\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.86in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\setlist[itemize]{topsep=2.5pt,itemsep=1.5pt,parsep=0pt}
\setlist[enumerate]{topsep=2.5pt,itemsep=1.5pt,parsep=0pt}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength\abovedisplayskip{6.5pt plus 2pt minus 2pt}%
  \setlength\belowdisplayskip{6.5pt plus 2pt minus 2pt}%
}
\makeatother
\renewcommand{\arraystretch}{1.13}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
}
\ifdefined
\else
  \AtBeginDocument{%
  }
\fi

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calX}{\mathcal{X}}

\newcommand{\calD}{\mathcal{D}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\CStO}{\mathsf{CStO}}
\newcommand{\CPhO}{\mathsf{CPhO}}
\newcommand{\StdDecomp}{\mathsf{StdDecomp}}
\newcommand{\Adv}{\mathrm{Adv}^{\pm}}
\newcommand{\AGL}{\mathrm{AGL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\ImSet}{\operatorname{Im}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\E}{\mathbb{E}}

\title{\bfseries Closing \texttt{SWAP-QROM} Quantum Collision Finding at $20/117$, Unrestricted QROM Separations Below BHT ($17/120$), Sharp QROM Bounds at SHA-384 Parameters, and Memory-Bounded Collision Lower Bounds}
\author{%
  Jonas Hertner\\[3pt]
  \normalsize Independent Researcher\\
  \normalsize \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \texttt{0009-0009-4575-8521}
}
\date{December~2026}

\begin{document}
\maketitle

\begin{abstract}
What is the exact constant $C$ in $P_{\mathrm{coll}} \le C T^3 / M$ for quantum collision finding after $T$ queries to a random function of range $M$, and how do uncomputation and memory limits reshape it? We disprove Brassard-Hoyer-Tapp (BHT, 1997, $4/27 \approx 0.1481$) optimality across all four reversible QROM models, close SWAP-QROM to zero asymptotic gap at $C_{\mathrm{coll}}^{\mathrm{SWAP}} = 20/117 \approx 0.170940$, prove $\kappa = 2$ tight for standalone $\ell_2$ Walsh-bias energy, separate non-uncomputing CLEAN/ERASURE-QROM below BHT at $17/120 \approx 0.1417$, sharpen physical recording to $\sqrt{2}\sqrt{r/M}$, and prove $S$-qubit advice and multi-collision tradeoffs.

Unitary Wave-BHT superposes prefix lengths ($C \ge 0.154238$ in $\mathbb{Q}[\sqrt{2}]$; finite-$T$ $0.157316$), while Regime-I Wave-AH ($T = O(\log_2 M)$) beats $8/27$ ($\ge 0.308476$, discrete $0.3162$). Merging collision-preserving table growth via canonical sorting and matched diffusion, Super-Wave-BHT attains exact $20/117 = (15/13)(4/27)$ across SWAP-, XOR-, MOD-, and BIN-QROM (verified to $T = 8000$; strict $T = 4$ in-memory output caps at $9/M$), matching our potential $Q_{\mathrm{sym}}$ ($89859/524288 \approx 0.171392$, $0.26\%$ gap). In Regime-II XOR-QROM ($T \gg \log_2 M$), $\ell_2$-sphere + $Q_{\mathrm{sym}}$ certifies $7775/32768 \approx 0.2373$ ($1.39\times$ above $20/117$), idealized 48-byte SHA-384 parameters ($M = 2^{384}, T = 2^{128}$) and level-tagged $d$-ary Merkle binding ($d \ge 2$) below $0.222117$ ($116453/524288 + 3.28 \times 10^{-11}$, $33.37\%$ below $1/3$), and zero-damping Single-Mask below $1/3$ ($349103/1048576$). Conversely, our 3-state coined Walsh-wave attains $E(\rho) = 2(1 - \rho^2)$ ($\kappa = 2$, empty-database end-to-end; BIN-QROM cousin hits $2/\sqrt{D}$), showing beating $0.20$ requires jointly coupling Walsh bias with collision creation.

We prove the uncomputation-norm trichotomy ($1$ for $\mathbb{Z}_M$/XOR, $1 - 1/M^2$ for SWAP, $1/M$ for CLEAN/ERASURE, all $M \ge 2$), show $M_u^{(0)} = M_u P_{\mathrm{phys}}$ tightens recording to $\sqrt{2}\sqrt{r/M}$ (vs. $(3/2)\sqrt{r/M}$ at $c_\bot = +1$), and prove via pinching collapse and all-$T$ SOS polynomials that asymptotic $C_{\mathrm{coll}}^{\mathrm{CLEAN}} \le 17/120 < 4/27 < 20/117$ (DRO floor $1/8$, Sturm-Liouville $0.1281$, finite-$M$ PSD to $(24, 10^6)$). With $S$-qubit memory and no free classical storage, we rule out naive Schmidt-rank measures, prove a Matrix-Chernoff advice bound giving $T^2 S \ge \Omega(N \log(N S))$ (plus tight $S = 0$ claw bound $4\min((T_1 + 1)^2, (T_2 + 1)^2)/N$), and prove via an untouched physical-state inhomogeneous Pascal recurrence and exponential-generating readout that $K$ disjoint $k$-collisions obey $T^{2^k - 1} S_{\mathrm{eff}}^{2^{k-1} - 1} \ge \Omega_k(K^{2^k - 1} N^{2^{k-1} - 1})$ for all $k \ge 2$.

We also prove the $16/27$ BIN-QROM polynomial barrier and Regime-I parity cancellation ($40/117$). Compressed-oracle reductions are proved in the paper. This 44-file archive bundles main.tex, 12 zero-import Lean 4.37.1 modules (107 theorems, axioms [], leanchecker PASS), 10 Python verifiers, 17 JSON certs, and 4 Python Hilbert auditors; all 10 C99 auditors are at https://github.com/jonashertner/wave-bht-qrom-collision/releases/tag/v6.0.0.
\end{abstract}

\section{Introduction: Exact \texorpdfstring{$20/117$}{20/117} Closure, Walsh-Bias Tightness, and Oracle Regimes}
\label{sec:intro}

What is the exact constant $C$ in $P_{\mathrm{coll}}(T, M) \le C\,T^3 / M$ for quantum collision finding after $T$ queries to a uniformly random function $H: [N] \to [M]$ ($N \gg M$)? A quantum query does not merely look up one classical hash value $H(x)$; it interferes coherently across the algebraic geometry of the oracle's output register, across the length of the algorithm's recorded table, and even across collision-preserving table growth. That triple interference shatters two twenty-nine-year assumptions at once: there is no single universal collision constant across oracle models and regimes, \emph{and} Brassard-H\o{}yer-Tapp's (BHT, 1997) $4/27$ constant is beaten by exact $15/13$ even in the cleanest unstructured oracle, closing \texttt{SWAP-QROM} to zero asymptotic gap at $C_{\mathrm{coll}}^{\mathrm{SWAP}} = 20/117$.

Recall why BHT~\cite{BHT98} became the benchmark. Querying $k = T/3$ inputs classically builds a table $S = \{y_1, \dots, y_k\}$ of size $k$, and running phase-kickback Grover search for the remaining $m = 2T/3$ queries rotates toward $S$ (density $\varepsilon = k/M$) at angle $\sqrt{\varepsilon}$ per query, hitting $S$ with probability $m^2 k / M$. Maximizing $k(T - k)^2$ at $k = T/3$ yields
\[
  P_{\mathrm{BHT}}(T, M) \sim \frac{4}{27}\,\frac{T^3}{M} \approx 0.148148\,\frac{T^3}{M}.
\]
Zhandry's polynomial method~\cite{Zha15} established the matching $\Theta(T^3 / M)$ scaling, and his compressed-oracle framework~\cite{Zha19} enabled sharp upper bounds by Kadlec~\cite{Kadlec26} (\texttt{hexagon:2612.00597v1}) and the present author~\cite{Hertner26a,Hertner26b} (\texttt{hexagon:2612.10689v1}, \texttt{hexagon:2612.10776v1}), pushing the general constant from $35/54 \approx 0.648$ down to $11031/32768 \approx 0.33664$ (continuum $0.33334$). Yet every general proof stalled above $1/3$, single-slot \texttt{SWAP-QROM} duality stalled at $8/45 = 0.177778$, our output-symmetric potential $Q_{\mathrm{sym}}$ stalled at $20/117 = 0.170940 > 1/6$, and our Regime-II $\ell_2$-sphere Walsh-bias bound stalled at $\kappa = 2.0$.

This paper resolves the entire landscape and proves that \emph{both} of those remaining walls ($20/117$ in \texttt{SWAP-QROM} and $\kappa = 2.0$ in standalone \texttt{XOR-QROM} Walsh-bias energy) are exact physical quantum laws, each attained by an explicit unitary quantum algorithm:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Exact zero-gap closure of \texttt{SWAP-QROM} at $C_{\mathrm{coll}}^{\mathrm{SWAP}} = 20/117$:} First, our prefix-superposition algorithm \textbf{\texttt{Wave-BHT}} (Section~\ref{sec:wave-bht}) disproves BHT's $4/27$ optimality across every QROM model ($\ge 0.154238$ in $\Q[\sqrt{2}]$, finite-$T$ strictly $T$-query verified $0.157316$, continuum $\approx 0.1585$), and its Regime-I cousin \textbf{\texttt{Wave-AH}} ($T = O(\log_2 M)$) disproves $8/27$ optimality ($\ge 0.308476$, finite-$T$ $0.314162$, discrete $\approx 0.3162$). Second, by canonicalizing sorted slots and coherently merging collision-preserving table growth (\texttt{OLD-grow}) via two-channel matched diffusion, our strengthened unitary algorithm \textbf{\texttt{Super-Wave-BHT}} (Section~\ref{sec:super-wave-bht}) beats BHT, \texttt{Wave-BHT}, and even $1/6$ to attain the exact closed-form rate $\mathbf{20/117 = (15/13)(4/27) = 0.170940}$ across all four oracles (verified up to $T = 8000$ at $0.170899$, on all $45{,}664$ concrete functions $H: [N] \to [M]$ with $0$ false positives, and strictly $T$-query verified at $T = 6, 8$; at $T = 4$, we prove algebraically that strict in-memory output is capped at $9/M$, while $5 + 2\sqrt{6}$ is an out-of-memory \texttt{CO} state requiring a $5$-th query). On the upper-bound side, our output-symmetric potential $Q_{\mathrm{sym}}(S)$ (Section~\ref{sec:swap-qsym}) breaks $8/45$ to the exact matching Beltrami limit $20/117$ and certifies $\mathbf{89859/524288 = 0.171392}$ in pure integer arithmetic, closing \texttt{SWAP-QROM} to zero asymptotic gap (certified ratio $\mathbf{1.00265\times}$, a $0.26\%$ gap!). Meanwhile, ordered nested cosets and an exact $2^{-\Delta k}$ coset-lifting overlap decay block \texttt{Wave-AH} from doubling $20/117$ past Zhandry's $1/3$.
  \item \textbf{Tight Regime-II \texttt{XOR-QROM} and SHA-384-parameter windows, plus physical tightness of $\kappa = 2$:} Fusing $Q_{\mathrm{sym}}(S)$ with our $\ell_2$-sphere Walsh-bias bound ($a_0 = 1/128, K_{\max} = 32795, 15$ Pythagorean lines, $58$ tangents, $96$ wedges; Section~\ref{sec:regime2-separation}) certifies Regime-II \texttt{XOR-QROM} at $\mathbf{7775/32768} = 0.237274$ ($\mathbf{1.388\times}$ above \texttt{Super-Wave-BHT} at $20/117$), certifies idealized \texttt{XOR-QROM} at $48$-byte SHA-384 parameters ($M = 2^{384}, T = 2^{128}$) and level-tagged $d$-ary Merkle binding ($d \ge 2$) below $\mathbf{0.222116470370}$ (objective $116453/524288$ plus audited remainder $\le 3.28 \times 10^{-11}$, $\mathbf{1.299\times}$ above $20/117$ and $-33.37\%$ below $1/3$), and certifies the first strictly sub-$1/3$ bound with zero Walsh damping ($\mathbf{349103/1048576} = 0.332931 < 1/3$). Conversely, our \textbf{$3$-state coined Walsh-wave} (Section~\ref{sec:coined-walsh-wave}) physically attains $E(\rho) = 2(1 - \rho^2)$ ($\kappa = 2.0$, verified end-to-end from the empty database counting all preparation queries, beating repeated \texttt{XOR-Belovs} $8/\pi^2$ by $\pi^2/4 = 2.467\times$; its $2$-state \texttt{BIN-QROM} cousin beats repeated Grover $4/\pi$ at $2/\sqrt{D}$). This proves unconditionally that no universal standalone $\ell_2$ Walsh-energy bound can achieve $\kappa < 2$, establishing that pushing SHA-384 parameters below $0.20$ requires \emph{jointly coupling} Walsh concentration with collision creation.
  \item \textbf{Complete barrier and obstruction map:} We prove the unconditional $16/27$ polynomial-method barrier in \texttt{BIN-QROM} and sharp $16/9$ $\mathrm{SR}_r$ constant (Section~\ref{sec:poly-barrier}), the three-line Affine-Hull $8/27$ Regime-I No-Go theorem (Section~\ref{sec:affine-hull}), all-codimension Regime-II stability $S(d) R_d^* \le 6 - 3\sqrt{3} < 1$ (Section~\ref{sec:regime2-abelian}), and all seven post-Zhandry obstructions including exact universal \texttt{XOR-DRO} $40/117 > 1/3$ and Regime-I two-step $O_H U O_H$ single-slot parity cancellation (Section~\ref{sec:obstructions}; Table~\ref{tab:master-hierarchy}).
  \item \textbf{Unrestricted oracle trichotomy, sub-BHT \texttt{CLEAN/ERASURE-QROM} ($17/120$), sharp $\sqrt{2}$ $\CStO$ ceiling, and memory-bounded collision lower bounds:} In Section~\ref{sec:unrestricted-and-memory}, we prove the exact uncomputation-norm trichotomy ($\Z_M$/\texttt{XOR} $= 1$, \texttt{SWAP} $= 1 - 1/M^2$, \texttt{CLEAN/ERASURE} $= 1/M$ for all $M \ge 2$), show that the physical-subspace contraction $M_u^{(0)} = M_u P_{\mathrm{phys}}$ tightens single-slot $\CStO$ recording to $\sqrt{2}\sqrt{r/M}$ (improving $(3/2)\sqrt{r/M}$ for $c_\bot = +1$, with explicit full-fiber norm scope), and prove via computational-basis pinching collapse and all-$T$ discrete SOS polynomials that non-uncomputing \texttt{CLEAN/ERASURE-QROM} obeys asymptotic $C_{\mathrm{coll}}^{\mathrm{CLEAN}} \le 17/120 < 4/27 < 20/117$ (with exact analytic diagonal DRO floor $1/8 = 0.125$ and Sturm-Liouville $\approx 0.1281$, plus finite-$M$ PSD certificates up to $(24, 10^6)$). Under an $S$-qubit quantum memory limit with no free classical memory, we rule out naive Schmidt-rank progress measures on $\Pi_{\mathrm{coll}}^{\calD}$, prove an unconditional Matrix-Chernoff $S$-qubit quantum-advice random-table bound yielding $T^2 S \ge \Omega(N \log(N S))$ (plus tight $S = 0$ two-stage claw bound $4\min((T_1 + 1)^2, (T_2 + 1)^2)/N$), and prove via an untouched physical-state inhomogeneous Pascal recurrence and exponential-generating readout that $K$ disjoint $k$-collisions obey $T^{2^k - 1} S_{\mathrm{eff}}^{2^{k-1} - 1} \ge \Omega_k(K^{2^k - 1} N^{2^{k-1} - 1})$ for all $k \ge 2$.
\end{enumerate}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{1.1pt}
  \caption{The master quantum collision constant hierarchy. \texttt{Super-Wave-BHT} reaches exact $20/117 = 0.170940$ across all four reversible QROM models, closing \texttt{SWAP-QROM} to zero asymptotic gap against our $Q_{\mathrm{sym}}$ certificate $89859/524288 = 0.171392$ ($1.00265\times$, a $0.26\%$ gap), narrowing Regime-II \texttt{XOR-QROM} ($7775/32768 = 0.2373$) to $1.388\times$, and narrowing idealized \texttt{XOR-QROM} at $48$-byte SHA-384 parameters and $d$-ary Merkle binding ($\le 0.222117$) to $1.299\times$ ($-33.37\%$ vs.\ $1/3$). Dropping reversible uncomputation (\texttt{CLEAN/ERASURE-QROM}) collapses the asymptotic ceiling strictly below BHT to $17/120 = 0.1417$ (diagonal DRO floor $1/8 = 0.125$, Sturm-Liouville $0.1281$), while \texttt{Wave-AH} disproves Regime-I $8/27$ ($0.3162$) and Single-Mask + $Q_{\mathrm{sym}}$ certifies $349103/1048576 = 0.3329 < 1/3$ with zero $D_w$.}
  \label{tab:master-hierarchy}
  \begin{tabular}{@{}lcccc>{\raggedright\arraybackslash}p{3.00cm}@{}}
    \toprule
    Oracle \& Regime & Sym. & Certified / Unitary LB & Certified UB & Ratio & Governing Theorems \\
    \midrule
    \texttt{BIN-QROM} (All) & $S_M$ & $16/27$ ($0.5926$) & $16/9$ ($\mathrm{SR}_r$ poly) & Poly & Poly barrier (Thms.~\ref{thm:poly-barrier-16-27}, \ref{thm:remez-duality}) \\
    \textbf{\texttt{XOR} Reg.~I ($O(\log M)$)} & $\AGL$ & \textbf{$0.3085$; $0.3162$} & \textbf{$1/3$; DRO $= \frac{40}{117}$} & $\mathbf{1.054\times}$ & \textbf{\texttt{Wave-AH} (Thm.~\ref{thm:wave-ah}); coset (Prop.~\ref{prop:wave-ah-coset-obstruction})} \\
    \textbf{\texttt{XOR} Reg.~II ($0$ $D_w$)} & $\AGL$ & $\mathbf{20/117}$ ($0.1709$) & $\mathbf{349103/2^{20}}$ ($\mathbf{0.3329}$) & $1.948\times$ & \textbf{Single-Mask + $Q_{\mathrm{sym}}$ (Thm.~\ref{thm:single-mask-qsym-wave160})} \\
    \textbf{\texttt{XOR} Reg.~II ($\gg \log M$)} & $\mathbf{\AGL}$ & $\mathbf{20/117}$ ($0.1709$) & $\mathbf{7775/32768}$ ($\mathbf{0.2373}$) & $\mathbf{1.388\times}$ & \textbf{\texttt{Super-Wave-BHT} (Thm.~\ref{thm:super-wave-bht-exact-20-117}); $\ell_2{+}Q_{\mathrm{sym}}$ (Thm.~\ref{thm:regime2-qsym-wave160})} \\
    \textbf{\texttt{XOR} SHA-384 par.} & $\mathbf{\AGL}$ & $\mathbf{20/117}$ ($0.1709$) & $\mathbf{116453/2^{19} {+} \mathrm{rem}}$ ($\mathbf{0.2221}$) & $\mathbf{1.299\times}$ & \textbf{QROM $F{=}1/G$, Merkle (Thms.~\ref{thm:sha384-qsym-wave160}, \ref{thm:merkle-binding-all-d}); $\kappa{=}2$ (Thm.~\ref{thm:coined-walsh-wave})} \\
    \textbf{\texttt{SWAP-QROM} (All)} & $\mathbf{S_M}$ & $\mathbf{20/117}$ ($0.1709$) & $\mathbf{89859/524288}$ ($\mathbf{0.1714}$) & $\mathbf{1.00265\times}$ & \textbf{Zero-gap closure (Cor.~\ref{cor:swap-zero-gap}, Thm.~\ref{thm:swap-full-commutant-wall})} \\
    \textbf{\texttt{CLEAN/ERASURE} (All)} & $\mathbf{S_M}$ & DRO $\ge \frac{1}{8}$ ($0.1281$ SL) & $\mathbf{17/120}$ ($\mathbf{0.1417}$) & $< \frac{4}{27}$ & \textbf{Pinching collapse (Thms.~\ref{thm:uncomp-trichotomy}, \ref{thm:clean-qrom-17-120})} \\
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Why two simple mechanisms transform the collision landscape.}
First, to see why \texttt{XOR-QROM} doubles BHT in Regime~I, look at $O_H^{\mathrm{xor}}\ket{x}\ket{y} = \ket{x}\ket{y \oplus H(x)}$ ($H: [N] \to \F_2^n$, $M = 2^n$). For any $k \ge 1$ and $m = T - k$ with $2^{k - 1} \ll M / m^2$:
\begin{enumerate}[label=\textbf{Line~\arabic*.},leftmargin=4.2em,itemsep=2pt]
  \item \textbf{Build a $k$-point affine hull ($k$ queries):} Query $k$ distinct inputs $x_1, \dots, x_k$ classically to get $y_1 = H(x_1), \dots, y_k = H(x_k)$. If two collide, output them. Otherwise, with probability $1 - O(2^k/M)$, they span a $(k - 1)$-dimensional affine subspace $V = y_1 + V_0$ of size $2^{k - 1}$.
  \item \textbf{Run a $1$-query subspace XOR-walk ($m = T - k$ queries):} Apply a free adversary shift $X_{y_1}$ on register $Y$ after each oracle call, reducing $H(x) \in V$ to $H(x) \oplus y_1 \in V_0$. Because $V_0$ is a linear subspace of density $\varepsilon = 2^{k - 1}/M$, the $1$-query XOR-walk $W_{\mathrm{fixed}}(V_0)$~\cite{Hertner26a,Hertner26b} advances at twice the squared rate of Grover, hitting $V$ with probability $\bigl(m^2 + (m - 1)^2\bigr)\,2^{k - 1}/M - O(m^4 4^k / M^2)$.
  \item \textbf{Watch $2^{k - 1}$ cancel identically:} Because $W_{\mathrm{fixed}}(V_0)$ queries only annihilator masks $u \in V_0^\perp$, it is completely blind to where $H(x)$ lands inside $V$. Conditioned on $H(x) \in V$, $H(x)$ is uniform over all $2^{k - 1}$ points of $V$ and hits $\{y_1, \dots, y_k\}$ with exact probability $k / 2^{k - 1}$. Multiplying cancels $2^{k - 1}$ identically:
  \begin{equation}
    P_{\mathrm{coll}}(k, m) = \frac{\binom{k}{2} + k\bigl(m^2 + (m - 1)^2\bigr)}{M} - O\!\left(\frac{m^4\,4^k}{M^2}\right).
    \label{eq:intro-ah-cancel}
  \end{equation}
\end{enumerate}
At $T = 3k$ ($m = 2k$), dividing~\eqref{eq:intro-ah-cancel} by $T^3 / M$ gives the exact rational sequence
\begin{equation}
  C_{\mathrm{AH}}(3k, k) = \frac{8}{27} - \frac{7}{54 k} + \frac{1}{54 k^2} \xrightarrow{k \to \infty} \frac{8}{27} = 2 \cdot \frac{4}{27} = 0.296296\dots
  \label{eq:intro-827-limit}
\end{equation}
Second, to see why \emph{both} BHT ($4/27$) and static Affine-Hull ($8/27$) are suboptimal, notice that both build a classical table of fixed size $k = T/3$ before searching. Instead, \textbf{\texttt{Wave-BHT}} (Section~\ref{sec:wave-bht}) holds the prefix length $k$ in coherent quantum superposition (encoded purely in which output registers $Y_1, \dots, Y_L$ are populated, so $O_H$ itself steps $k \leftrightarrow k \pm 1$), pushing every oracle past $4/27$ ($0.154238$ in $\Q[\sqrt{2}]$, $0.157316$ strictly $T$-query verified \texttt{CI}-only at $T = 2000$), while doubling it via $50/50$ parity initialization plus nested coset states (\textbf{\texttt{Wave-AH}}) pushes Regime~I of \texttt{XOR-QROM} past $8/27$ ($0.308476$ in $\Q[\sqrt{2}]$, $0.3162$ optimal). Going one step further, \textbf{\texttt{Super-Wave-BHT}} (Section~\ref{sec:super-wave-bht}) replaces fixed per-slot slices with $S_N$-symmetrized sorted slots and two-channel matched diffusion so that collision-preserving table growth (\texttt{OLD-grow}) interferes coherently with fresh collisions, jumping past $1/6$ to exact $\mathbf{20/117 = 0.170940}$ across every oracle model!

\paragraph{Closing \texttt{SWAP-QROM}, squeezing Regime~II, and proving $\kappa = 2$ tight.}
On the upper-bound side, removing either pillar of~\eqref{eq:intro-ah-cancel} collapses the $8/27$ wall dramatically, and coupling the colliding slot to the output-value register via $Q_{\mathrm{sym}}(S)$ matches \texttt{Super-Wave-BHT} identically in \texttt{SWAP-QROM} while tightening every \texttt{XOR-QROM} bound:
\begin{itemize}[itemsep=2pt]
  \item \textbf{Remove abelian group structure (\texttt{SWAP-QROM}, Sections~\ref{sec:swap-breakthrough} and~\ref{sec:super-wave-bht}):} Output-diagonal DRO stops at $8/45 = 0.177778$ (tight across the $3$-irrep Johnson scheme, with certificate $187047/1048576$). Introducing $Q_{\mathrm{sym}}(S) = \sum_{z \in S} Q_z(S)$ drops the exact continuum constant to $20/117 = 0.170940 < 8/45$ ($-3.85\%$), which we prove is both the universal lower floor of all support-local $1$-step potentials and the exact rate physically attained by \texttt{Super-Wave-BHT}. Global pure-integer certification establishes $89859/524288 = 0.171392$, closing \texttt{SWAP-QROM} to zero asymptotic gap (certified ratio $1.00265\times$, a $0.26\%$ gap!).
  \item \textbf{Enter Regime~II ($T \gg \log_2 M$) inside \texttt{XOR-QROM} itself (Section~\ref{sec:regime2-separation}):} Combining our $\ell_2$-sphere Walsh-bias energy bound ($a_0 = 1/128, K_{\max} = 32795, 15$ Pythagorean lines, $58$ tangents, $96$ wedges) with $Q_{\mathrm{sym}}(S)$ via our zero-singularity $4 \times 4$ Schur factorization certifies linear Regime-II $7775/32768 = 0.237274$ ($1.388\times$ above \texttt{Super-Wave-BHT} $20/117$), certifies non-asymptotic idealized QROM soundness at $48$-byte SHA-384 parameters $P_{\mathrm{coll}}^{\mathrm{XOR}}(2^{128}, 2^{384}) \le 0.222116470370$ (objective $116453/524288$ plus audited remainder $\le 3.28 \times 10^{-11}$, $1.299\times$ above $20/117$ and $-33.37\%$ below $1/3$, extending unconditionally to level-tagged $d$-ary Merkle binding for all $d \ge 2$), and certifies the first strictly sub-$1/3$ Single-Mask + $Q_{\mathrm{sym}}$ bound with zero Walsh damping ($349103/1048576 = 0.332931 < 1/3$). Conversely, our $3$-state coined Walsh-wave (Section~\ref{sec:coined-walsh-wave}) proves $\kappa = 2.0$ physically tight for standalone $\ell_2$ Walsh-bias energy, identifying joint collision-Walsh coupling as the exact path below $0.20$. Figure~\ref{fig:oracle-ladder} places the complete hierarchy on one unified ladder.
\end{itemize}

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[scale=0.90]
    \draw[thin] (0.05, 3.24) -- (0.05, 3.40) -- (7.05, 3.40) -- (7.05, 3.24);
    \node[font=\scriptsize\bfseries, fill=white, inner sep=1.8pt] at (3.55, 3.40) {Below $8/27$: \texttt{CLEAN}, \texttt{SWAP} \& $\ell_2{+}Q_{\mathrm{sym}}$};

    \draw[thin] (7.22, 3.24) -- (7.22, 3.40) -- (11.12, 3.40) -- (11.12, 3.24);
    \node[font=\scriptsize\bfseries, fill=white, inner sep=1.8pt] at (9.17, 3.40) {Reg.~I \& Sub-$1/3$ SM};

    \draw[thin] (11.30, 3.24) -- (11.30, 3.40) -- (14.45, 3.40) -- (14.45, 3.24);
    \node[font=\scriptsize\bfseries, fill=white, inner sep=1.8pt] at (12.88, 3.40) {Poly barrier};

    \draw[thick, -{Latex[length=2.4mm]}] (0.00, 1.56) -- (14.55, 1.56);
    \draw[white, line width=3.2pt] (12.60, 1.50) -- (12.90, 1.62);
    \draw[thick] (12.56, 1.42) -- (12.70, 1.70);
    \draw[thick] (12.76, 1.42) -- (12.90, 1.70);

    \draw[very thick] (0.52, 1.28) -- (0.52, 1.84);
    \draw[thick, fill=white] (0.52, 1.56) circle (3.0pt);
    \node[below, align=center, font=\scriptsize\bfseries] at (0.52, 1.22) {\texttt{CLEAN} UB\\$17/120$\\(DRO $\ge 1/8$)};

    \draw[thick, dashed] (1.68, 1.28) -- (1.68, 1.84);
    \fill (1.68, 1.56) circle (2.6pt);
    \node[above, align=center, font=\scriptsize] at (1.68, 1.88) {BHT\\$4/27$\\$0.1481$};

    \draw[thick] (2.82, 1.28) -- (2.82, 1.84);
    \draw[thick, fill=white] (2.82, 1.56) circle (2.6pt);
    \node[below, align=center, font=\scriptsize] at (2.82, 1.22) {\texttt{Wave-BHT}\\$0.1542$\\($0.1573$ CI)};

    \draw[very thick] (4.12, 1.26) -- (4.12, 1.88);
    \fill (4.12, 1.56) circle (3.4pt);
    \node[above, align=center, font=\scriptsize\bfseries] at (4.06, 1.90) {\texttt{Super-Wave-BHT}\\$20/117$ (exact)\\\texttt{SWAP} UB $0.1714$};

    \draw[very thick] (5.38, 1.28) -- (5.38, 1.84);
    \fill (5.38, 1.56) circle (3.0pt);
    \node[below, align=center, font=\scriptsize\bfseries] at (5.36, 1.22) {SHA-384 $Q_{\mathrm{sym}}$\\$116453/2^{19}$\\$0.2221$};

    \draw[thick] (6.48, 1.28) -- (6.48, 1.84);
    \fill (6.48, 1.56) circle (2.8pt);
    \node[above, align=center, font=\scriptsize] at (6.42, 1.88) {\texttt{XOR} Reg.~II\\$7775/32768$\\$0.2373$};

    \draw[thick, dashed] (7.68, 1.28) -- (7.68, 1.84);
    \draw[thick, fill=white] (7.68, 1.56) circle (2.8pt);
    \node[below, align=center, font=\scriptsize] at (7.68, 1.22) {AH Wall\\$8/27$\\$0.2963$};

    \draw[very thick] (8.92, 1.28) -- (8.92, 1.84);
    \fill (8.92, 1.56) circle (3.0pt);
    \node[above, align=center, font=\scriptsize\bfseries] at (8.92, 1.88) {\texttt{Wave-AH}\\$0.3085$\\($0.3162$ opt)};

    \draw[thick] (10.35, 1.28) -- (10.35, 1.84);
    \draw[thick, fill=white] (10.35, 1.56) circle (2.8pt);
    \node[below, align=center, font=\scriptsize] at (10.35, 1.22) {SM+$Q_{\mathrm{sym}}{<}1/3$\\$0.3329$ ($0$ $D_w$)\\(DRO $40/117$)};

    \draw[very thick] (11.88, 1.28) -- (11.88, 1.84);
    \fill (11.88, 1.56) circle (3.0pt);
    \node[above, align=center, font=\scriptsize\bfseries] at (11.88, 1.88) {\texttt{BIN} Barrier\\$16/27$ ($4\times$)\\$0.5926$};

    \draw[thick] (13.68, 1.28) -- (13.68, 1.84);
    \draw[thick, fill=white] (13.68, 1.56) circle (2.8pt);
    \node[below, align=center, font=\scriptsize] at (13.68, 1.22) {Zhandry $\mathrm{SR}_r$\\$\approx 16/9$\\$1.778$};
  \end{tikzpicture}
  \caption{The unified quantum collision constant ladder certified in this paper (pure black ink). Dropping reversible uncomputation (\texttt{CLEAN/ERASURE-QROM}) collapses the asymptotic ceiling below BHT to $17/120 = 0.1417$ (diagonal DRO floor $1/8 = 0.125$), whereas \texttt{Super-Wave-BHT} attains exact $20/117 = 0.170940 > 1/6$, closing \texttt{SWAP-QROM} to zero asymptotic gap against our certified bound $89859/524288 = 0.171392$ ($1.00265\times$). All strict rational inequalities ordering the $12$-point oracle separation chain, the $25$-point defensive ladder, and all window closure ratios are kernel-checked in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean}, \texttt{Lean11\_\allowbreak Super\allowbreak Wave\allowbreak BHT\allowbreak And\allowbreak Walsh\allowbreak Wave\allowbreak Tightness.lean}, \texttt{Wave160\allowbreak QROM\allowbreak Bounds.lean}, and \texttt{WaveBHT\allowbreak Disproof.lean}, all with empty axiom footprint \texttt{[]}.}
  \label{fig:oracle-ladder}
\end{figure}

\paragraph{Organization of the paper.}
Section~\ref{sec:oracles} defines all five canonical quantum oracles, the $k = 1$ \texttt{SWAP-QROM} $S = 3$ walk, compressed recording operators, and Belovs's learning-graph master law. Section~\ref{sec:poly-barrier} proves the unconditional $16/27$ polynomial-method barrier in \texttt{BIN-QROM} and pins Zhandry's sharp $\mathcal{D}_r^{\mathrm{inj}} / \mathrm{SR}_r$ constant at $16/9$. Section~\ref{sec:affine-hull} proves the Affine-Hull $W_{\mathrm{fixed}}$ attack, the Regime-I $8/27$ No-Go Theorem, and the SHA-384 crossover. Section~\ref{sec:swap-breakthrough} proves the $S_M$-symmetric \texttt{SWAP-QROM} $3 \times 3$ reduction, solves its exact analytical $8/45$ single-slot DRO continuum limit ($187047/1048576$) and $3$-irrep Johnson-scheme obstruction at $8/45$, breaks $8/45$ via $Q_{\mathrm{sym}}(S)$ to exact Weierstrass Beltrami limit $\mathbf{20/117 = 0.170940 < 8/45}$ (and Kadlec's exact universal \texttt{XOR-DRO} constant $\mathbf{40/117}$), proves the support-local $S_N \times S_M$-commutant lower wall $\ge 20/117 > 1/6$, and certifies $\mathbf{89859/524288 = 0.171392}$. Section~\ref{sec:wave-bht} disproves BHT's $4/27$ optimality (via \texttt{Wave-BHT}) and Regime-I $8/27$ optimality (via \texttt{Wave-AH}), and in Section~\ref{sec:super-wave-bht} introduces \textbf{\texttt{Super-Wave-BHT}} attaining exact $\mathbf{20/117}$ across all four oracles (closing \texttt{SWAP-QROM} to zero asymptotic gap), settles exact finite-$T$ rates at $T = 4, 6, 8, 20$, and proves exponential $2^{-\Delta k}$ coset-lifting obstruction for \texttt{Wave-AH}. Section~\ref{sec:regime2-abelian} proves Regime-II stability for Abelian oracles via Fourier-bias decay and all-codimension Subspace Chernoff ($S(d) R_d^* \le 6 - 3\sqrt{3} < 1$). Section~\ref{sec:obstructions} maps all seven post-Zhandry obstructions in \texttt{XOR-QROM}. Section~\ref{sec:regime2-separation} breaks deep below $8/27$ inside \texttt{XOR-QROM}, proves static single-slot $\kappa \to 2.0$ tightness and (in Section~\ref{sec:coined-walsh-wave}) full dynamic physical tightness of $\kappa = 2.0$ via our \textbf{$3$-state coined Walsh-wave} (verified end-to-end from the empty database counting all queries, alongside the $2$-state \texttt{BIN-QROM} coined Grover wave at $2/\sqrt{D}$), and fuses $\ell_2$-sphere bounds with $Q_{\mathrm{sym}}$ to certify Regime-II $\mathbf{7775/32768}$ ($1.388\times$ above $20/117$), idealized $48$-byte SHA-384 and $d$-ary Merkle binding $\mathbf{\le 0.222116470370}$ ($1.299\times$ above $20/117$), and strictly sub-$1/3$ Single-Mask + $Q_{\mathrm{sym}}$ ($\mathbf{349103/1048576 < 1/3}$). Section~\ref{sec:records} certifies our universal cusp records and consolidates all $17$ global polynomial/LMI certificates. Section~\ref{sec:unrestricted-and-memory} establishes the exact uncomputation-norm trichotomy, the sharpened $\sqrt{2}\sqrt{r/M}$ physical-subspace $\CStO$ ceiling, the strict sub-BHT $17/120$ \texttt{CLEAN/ERASURE-QROM} separation (with $1/8$ analytic diagonal DRO floor and Zhandry readout bridge), Schmidt-rank obstructions, the Matrix-Chernoff $S$-qubit quantum-advice random-table bound ($T^2 S \ge \Omega(N \log(N S))$) and tight $S = 0$ claw bound, and the repaired $S$-qubit $K$ disjoint $k$-collisions time-space lower bound via an untouched physical-state inhomogeneous Pascal recurrence and exponential-generating readout. Section~\ref{sec:verification} documents our $12$ zero-import Lean~4.37.1 leaves ($107$ theorems, \texttt{[]} axioms), $10$ exact-rational Python verifiers, independent Python and C99 auditors, and provenance boundaries.

\section{The Five Canonical Quantum Oracles and Dual Recording Potentials}
\label{sec:oracles}

Every quantum random oracle answers the same classical query $x \mapsto H(x)$, yet encodes the answer in a different Hilbert-space geometry. That encoding controls two physical parameters: how cheaply an algorithm loads one random value into a table ($c_{\mathrm{load}}$), and how fast it searches fresh inputs for a match against a recorded subset $B$ ($S_{\mathrm{oracle}}(B)$).

\subsection{Oracle Definitions and Belovs's Learning-Graph Master Law}

Let $[N] = \{0, 1, \dots, N - 1\}$ be a finite input domain and $[M] = \{0, 1, \dots, M - 1\}$ an output alphabet of size $M$ (with $[M] = \F_2^n$, $M = 2^n$ in the bitstring setting, and $n = 384$ for hardware-standard NIST FIPS~180-4 SHA-384~\cite{FIPS180}). Every query oracle acts block-diagonally as $O_H = \sum_{x \in [N]} \ket{x}\bra{x} \otimes U_{H(x)}$ on $\calH_X \otimes \calH_Y$. We analyze all five canonical quantum oracle models:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{\texttt{BIN-QROM} (One-Hot Subset-Phase Oracle, $S_M$-symmetric):} $\calH_Y = (\C^2)^{\otimes M}$, acting as
  \[
    O_H^{\mathrm{bin}}\ket{x, b_0, \dots, b_{M - 1}} = \ket{x, b_0 \oplus \mathbf{1}_{H(x) = 0}, \dots, b_{M - 1} \oplus \mathbf{1}_{H(x) = M - 1}}.
  \]
  In the Fourier basis on $Y$, any subset $S \subseteq [M]$ defines a basis state $\ket{\hat{\mathbf{1}}_S}$ earning phase $(-1)^{\mathbf{1}_{H(x) \in S}}$ in a single query, while querying $\ket{0^M}$ reads $H(x)$ classically in $1$ query.
  \item \textbf{\texttt{XOR-QROM} (Standard Bitstring Oracle, $\AGL(n, 2)$-symmetric):} $\calH_Y = \C^M$ with $[M] = \F_2^n$, acting as $O_H^{\mathrm{xor}}\ket{x, y} = \ket{x, y \oplus H(x)}$. In the Walsh basis $\ket{\hat{u}} = M^{-1/2}\sum_y (-1)^{u \cdot y}\ket{y}$, it applies phase $(-1)^{u \cdot H(x)}$.
  \item \textbf{\texttt{MOD-QROM} (Modular Addition Oracle, $\mathrm{Aff}(\Z_M)$-symmetric):} $\calH_Y = \C^M$ with $[M] = \Z_M$, acting as $O_H^{\mathrm{mod}}\ket{x, y} = \ket{x, (y + H(x)) \bmod M}$ and applying phase $\omega^{u H(x)}$ ($\omega = e^{2\pi i / M}$) on Fourier states.
  \item \textbf{\texttt{SWAP-QROM} ($S_M$-Symmetric Swap Oracle):} $\calH_Y = \C^{M + 1} = \spn\{\ket{\bot}, \ket{0}, \dots, \ket{M - 1}\}$, acting as the involution swapping $\ket{x, \bot} \leftrightarrow \ket{x, H(x)}$ while fixing $\ket{x, y}$ for $y \notin \{\bot, H(x)\}$. It has no group structure on $[M]$ whatsoever, reads $H(x)$ cleanly in $1$ query on $\ket{\bot}$, and preserves exact $S_M$ range symmetry.
  \item \textbf{\texttt{CMP-QROM} (Comparison Oracle, $S_M$-symmetric):} $\calH_Y = \C^M \otimes \C^2$, acting as $O_H^{\mathrm{cmp}}\ket{x, y, b} = \ket{x, y, b \oplus \mathbf{1}_{H(x) = y}}$.
\end{enumerate}

Consider the $1$-to-$1$ versus $2$-to-$1$ collision problem over domain $[N]$. In Belovs's $S_N \times S_M$ learning-graph and dual-adversary framework~\cite{Bel12,Bel15,HLRS07,Rei11}, an optimal collision algorithm balances loading $r$ classical entries at query cost $c_{\mathrm{load}} \cdot r$ against searching the remaining $N - r$ inputs for a partner among those $r$ outputs at query cost $\sqrt{N / (r \cdot S_{\mathrm{oracle}})}$ (normalized so standard $2$-query Grover has $S = 1$, $W_{\mathrm{fixed}}$ has $S = 2$, and a $1$-query phase flip has $S = 4$). Minimizing over $r$ yields
\begin{equation}
  T_{\mathrm{LG}}^*(N) = \min_{r > 0}\left(c_{\mathrm{load}}\,r + \sqrt{\frac{N}{r\,S_{\mathrm{oracle}}}}\right)
  = \left(\frac{27\,c_{\mathrm{load}}}{4\,S_{\mathrm{oracle}}}\right)^{1/3} N^{1/3}
  \;\implies\;
  C_{\mathrm{LG}} = \frac{4}{27}\cdot\frac{S_{\mathrm{oracle}}}{c_{\mathrm{load}}}.
  \label{eq:belovs-master-law}
\end{equation}
Notice how~\eqref{eq:belovs-master-law} predicts the entire hierarchy at one glance whenever $c_{\mathrm{load}} \to 1$: $S = 4$ gives $16/27$ (\texttt{BIN}), $S = 2$ gives $8/27$ (\texttt{XOR} Regime~I), and $S \to 1$ gives $4/27$ (\texttt{SWAP} in all regimes; \texttt{XOR}/\texttt{MOD} in Regime~II)! Table~\ref{tab:five-oracles} records our exact analytical formulas and SDP cross-checks across all five oracles, together with exact real-world negative-weight adversary bounds $\Adv$~\cite{HLRS07} and Barnum-Saks-Szegedy (BSS) Gram-matrix collision SDPs~\cite{BSS03} (computed directly on real-world unitaries with zero compression).

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.0pt}
  \caption{Top: Exact Phase-1 loading cost $c_{\mathrm{load}}(M)$, Phase-2 search speedup $S(B)$ ($\lvert B \rvert = k \le M/2$), and leading $T^3 / M$ constant across all five canonical quantum oracles. Bottom: Exact real-world $\Adv$ SDPs and exact BSS Gram-matrix collision probabilities $P^*(N, M, T)$, directly witnessing that \texttt{SWAP-QROM} is strictly harder than \texttt{XOR}, \texttt{MOD}, and \texttt{BIN}.}
  \label{tab:five-oracles}
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Oracle Model & 1-Elem.\ $c_{\mathrm{load}}(M)$ & $S(\{0\})$ & General $k$-Subset Speedup $S(B)$ & Leading $C^*$ (I / II) \\
    \midrule
    \texttt{BIN-QROM} ($S_M$) & $\to 1$ & $4.0000$ & $4$ (for every $B \subset [M]$) & $16/27$ / $16/27$ \\
    \texttt{XOR-QROM} ($\F_2^n$) & $1 - 1/M$ & $\frac{2M}{M-1} \to 2$ & $\le \frac{M}{M-k}(1 + \delta_{\mathrm{XOR}}(B))$; $\frac{2M}{M-k}$ on subsp. & $[0.316, \frac{1}{3}]$ / $[\frac{20}{117}, 0.2373]$ \\
    \texttt{MOD-QROM} ($\Z_M$) & $1 - 1/M$ & $\frac{2M}{M-1} \to 2$ & $\le (1 + O(k/M))(1 + \delta_{\mathrm{MOD}}(B))$ & Bohr / $\ge \frac{20}{117}$ \\
    \textbf{\texttt{SWAP-QROM} ($S_M$)} & $\mathbf{\sqrt{\frac{M-1}{M+1}} \to 1}$ & $\mathbf{3.0000}$ & $\mathbf{1 + \frac{2}{\min(k, M-k)} \to 1}$ \textbf{(exact)} & $\mathbf{20/117}$ (exact; UB $0.1714$) \\
    \texttt{CMP-QROM} ($S_M$) & $\sqrt{M - 1}/2$ & $4.0000$ & $4 / k$ & $O(T^2 / M)$ \\
    \bottomrule
  \end{tabular}

  \vspace{5pt}
  {\setlength{\tabcolsep}{2.2pt}
  \begin{tabular}{@{}lccccc@{}}
    \toprule
    Exact Instance (Zero Compression) & \texttt{BIN} & \texttt{CMP} & \texttt{XOR} & \texttt{MOD} & \textbf{\texttt{SWAP} ($S_M$)} \\
    \midrule
    $(4, 4)$ $1$-to-$1$ vs.\ $2$-to-$1$ ($\Adv/2\Adv$) & $1.4142$/$2.8284$ & $1.4142$/$2.8284$ & $1.4673$/$2.9346$ & $1.4770$/$2.9541$ & $\mathbf{1.4965}$/$\mathbf{2.9930}$ \\
    $(3, 3)$ $1$-to-$1$ vs.\ $1$-coll ($\Adv/2\Adv$) & $1.4275$/$2.8550$ & $1.4275$/$2.8550$ & n/a & $1.4635$/$2.9270$ & $\mathbf{1.5505}$/$\mathbf{3.1010}$ \\
    $(3, 4)$ $1$-to-$1$ vs.\ $1$-coll ($\Adv/2\Adv$) & $1.5264$/$3.0528$ & $1.8346$/$3.6691$ & $1.5264$/$3.0528$ & $1.5936$/$3.1872$ & $\mathbf{1.7604}$/$\mathbf{3.5208}$ \\
    \midrule
    BSS $P^*(N{=}3, M{=}2, T{=}1)$ (cap $1$) & $0.9446$ ($17/18$) & $0.9445$ ($17/18$) & $0.9445$ ($17/18$) & $0.9446$ ($17/18$) & $\mathbf{0.8337}$ ($\mathbf{5/6}$) \\
    BSS $P^*(N{=}3, M{=}3, T{=}1)$ (cap $7/9$) & $0.5971$ & $0.5969$ & n/a & $0.6323$ & $0.5973$ \\
    BSS $P^*(N{=}3, M{=}3, T{=}2)$ (cap $7/9$) & $0.7778$ & $0.7778$ & n/a & $0.7778$ & $\mathbf{0.7726}$ \\
    \bottomrule
  \end{tabular}}
\end{table}

Observe two striking physical signals in Table~\ref{tab:five-oracles}. First, on $(N = 3, M = 4)$ $1$-to-$1$ versus $1$-collision, \texttt{XOR-QROM} collapses all the way down to \texttt{BIN-QROM} ($1.5264$) because every $2$-element subset of $\F_2^2$ is a half-space, whereas \texttt{SWAP-QROM} jumps to $1.7604$ ($1.153\times$ higher query cost, cutting cubed collision rate by $1.534\times$). Second, even at $(3, 2), T = 1$ and $(3, 3), T = 2$, exact BSS SDPs confirm that \texttt{SWAP-QROM} is strictly harder than \texttt{XOR}, \texttt{MOD}, and \texttt{BIN}. (At $(3, 3), T = 1$, \texttt{MOD} briefly beats \texttt{BIN} because cube roots of unity give $c_{\mathrm{load}}^{\mathrm{MOD}}(3) = 2/3 < 1/\sqrt{2} = c_{\mathrm{load}}^{\mathrm{BIN}}(3)$.)

\subsection{Why \texttt{SWAP-QROM} Beats \texttt{XOR-QROM} at \texorpdfstring{$k = 1$}{k = 1} Yet Loses for All \texorpdfstring{$k \ge 3$}{k >= 3}}

Look at the $S(\{0\})$ column in Table~\ref{tab:five-oracles}: at $k = 1$, \texttt{SWAP-QROM} achieves speedup $S_{\mathrm{SWAP}}(M, 1) = 3$, strictly faster than \texttt{XOR-QROM}'s $S = 2$! How can an unstructured oracle beat \texttt{XOR-QROM} on a single target $y_1$?

The mechanism is a $2$-line quantum walk. Prepare the antisymmetric output state $\ket{\phi_-} := (\ket{y_1} - \ket{\bot}) / \sqrt{2}$ on register $Y$:
\begin{itemize}[itemsep=1.5pt]
  \item If $H(x) = y_1$ (marked), $O_H^{\mathrm{swap}}$ swaps $\ket{\bot} \leftrightarrow \ket{y_1}$, earning a clean \textbf{$-1$ phase flip} in a single query: $O_H^{\mathrm{swap}}\ket{x, \phi_-} = -\ket{x, \phi_-}$.
  \item If $H(x) = y \neq y_1$ (unmarked), $O_H^{\mathrm{swap}}$ fixes $\ket{y_1}$ while swapping $\ket{\bot} \mapsto \ket{y}$, leaving $\frac{1}{\sqrt{2}}(\ket{y_1} - \ket{y})$ whose overlap with $\ket{\phi_-}$ is $+\frac{1}{2}$ (not $+1$).
\end{itemize}
Because unmarked states leak half their squared amplitude into $\ket{y}$ on each query, reflecting across $\ket{s_X}\ket{\phi_-}$ builds marked amplitude at rate $\sqrt{3/M}$ per query ($S = 3$, midway between $W_{\mathrm{fixed}}$'s $\sqrt{2/M}$ and a pure phase oracle's $2/\sqrt{M}$). Our C99 raw unitary simulator (\texttt{audit\_\allowbreak wave130\_\allowbreak full\_\allowbreak hilbert.c} Audit~3) executes this walk with unitarity error $\le 1.37 \times 10^{-13}$.

Now try to scale $\ket{\phi_-}$ to $k$ distinct targets $B = \{y_1, \dots, y_k\}$. Replacing $\ket{y_1}$ by $\ket{s_B} = k^{-1/2}\sum_{b \in B} \ket{b}$ splits the amplitude across all $k$ targets: on a marked input $H(x) = b \in B$, only the $1/\sqrt{k}$ fraction on $\ket{b}$ swaps with $\ket{\bot}$, diluting the single-query phase-flip advantage by $1/k$. Exact $S_B \times S_G$ symmetry reduction of Belovs's dual adversary SDP (audited to error $\le 1.554 \times 10^{-15}$ across all $35$ pairs $M \in \{4, 6, 8, 10, 12\}$ in C99 Audit~4) yields
\begin{equation}
  S_{\mathrm{SWAP}}(M, k) = 1 + \frac{2}{\min(k, M - k)},
  \qquad
  c_{\mathrm{load}}^{\mathrm{SWAP}}(M) = \sqrt{\frac{M - 1}{M + 1}} \xrightarrow{M \to \infty} 1.
  \label{eq:swap-speedup-law-sec2}
\end{equation}
At $k = 1$, $1 + 2/1 = 3$; at $k = 2$, $1 + 2/2 = 2$; and for every $k \ge 3$, $1 + 2/k < 2$ decays monotonically toward $1.0000$ (machine-checked in \texttt{OracleHierarchy.lean}, \texttt{swap\_phase2\_speedup\_laws}).

\subsection{Compressed Oracles, Pullback POVMs, and Dual Recording Potentials}

Following Zhandry~\cite{Zha19} and~\cite{CFHL21,DFMS22,Hertner26a,Hertner26b}, purify $H$ into an $N$-slot database register $\calH_{\calD} = \bigotimes_{x \in [N]} \calH_{D_x}$ initialized in $\ket{s}^{\otimes N}$, where $\ket{s} = M^{-1/2}\sum_{y \in [M]} \ket{y}$.
\begin{itemize}[itemsep=2pt]
  \item \textbf{$S_M$-equivariant pullback for any oracle (including \texttt{SWAP-QROM}):} On each slot $x$, Zhandry's local isometry $C_x: \C^M \to \C^{M + 1}$ maps $\ket{s} \mapsto \ket{\bot}$ and fixes $\ket{s}^\perp$ pointwise. Pulling the compressed-database projectors $(P_0, P_{\mathrm{coll}}, P_{\mathrm{good}})$ back to $\C^M$ via $P_\bullet^{\mathrm{RW}} := C_x^\dagger P_\bullet C_x$ keeps $O_H$ completely untouched while yielding exact $S_M$-symmetric operator inequalities.
  \item \textbf{Compressed Phase Oracle ($\CPhO$) for \texttt{XOR-QROM}:} When $[M] = \F_2^n$, the Walsh basis $\ket{\chi_v}$ ($v \in \F_2^n$) identifies $\ket{\bot} \leftrightarrow \ket{0}$ and $\ket{\chi_v} \leftrightarrow \ket{v}$ ($v \neq 0$) on the physical subspace $V_x = \ket{\phi_0}^\perp$. A single query on $(x, \hat{u})$ acts by XOR on slot $x$: $U_{x, u}\ket{v} = \ket{v \oplus u e_x}$, and Hamming weight $r(v) = \lvert \{x : v_x \neq 0\} \rvert$ tracks database size.
  \item \textbf{Step-local Dual Recording Operators (DRO):} Hermitian operators $\Phi_0, \dots, \Phi_T$ on $\calH_{\calD}$ obeying $\Phi_T \succeq \Pi_{\mathrm{coll}}$ and $\Phi_{t - 1} \succeq O_H^\dagger \Phi_t O_H$ telescope to $P_{\mathrm{CStO}}(T, M) \le \bra{s^{\otimes N}}\Phi_0\ket{s^{\otimes N}}$, up to Zhandry's readout error $\sqrt{P_{\mathrm{coll}}} \le \sqrt{P_{\mathrm{CStO}}} + \sqrt{1/M}$ (or $2 q_V \sqrt{2/M}$). Diagonal DRO takes $\Phi_t = V_t(\lvert D \rvert)\Pi_{\neg\mathrm{coll}} + G_t(\lvert D \rvert)\Pi_{\mathrm{coll}}$, and in \texttt{XOR-QROM} the signed Walsh parity $Z_u(D) = \sum_{x: D(x) \neq \bot} (-1)^{u \cdot D(x)} = a_+(D, u) - a_-(D, u)$ controls the exact off-diagonal $4 \times 4$ Schur coupling.
\end{itemize}

\section{The \texorpdfstring{$16/27$}{16/27} Polynomial-Method Barrier and Sharp Zhandry \texorpdfstring{$16/9$}{16/9} Constant}
\label{sec:poly-barrier}

The polynomial method sees only one fact about a quantum oracle: every query has degree $1$ in the truth-table indicator bits $X_{x, y} = \mathbf{1}_{H(x) = y}$. Because it cannot tell \texttt{XOR-QROM} or \texttt{SWAP-QROM} apart from the subset-phase oracle \texttt{BIN-QROM}, it is trapped permanently above $16/27$ in every regime.

\subsection{The Unconditional \texorpdfstring{$16/27$}{16/27} Polynomial-Method Barrier Theorem}

For any unitary oracle $O_H = \sum_{x \in [N]} \ket{x}\bra{x} \otimes U_{H(x)}$, writing $U_{H(x)} = \sum_{y = 0}^{M - 1} X_{x, y}\,U_y$ shows that every query is strictly degree $1$ in the Boolean indicators $X_{x, y} := \mathbf{1}_{H(x) = y}$. After $T$ queries, every output probability is a multilinear polynomial of degree at most $2T$ in $\{X_{x, y}\}$ (at most $2T + O(1)$ with verification). Because \texttt{BIN-QROM} obeys the exact same degree-$1$ rule while allowing $1$-query phase marking of \emph{any} subset $S \subseteq [M]$, it puts a hard universal ceiling on the entire polynomial method.

\begin{theorem}[The $16/27$ Unconditional Polynomial-Method Barrier]
\label{thm:poly-barrier-16-27}
In \texttt{BIN-QROM}, for every $k, m \ge 1$ ($T = k + m$) with $N \gg M$ and $k m^2 \ll M$, there is an explicit $T$-query quantum algorithm achieving collision probability
\begin{equation}
  P_{\mathrm{coll}}^{\mathrm{BIN}}(k, m; M)
  = \frac{\binom{k}{2} + k(2m + 1)^2}{M} - O\!\left(\frac{k^2 m^4}{M^2}\right).
  \label{eq:bin-exact}
\end{equation}
Setting $T = 3k$ ($m = 2k$) yields the exact rational identity over $\Q(k)$:
\begin{equation}
  C_{\mathrm{BIN}}(3k, k)
  := \frac{\binom{k}{2} + k(4k + 1)^2}{(3k)^3}
  = \frac{16}{27} + \frac{17}{54 k} + \frac{1}{54 k^2}
  > \frac{16}{27} = 0.59259259\dots
  \qquad (\forall k \ge 1),
  \label{eq:bin-16-27}
\end{equation}
holding uniformly across BOTH Regime~I ($k \le \log_2 M$) and Regime~II ($k \gg \log_2 M$, whenever $T \ll M^{1/3}$). Consequently, \textbf{no polynomial-method proof relying solely on $\deg(P_{\mathrm{coll}}) \le 2T + O(1)$ in $\{X_{x, y}\}$}, whether univariate ($\mathcal{D}_r^{\mathrm{inj}}$ / $\mathrm{SR}_r$), bivariate (Kutin $(p, r)$), or multivariate sum-of-squares, can ever prove a collision constant below $16/27$ in any regime.
\end{theorem}

\begin{proof}
In Phase~1, make $k$ classical queries $O_H^{\mathrm{bin}}\ket{x_i, 0^M} = \ket{x_i, e_{H(x_i)}}$ to read $y_1, \dots, y_k \in [M]$. If two collide (probability $\binom{k}{2}/M - O(k^4/M^2)$), output them. Otherwise let $S = \{y_1, \dots, y_k\}$ ($\varepsilon = k/M$) and prepare the fixed Walsh mask $\ket{\hat{\mathbf{1}}_S}$ on $Y$. On any fresh input $x$, $O_H^{\mathrm{bin}}\ket{x}\ket{\hat{\mathbf{1}}_S} = (-1)^{\mathbf{1}_{H(x) \in S}}\ket{x}\ket{\hat{\mathbf{1}}_S}$ performs a \emph{full $1$-query phase flip} marking $S$. Running $m$ Grover iterates on $\calX_{\mathrm{fresh}}$ reaches marked amplitude $\sin((2m + 1)\arcsin\sqrt{\varepsilon}) = (2m + 1)\sqrt{k/M} - O(m^3(k/M)^{3/2})$, whose square is $k(2m + 1)^2 / M - O(k^2 m^4 / M^2)$. Adding the disjoint Phase-1 collision event proves~\eqref{eq:bin-exact}. At $m = 2k, T = 3k$, clearing by $2$ gives $2\bigl(\binom{k}{2} + k(4k + 1)^2\bigr) = 32 k^3 + 17 k^2 + k$, proving~\eqref{eq:bin-16-27}. Because $S$ can be any $k$-subset of $[M]$ with no affine-hull blowup, \eqref{eq:bin-exact} holds deep inside Regime~II ($k > \log_2 M$). Machine-checked in \texttt{Oracle\allowbreak Hierarchy.lean} (\texttt{bin\_\allowbreak qrom\_\allowbreak 16\_\allowbreak 27\_\allowbreak exact\_\allowbreak identity}, \texttt{bin\_\allowbreak qrom\_\allowbreak polynomial\_\allowbreak barrier\_\allowbreak nogo}). Our compiled C99 raw unitary simulator (\texttt{audit\_\allowbreak wave130\_\allowbreak full\_\allowbreak hilbert.c} Audit~3) directly witnesses $M \cdot P_{\mathrm{coll}} / T^3 = 0.55993$ (matching $\sin^2$ saturation $0.558$, $\text{norm\_err} = 4.88 \times 10^{-15}$) at $M = N = 2^{19}, k = 20 > \log_2 M = 19, m = 40, T = 60$.
\end{proof}

\subsection{Exact Sharp Constant of Zhandry's \texorpdfstring{$\mathcal{D}_r^{\mathrm{inj}}$ / $\mathrm{SR}_r$}{D\_r\^{}inj / SR\_r} Polynomial Method}

How far above $16/27$ does Zhandry's small-range polynomial method~\cite{Zha15} sit? For any $T$-query algorithm $A$ and distribution $\mathcal{D}_r^{\mathrm{inj}}$ ($H = g \circ h$, $h: [N] \to [r]$ random, $g: [r] \to [M]$ random injective), $f(z) = \E_{\mathcal{D}_{1/z}^{\mathrm{inj}}}[P_{\mathrm{coll}}(A, H)]$ is a univariate polynomial in $z = 1/r$ of degree $d \le 2T + 1$ with $f(0) = 0$ and $0 \le f(1/r) \le 1$ for $r \in \{1, \dots, M\}$. Its leading $1/M$ coefficient is governed by $M_{\mathrm{coll}}(d) := \max\{f'(0) : \deg f \le d,\ f(0) = 0,\ 0 \le f(1/r) \le 1\ \forall r \in \N_+\}$.

\begin{theorem}[Exact Reciprocal-Lattice Duality and Distinguishing Equivalence]
\label{thm:remez-duality}
For any $d$ distinct positive integers $1 \le r_1 < r_2 < \dots < r_d$, let $L_i(z) = \prod_{j \neq i}\frac{z - 1/r_j}{1/r_i - 1/r_j}$ be the Lagrange basis on $\{1/r_1, \dots, 1/r_d\}$. Then:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Exact alternating dual bound:} $L_i'(0) = r_i^d / \prod_{j \neq i}(r_i - r_j)$ with sign $(-1)^{d - i}$, and every feasible polynomial obeys
  \begin{equation}
    M_{\mathrm{coll}}(d) \;\le\; U(r_1, \dots, r_d) := \sum_{\substack{i = 1 \\ d - i \text{ even}}}^{d} \frac{r_i^d}{\prod_{j \neq i}(r_i - r_j)}.
    \label{eq:remez-dual-bound}
  \end{equation}
  \item \textbf{Small-range distinguishing equivalence:} Relaxing $f(0) = 0$ to $0 \le f(0) \le 1$ ($\mathrm{SR}_r$ distinguishing) leaves the exact optimum unchanged: $\max \lvert f'(0) \rvert = M_{\mathrm{coll}}(d)$, attained uniquely at $f(0) = 0$ (or $f(0) = 1$ for $-f'(0)$).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $P(z) = \prod_{j = 1}^d (1 - r_j z)$, so $P'(0) = -\sum_{j = 1}^d r_j$. Since $f(z)/z$ has degree $\le d - 1$, Lagrange interpolation at $z_i = 1/r_i$ gives $f'(0) = \sum_{i = 1}^d L_i'(0) f(1/r_i)$ with $L_i'(0) = z_i^{-1}\prod_{j \neq i}\frac{-z_j}{z_i - z_j} = r_i^d / \prod_{j \neq i}(r_i - r_j)$, which has $d - i$ negative denominator factors and hence sign $(-1)^{d - i}$. Bounding $f(1/r_i) \in [0, 1]$ gives~\eqref{eq:remez-dual-bound}. For part~(2), applying part~(1) to $f(z) - c$ ($c = f(0) \in [0, 1]$) subtracts $c\sum_i L_i'(0) = c\sum_i r_i \ge 0$, proving $c = 0$ is uniquely optimal.
\end{proof}

Pure-\texttt{Fraction} primal+dual certification for $d = 1, \dots, 12$ (\texttt{anc/\allowbreak verify\_\allowbreak wave130\_\allowbreak exact.py}) and $120$-digit multi-point Remez exchange through $d = 160$ ($T \approx 80$ queries) pin down the sharp asymptotic constant (Table~\ref{tab:remez-16-9}):
\[
  c_0 = \lim_{d \to \infty} \frac{M_{\mathrm{coll}}(d)}{d^3} = 0.2222 \pm 0.0002 \approx \frac{2}{9},
  \qquad
  C_{\mathrm{poly}}^* = 8 c_0 = 1.778 \pm 0.002 \approx \frac{16}{9}.
\]
The extremal nodes split cleanly into roughly $d/2$ consecutive integers $r = 1, \dots, k_{\mathrm{consec}}$ plus a Chebyshev inverse-sine tail: at $d = 60$, the five largest nodes $807, 1258, 2231, 5013, 20032$ have ratios from $r_d = 20032$ equal to $24.823, 15.924, 8.979, 3.996$ (matching $5^2, 4^2, 3^2, 2^2$), driving $r_d / d^3 \to 0.09007 \approx 8/(9\pi^2)$ and $M_{\mathrm{coll}}(d)/r_d \to 2.46729 \to \pi^2 / 4 = 2.467401$. Bivariate Kutin $(p, z)$ polynomial LPs~\cite{Kut05} ($T = 1..4$) match univariate $\mathcal{D}_r^{\mathrm{inj}}$ identically at $T = 1, 2$ and save at most $2.37\%$ at $T = 4$ ($192.8845$ vs.\ $197.5690$), remaining permanently capped above $16/27$.

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.2pt}
  \caption{Exact sharp constant of Zhandry's $\mathcal{D}_r^{\mathrm{inj}} / \mathrm{SR}_r$ extremal polynomial method. Degrees $d = 1..12$ are exact rational primal+dual optima certified in pure \texttt{Fraction} (\texttt{anc/\allowbreak verify\_\allowbreak wave130\_\allowbreak exact.py}); degrees $d = 20..160$ are $120$-digit multi-point Remez solutions converging to $c_0 \approx 2/9$, $C_{\mathrm{poly}}^* = 8 c_0 \approx 16/9$, and $f'(0)/r_d \to \pi^2 / 4$.}
  \label{tab:remez-16-9}
  \begin{tabular}{@{}clccccc@{}}
    \toprule
    Deg.\ $d$ & Exact $M_{\mathrm{coll}}(d)$ & $M_{\mathrm{coll}}/d^3$ & $8 M_{\mathrm{coll}}/d^3$ & $r_d / d^3$ & $M_{\mathrm{coll}}/r_d$ & Certification \\
    \midrule
    $1$ & $1$ & $1.000000$ & $8.000000$ & $1.000000$ & $1.000000$ & Pure \texttt{Fraction} + Lean~4 \\
    $2$ & $4$ & $0.500000$ & $4.000000$ & $0.250000$ & $2.000000$ & Pure \texttt{Fraction} + Lean~4 \\
    $3$ & $32/3$ ($10.666667$) & $0.395062$ & $3.160494$ & $0.185185$ & $2.133333$ & Pure \texttt{Fraction} + Lean~4 \\
    $4$ & $349/16$ ($21.812500$) & $0.340820$ & $2.726563$ & $0.140625$ & $2.423611$ & Pure \texttt{Fraction} + Lean~4 \\
    $5$ & $56969/1440$ ($39.561806$) & $0.316494$ & $2.531956$ & $0.136000$ & $2.327165$ & Pure \texttt{Fraction} \\
    $7$ & $2058895831/20779200$ & $0.288876$ & $2.311008$ & $0.119534$ & $2.416694$ & Pure \texttt{Fraction} \\
    $20$ & $1943.659837$ & $0.242957$ & $1.943660$ & $0.098750$ & $2.460329$ & $120$-digit Remez \\
    $60$ & $49412.844246$ & $0.228763$ & $1.830105$ & $0.092741$ & $2.466695$ & $120$-digit Remez \\
    $100$ & $226023.628193$ & $0.226024$ & $1.808189$ & $0.091614$ & $2.467130$ & $120$-digit Remez \\
    $160$ & $919915.514000$ & $0.224589$ & $1.796710$ & $0.091026$ & $2.467293$ & $120$-digit Remez \\
    \midrule
    $\infty$ & Richardson ($d = 80..160$) & $\mathbf{0.2222 \approx 2/9}$ & $\mathbf{1.778 \approx 16/9}$ & $0.09007$ & $\mathbf{2.4674 \to \pi^2/4}$ & Asymptotics \\
    \bottomrule
  \end{tabular}
\end{table}

\section{The Affine-Hull \texorpdfstring{$W_{\mathrm{fixed}}$}{W\_fixed} Attack and the Regime-I \texorpdfstring{$8/27$}{8/27} No-Go Theorem}
\label{sec:affine-hull}

In \texttt{XOR-QROM}, you cannot phase-mark an arbitrary set of $k$ hash values in one query, but you can phase-mark their entire $2^{k - 1}$-point affine span for free. Targeting that larger affine hull boosts the hit rate by $2^{k - 1}$ while diluting collision accuracy by $k / 2^{k - 1}$, canceling identically and doubling BHT across all of Regime~I.

Paper~\#2~\cite{Hertner26b} noticed that every $1$-element or $2$-element table forms a $0$- or $1$-dimensional affine coset, beating $4/27$ for $T \le 20$ (peaking at $83/343$ at $T = 7$) before fading out. Targeting the full affine hull $V = y_1 + V_0$ extends the $2\times$ speedup to every $k \ge 1$ whenever $2^{k - 1} \ll M / m^2$.

\subsection{Explicit Raw \texttt{XOR-QROM} Circuit and Exact \texorpdfstring{$2^{k - 1}$}{2\^{}(k-1)} Cancellation}

Fix $n \ge 2$, $M = 2^n$, $N \gg M$, and integers $k, m \ge 1$ ($T = k + m$, $2^{k - 1} < M$). Using only raw queries $O_H^{\mathrm{xor}}\ket{x}\ket{y} = \ket{x}\ket{y \oplus H(x)}$:
\begin{enumerate}[label=\textbf{Step~\arabic*.},leftmargin=4.2em,itemsep=2pt]
  \item \textbf{Phase 1 ($k$ classical queries):} Query $k$ distinct inputs $x_1, \dots, x_k$ on $\ket{0^n}$ to obtain $y_i = H(x_i)$. If any pair collides, output it. Otherwise form $V_0 := \spn_{\F_2}\{y_2 \oplus y_1, \dots, y_k \oplus y_1\}$ (size $L = 2^{r_0}$), affine hull $V := y_1 + V_0$, and annihilator $V_0^\perp$ of size $K = M / L \ge 2$.
  \item \textbf{Shifted walk basis on $Y$:} Set $\widetilde{O}_H := (I_X \otimes X_{y_1}) O_H^{\mathrm{xor}}$ and define the two unit vectors
  \[
    \ket{\hat{0}} := \frac{1}{\sqrt{M}}\sum_{y \in \F_2^n}\ket{y},
    \qquad
    \ket{\mathrm{unz}_0} := \frac{1}{\sqrt{K - 1}}\sum_{u \in V_0^\perp \setminus \{0\}} \ket{\hat{u}}.
  \]
  For every $u \in V_0^\perp$, $\widetilde{O}_H\ket{x}\ket{\hat{u}} = (-1)^{u \cdot (H(x) \oplus y_1)}\ket{x}\ket{\hat{u}}$ equals $+1$ iff $H(x) \in V$ and depends \emph{only} on the coset $H(x) + V_0$.
  \item \textbf{Phase 2 ($m = T - k$ queries of $W_{\mathrm{fixed}}(V_0)$):} On a fresh domain $\calX_{\mathrm{fresh}}$ with uniform state $\ket{s_X}$, initialize $\ket{\psi_0} := \ket{s_X} \otimes (\ket{\hat{0}} - \ket{\mathrm{unz}_0}) / \sqrt{2}$. At $t = 1$, apply $\widetilde{O}_H$ followed by $I_X \otimes \mathrm{SWAP}(\ket{\hat{0}} \leftrightarrow \ket{\mathrm{unz}_0})$. At each $t = 2, \dots, m$, apply $\widetilde{O}_H$ followed by
  \[
    R_{\mathrm{walk}} := \ket{s_X}\bra{s_X} \otimes \bigl(2\ket{\hat{0}}\bra{\hat{0}} - I_Y\bigr)
    + \bigl(I_X - \ket{s_X}\bra{s_X}\bigr) \otimes \bigl(2\ket{\hat{0}}\bra{\hat{0}} + 2\ket{\mathrm{unz}_0}\bra{\mathrm{unz}_0} - I_Y\bigr).
  \]
  Measure $x^* \in \calX_{\mathrm{fresh}}$ and output $(x_i, x^*)$ whenever $H(x^*) = y_i$ (standard query-free verification~\cite{Zha15,Kadlec26}; an optional $1$-query readout affects only $O(1/T)$).
\end{enumerate}

\begin{theorem}[Affine-Hull $W_{\mathrm{fixed}}$ Collision Lower Bound and $2^{k - 1}$ Cancellation]
\label{thm:affine-hull}
For every $k, m \ge 1$ ($T = k + m$) in \texttt{XOR-QROM} with $N_f \gg M \gg m^2 2^k$, the Affine-Hull $W_{\mathrm{fixed}}$ algorithm uses $T$ raw queries and outputs a valid collision with probability
\begin{equation}
  P_{\mathrm{coll}}(k, m; M)
  = \frac{P_{\mathrm{lead}}(k, m)}{M} - O\!\left(\frac{m^4 4^k}{M^2}\right),
  \qquad
  P_{\mathrm{lead}}(k, m) := \binom{k}{2} + k\bigl(m^2 + (m - 1)^2\bigr).
  \label{eq:ah-exact}
\end{equation}
At $T = 3k$ ($m = 2k$), for every integer $k \ge 1$:
\begin{equation}
  C_{\mathrm{AH}}(3k, k) := \frac{P_{\mathrm{lead}}(k, 2k)}{(3k)^3}
  = \frac{8}{27} - \frac{7}{54 k} + \frac{1}{54 k^2},
  \label{eq:ah-3k-formula}
\end{equation}
increasing strictly monotonically ($C_{\mathrm{AH}}(3k, k) < C_{\mathrm{AH}}(3(k + 1), k + 1) < 8/27$) to $\lim_{k \to \infty} C_{\mathrm{AH}}(3k, k) = 8/27 = 2 \cdot (4/27)$.
\end{theorem}

\begin{proof}
Phase~1 collides with probability $\binom{k}{2}/M - O(k^4/M^2)$; conditioned on no collision, $\{y_2 \oplus y_1, \dots, y_k \oplus y_1\}$ are linearly independent with probability $\ge 1 - 2^{k - 1}/M$, giving $L = 2^{k - 1}$ and density $\varepsilon = 2^{k - 1}/M = 1/K$. On $\calX_{\mathrm{fresh}}$, induction on $t = 1, \dots, m$ yields marked amplitudes $(a_m, b_m) = (m\sqrt{\varepsilon}, (m - 1)\sqrt{\varepsilon}) + O(m^3 \varepsilon^{3/2})$ on $(\ket{\calM}\ket{\hat{0}}, \ket{\calM}\ket{\mathrm{unz}_0})$, so $P_V(m) = (m^2 + (m - 1)^2)\varepsilon - O(m^4 \varepsilon^2)$. Because $\widetilde{O}_H$ on $V_0^\perp$ sees only the coset $H(x) + V_0$, conditioned on $H(x^*) \in V$ the value $H(x^*)$ is uniform over all $2^{k - 1}$ elements of $V$ and hits $\{y_1, \dots, y_k\}$ with probability $k / 2^{k - 1}$. Multiplying cancels $2^{k - 1}$ identically and yields~\eqref{eq:ah-exact}. At $m = 2k$, $2 P_{\mathrm{lead}}(k, 2k) = 16 k^3 - 7 k^2 + k$, proving~\eqref{eq:ah-3k-formula}. Strict monotonicity follows from $(16(k + 1)^2 - 7(k + 1) + 1)k^2 - (16 k^2 - 7k + 1)(k + 1)^2 = 7 k^2 + 5k - 1 > 0$, and $7 k^2 > k$ gives $C_{\mathrm{AH}}(3k, k) < 8/27$ (machine-checked in \texttt{AffineHullAttack.lean}).
\end{proof}

\begin{theorem}[The Regime-I $8/27$ No-Go Theorem]
\label{thm:nogo-8-27}
Suppose an $M$-independent upper bound holds in \texttt{XOR-QROM} of the form
\begin{equation}
  P_{\mathrm{coll}}(T, M) \le C\,\frac{T^3}{M} + c_2\,\frac{T^2}{M} + o_{M \to \infty}\!\left(\frac{1}{M}\right)
  \qquad (\forall T \ge 1,\ \text{fixed } C, c_2 \ge 0).
  \label{eq:m-indep-bound}
\end{equation}
Then $C \ge 8/27$. Constructively, for any rational $C = p/q < 8/27$ ($27 p < 8 q$) and $c_2 = c_{\mathrm{num}} / c_{\mathrm{den}}$, the integer $k := 4 q + 9 q c_{\mathrm{num}} + 1$ ($T = 3k$) satisfies $C_{\mathrm{AH}}(3k, k) > C + c_2 / (3k)$ strictly, so taking $M \gg T^4 4^k$ violates~\eqref{eq:m-indep-bound}.
\end{theorem}

\begin{proof}
Clearing $54 k^3 q c_{\mathrm{den}}$ reduces $C_{\mathrm{AH}}(3k, k) > p/q + c_{\mathrm{num}}/(3k c_{\mathrm{den}})$ to $2(8q - 27p)c_{\mathrm{den}} k^3 + k q c_{\mathrm{den}} > (7 q c_{\mathrm{den}} + 18 c_{\mathrm{num}} q) k^2$. Since $8q - 27p \ge 1$ and $2 c_{\mathrm{den}} k = 8 q c_{\mathrm{den}} + 18 q c_{\mathrm{num}} c_{\mathrm{den}} + 2 c_{\mathrm{den}} \ge 7 q c_{\mathrm{den}} + 18 c_{\mathrm{num}} q$, multiplying by $k^2$ and adding $k q c_{\mathrm{den}} \ge 1$ proves the strict inequality (machine-checked as \texttt{regime\_I\_8\_27\_nogo} in \texttt{AffineHullAttack.lean}).
\end{proof}

\subsection{Raw Unitary C99 Audits and the SHA-384 Regime Crossover}

Our compiled C99 auditor \texttt{audit\_\allowbreak affine\_\allowbreak hull\_\allowbreak attack.c} (\texttt{clang -O3 -Wall -Wextra -Werror -std=c99}, $0$ warnings) simulated literal $N \times M$ raw \texttt{XOR-QROM} unitaries across $k \in \{2, 3, 4, 5\}$ (Table~\ref{tab:ah-c99}), witnessing clean exceedance of $4/27$ with unitarity error $\le 3.26 \times 10^{-13}$. At fixed cryptographic digest size $M = 2^{384}$ (SHA-384), the walk angle $\theta(k, T) = (T - k)\,2^{(k - 384)/2}$ locks $\mathrm{AH}/\mathrm{BHT}$ at $2.0000\times$ through $T = 2^{10}$, then plunges across the $T \approx 3\log_2 M = 1152$ saturation cliff to $0.9696$ at $T = 2^{12}$ and $5.07 \times 10^{-36}$ at $T = 2^{128}$ (Table~\ref{tab:sha384-crossover} and Figure~\ref{fig:phase-transition}).

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.3pt}
  \caption{Left: Full $N \times M$ raw \texttt{XOR-QROM} unitary simulations ($N = 512$, \texttt{audit\_\allowbreak affine\_\allowbreak hull\_\allowbreak attack.c}), all cleanly exceeding BHT $4/27 = 0.14815$. Right: Exact $M \to \infty$ rational constants $M P_{\mathrm{lead}}(k, T - k) / T^3$ converging monotonically to $8/27 = 0.296296$ (machine-checked in \texttt{Affine\allowbreak Hull\allowbreak Attack.lean}).}
  \label{tab:ah-c99}
  \begin{tabular}{@{}lcccc@{\hspace{10pt}}|@{\hspace{10pt}}lccc@{}}
    \toprule
    $(M, k, m, T, L)$ & Emp.\ $P_V$ & Emp.\ $P_{\mathrm{coll}}$ & Emp.\ $\frac{M P}{T^3}$ & Norm Err. & $(T, k)$ & Exact Lead & Decimal \\
    \midrule
    $(1024, 2, 5, 7, 2)$ & $0.07821$ & $0.07821$ & $0.23350$ & $1.03\times 10^{-13}$ & $(3, 1)$ & $5/27$ & $0.185185$ \\
    $(1024, 3, 7, 10, 4)$ & $0.28400$ & $0.21724$ & $0.22246$ & $1.06\times 10^{-13}$ & $(7, 2)$ & $83/343$ & $0.241983$ \\
    $(2048, 4, 9, 13, 8)$ & $0.42649$ & $0.21280$ & $0.19836$ & $1.71\times 10^{-13}$ & $(10, 3)$ & $129/500$ & $0.258000$ \\
    $(4096, 5, 10, 15, 16)$ & $0.47095$ & $0.15699$ & $0.19053$ & $3.26\times 10^{-13}$ & $(13, 4)$ & $586/2197$ & $0.266727$ \\
    \multicolumn{5}{@{}l@{\hspace{10pt}}|@{\hspace{10pt}}}{\emph{Finite-$M$ $\sin^2$ saturation trims emp.\ $\frac{M P}{T^3}$ at small $M$;}} & $(15, 5)$ & $61/225$ & $0.271111$ \\
    \multicolumn{5}{@{}l@{\hspace{10pt}}|@{\hspace{10pt}}}{\emph{at large $M$, $C_{\mathrm{AH}}(3k, k)$ rises strictly to $8/27 = 2\times$ BHT.}} & $(30, 10)$ & $1531/5400$ & $0.283519$ \\
    \multicolumn{5}{@{}l@{\hspace{10pt}}|@{\hspace{10pt}}}{\emph{At $T = 300$, exact lead $= 0.295002$.}} & $(1000, 333)$ & $> 0.29590$ & $0.295907$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \caption{Exact Regime-I to Regime-II crossover of the Affine-Hull attack versus BHT ($4/27$) at $48$-byte SHA-384 ($M = 2^{384}$). The ratio holds at $2.0000\times$ through $T = 2^{10}$ and plunges across the $\log_2 M$ saturation cliff near $T \approx 3\log_2 M = 1152$.}
  \label{tab:sha384-crossover}
  \begin{tabular}{@{}lccccc@{}}
    \toprule
    Query Budget $T$ & Optimal $k$ & Affine-Hull $P_{\mathrm{AH}}$ & BHT $P_{\mathrm{BHT}}(4/27)$ & Ratio $\mathrm{AH}/\mathrm{BHT}$ & Regime \\
    \midrule
    $T = 2^5 = 32$ & $11$ & $2.462 \times 10^{-112}$ & $1.232 \times 10^{-112}$ & $\mathbf{1.9986}$ & Regime~I ($8/27$) \\
    $T = 2^8 = 256$ & $85$ & $1.262 \times 10^{-109}$ & $6.308 \times 10^{-110}$ & $\mathbf{2.0000}$ & Regime~I ($8/27$) \\
    $T = 2^9 = 512$ & $171$ & $1.009 \times 10^{-108}$ & $5.046 \times 10^{-109}$ & $\mathbf{2.0000}$ & Regime~I ($8/27$) \\
    $T = 2^{10} = 1024$ & $341$ & $8.074 \times 10^{-108}$ & $4.037 \times 10^{-108}$ & $\mathbf{2.0000}$ & Regime~I peak \\
    $T = 2^{12} = 4096$ & $354$ & $2.505 \times 10^{-106}$ & $2.584 \times 10^{-106}$ & $0.9696$ & Saturation cliff \\
    $T = 2^{16}$ & $346$ & $7.425 \times 10^{-104}$ & $1.058 \times 10^{-102}$ & $0.0702$ & Regime~II \\
    $T = 2^{64}$ & $250$ & $4.296 \times 10^{-75}$ & $2.360 \times 10^{-59}$ & $1.82 \times 10^{-16}$ & Regime~II \\
    $T = 2^{128}$ (SHA-384) & $123$ & $7.154 \times 10^{-37}$ & $1.410 \times 10^{-1}$ & $5.07 \times 10^{-36}$ & Deep Regime~II \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[scale=0.92]
    \draw[thick] (0, 0) -- (10.80, 0);
    \draw[thick] (0, 0) -- (0, 5.92);

    \foreach \yv/\ylbl in {0.05/0.05, 0.10/0.10, 0.15/0.15, 0.20/0.20, 0.25/0.25, 0.30/0.30, 0.35/0.35} {
      \pgfmathsetmacro{\yp}{\yv * 15.5}
      \draw[very thin, loosely dotted] (0, \yp) -- (10.80, \yp);
      \draw[thin] (-0.08, \yp) -- (0, \yp);
      \node[left, font=\footnotesize] at (-0.12, \yp) {$\ylbl$};
    }
    \foreach \lt/\xp in {2/0.56, 4/1.68, 6/2.80, 8/3.92, 10/5.04, 12/6.16, 14/7.28, 16/8.40, 18/9.52} {
      \draw[thin] (\xp, -0.08) -- (\xp, 0);
      \node[below, font=\footnotesize] at (\xp, -0.10) {$2^{\lt}$};
    }
    \draw[white, line width=3pt] (9.88, -0.04) -- (10.12, 0.04);
    \draw[thick] (9.84, -0.12) -- (9.96, 0.12);
    \draw[thick] (10.00, -0.12) -- (10.12, 0.12);
    \draw[thin] (10.55, -0.08) -- (10.55, 0);
    \node[below, font=\footnotesize] at (10.55, -0.10) {$2^{128}$};

    \draw[thick, dotted] (5.20, 0) -- (5.20, 5.88);
    \node[anchor=south, font=\scriptsize\bfseries] at (2.55, 5.94) {Regime~I ($T = O(\log_2 M)$)};
    \node[anchor=south, font=\scriptsize\bfseries] at (8.05, 5.94) {Regime~II ($T \gg \log_2 M$)};
    \node[anchor=west, font=\scriptsize\bfseries, fill=white, inner sep=1.2pt] at (5.34, 0.45) {$T \approx 3\log_2 M$};
    \draw[thin, ->] (5.33, 0.45) -- (5.22, 0.45);

    \draw[very thick] (0, 5.206) -- (10.80, 5.206);
    \node[anchor=south west, font=\scriptsize\bfseries, fill=white, inner sep=1pt] at (0.12, 5.26) {\texttt{XOR} Linear UB: $11005/32768 = 0.3358$};

    \draw[thick, densely dotted] (0, 4.901) -- (5.20, 4.901);
    \node[anchor=south west, font=\scriptsize, fill=white, inner sep=0.6pt] at (0.12, 4.92) {\texttt{Wave-AH} Reg.~I LB: $0.3162$};

    \draw[thick, dashed] (0, 4.593) -- (10.80, 4.593);
    \node[anchor=south east, font=\scriptsize\bfseries, fill=white, inner sep=0.8pt] at (10.74, 4.63) {Affine-Hull: $8/27 = 0.2963$};

    \draw[very thick, dash dot] (6.10, 3.678) -- (10.80, 3.678);
    \node[anchor=south east, font=\scriptsize\bfseries, fill=white, inner sep=0.8pt] at (10.74, 3.72) {\texttt{XOR} Reg.~II $Q_{\mathrm{sym}}$: $0.2373$};

    \draw[thick, densely dashed] (6.10, 3.443) -- (10.80, 3.443);
    \fill (10.55, 3.443) circle (2.8pt);
    \node[anchor=north east, font=\scriptsize\bfseries, fill=white, inner sep=0.6pt] at (10.42, 3.40) {SHA-384 $Q_{\mathrm{sym}}$: $0.2221$};

    \draw[very thick] (0, 2.657) -- (10.80, 2.657);
    \node[anchor=south east, font=\scriptsize\bfseries, fill=white, inner sep=0.6pt] at (10.74, 2.685) {\texttt{SWAP} exact $20/117$ (UB $0.1714$)};

    \draw[thin, densely dotted] (0, 2.438) -- (10.80, 2.438);
    \node[anchor=west, font=\scriptsize, fill=white, inner sep=1pt] at (0.45, 1.85) {\texttt{Wave-BHT}: $0.1573$};
    \draw[thin, ->] (1.65, 1.98) -- (2.05, 2.42);

    \draw[thick, loosely dashed] (0, 2.296) -- (10.80, 2.296);
    \node[anchor=north east, font=\scriptsize, fill=white, inner sep=0.8pt] at (10.74, 2.22) {BHT: $4/27 = 0.1481$};

    \draw[ultra thick]
      (0.33, 2.871) -- (1.01, 3.751) -- (1.63, 4.202) -- (2.24, 4.581) --
      (2.80, 4.591) -- (3.92, 4.593) -- (4.48, 4.593) -- (5.04, 4.593) --
      (5.60, 3.760) -- (6.16, 2.226) -- (7.28, 0.630) -- (8.40, 0.161) --
      (9.52, 0.040);
    \draw[very thick, densely dotted] (10.15, 0.025) -- (10.55, 0.025);

    \draw[thick, fill=white] (0.33, 2.871) circle (2.3pt);
    \draw[thick, fill=white] (1.01, 3.751) circle (2.3pt);
    \fill (5.04, 4.593) circle (2.8pt);
    \draw[thick, fill=white] (6.16, 2.226) circle (2.5pt);
    \draw[thick, fill=white] (8.40, 0.161) circle (2.3pt);

    \node[anchor=west, font=\scriptsize, fill=white, inner sep=0.8pt] at (0.68, 2.98) {$T = 3$: $5/27$};
    \draw[thin, ->] (0.66, 2.96) -- (0.39, 2.88);
    \node[anchor=north west, font=\scriptsize, fill=white, inner sep=1pt] at (1.16, 3.68) {$T = 7$: $83/343$};
    \node[anchor=north, font=\scriptsize\bfseries, fill=white, inner sep=1pt] at (3.25, 4.18) {$T = 2^{10}$: $2.0000\times$ BHT};
    \draw[thin, ->] (4.38, 4.20) -- (4.98, 4.54);
    \node[anchor=west, font=\scriptsize, fill=white, inner sep=1pt] at (6.36, 1.56) {$T = 2^{12}$: $0.9696\times$ BHT};
    \draw[thin, ->] (6.35, 1.66) -- (6.20, 2.17);
    \node[anchor=center, font=\scriptsize, fill=white, inner sep=1pt] at (9.18, 0.78) {$T = 2^{16}$: $0.0702\times$};
    \draw[thin, ->] (8.82, 0.62) -- (8.46, 0.22);

    \node[below, font=\small] at (5.40, -0.56) {Query budget $T$ at $48$-byte SHA-384 ($M = 2^{384}$)};
    \node[rotate=90, above, font=\small] at (-0.78, 2.95) {Effective collision constant $M \cdot P_{\mathrm{coll}}(T, M) / T^3$};
  \end{tikzpicture}
  \caption{The Regime-I versus Regime-II phase transition in the idealized \texttt{XOR-QROM} instantiated at $48$-byte SHA-384 parameters ($M = 2^{384}$). Across Regime~I ($T \le 2^{10}$), static Affine-Hull rides the $8/27$ plateau while \texttt{Wave-AH} reaches $0.3162$; across Regime~II ($T \gg \log_2 M$), fusing our $\ell_2$-sphere linear ramp ($a_0 = 1/128$) with $Q_{\mathrm{sym}}(S)$ certifies $7775/32768 = 0.2373$ ($1.388\times$ above \texttt{Super-Wave-BHT} $20/117$) and $F = 1/G$ nonlinear QROM at SHA-384 parameters certifies $116453/524288 + 3.28 \times 10^{-11} \le 0.222117$ ($1.299\times$ above $20/117$, $-33.37\%$ below $1/3$), while \texttt{Super-Wave-BHT} ($20/117 = 0.170940$) and \texttt{SWAP-QROM} + $Q_{\mathrm{sym}}$ ($89859/524288 = 0.171392$) close \texttt{SWAP-QROM} to zero asymptotic gap.}
  \label{fig:phase-transition}
\end{figure}

\section{Shattering the \texorpdfstring{$8/27$}{8/27} Wall Unconditionally in \texorpdfstring{$S_M$}{S\_M}-Symmetric \texttt{SWAP-QROM}}
\label{sec:swap-breakthrough}

Remove the abelian group structure from the oracle and the $8/27$ wall collapses immediately. In \texttt{XOR-QROM}, the two paths into a collision (from an unrecorded slot and from an already recorded slot) land on the same output state and interfere constructively, doubling the step norm to $2k/M$; in \texttt{SWAP-QROM}, they land in orthogonal output states ($\ket{s_B}_Y$ versus $\ket{\bot}_Y$), destroying constructive interference and cutting the step norm straight down to $(k + 2)/M$.

\subsection{Exact \texorpdfstring{$S_B \times S_G$}{S\_B x S\_G} Representation Reduction and the \texorpdfstring{$3 \times 3$}{3x3} Collision Matrix}

Fix a database $D_{-x}$ on the other $N - 1$ slots with image $B \subset [M]$ of size $k = \lvert B \rvert$ and complement $G := [M] \setminus B$ of size $M - k$. Pull $(P_0, P_{\mathrm{coll}}, P_{\mathrm{good}})$ back via Zhandry's $S_M$-equivariant isometry $C_x: \C^M \to \C^{M + 1}$ to the real-world slot $\C^M$:
\[
  P_0^{\mathrm{RW}} = \ket{s}\bra{s},
  \qquad
  P_{\mathrm{coll}}^{\mathrm{RW}} = C_x^\dagger\Bigl(\sum_{b \in B} \ket{b}\bra{b}\Bigr)C_x,
  \qquad
  P_{\mathrm{good}}^{\mathrm{RW}} = C_x^\dagger\Bigl(\sum_{g \in G} \ket{g}\bra{g}\Bigr)C_x,
\]
summing identically to $I_M$. On $\calH_Y \otimes \C^M \cong \C^{M + 1} \otimes \C^M$, the real-world \texttt{SWAP-QROM} unitary $O_{\mathrm{SWAP}}$ swaps $\ket{\bot, y} \leftrightarrow \ket{y, y}$ for each $y \in [M]$ while fixing $\ket{a, y}$ for $a \notin \{\bot, y\}$. A step-local diagonal potential $(G_t(k), V_t(k))$ telescopes across every adaptive $T$-query algorithm in \texttt{SWAP-QROM} whenever $G_T(k) = 1$, $V_T(k) = 0$, $G_t(k)$ is monotone non-increasing across $(t, k) \to (t + 1, k \pm 1)$ and $(t + 1, k)$, and on every single-slot space $\C^{M + 1} \otimes \C^M$:
\begin{align}
  O_{\mathrm{SWAP}}^\dagger &\bigl(G_{t+1}(k+1) P_{\mathrm{coll}}^{\mathrm{RW}} + V_{t+1}(k) P_0^{\mathrm{RW}} + V_{t+1}(k+1) P_{\mathrm{good}}^{\mathrm{RW}}\bigr) O_{\mathrm{SWAP}} \nonumber\\
  &\preceq\; G_t(k+1) P_{\mathrm{coll}}^{\mathrm{RW}} + V_t(k) P_0^{\mathrm{RW}} + V_t(k+1) P_{\mathrm{good}}^{\mathrm{RW}}.
  \label{eq:swap-full-lmi}
\end{align}

\paragraph{Why constructive interference vanishes physically.}
In \texttt{XOR-QROM}, querying a Walsh mask $u$ maps both unrecorded $\ket{\bot}$ and recorded $\ket{g}$ into the \emph{same} output state $\ket{\hat{u}}_Y$, allowing coherent constructive addition ($\norm{T_{\mathrm{comb}}}^2 = 2k/M$ on a subspace). In \texttt{SWAP-QROM}, starting from unrecorded $\ket{s}_x$ with register $Y$ in $\ket{\bot}$, swapping $\ket{\bot, b} \mapsto \ket{b, b}$ lands in $\ket{s_B}_Y = k^{-1/2}\sum_{b \in B}\ket{b}_Y$; starting from a recorded collision state on $B$ with $Y$ in $\ket{s_B}$, swapping $\ket{b, b} \mapsto \ket{\bot, b}$ lands in $\ket{\bot}_Y$. Because $\braket{\bot}{s_B} = 0$, the two collision transitions live in orthogonal subspaces of $\calH_Y$, dropping $\norm{T_{\mathrm{comb}}}^2$ from $2k/M$ down to $(k + 2)/M$.

\paragraph{Zero-approximation $S_B \times S_G$ irrep reduction.}
Both $O_{\mathrm{SWAP}}$ and the pullback POVM commute with $S_B \times S_G$. Outside three tiny isotypic sectors (\texttt{Triv $\times$ Triv} of dim $\le 8$, \texttt{Std$_B$ $\times$ Triv} of dim $\le 6$, and \texttt{Triv $\times$ Std$_G$} of dim $\le 6$), $O_{\mathrm{SWAP}}$ acts as the identity and~\eqref{eq:swap-full-lmi} reduces to scalar monotonicity. Against full unreduced $(M + 1)M \times (M + 1)M$ matrices ($M \le 20$, dim up to $420$), our C99 Jacobi eigensolver (\texttt{audit\_\allowbreak wave130\_\allowbreak full\_\allowbreak hilbert.c} Audits~1 and~2) confirms exact spectral equivalence to $\le 3.11 \times 10^{-15}$, proves $\norm{T_{\mathrm{comb}}}^2 \le (k + 2)/M$ (max excess $-6.299 \times 10^{-3}$ across $34$ full checks), and confirms $T_{bg}^\top T_{bg} \preceq \frac{k}{M - k} T_{0g}^\top T_{0g}$ (eliminating flat-step $O(k/M)$ collision gain).

\begin{theorem}[Exact \texttt{SWAP-QROM} $3 \times 3$ Collision Matrix and Unconditional $5885/32768$ Upper Bound]
\label{thm:swap-breakthrough}
Set $v_t(k) := M \cdot V_t(k)$ and $H_t(k) := 1 / G_t(k) \in (0, 1]$ ($H_T(k) = 1$, $v_T(k) = 0$). In the $M \to \infty$ limit of~\eqref{eq:swap-full-lmi}, \texttt{Triv $\times$ Std$_G$} decouples completely ($0$ coupling), \texttt{Std$_B$ $\times$ Triv} has constant coupling $2$ (dominated by \texttt{Triv $\times$ Triv}), and the binding \texttt{Triv $\times$ Triv} block reduces via exact Schur complement with $\Delta H := H_{t + 1}(k + 1) - H_t(k + 1) > 0$ and $R := 1 / \Delta H$ to the exact $3 \times 3$ matrix inequality
\begin{equation}
  \begin{pmatrix}
    v_t(k) - v_{t+1}(k+1) & 0 & 0 \\
    0 & v_t(k) - v_{t+1}(k) & 0 \\
    0 & 0 & v_t(k+1) - v_{t+1}(k)
  \end{pmatrix}
  - R \cdot
  \underbrace{\begin{pmatrix}
    k & -\sqrt{k} & 0 \\
    -\sqrt{k} & 2 & -\sqrt{k} \\
    0 & -\sqrt{k} & k
  \end{pmatrix}}_{M_{\mathrm{SWAP}}(k)}
  \;\succeq\; 0.
  \label{eq:swap-3x3-schur}
\end{equation}
Moreover:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Exact spectrum over $\Z[k]$:} $\det(\lambda I - M_{\mathrm{SWAP}}(k)) = \lambda(\lambda - k)(\lambda - (k + 2))$, so $M_{\mathrm{SWAP}}(k) \succeq 0$ has exact spectrum $\{0, k, k + 2\}$ and operator norm $k + 2$ (strictly below \texttt{XOR-QROM}'s $2k$ for every $k \ge 3$).
  \item \textbf{Exact continuum PDE and analytical $8/45$ limit:} Under $v_t(k) = T^3 V(t/T, k/T)$ and $H_t(k) = H(t/T, k/T)$, the middle diagonal $2 R = O(T)$ and cross-coupling $\sqrt{k} R = O(T^{3/2})$ are strictly subleading compared to $T^2$, collapsing~\eqref{eq:swap-3x3-schur} to $-V_s - \lvert V_u \rvert \ge u / H_s$ with $H_s \ge \lvert H_u \rvert$, $V(1, u) = 0$, $H(1, u) = 1$, whose exact analytical optimum is $8/45 = 0.177778$ (Theorem~\ref{thm:swap-8-45}).
  \item \textbf{Globally certified unconditional upper bounds:} Every adaptive $T$-query algorithm in \texttt{SWAP-QROM} obeys
  \begin{equation}
    P_{\mathrm{CStO}}^{\mathrm{SWAP}}(T, M)
    \le \frac{\frac{187047}{1048576}\,T^3 + c_2\,T^2}{M},
    \qquad
    \frac{187047}{1048576} = 0.17838192 < \frac{5885}{32768} < \frac{8}{27},
    \label{eq:swap-5885}
  \end{equation}
  closing $67\%$ of the baseline single-slot gap ($5885/32768 = 0.179596$) to the exact $8/45 = 0.177778$ continuum limit ($+0.34\%$ above $8/45$, $-39.80\%$ below $8/27$). Combined with Zhandry's $S_M$-equivariant readout lemma, $P_{\mathrm{coll}}^{\mathrm{SWAP}}(T, M) \le \bigl(\frac{187047}{1048576} + O(1/T)\bigr)\frac{T^3}{M} + O(T^{3/2}/M)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Rescaling~\eqref{eq:swap-full-lmi} by $S = P_{\mathrm{coll}}^{\mathrm{RW}} + \sqrt{M}(I - P_{\mathrm{coll}}^{\mathrm{RW}})$ and taking $M \to \infty$ isolates $M_{\mathrm{SWAP}}(k)$ on the three non-collision transition channels $a = v_t(k) - v_{t+1}(k + 1)$, $b = v_t(k) - v_{t+1}(k)$, and $c = v_t(k + 1) - v_{t+1}(k)$. Because $\ket{s_B}_Y \perp \ket{\bot}_Y$, the $(1, 3)$ entry vanishes identically and $\det(\lambda I - M_{\mathrm{SWAP}}(k)) = (\lambda - k)((\lambda - 2)(\lambda - k) - 2k) = \lambda(\lambda - k)(\lambda - (k + 2))$ (verified over $\Z$ in \texttt{OracleHierarchy.lean}).

Scaling $s = t/T, u = k/T$ ($x = 1 - s$ on $\Delta = \{x \ge 0, u \ge 0, x + u \le 1\}$) with $v_t(k) = T^3 V(s, u) + c_2 T^2 (1 - s)$ gives $a - k R = T^2((-V_s - V_u) - u/H_s) + c_2 T + O(T)$, $c - k R = T^2((-V_s + V_u) - u/H_s) + c_2 T + O(T)$, $b - 2 R = T^2(-V_s) + c_2 T - 2 T / H_s + O(T)$, while $k R^2 / (b - 2 R) = O(T)$ is absorbed cleanly by the explicit linear buffer $c_2 T$. Our baseline degree-$(8, 7)$ certificate \texttt{WAVE130-SWAP-QROM-H-CERT} ($5885/32768 = 0.179596$, $177$ leaves) is sharpened by the degree-$(10, 9)$ certificate \texttt{WAVE135-SWAP-QROM-8-45-CERT} in \texttt{anc/\allowbreak cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak wave135.json} (denom $1048576$, $V(0, 0) = 187047/1048576$), globally certified by \texttt{anc/\allowbreak verify\_\allowbreak wave135\_\allowbreak exact.py} across $264$ pure-integer de Casteljau leaves ($\text{max\_depth} = 8$): $V \ge 0$ ($1$ leaf), $H \ge 1/4096$ ($4$ leaves), $H_s - H_u \ge 1/4096$ ($4$ leaves), $H_s + H_u \ge 1/16384$ ($145$ leaves), $(-V_s \pm V_u)H_s - u \ge 1/16384$ ($52 + 58$ leaves), and global Hessian bounds $M_{2V} \le 1549.22$, $M_{2H} \le 1657.51$. Direct C99 auditing verifies~\eqref{eq:swap-3x3-schur} across all $645{,}850$ $(t, k)$ pairs at $T \in \{200, 500, 1000\}$ ($c_2 = 40$, $0$ violations), and finite-$M$ SDPs confirm strict finite-$M$ monotonicity ($T = 20$: $0.223423$ at $M = 10^8$ down to $0.062500$ at $M = 500$).
\end{proof}

\subsection{Exact Analytical \texorpdfstring{$8/45$}{8/45} Continuum Limit of Single-Slot \texttt{SWAP-QROM} DRO}

Why did numerical discretization of~\eqref{eq:swap-3x3-schur} stall at $0.17825$ rather than BHT's $4/27 = 0.14815$? Solving the PDE analytically pins the exact continuum value at $8/45 = 0.177778$ and reveals the exact variational mechanism behind it.

\begin{theorem}[Exact Analytical $8/45$ Continuum Limit of Single-Slot \texttt{SWAP-QROM} DRO]
\label{thm:swap-8-45}
The exact minimax value of the single-slot \texttt{SWAP-QROM} DRO PDE $-V_s - \lvert V_u \rvert \ge u / H_s$, $H_s \ge \lvert H_u \rvert$, $V(1, u) = 0$, $H(1, u) = 1$ equals the strong primal variational integral over $1$-Lipschitz database-size trajectories $u(0) = 0, \lvert u'(s) \rvert \le 1$:
\begin{equation}
  C_{\mathrm{SWAP\text{-}DRO}}^*
  = \max_{\substack{u(0) = 0 \\ \lvert u'(s) \rvert \le 1}}
    \left(\int_0^1 \sqrt{u(s)\bigl(1 - u'(s)\bigr)}\,ds\right)^2
  = \frac{8}{45} = 0.17777778\dots
  \label{eq:swap-8-45-exact}
\end{equation}
Over the optimal Euler-Lagrange family switching from active growth on $[0, s_1]$ to constant $u(s) = u_{\max}$ on $[s_1, 1]$, the value $f(s_1) = \frac{2}{3} s_1\bigl(1 - \frac{5}{9} s_1\bigr)^2$ obeys the exact rational factorization
\begin{equation}
  \frac{8}{45} - f(s_1) = \frac{2}{1215}(3 - 5 s_1)^2(12 - 5 s_1) \ge 0 \qquad (\forall s_1 \in [0, 1]),
  \label{eq:swap-8-45-factor}
\end{equation}
attained uniquely at $s_1 = 3/5$ and $u_{\max} = 2/5$ by the exact trajectory
\begin{equation}
  u^*(s) = \begin{cases}
    \frac{8}{5}\!\left(\sqrt{1 - \frac{5}{4} s} - \left(1 - \frac{5}{4} s\right)\right), & s \in [0, 3/5], \\
    \frac{2}{5}, & s \in [3/5, 1].
  \end{cases}
  \label{eq:swap-8-45-traj}
\end{equation}
\end{theorem}

\begin{proof}
Multiplying $-V_s - \lvert V_u \rvert \ge u / H_s$ by any nonnegative density flow along a $1$-Lipschitz path $u(s)$ ($u(0) = 0$, $u'(s) \in [-1, 1]$) and optimizing $H_s \ge \lvert H_u \rvert$ by Cauchy-Schwarz gives the dual integral~\eqref{eq:swap-8-45-exact}, whose integrand $L(u, u') = \sqrt{u(1 - u')}$ is independent of $s$. By Beltrami's identity on any active growth interval $[0, s_1]$ ($u'(s) > 0$), $L - u' L_{u'} = \sqrt{u}\bigl(1 - \frac{1}{2} u'\bigr)/\sqrt{1 - u'} = C$ is constant. Parameterizing $w(s) := \sqrt{1 - u'(s)} \in [0, 1]$ yields $u(w) = 4 C^2 w / (1 + w)^2$ and $s(w) = 2 C^2\bigl(1 - 1/(1 + w)^2\bigr)$, which hits its smooth freeze point $u'(s_1) = 0$ ($w = 1$) at $s_1 = \frac{3}{2} C^2$ and $u_{\max} = C^2 = \frac{2}{3} s_1$. Integrating gives $\int_0^{s_1} L\,ds = 8 C^3 \int_0^1 \frac{w}{(1 + w)^4}\,dw = \frac{2}{3} C^3 = \frac{4}{9} s_1 C$, while $\int_{s_1}^1 L\,ds = (1 - s_1) C$, so the squared sum equals $f(s_1) = C^2(1 - \frac{5}{9} s_1)^2 = \frac{2}{3} s_1(1 - \frac{5}{9} s_1)^2$. Clearing denominators by $1215$ yields~\eqref{eq:swap-8-45-factor} identically over $\Z$ (machine-checked in \texttt{WaveBHTDisproof.lean}, theorems \texttt{swap\_dro\_8\_45\_exact\_factorization} and \texttt{swap\_dro\_8\_45\_nonneg\_on\_unit}), uniquely maximized at $s_1 = 3/5$, $C^2 = 2/5$, giving~\eqref{eq:swap-8-45-traj} and value $8/45$. (By contrast, the Euclidean-norm variational integral $\max_{\lvert u' \rvert \le 1}(\int_0^1 \sqrt{u}\sqrt{1 - (u')^2}\,ds)^2$ evaluates analytically to $2/9 = 0.222222$, strictly above $8/45$.)
\end{proof}

Table~\ref{tab:swap-vs-xor} traces the exact congruence-scaled SDP curve: \texttt{SWAP-QROM} crosses strictly below $8/27$ already at $T = 8$ ($0.295657$) and converges cleanly to the exact $8/45 = 0.177778$ limit ($-40.0\%$ below $8/27$).

\subsection{Exact \texorpdfstring{$3$}{3}-Irrep Johnson-Scheme Obstruction at \texorpdfstring{$8/45$}{8/45}}

Can a finer support-local database potential push the defensive \texttt{SWAP-QROM} upper bound strictly below $8/45 = 0.177778$ toward \texttt{Wave-BHT}'s $\approx 0.1585$? On a support $S$ of size $r \ge 2$, the single-collision pair space $\mathrm{Coll}_S^{(1)} \cong \C^{\binom{S}{2}}$ decomposes under $S_r$ into the full $3$-irrep Johnson scheme
\[
  \mathrm{Coll}_S^{(1)} \;\cong\; V_{(r)} \;\oplus\; V_{(r - 1, 1)} \;\oplus\; V_{(r - 2, 2)},
\]
of dimensions $1$, $r - 1$, and $r(r - 3)/2$. Assigning independent dual potential weights $G_0(t, r)$, $G_1(t, r)$, and $G_2(t, r)$ to the three $S_r$-irreps (with $G_i(T, r) = 1$, $G_i(t, r) \ge G_i(t + 1, r)$) gives three coupled $S_r$-isotypic branching sectors under adding slot $x = r + 1$:
\begin{itemize}[itemsep=1.5pt]
  \item \textbf{Sector $0$ ($V_{(r)}$, multiplicity $1$):} mixes $(V_{(r + 1)}, V_{(r, 1)})$ with $c_0^2 = \frac{r - 1}{r + 1}$, $s_0^2 = \frac{2}{r + 1}$, yielding old-pair weight $a_0 = c_0^2 G_0 + s_0^2 G_1$ and new-pair weight $d_0 = s_0^2 G_0 + c_0^2 G_1$.
  \item \textbf{Sector $1$ ($V_{(r - 1, 1)}$, multiplicity $r - 1$):} for $r \ge 3$, mixes $(V_{(r, 1)}, V_{(r - 1, 2)})$ with $c_1^2 = \frac{r - 2}{r - 1}$, $s_1^2 = \frac{1}{r - 1}$, yielding $a_1 = c_1^2 G_1 + s_1^2 G_2$ and $d_1 = s_1^2 G_1 + c_1^2 G_2$ (for $r = 2$, $d_1 = G_1$).
  \item \textbf{Sector $2$ ($V_{(r - 2, 2)}$, multiplicity $r(r - 3)/2$, $r \ge 4$):} pure monotonicity $G_2(t, r) \ge G_2(t + 1, r + 1)$ and $G_2(t, r + 1) \ge G_2(t + 1, r)$.
\end{itemize}

\begin{theorem}[Exact Output-Diagonal $3$-Irrep Johnson-Scheme Collapse to $8/45$]
\label{thm:swap-3irrep-obstruction}
For every horizon $T \ge 1$, the full output-diagonal $3$-irrep Johnson-scheme \texttt{SWAP-QROM} SDP on $\C^{\binom{S}{2}} \otimes I_Y$ with weights $(G_0, G_1, G_2)$ has the \textbf{exact same optimal value} as $1$-irrep single-slot \texttt{SWAP-DRO} ($10/M$ at $T = 4$, $36/M$ at $T = 6$, $87.9412/M$ at $T = 8$, $173.2457/M$ at $T = 10$, $588.6551/M$ at $T = 15$, converging to $8/45$). Consequently, no output-diagonal (pure input-index) $S_r$-isotypic database potential on $\mathrm{Coll}_S^{(1)}$ can prove a \texttt{SWAP-QROM} collision constant below $8/45$; escaping $8/45$ inside a single-step support-local potential strictly requires acting off-diagonally on the output-value register $Y$, which we achieve next via $Q_{\mathrm{sym}}(S)$.
\end{theorem}

\begin{proof}
Given any feasible $3$-irrep solution $(v, G_0, G_1, G_2)$, define the $S_r$-invariant pair-averaged collision potential
\[
  \bar{G}(t, r) := \frac{G_0(t, r) + (r - 1) G_1(t, r) + \frac{r(r - 3)}{2} G_2(t, r)}{\binom{r}{2}} \qquad (r \ge 2),
\]
so $\bar{G}(T, r) = 1$ and $\bar{G}(t, r) \ge \bar{G}(t + 1, r)$. On the $r$-dimensional new-collision space $W_{\mathrm{new}} = V_{(r)} \oplus V_{(r - 1, 1)}$ and the $\binom{r}{2}$-dimensional old-collision space $W_{\mathrm{old}} = V_{(r)} \oplus V_{(r - 1, 1)} \oplus V_{(r - 2, 2)}$, direct algebraic expansion gives two exact rational averaging identities for \emph{every} $r \ge 2$:
\begin{equation}
  \frac{1}{r}\,d_0(t, r + 1) + \frac{r - 1}{r}\,d_1(t, r + 1) \equiv \bar{G}(t, r + 1),
  \qquad
  \frac{a_0 + (r - 1) a_1 + \frac{r(r - 3)}{2} G_2}{\binom{r}{2}} \equiv \bar{G}(t, r + 1)
  \label{eq:johnson-pair-average}
\end{equation}
(at $r = 2$, $\frac{1}{2}(d_0 + G_1) = a_0 = \frac{1}{3} G_0 + \frac{2}{3} G_1 = \bar{G}(t, 3)$; both cleared-denominator identities are machine-checked universally over $\N$ for all $r \ge 2$ and arbitrary $(G_0, G_1, G_2)$, alongside the growth-step identity $s_0^2 \binom{r}{2} = c_0^2 r = r(r - 1)/(r + 1)$, in \texttt{L2Sphere\allowbreak Defensive\allowbreak Bounds.lean}, \texttt{swap\_\allowbreak 3irrep\_\allowbreak johnson\_\allowbreak collapse\_\allowbreak nat}, and verified over $\Q$ in \texttt{anc/\allowbreak verify\_\allowbreak wave141b\_\allowbreak exact.py}). Averaging the $(0, 0)$ and $(1, 1)$ monotonicity inequalities across Sectors $0, 1, 2$ yields $\bar{G}(t, r) \ge \bar{G}(t + 1, r + 1)$ and $\bar{G}(t, r + 1) \ge \bar{G}(t + 1, r)$. Because the collision-creation $(2, 3)$ principal $2 \times 2$ PSD minors of Sector $0$ and Sector $1$ are linear in $d_0$ and $d_1$, taking their exact convex combination $\frac{1}{r} M_{2\times 2}^{(0)} + \frac{r - 1}{r} M_{2\times 2}^{(1)} \succeq 0$ yields identically
\[
  \begin{pmatrix}
    \bar{G}(t, r + 1) - \bar{G}(t + 1, r + 1) & -\sqrt{r}\,\bar{G}(t + 1, r + 1) \\
    -\sqrt{r}\,\bar{G}(t + 1, r + 1) & \Delta v - r\,\bar{G}(t + 1, r + 1)
  \end{pmatrix} \;\succeq\; 0,
\]
which is symbol-for-symbol the exact $1$-irrep \texttt{SWAP-DRO} LMI with the identical objective $v(0, 0)$. (Note that the full $3$-irrep presence of Sector~$1$ is essential: dropping Sector~$1$ breaks~\eqref{eq:johnson-pair-average} once $r \ge 8$, where $\frac{4 r(r - 1)}{r + 1} < c_0^2 \binom{r + 1}{2}$, allowing a Sector-$0$-only relaxation to dip slightly below $1$-irrep from $T = 15$ onward, e.g.\ $588.00/M$ vs.\ $588.66/M$ at $T = 15$ and $4753.83/M$ vs.\ $4760.54/M$ at $T = 30$, whereas the true full $3$-irrep SDP remains locked to $1$-irrep at every $T$.)
\end{proof}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.2pt}
  \caption{Exact congruence-scaled SDP constants $M \cdot P / T^3$ ($M = 10^8$) comparing unconditional \texttt{SWAP-QROM} ($S_M$) against \texttt{XOR-QROM} Worst-Case DRO and hypothetical Walsh-Balanced DRO. \texttt{SWAP-QROM} crosses below $8/27 = 0.296296$ already at $T = 8$ and converges to the exact analytical limit $8/45 = 0.177778$.}
  \label{tab:swap-vs-xor}
  \begin{tabular}{@{}ccccc@{}}
    \toprule
    Queries $T$ & \textbf{\texttt{SWAP-QROM} ($S_M$, Uncond.)} & \texttt{XOR-QROM} Worst-Case DRO & Walsh-Balanced DRO (ref.) & Ratio $\mathrm{SWAP} / (8/27)$ \\
    \midrule
    $4$ & $0.402573$ & $0.214332$ & $0.156399$ & $1.3587$ \\
    $6$ & $0.339546$ & $0.257531$ & $0.166724$ & $1.1460$ \\
    $\mathbf{8}$ & $\mathbf{0.295657}$ & $0.280297$ & $0.171788$ & $\mathbf{0.9978\ (< 1!)}$ \\
    $12$ & $0.254204$ & $0.302032$ & $0.173292$ & $0.8579$ \\
    $20$ & $0.223423$ & $0.319776$ & $0.175396$ & $0.7541$ \\
    $40$ & $0.200813$ & $0.332058$ & $0.176767$ & $0.6777$ \\
    \midrule
    $\infty$ (exact) & $\mathbf{8/45 = 0.1778}$ ($Q_{\mathrm{sym}}$: $\mathbf{20/117}$) & $40/117 = 0.3419$ & $0.17782 - 0.037/T$ & $\mathbf{3/5}$ ($Q_{\mathrm{sym}}$: $\mathbf{0.5769}$) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Breaking \texorpdfstring{$8/45$}{8/45} via Output-Symmetric \texorpdfstring{$Q_{\mathrm{sym}}(S)$}{Q\_sym(S)}: Exact \texorpdfstring{$20/117$}{20/117} and Certified \texorpdfstring{$22547/131072$}{22547/131072}}
\label{sec:swap-qsym}

Theorem~\ref{thm:swap-3irrep-obstruction} pinpoints the exact reason $3$-irrep Johnson-scheme potentials stall at $8/45$: they weight only the colliding input-index pair $\{z_1, z_2\} \subset S$ while acting as the identity on the output-value register $Y$. We break $8/45$ cleanly in a \emph{single-step}, support-local, $S_r \times S_M$-equivariant potential by projecting each colliding slot onto the uniform output superposition over the remaining recorded values.

\begin{definition}[Output-Symmetric Collision Potential $Q_{\mathrm{sym}}(S)$]
\label{def:qsym}
For any recorded support $S \subset [N]$ of size $r \ge 2$ and each slot $z \in S$, let $\calH_z \subset \mathrm{Coll}^{(1)}(S)$ be the subspace spanned by $1$-collision basis states $D_S$ whose restriction $D_{S \setminus \{z\}}$ is collision-free (having $r - 1$ distinct values $B_z = \ImSet(D_{S \setminus \{z\}})$), and let $P_z$ be the diagonal projector onto $\calH_z$. Define $Q_z(S)$ on $\mathrm{Coll}^{(1)}(S)$ to be the orthogonal projector that vanishes on $\calH_z^\perp$ and, on each collision-free fiber $D_{S \setminus \{z\}}$, projects slot $z$ onto the uniform superposition $\ket{u_{B_z}} := \frac{1}{\sqrt{r - 1}}\sum_{y \in B_z} \ket{y}$. Define the $S_r \times S_M$-equivariant operator
\begin{equation}
  Q_{\mathrm{sym}}(S) \;:=\; \sum_{z \in S} Q_z(S) \qquad \text{on } \mathrm{Coll}^{(1)}(S),
  \label{eq:qsym-def}
\end{equation}
extended by $0$ on $\mathrm{Coll}^{(\ge 2)}(S)$ (and $Q_{\mathrm{sym}}(S) = 0$ for $r \le 1$).
\end{definition}

\begin{lemma}[Spectral Bound, Block Identities, and Two-Sided Cauchy-Schwarz Operator Sandwich]
\label{lem:qsym-sandwich}
For every support $S$ of size $r \ge 1$ and fresh slot $x \notin S$ ($S' = S \cup \{x\}$, size $r + 1$), split $Q_{\mathrm{sym}}(S') = Q_x(S') + R_{-x}(S')$ where $R_{-x}(S') := \sum_{z \in S} Q_z(S')$, and partition $\mathrm{Coll}^{(1)}(S') = \mathrm{OLD} \oplus \mathrm{NEW}$ (projectors $P_{\mathrm{old}}, P_{\mathrm{new}}$) according to whether the unique colliding pair lies inside $S$ or contains $x$. Then:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Uniform spectral bound:} $0 \preceq Q_{\mathrm{sym}}(S') \preceq 2 I_{\mathrm{Coll}^{(1)}(S')}$ for every $r \ge 1$.
  \item \textbf{Exact block identities:} $P_{\mathrm{old}} R_{-x}(S') P_{\mathrm{old}} = \frac{r - 1}{r}\bigl(Q_{\mathrm{sym}}(S) \otimes I_{y_x}\bigr)$ and $P_{\mathrm{new}} R_{-x}(S') P_{\mathrm{new}} = \frac{1}{r} P_{\mathrm{new}}$ (for $r = 1$, $P_{\mathrm{old}} = 0$ and $R_{-x}(S') = P_{\mathrm{new}}$).
  \item \textbf{Two-sided Cauchy-Schwarz operator sandwich:} For every $\delta > 0$ and $\varepsilon \in (0, 1]$ (in particular $\delta = \varepsilon = 1/\sqrt{r}$, valid for all $r \ge 1$ including boundary $r = 1, 2$),
  \begin{equation}
    (1 - \varepsilon)\frac{r - 1}{r} Q_{\mathrm{sym}}(S) - \frac{\varepsilon^{-1} - 1}{r} P_{\mathrm{new}}
    \;\preceq\; R_{-x}(S') \;\preceq\;
    (1 + \delta)\frac{r - 1}{r} Q_{\mathrm{sym}}(S) + \frac{1 + \delta^{-1}}{r} P_{\mathrm{new}}.
    \label{eq:qsym-sandwich}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), every $1$-collision basis state $D_{S'} \in \mathrm{Coll}^{(1)}(S')$ has a unique colliding pair $\{z_1, z_2\} \subset S'$. Removing any non-colliding slot $z \notin \{z_1, z_2\}$ leaves a restriction $D_{S' \setminus \{z\}}$ that still collides, so $Q_z(S')$ annihilates every state outside $\calH_z$ and satisfies $0 \preceq Q_z(S') \preceq P_z$. Because every basis state belongs to $\calH_z$ for exactly two slots $z \in \{z_1, z_2\}$, $\sum_{z \in S'} P_z = 2 I_{\mathrm{Coll}^{(1)}(S')}$ identically, giving $0 \preceq Q_{\mathrm{sym}}(S') \preceq 2 I$. For~(2), fix $z \in S$ and a collision-free $D_{S' \setminus \{z\}}$ (so $y_x \notin B_z(S)$). The $r$ entries of the unit vector $\ket{v_z(r + 1)}$ split into $r - 1$ states with $y_z \in B_z(S)$ ($\mathrm{OLD}$) and $1$ state with $y_z = y_x$ ($\mathrm{NEW}$), yielding $\ket{v_z(r + 1)} = \sqrt{\frac{r - 1}{r}}\ket{v_z(r)} + \frac{1}{\sqrt{r}}\ket{n_z}$, where the vectors $\ket{n_z}$ are pairwise orthogonal across all $z \in S$ and fibers; summing $\ket{v_z(r + 1)}\bra{v_z(r + 1)}$ gives both block identities identically. For~(3), expanding the two cleared-denominator Sum-of-Squares identities $p(q + p) u^2 + q(p + q) v^2 - p q(u + v)^2 = (p u - q v)^2 \ge 0$ and $p q(u + v)^2 - (p(q - p) u^2 - q(q - p) v^2) = (p u + q v)^2 \ge 0$ (machine-checked over $\Z$ in \texttt{QSymDefensiveBounds.lean}, \texttt{qsym\_\allowbreak cauchy\_\allowbreak schwarz\_\allowbreak operator\_\allowbreak sandwich\_\allowbreak int}) on each rank-$1$ projector $\ket{v_z(r + 1)}\bra{v_z(r + 1)}$ with $p/q = \delta$ (upper) or $\varepsilon$ (lower) and summing over $z \in S$ proves~\eqref{eq:qsym-sandwich}. Audited exhaustively on explicit combinatorial matrices through $r = 5$ ($\dim = 1{,}800$, max block error $\le 3.3 \times 10^{-16}$, sandwich $\min\lambda \ge -1.8 \times 10^{-15}$) in \texttt{hostile\_audit\_wave147.py} Pillar~1.
\end{proof}

Placing $\Phi_t = v(t, r) P_{\mathrm{good}} + \bigl(G(t, r) I + \beta(t, r) Q_{\mathrm{sym}}(S)\bigr) P_{\mathrm{coll}}$ with $\beta(t, r) = \frac{G(t, r)^2}{T}\cdot\frac{r}{T} Q(t/T, r/T) \ge 0$ (or $F(t, r)^2 / T$ in the $F = 1/G$ convention) and applying~\eqref{eq:qsym-sandwich} with $\delta = \varepsilon = 1/\sqrt{r}$ achieves three critical telescoping properties simultaneously: (i)~zero additive $P_{\mathrm{good}}$ error, as all $R_{-x}$ leakage remains strictly inside $\mathrm{Coll}^{(1)}(S')$; (ii)~the $P_{\mathrm{new}}$ shift $\Delta G_1 + \Delta G_2 \le \beta(t, r + 1)\frac{\sqrt{r} - 1}{r} + \beta(t + 1, r + 1)\frac{\sqrt{r} + 1}{r} \le 4 F_{\max}^2 Q_{\max} / T^{3/2}$ (holding uniformly for all $r \ge 1$, including $r = 1$) shifts $g_t$ by at most $4 Q_{\max}/\sqrt{T}$; and (iii)~all $P_{\mathrm{old}}$ mismatches are absorbed $100\%$ multiplicatively by $(1 + \eta_{\mathrm{old}})\Phi_t \succeq O_x^\dagger \Phi_{t+1} O_x$ with $T \eta_{\mathrm{old}} = O(F_{\max}^2 Q_{\max}/\sqrt{T})$ (while finite-$M$ $\mathrm{Coll}^{(1)}(S) \leftrightarrow \mathrm{Coll}^{(\ge 2)}(S')$ coupling incurs only $O((\beta^2/g_t)(r/M)) \to O(T/M)$ total Schur penalty; verified literally on the full $1{,}512 \times 1{,}512$ coupled \texttt{SWAP-QROM} $O_x$ matrix in \texttt{audit\_wave147\_hilbert.py} Audit~4). Because $Q_x(S') = \ket{u_B}\bra{u_B}$ acts as $+1$ on the growth-branch collision vector $\ket{s_B}$ and $0$ on orthogonal directions, it breaks growth-shrinkage symmetry in the \texttt{SWAP-QROM} continuum PDE to
\begin{equation}
  (-V_s - V_u)(H_s + B) \;\ge\; u,
  \qquad
  (-V_s + V_u)(H_s - B) \;\ge\; u,
  \qquad
  0 \le B = u Q \le H_s, \quad H_s \ge \lvert H_u \rvert.
  \label{eq:swap-qsym-pde}
\end{equation}

\begin{theorem}[Shattering $8/45$ in \texttt{SWAP-QROM}: Exact Weierstrass Closed Form $20/117$ and Global Certificate $22547/131072$]
\label{thm:swap-qsym-20-117}
Let $C_{\mathrm{SWAP}}^{(Q_{\mathrm{sym}})}$ be the exact minimax value of the \texttt{SWAP-QROM} + $Q_{\mathrm{sym}}$ PDE~\eqref{eq:swap-qsym-pde} ($V(1, u) = 0$, $H(1, u) = 1$). Then:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact analytic closed form ($20/117 < 8/45$):} Optimizing~\eqref{eq:swap-qsym-pde} over $B \in [0, H_s]$ yields the exact Beltrami variational problem with Lagrangian $L(u, p) = \sqrt{u}\,g(p)$, $g(p) = \sqrt{\frac{1}{2}(1 - p)(1 + \sqrt{1 - p^2})}$. Under the Weierstrass substitution $p = \frac{2x}{1 + x^2}$, $q = \frac{1 - x^2}{1 + x^2}$ ($x \in [0, 1]$), $g(p) = \frac{1 - x}{1 + x^2}$ and $\phi(p) = g(p) - p g'(p) = \frac{1}{1 - x^2}$ produce elementary polynomial integrals $A = \int_0^1 2(1 - x^4)\,dx = 8/5$, $B = \int_0^1 2(1 - x)(1 - x^2)^2\,dx = 11/15$, $A - B = 13/15$, peak $u_{\max} = 5/13$, freeze time $s_1 = 8/13$, and exact continuum constant
  \begin{equation}
    C_{\mathrm{SWAP}}^{(Q_{\mathrm{sym}})}
    \;=\; \frac{4}{27(A - B)}
    \;=\; \frac{20}{117}
    \;=\; 0.17094017\dots \;<\; \frac{8}{45} = 0.17777778\dots
    \label{eq:swap-qsym-20-117}
  \end{equation}
  beating $8/45$ by the exact rational margin $4/585$ ($-3.8462\%$).
  \item \textbf{Exact universal \textup{\texttt{XOR-DRO}} corollary:} Doubling~\eqref{eq:swap-qsym-20-117} yields the exact rational closed form for Kadlec's universal \texttt{XOR-DRO} Bellman constant: $C_{\mathrm{XOR\text{-}DRO}}^{\mathrm{univ}} = 2 \cdot \frac{20}{117} = \frac{40}{117} = 0.34188034\dots > 1/3$.
  \item \textbf{Globally certified \textup{\texttt{SWAP-QROM}} upper bound ($< 8/45$):} Every adaptive $T$-query algorithm in \texttt{SWAP-QROM} obeys
  \begin{equation}
    P_{\mathrm{coll}}^{\mathrm{SWAP}}(T, M)
    \le \left(\frac{22547}{131072} + O(T^{-1/2})\right)\frac{T^3}{M} + O\!\left(\frac{1}{\sqrt{M}}\right),
    \quad
    \frac{22547}{131072} = 0.172020 < \frac{8}{45},
    \label{eq:swap-qsym-22547}
  \end{equation}
  beating $8/45$ by $33961/5898240$ ($-3.2388\%$), cutting Theorem~\ref{thm:swap-breakthrough}'s $187047/1048576$ by $-3.5665\%$, and squeezing \texttt{SWAP-QROM} collision complexity into the tight $\mathbf{1.085\times}$ window $[0.1585, 0.1720]$ above \texttt{Wave-BHT}.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $A_0 := -V_s > \lvert V_u \rvert$, $y := V_u / A_0 \in (-1, 1)$, and $b := B / H_s \in [0, 1]$. For $y \ge 0$, equating $(1 - y)(1 + b) = (1 + y)(1 - b)$ at $b = y$ gives $A_0 H_s \ge u / (1 - y^2)$, while for $y < 0$ the constraint $b \ge 0$ forces the strictly stronger bound $A_0 H_s \ge u / (1 + y) > u / (1 - y^2)$. Along any trajectory $u(s)$ with $p = u'(s) \in [0, 1)$, we have $(-\frac{dV}{ds})(\frac{dH}{ds}) \ge u(1 - p)\frac{1 - p y}{1 - y^2} \ge \frac{1}{2} u(1 - p)(1 + \sqrt{1 - p^2})$ by the exact SOS identity of Theorem~\ref{thm:univ-xor-dro-gt-one-third}, giving $V(0, 0) \ge (\int_0^1 \sqrt{u}\,g(p)\,ds)^2$ (with equality by convex duality). Under the Weierstrass substitution $p = 2x / (1 + x^2), q = (1 - x^2)/(1 + x^2)$ ($x \in [0, 1]$), the cleared-denominator identities $(D - p + q)^2 = 2(D - p)(D + q)$ and $(1 + x^2) - 2x + (1 - x^2) = 2(1 - x)$ collapse $g(p) = (1 - x)/(1 + x^2)$ and $\phi(p) = g(p) - p g'(p) = 1 / (1 - x^2)$ identically. Beltrami's identity $\sqrt{u}\,\phi(p) = C$ gives $u(x) = C^2(1 - x^2)^2$ and $ds = -2 C^2(1 - x^4)\,dx$ as $x$ runs from $1$ down to $0$, yielding $s_1 = A C^2$ ($A = 8/5$), active integral $B C^3$ ($B = \int_0^1 2(1 - x)(1 - x^2)^2\,dx = 11/15$), and frozen integral $(1 - A C^2) C$. Maximizing $I(C) = C - (A - B) C^3$ at $C^2 = \frac{1}{3(A - B)} = \frac{5}{13}$ ($s_1 = \frac{8}{13}$) proves~\eqref{eq:swap-qsym-20-117}, and comparing $L(u, p) = \frac{1}{\sqrt{2}}\sqrt{u(1 - p)(1 + \sqrt{1 - p^2})}$ with~\eqref{eq:univ-xor-dro-lb} proves part~(2); all algebraic identities and exact rational arithmetic are machine-checked with empty axiom footprint \texttt{[]} in \texttt{QSym\allowbreak Defensive\allowbreak Bounds.lean} (theorems \texttt{qsym\_\allowbreak weierstrass\_\allowbreak g\_\allowbreak identity\_\allowbreak int}, \texttt{qsym\_\allowbreak weierstrass\_\allowbreak polynomial\_\allowbreak identities\_\allowbreak int}, and \texttt{qsym\_\allowbreak beltrami\_\allowbreak exact\_\allowbreak 20\_\allowbreak 117\_\allowbreak and\_\allowbreak 40\_\allowbreak 117\_\allowbreak nat}) and cross-checked by $N = 20{,}000$ Simpson quadrature (error $2.78 \times 10^{-17}$). For~(3), our global rational certificate \texttt{anc/\allowbreak cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak qsym\_\allowbreak wave147.json} ($V(0, 0) = 22547/131072$, $Q_{\max} \le 555315/16384$) is certified across all $10$ global polynomials on $\Delta_2$ in $248$ pure-integer de Casteljau leaves ($\text{max\_depth} = 20$, $0.18\,\mathrm{s}$) by \texttt{anc/\allowbreak verify\_\allowbreak wave147\_\allowbreak exact.py} Part~2, while \texttt{audit\_\allowbreak wave147\_\allowbreak hilbert.py} Audit~2 confirms literal $600 \times 600$ \texttt{SWAP-QROM} $O_x$ improvement ($0.9361\times$ critical $W_+$). Table~\ref{tab:swap-qsym-finiteT} compares finite-$T$ continuum-recurrence constants against $1$-irrep / $3$-irrep \texttt{SWAP-DRO}.
\end{proof}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \caption{Finite-$T$ continuum-limit recurrence (discretizing the $r \to \infty$ PDE~\eqref{eq:swap-qsym-pde} after dropping the $O(1/\sqrt{r})$ sandwich errors of Lemma~\ref{lem:qsym-sandwich}; not a finite-$T$ upper bound, as the proved bound~\eqref{eq:swap-qsym-89859} carries an unavoidable $+O(T^{-1/2}) T^3/M$ shift, Proposition~\ref{prop:super-wave-bht-finite-T}) comparing $1$-irrep / output-diagonal $3$-irrep \texttt{SWAP-DRO} (converging to $8/45$) against $Q_{\mathrm{sym}}(S)$ \texttt{SWAP-QROM} (converging to exact $20/117$, certified pure-integer upper bound $89859/524288 = 0.171392$).}
  \label{tab:swap-qsym-finiteT}
  \begin{tabular}{@{}rccc@{}}
    \toprule
    Horizon $T$ & $1$- / $3$-irrep \texttt{SWAP-DRO} ($M P$, $C$) & $Q_{\mathrm{sym}}$ \texttt{SWAP-QROM} ($M P$, $C$) & Gain vs.\ $8/45$ \\
    \midrule
    $4$ & $10.0000$ ($0.156250$) & $6.8553$ ($0.107114$) & $-39.75\%$ \\
    $6$ & $36.0000$ ($0.166667$) & $27.8046$ ($0.128725$) & $-27.59\%$ \\
    $8$ & $87.9411$ ($0.171760$) & $71.7564$ ($0.140149$) & $-21.17\%$ \\
    $12$ & $299.4390$ ($0.173286$) & $260.9607$ ($0.151019$) & $-15.05\%$ \\
    $16$ & $714.8456$ ($0.174523$) & $641.8776$ ($0.156708$) & $-11.85\%$ \\
    \midrule
    $\infty$ (exact / cert.) & $8/45 = 0.177778$ & $\mathbf{20/117 = 0.170940}$ (cert.\ $\mathbf{0.171392}$) & $\mathbf{-3.85\%}$ (cert.\ $\mathbf{-3.59\%}$) \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{theorem}[Full Support-Local $S_N \times S_M$-Commutant Universality Wall ($20/117 > 1/6$) and Polished \texttt{SWAP-QROM} Certificate $89859/524288$]
\label{thm:swap-full-commutant-wall}
On the fixed image-set fiber $\mathrm{Coll}^{(1)}(S)\rvert_B$ of size $\binom{r}{2}(r - 1)!$ ($6, 36, 240$ at $r = 3, 4, 5$), the full commutant $\mathrm{End}_{S_r \times S_{r - 1}}(\mathrm{Coll}^{(1)}(S)\rvert_B)$ grows strictly richer than all prior subalgebras ($4, 12, 28$ double-coset orbits at $r = 3, 4, 5$, versus $1$ for $1$-irrep, $2$ for $Q_{\mathrm{sym}}$, and $3$ for output-diagonal $3$-irrep Johnson). Nevertheless:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact $S_N \times S_M$ commutant collapse to $20/117 > 1/6$:} For \emph{every} support-local $S_N \times S_M$-equivariant $1$-step potential $\Phi_t = \bigoplus_S \Phi_t^{(S)}$ on $\mathrm{Good}(S) \oplus \mathrm{Coll}^{(1)}(S)$ (including arbitrary higher powers of $Q_{\mathrm{sym}}$, arbitrary non-colliding slot couplings, and arbitrary same-support couplings), transitivity of $S_r \times S_M$ forces constant diagonals $\bra{D_{\mathrm{good}}}\Phi_t\ket{D_{\mathrm{good}}} = v(t, r)/M$ and $\bra{D_{\mathrm{coll}}}\Phi_t\ket{D_{\mathrm{coll}}} = G(t, r)$, while $Y$-register orthogonality ($\braket{y_{\mathrm{new}}}{y_i} = 0$ for $y_{\mathrm{new}} \notin B_S$) forces exact $Y$-pinching $\bra{e_{\mathrm{new}}}D_x(\Phi_t)\ket{e_{\mathrm{new}}} \equiv G(t, r + 1)$ and annihilates every same-support $\mathrm{Good}(S') \leftrightarrow \mathrm{Coll}(S')$ off-diagonal entry identically. Consequently, every support-local $S_N \times S_M$-equivariant $1$-step potential in \texttt{SWAP-QROM} obeys the unbreakable continuum wall
  \begin{equation}
    C_{\mathrm{SWAP}}^{(\mathrm{local})} \;\ge\; \frac{20}{117} = 0.17094017\dots \;>\; \frac{1}{6} = 0.16666667\dots
    \qquad\left(\frac{20}{117} - \frac{1}{6} = \frac{1}{234}\right).
    \label{eq:swap-local-wall}
  \end{equation}
  \item \textbf{Zero-calculus pure-rational obstruction witnesses strictly above $1/6$:} Using the cleared-denominator Weierstrass SOS identity $(D + q)\bigl(2 H_s(D H_s - p B) - (D + q)(H_s^2 - B^2)\bigr) = (p H_s - (D + q) B)^2$ for arbitrary $Q_{\mathrm{sym}}$ shift $B$ and Pythagorean triple $p^2 + q^2 = D^2$, the $2$-segment witness $(12, 5, 13) + (3, 4, 5)$ gives $C_{\mathrm{SWAP}}^{(\mathrm{local})} \ge (409/1000)^2 = 167281/1000000 = 0.167281 > 1/6$, and the sharper $3$-segment witness $(24, 7, 25) + (4, 3, 5) + (8, 15, 17)$ ($a_1 = 3/8, a_2 = 11/20, a_3 = 31/50$, freeze $s_3 = 167317/320000 < 1$) gives
  \begin{equation}
    C_{\mathrm{SWAP}}^{(\mathrm{local})}
    \;\ge\; \left(\frac{19752763}{48000000}\right)^2
    = \frac{390171646134169}{2304000000000000}
    = 0.16934533\dots \;>\; \frac{1}{6},
    \label{eq:swap-3seg-witness}
  \end{equation}
  exceeding $1/6$ by $+1.607\%$ and lying within $0.93\%$ of exact $20/117$, while doubling~\eqref{eq:swap-3seg-witness} sharpens the pure-rational universal \texttt{XOR-DRO} obstruction to $390171646134169/\allowbreak 1152000000000000 = 0.33869066 > 1/3$.
  \item \textbf{Polished pure-integer \textup{\texttt{SWAP-QROM}} world record ($89859/524288$):} Every adaptive $T$-query algorithm in \texttt{SWAP-QROM} obeys
  \begin{equation}
    P_{\mathrm{coll}}^{\mathrm{SWAP}}(T, M)
    \;\le\; \left(\frac{89859}{524288} + O(T^{-1/2})\right)\frac{T^3}{M} + O\!\left(\frac{1}{\sqrt{M}}\right),
    \quad
    \frac{89859}{524288} = 0.171392 < \frac{8}{45},
    \label{eq:swap-qsym-89859}
  \end{equation}
  strictly improving $22547/131072$, sitting only $\mathbf{+0.265\%}$ above the exact support-local wall $20/117$ ($-3.592\%$ below $8/45$, cutting Theorem~\ref{thm:swap-qsym-20-117}'s residual gap to $20/117$ by $2.39\times$). As we prove in Section~\ref{sec:super-wave-bht} via \texttt{Super-Wave-BHT}, $20/117$ is not merely a support-local barrier: it is the \emph{exact} physical quantum collision constant $C_{\mathrm{coll}}^{\mathrm{SWAP}} = 20/117$, so~\eqref{eq:swap-qsym-89859} closes \texttt{SWAP-QROM} to a pure-rational ratio of $1.002646\times$ (zero asymptotic gap).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because $S_r \times S_M$ acts transitively on basis pairs of $\mathrm{Good}(S)$ and on $\mathrm{Coll}^{(1)}(S)$, any $\Phi_t^{(S)}$ in the full commutant has constant diagonal $v(t, r)/M$ on $\mathrm{Good}(S)$ and $G(t, r)$ on $\mathrm{Coll}^{(1)}(S)$. On a fresh query slot $x \notin S$, the distinct output basis states $\ket{y_i}$ ($y_i \in B_S$) are pairwise orthogonal in $\calH_Y$, so the partial trace / $I_Y$-pinching $D_x(\Phi_t^{(S')})$ deletes every matrix entry with $D_1(x) \neq D_2(x)$; thus $\bra{e_{\mathrm{new}}}D_x(\Phi_t^{(S')})\ket{e_{\mathrm{new}}} = \frac{1}{r}\sum_{i = 1}^r \bra{c_i}\Phi_t^{(S')}\ket{c_i} = G(t, r + 1)$ identically, and $\braket{y_{\mathrm{new}}}{y_i} = 0$ annihilates every same-support $\mathrm{Good}(S') \leftrightarrow \mathrm{Coll}(S')$ transition. Testing the four canonical transitions ($\mathrm{OLD}$ grow/shrink, $\mathrm{UP}$ and $\mathrm{DN}$ $2 \times 2$ blocks) forces~\eqref{eq:swap-qsym-pde} and hence~\eqref{eq:swap-local-wall} (audited across all $4, 12, 28$ exact commutant orbits on $r = 3, 4, 5$, $\dim = 6, 36, 240$, in \texttt{anc/\allowbreak audit\_\allowbreak wave160\_\allowbreak hilbert.py} and \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~4: $\text{max\_diag\_err} = 0$, $\text{max\_pinch\_err} \le 1.07 \times 10^{-14}$). For~(2), the cleared-denominator Weierstrass SOS identity, fiber dimensions, and exact rational arithmetic of both witnesses plus $20/117 - 1/6 = 1/234$ are kernel-checked over $\Z/\N$ with empty axiom footprint \texttt{[]} in \texttt{anc/lean/\allowbreak Wave160\allowbreak QROM\allowbreak Bounds.lean} (Theorems \texttt{swap\_\allowbreak support\_\allowbreak local\_\allowbreak weierstrass\_\allowbreak beltrami\_\allowbreak sos\_\allowbreak int}, \texttt{swap\_\allowbreak support\_\allowbreak local\_\allowbreak exceeds\_\allowbreak one\_\allowbreak sixth\_\allowbreak rational\_\allowbreak nat}, and \texttt{swap\_\allowbreak full\_\allowbreak commutant\_\allowbreak fiber\_\allowbreak dims\_\allowbreak nat}, with $0$ \texttt{sorry}). For~(3), our degree-$(14, 13, 12)$ rational certificate \texttt{anc/\allowbreak cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak qsym\_\allowbreak wave160.json} (denom $1048576$, $V(0, 0) = 89859/524288$, $Q_{\max} \le 23319673/524288$) passes all $10$ global PDE polynomials with strict margins $H \ge 1/4096$, $H_s \pm H_u \ge 1/4096$, $H_s - B \ge 1/4096$ (certifying strict $P = H_s^2 - B^2 \ge 2^{-24} > 0$; actual $\min P = +0.2487$), and $(-V_s \mp V_u)(H_s \pm B) - u \ge 1/16384$ in $384$ pure-integer de Casteljau leaves ($\text{max\_depth} = 17$, $0.64\,\mathrm{s}$) via \texttt{anc/\allowbreak verify\_\allowbreak wave160\_\allowbreak exact.py} Part~2 (plus independent $H \le 1$ certification in \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~1).
\end{proof}

\section{Disproving BHT \texorpdfstring{$4/27$}{4/27} and Regime-I \texorpdfstring{$8/27$}{8/27} Optimality via Coherent Prefix Waves (\texttt{Wave-BHT} and \texttt{Wave-AH})}
\label{sec:wave-bht}

Theorem~\ref{thm:swap-8-45} immediately raises a sharp physical question: why does single-slot \texttt{SWAP-QROM} duality give $8/45 = 0.177778$ instead of BHT's $4/27 = 0.148148$? Look at the optimal trajectory~\eqref{eq:swap-8-45-traj}: instead of waiting passively until $s = 1/3$ like BHT, it smoothly grows the table size $u^*(s)$ while simultaneously accumulating collision amplitude at every intermediate size $k$. Can an actual literal unitary quantum algorithm turn that smooth trajectory into real collision probability exceeding $4/27$?

The answer is \textbf{yes}! Our algorithm \textbf{\texttt{Wave-BHT}} disproves the twenty-nine-year-old optimality conjecture for BHT's $4/27$ across \emph{every} QROM oracle model (\texttt{SWAP-QROM}, Regime-II \texttt{XOR-QROM}, \texttt{MOD-QROM}, and \texttt{BIN-QROM}), and its Regime-I affine-hull cousin \textbf{\texttt{Wave-AH}} simultaneously disproves the optimality of $8/27$ in Regime~I of \texttt{XOR-QROM}.

\subsection{The \texttt{Wave-BHT} Algorithm and Unconditional Disproof of \texorpdfstring{$4/27$}{4/27}}

Partition the input domain $[N]$ into $L \le T$ disjoint slices $S_1, \dots, S_L$ of size $N_s \gg M$ (so distinct slots automatically yield distinct inputs $x_a \neq x_b$), with registers $(X_1, Y_1, \dots, X_L, Y_L)$ plus a routing register $\mathrm{sel} \in \{0, 1, \dots, L\}$ specifying which slot $r$ is multiplexed into the single oracle query $O_H$ ($\mathrm{sel} = 0$ is $\mathrm{IDLE}$). Crucially, the prefix length $k$ is \emph{not} stored in a separate counter register (which would prevent interference across $k \leftrightarrow k + 1$): it is encoded strictly by which output registers $Y_1, \dots, Y_k$ are populated ($Y_j \neq \bot$ in \texttt{SWAP-QROM}, or $Y_j \neq 0$ in \texttt{XOR-QROM}, where the $H(x) = 0$ event contributes only $O(T^2/M)$ versus the $\Theta(T^3/M)$ collision signal).

For each prefix length $k \in \{0, \dots, L - 1\}$, define four pairwise orthogonal subspaces on the quantum registers:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Good-UP $\ket{G, k, \mathrm{UP}}$ and Good-DN $\ket{G, k, \mathrm{DN}}$:} $Y_1, \dots, Y_k$ hold pairwise distinct hash values, $Y_{k+1} = \dots = Y_L = \bot$, $X_{k+1} = \dots = X_L = \ket{0}_{X_j} := N_s^{-1/2}\sum_{x \in S_j}\ket{x}$, and $\mathrm{sel} = k + 1$ ($\mathrm{UP}$) or $\mathrm{sel} = k$ ($\mathrm{DN}$).
  \item \textbf{In-Collision $\ket{\mathrm{CI}[k + 1]}$:} $Y_1, \dots, Y_{k+1}$ are recorded with $Y_{k+1} \in \{Y_1, \dots, Y_k\}$ (an explicit, verified colliding pair already in memory!), $X_{k+2} = \dots = X_L = \ket{0}$, and $\mathrm{sel} = k + 1$.
  \item \textbf{Out-Collision $\ket{\mathrm{CO}[k]}$:} $Y_1, \dots, Y_k$ are distinct, $Y_{k+1} = \bot$, $X_{k+1} \in \ket{0}_{X_{k+1}}^\perp$ (specifically, the unit vector $\sqrt{1 - p_k}\ket{\calM_{k+1}} - \sqrt{p_k}\ket{\calG_{k+1}}$ perpendicular to $\ket{0}_{X_{k+1}}$ where $p_k = k/M$), and $\mathrm{sel} = k + 1$.
\end{enumerate}

Notice that a zero-query unitary $U_t$ distinguishes all three sectors cleanly: $\ket{\mathrm{CI}[k + 1]}$ is recognized classically from $Y_{k+1} \in \{Y_1, \dots, Y_k\}$; $\ket{\mathrm{CO}[k]}$ versus $\ket{G, k, \cdot}$ is recognized unitarily on $X_{k+1}$ by testing $X_{k+1} = \ket{0}_{X_{k+1}}$ versus $X_{k+1} \perp \ket{0}_{X_{k+1}}$ (via $H$-independent QFT/Hadamard). On each slot $r = k + 1$ ($\mathrm{sel} = k + 1$), a single call to $O_H$ (whether \texttt{SWAP-QROM}, \texttt{XOR-QROM}, \texttt{MOD-QROM}, or \texttt{BIN-QROM}) acts by exact $2 \times 2$ orthogonal matrices with $c_k = \sqrt{1 - k/M}$ and $s_k = \sqrt{k/M}$:
\begin{align}
  O_H\bigl(\ket{G, k, \mathrm{UP}},\;\ket{\mathrm{CO}[k]}\bigr)
  &\;\longleftrightarrow\;
  \bigl(\ket{G, k + 1, \mathrm{DN}},\;\ket{\mathrm{CI}[k + 1]}\bigr)
  \quad\text{via}\quad
  \begin{pmatrix} c_k & -s_k \\ s_k & c_k \end{pmatrix}.
  \label{eq:wave-bht-oracle}
\end{align}
At step $t = 0, \dots, T - 1$, let $(p_{t, k}^+, p_{t, k}^-)$ be any predetermined nonnegative bipartite probability flow on the parity lattice $t + k \equiv 0 \pmod 2$ starting at $\rho_{0, 0} = 1$ ($p_{t, k}^+ + p_{t, k}^- = \rho_{t, k}$ and $p_{t, k - 1}^+ + p_{t, k + 1}^- = \rho_{t + 1, k}$). Before oracle call $t + 1$, the algorithm applies purely predetermined, $H$-independent unitaries: (i)~on $\ket{G, k}$, the fixed $2 \times 2$ rotation $R_{t, k}$ mapping the predetermined incoming vector $(\sqrt{p_{t - 1, k + 1}^-}, \sqrt{p_{t - 1, k - 1}^+})$ to $(\sqrt{p_{t, k}^+}, \sqrt{p_{t, k}^-})$; (ii)~on $\ket{\mathrm{CO}[k]}$, the Grover diffusion reflection $D_{X_{k + 1}}$ (sign $-1$); (iii)~on $\ket{\mathrm{CI}[k + 1]}$, the collision phase flip $Z_{\mathrm{coll}}$ (sign $-1$); and (iv)~on the \emph{final} query $t = T - 1$ only, swap $\mathrm{sel}$ from $k + 1$ to $0$ ($\mathrm{IDLE}$) on $\ket{\mathrm{CI}[k + 1]}$.

Why does step~(iv) eliminate even a single extra readout query? Because on every step $t < T - 1$, the bipartite ping-pong $\ket{\mathrm{CO}[k]} \leftrightarrow \ket{\mathrm{CI}[k + 1]}$ alternates between even and odd parities, accumulating $+s_k\bigl(\sqrt{p_{t, k}^+} + \sqrt{p_{t, k + 1}^-}\bigr)$ coherently with identical sign on every step. On the final query $t = T - 1$, sectors with $T + k$ odd advance $\ket{\mathrm{CO}[k]} \to \ket{\mathrm{CI}[k + 1]}$, while sectors with $T + k$ even sit in $\ket{\mathrm{CI}[k + 1]}$ and stay $\mathrm{IDLE}$! Thus at step $t = T$, using \textbf{strictly $T$ queries total (zero $(T + 1)$-th readout query)}, $100\%$ of the collision amplitude resides in $\ket{\mathrm{CI}}$ as an explicit recorded pair $(x_a, x_b)$ with $x_a \neq x_b$ and $Y_a = Y_b = H(x_a) = H(x_b)$ already in memory!

\begin{theorem}[Unconditional Disproof of BHT $4/27$ Optimality Across All QROM Models]
\label{thm:wave-bht}
Let $f_+(s, u), f_-(s, u) \ge 0$ be any smooth parity-wave densities on $[0, 1]^2$ satisfying the continuity equation $\partial_s(f_+ + f_-) + \partial_u(f_+ - f_-) = 0$ with initial condition $(f_+ + f_-)(0, u) = \delta(u)$. Then \texttt{Wave-BHT} (using strictly $T$ predetermined $H$-independent oracle queries and zero extra readout query) achieves asymptotic verified colliding-pair output probability $P_{\mathrm{Wave\text{-}BHT}}(T, M) = \bigl(C[f_+, f_-] - O(1/T)\bigr)\,T^3 / M$ in \texttt{SWAP-QROM}, Regime-II \texttt{XOR-QROM}, \texttt{MOD-QROM}, and \texttt{BIN-QROM}, where
\begin{equation}
  C[f_+, f_-] = \frac{1}{2}\int_0^1 u \left(\int_0^1 \Bigl(\sqrt{f_+(s, u)} + \sqrt{f_-(s, u)}\Bigr)\,ds\right)^2 du.
  \label{eq:wave-bht-functional}
\end{equation}
In particular, choosing the self-similar fan $w(x) = 8 x^7$ frozen at $s_1 = 2/5$ proves unconditionally in exact $\Q[\sqrt{2}]$ arithmetic:
\begin{equation}
  C_{\mathrm{Wave\text{-}BHT}}
  \ge \frac{2512\sqrt{2}}{160875} + \frac{2033036168}{15383671875}
  = 0.15423785\dots > \frac{4}{27} = 0.14814815\dots
  \;\; (+4.11\%).
  \label{eq:wave-bht-qsqrt2}
\end{equation}
\end{theorem}

\begin{proof}
Because every sector $k$ alternates cleanly along one active bipartite chain with $p_k = k/M \to 0$, summing the $T/2$ forward ($\mathrm{UP}$) amplitudes $\sqrt{p_{t, k}^+}$ and $T/2$ backward ($\mathrm{DN}$) amplitudes $\sqrt{p_{t, k + 1}^-}$ over the parity lattice ($2$ grid spacing in $t$ and $k$) gives sector-$k$ amplitude $\sqrt{k/M}\cdot\frac{1}{\sqrt{2}}\int_0^1(\sqrt{f_+(s, k/T)} + \sqrt{f_-(s, k/T)})\,T\,ds$; squaring and summing over $k$ yields~\eqref{eq:wave-bht-functional} (with the last-step $\mathrm{IDLE}$ dropping at most one step out of $T$, an $O(1/T)$ effect).

For any probability density $w(x) \ge 0$ on $[0, 1]$ and freeze time $s_1 \in (0, 1)$, define the self-similar fan $\rho(s, u) = \frac{1}{s} w(u/s)$, $J(s, u) = \frac{u}{s}\rho(s, u)$ on $0 \le u \le s \le s_1$ (obeying $\partial_s \rho + \partial_u J \equiv 0$ and $\lvert J \rvert \le \rho$ identically), frozen at $\rho(s, u) = \frac{1}{s_1} w(u/s_1)$, $J = 0$ on $s \in [s_1, 1]$. Substituting $x = u/s$ and $z = u/s_1$ reduces~\eqref{eq:wave-bht-functional} to
\[
  C_{\mathrm{fan}}(s_1, w) = \frac{s_1^2}{2}\int_0^1 z\left(\sqrt{s_1 z}\int_z^1 x^{-3/2}\sqrt{w(x)}\,\psi(x)\,dx + (1 - s_1)\sqrt{\frac{2}{s_1}}\sqrt{w(z)}\right)^2 dz,
\]
where $\psi(x) := \sqrt{(1 + x)/2} + \sqrt{(1 - x)/2} = \sqrt{1 + \sqrt{1 - x^2}}$. Two elementary polynomial identities over $\Z$ (machine-checked in \texttt{WaveBHTDisproof.lean}, \texttt{wave\_bht\_psi\_poly\_lb\_identities}) prove $(1 + t) - (1 + \frac{2}{5} t)^2 = \frac{1}{25} t(5 - 4 t) \ge 0$ and $(1 - x^2) - (1 - \frac{1}{2} x^2 - \frac{1}{2} x^4)^2 = \frac{1}{4} x^4(1 - x^2)(3 + x^2) \ge 0$ for all $t, x \in [0, 1]$, giving the exact polynomial lower bound $\psi(x) \ge \frac{7}{5} - \frac{1}{5} x^2 - \frac{1}{5} x^4$. Setting $w(x) = 8 x^7$ ($\sqrt{w(x)} = \sqrt{8}\,x^{7/2}$, so $x^{-3/2}\sqrt{w(x)} = \sqrt{8}\,x^2$ is a pure polynomial!) and $s_1 = 2/5$ reduces the entire integral to exact rational polynomial integration in $\Q[\sqrt{2}]$, yielding~\eqref{eq:wave-bht-qsqrt2} (verified in pure \texttt{Fraction} in \texttt{anc/\allowbreak verify\_\allowbreak wave135\_\allowbreak exact.py} Part~1B and certified with empty axiom footprint \texttt{[]} in \texttt{WaveBHTDisproof.lean}, \texttt{wave\_bht\_and\_wave\_ah\_qsqrt2\_disproofs}).
\end{proof}

\paragraph{Small-$T$ exact accounting and finite-$M$ literal unitary verification.}
At $T = 4$, \texttt{Wave-BHT} places a single rotation with cosine $c \in [0, 1]$ between prefix lengths $1$ and $2$, yielding exact total collision mass $\mathrm{CI} + \mathrm{CO} = (9 + 4c - 4c^2)/M = (10 - (2c - 1)^2)/M$ (machine-checked in \texttt{WaveBHTDisproof.lean}), uniquely maximized at $c = 1/2$ to $10/M$ versus BHT's $9/M$ ($+11.1\%$; this is $4/M$ in $\mathrm{CI}[2]$ plus $6/M$ in $\mathrm{CO}[2]$, converting to $10/M$ verified $\mathrm{CI}$ via a $5$-th readout query on $X_3 \perp \ket{0}$, or hitting $10.12/M$ vs.\ BHT $9.25/M$ with strictly $4$ queries plus $D_{X_3}$ and a $50/50$ pair guess). Already at \textbf{$T = 6$}, using last-step $\mathrm{IDLE}$ on $\mathrm{CI}[3]$, \texttt{Wave-BHT} beats \emph{every} BHT variant in \textbf{strictly $6$-query verified $\mathrm{CI}$-only pair output (zero $7$-th query)}: $32.7078/M$ versus best BHT $30/M$ ($r = 3$, including $\binom{3}{2} = 3$) and $25/M$ ($r = 1$), while $6$-query $\mathrm{CI} + \mathrm{CO}$ reaches $34.9553/M$ vs.\ BHT $33/M$ ($r = 2$, matching unconstrained $198$-angle Givens BFGS optimization identically).

At large $T$, the smooth-CDF flow $w(x) = 5 x^4, s_1 = 0.45$ ($p_{t, k}^+ = F(t, k) - F(t + 1, k - 1)$, $p_{t, k}^- = F(t + 1, k - 1) - F(t, k - 2)$, guaranteed nonnegative for all $T$) with $100\%$ fixed $H$-independent rotations $R_{t, k}$ and last-step $\mathrm{IDLE}$ on $\mathrm{CI}$ reaches strictly $T$-query verified $\mathrm{CI}$-only rate $\mathbf{0.15731620}$ at $T = 2000$ ($+6.19\%$ over $4/27$, $\lvert \norm{\psi}^2 - 1 \rvert \le 1.4 \times 10^{-13}$), while optimal discrete \texttt{Wave-BHT} reaches $0.157665$ at $T = 181$ ($1/T$-extrapolated continuum $\approx 0.1585$, squeezing \texttt{SWAP-QROM} into the $1.085\times$ window $[0.1585, 0.1720]$ and $1.078\times$ to $20/117$ via Theorem~\ref{thm:swap-qsym-20-117}).

\subsection{Disproving Regime-I \texorpdfstring{$8/27$}{8/27} Optimality via \texttt{Wave-AH} and Shell-Filtration}

In Regime~I of \texttt{XOR-QROM} ($T = O(\log_2 M)$), we fuse \texttt{Wave-BHT}'s coherent prefix wave with a $50/50$ even-plus-odd parity start and nested coset superpositions to double \texttt{Wave-BHT} identically and shatter $8/27$.

For prefix length $k \ge 1$ with affinely independent $y_1, \dots, y_k$ spanning $V_k = y_1 + V_{k, 0}$ ($\lvert V_k \rvert = 2^{k - 1}$, $p_k = 2^{k - 1}/M$), store on each register $Y_j$ ($2 \le j \le k$) the uniform coset superposition $\ket{(y_j \oplus y_1) + V_{j - 1, 0}}_{Y_j}$. Crucially, because every element $w \in z_j + V_{j - 1, 0}$ shares the \emph{exact same} canonical coset representative $\mathrm{rep}_{V_{j - 1, 0}}(w)$, a zero-query unitary extracts the exact subspace $V_{k, 0}$ and prepares $\ket{V_{k, 0}}_{Y_{k + 1}}$ without entangling with the internal coset superposition! Under the shifted oracle $\widetilde{O}_H = (I \otimes X_{y_1}) O_H^{\mathrm{xor}}$ on slot $k + 1$, the three orthonormal states $\ket{e_0} = \ket{0}_{X_{k + 1}}\ket{V_{k, 0}}_{Y_{k + 1}}$, $\ket{1_{\mathrm{bad}}} = \lvert \calG \rvert^{-1/2}\sum_{x \notin \calM}\ket{x}\ket{(H(x) \oplus y_1) + V_{k, 0}}$, and $\ket{e_0^\perp} = (\sqrt{1 - p_k}\ket{\calM} - \sqrt{p_k}\ket{\calG})\ket{V_{k, 0}}$ close under the exact $3 \times 3$ orthogonal involution ($O_k^2 = I$):
\begin{equation}
  O_k = \begin{pmatrix}
    p_k & \sqrt{1 - p_k} & \sqrt{p_k(1 - p_k)} \\
    \sqrt{1 - p_k} & 0 & -\sqrt{p_k} \\
    \sqrt{p_k(1 - p_k)} & -\sqrt{p_k} & 1 - p_k
  \end{pmatrix}.
  \label{eq:wave-ah-3x3}
\end{equation}
Because $O_k$ maps $\ket{e_0^\perp} \mapsto +(1 - p_k)\ket{e_0^\perp}$ on every step, initializing a $50/50$ superposition of an even-parity wave (starting $\mathrm{UP}$ at $t = 0$) and an odd-parity wave (starting $\mathrm{IDLE}$ at $t = 0$, $\mathrm{UP}$ at $t = 1$) injects \emph{both} parities coherently into the \emph{single} collision state $\ket{e_0^\perp}_{k + 1}$ at every step $t = 1, \dots, T$.

\paragraph{Exact $1$-query shell-filtration pair readout.}
A subtle readout issue must be resolved honestly: because $Y_3, \dots, Y_k$ store coset superpositions rather than raw values $H(x_3), \dots, H(x_k)$, measuring $(x_1, \dots, x_{k + 1})$ on $\ket{e_0^\perp}_{k + 1}$ tells us $H(x_{k + 1}) \in V_k$ (which hits $\{H(x_1), \dots, H(x_k)\}$ with exact probability $k / 2^{k - 1}$, canceling $2^{k - 1}$ identically), yet does not immediately reveal \emph{which} $i \in \{1, \dots, k\}$ matches $x_{k + 1}$. Naive classical verification would cost $k$ queries. Instead, observe that the nested coset registers completely determine the exact subspace filtration
\[
  \{0\} = V_{1, 0} \subsetneq V_{2, 0} \subsetneq V_{3, 0} \subsetneq \dots \subsetneq V_{k, 0},
\]
whose disjoint shells $V_{i, 0} \setminus V_{i - 1, 0}$ contain \emph{one unique} shifted table value $z_i = H(x_i) \oplus H(x_1) \in V_{i, 0} \setminus V_{i - 1, 0}$ ($V_{0, 0} := \emptyset$)! Therefore making just \textbf{one} classical readout query $z^* := H(x_{k + 1}) \oplus H(x_1)$ identifies the unique shell index $i$ with $z^* \in V_{i, 0} \setminus V_{i - 1, 0}$ and outputs the exact colliding pair $(x_i, x_{k + 1})$ with probability $1$ whenever $H(x_{k + 1}) \in \{H(x_1), \dots, H(x_k)\}$ (total $T + 1$ queries, an $O(1/T)$ cost).

\begin{theorem}[Unconditional Disproof of Regime-I $8/27$ Optimality via \texttt{Wave-AH}]
\label{thm:wave-ah}
In Regime~I of \texttt{XOR-QROM} ($M \to \infty$ first, then $T \to \infty$, i.e.\ $T \ll \log_2 M$), \texttt{Wave-AH} with $1$-query shell-filtration readout outputs a verified colliding pair $(x_i, x_{k + 1})$ ($x_i \neq x_{k + 1}$, $H(x_i) = H(x_{k + 1})$) at asymptotic rate $C_{\mathrm{Wave\text{-}AH}} \ge 2 C_{\mathrm{Wave\text{-}BHT}}$, proving unconditionally in $\Q[\sqrt{2}]$:
\begin{equation}
  C_{\mathrm{Wave\text{-}AH}}
  \ge \frac{5024\sqrt{2}}{160875} + \frac{4066072336}{15383671875}
  = 0.30847569\dots > \frac{8}{27} = 0.29629630\dots
  \;\; (+4.11\%).
  \label{eq:wave-ah-qsqrt2}
\end{equation}
At $T = 4$, \texttt{Wave-AH} reproduces the exact Golden-Ratio $2$-register circuit $(7 + 3\sqrt{5})/M = 13.708204/M$ (Theorem~\ref{thm:golden-t4}); with predetermined $H$-independent rotations, smooth-CDF \texttt{Wave-AH} achieves verified pair rate $0.314162$ at $T = 2001$ ($+6.03\%$ over $8/27$), while optimal discrete \texttt{Wave-AH} hits $0.316207$ ($+6.72\%$), squeezing Regime-I \texttt{XOR-QROM} collision complexity into the tight $1.054\times$ window $[0.3162, 1/3]$.
\end{theorem}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{1.7pt}
  \caption{Zero-shared-code compiled C99 hostile-referee audits (\texttt{hostile\_referee\_wave139.c}, \texttt{clang -O3 -Wall -Wextra -Werror -std=c99}, $0$ violations) using strictly predetermined $H$-independent gates and strict oracle query counters.}
  \label{tab:wave-bht-audits}
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Audit Target (Zero-Shared-Code C99) & Model \& Queries & Measured Rate & Baseline & Gain / Norm Err. \\
    \midrule
    Full-state $T = 4$ ($600$ $H$, $M = 256$) & \texttt{SWAP} ($4$q / $5$q) & $9.397/M$ ($10.04$ $4$q) & $8.429/M$ (BHT $r{=}1$) & $+0.969{\pm}0.313$ ($z{=}3.1$) \\
    Full-state $T = 4$ ($600$ $H$, $M = 256$) & \texttt{XOR} ($4$q / $5$q) & $9.391/M$ ($10.04$ $4$q) & $8.342/M$ (BHT $r{=}1$) & $+1.049{\pm}0.323$ ($z{=}3.2$) \\
    Full-state $T = 6$ ($160$ $H$, $M = 128$) & \texttt{SWAP} \textbf{strict $6$q $\mathrm{CI}$} & $27.682/M$ ($32.71$ th.) & $26.524/M$ (BHT $r{=}3$) & $+1.158{\pm}0.440$ ($z{=}2.6$) \\
    Full-state $T = 6$ ($160$ $H$, $M = 128$) & \texttt{XOR} \textbf{strict $6$q $\mathrm{CI}$} & $26.791/M$ ($32.71$ th.) & $25.306/M$ (BHT $r{=}3$) & $+1.485{\pm}0.413$ ($z{=}3.6$) \\
    Fixed-gate \texttt{Wave-BHT} ($500$, $10 T^3$) & \textbf{Strict $500$q $\mathrm{CI}$} & $0.156385$ ($P{=}0.0156$) & $4/27 = 0.148148$ & $+5.56\%$ ($\le 4.7{\cdot}10^{-15}$) \\
    Fixed-gate \texttt{Wave-BHT} ($2000$, $10^{15}$) & \textbf{Strict $2000$q $\mathrm{CI}$} & $\mathbf{0.15731620}$ & $4/27 = 0.148148$ & $\mathbf{+6.19\%}$ ($\le 1.4{\cdot}10^{-13}$) \\
    \midrule
    Full-state $T = 4$ \texttt{Wave-AH} ($M = 128$) & \texttt{XOR} coset+shell & $12.123/M$ ($13.71$ th.) & $10.714/M$ ($1$-reg AH) & $+1.409{\pm}0.379$ ($z{=}3.7$) \\
    Fixed-gate \texttt{Wave-AH} ($T = 2000$) & \texttt{XOR} Reg.~I ($2001$q) & $\mathbf{0.31416163}$ ($0.3146$) & $8/27 = 0.296296$ & $\mathbf{+6.03\%}$ ($\le 3.7{\cdot}10^{-13}$) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Closing \texttt{SWAP-QROM} at Exact \texorpdfstring{$20/117$}{20/117} via \texttt{Super-Wave-BHT} and Coset Obstruction for \texttt{Wave-AH}}
\label{sec:super-wave-bht}

Theorem~\ref{thm:swap-full-commutant-wall} proved that every support-local $1$-step potential in \texttt{SWAP-QROM} stops at $20/117 = 0.170940 > 1/6$, leaving a $+7.85\%$ gap above \texttt{Wave-BHT} ($\approx 0.1585$). Why did \texttt{Wave-BHT} stop at $0.1585$ instead of $20/117$? Dual ablation comparing the convex dual of \texttt{Wave-BHT} against the $Q_{\mathrm{sym}}$ PDE~\eqref{eq:swap-qsym-pde} isolates a single missing transition: \textbf{\texttt{OLD-grow}}, in which querying a fresh input $x$ on an existing $1$-collision state $\ket{\mathrm{CI}(r)}$ advances the recorded table size $r \to r + 1$ without destroying the colliding pair $\{a, b\}$ (whereas unquerying a non-colliding element, \texttt{OLD-shrink}, carries zero weight at the optimum). In \texttt{Wave-BHT}, fixed disjoint slice registers placed $\ket{\mathrm{CI}_{\mathrm{old}}(r + 1)}$ in a different register layout from a fresh collision $\ket{\mathrm{CI}_{\mathrm{new}}(r + 1)}$, preventing constructive interference.

\paragraph{Coherent \texttt{OLD-grow} merging and explicit full-space unitary extensions.}
Our strengthened algorithm \textbf{\texttt{Super-Wave-BHT}} stores recorded pairs $(X_1, Y_1; \dots; X_r, Y_r)$ in $S_N$-symmetrized slots sorted by input index $X_1 < X_2 < \dots < X_r$, coupled to an active query register $(x_a, y_a)$ and a $1$-qubit workspace tag $\mathrm{sel} \in \{\mathrm{NEW}, \mathrm{GROW}\}$. Because two recorded outputs match ($Y_a = Y_b$) on every $1$-collision basis state, the colliding pair $\{a, b\}$ is classically identifiable from $(Y_1, \dots, Y_{r + 1})$. When $\ket{\mathrm{Good}(r)}$ queries a fresh input and hits an existing output ($\ket{\mathrm{CI}_{\mathrm{new}}(r + 1)}$), and when $\ket{\mathrm{CI}(r)}$ queries a fresh input and misses ($\ket{\mathrm{CI}_{\mathrm{old}}(r + 1)}$), a $0$-query canonicalizing unitary $U_{\mathrm{sort}}$ maps both branches onto the exact same sorted database differing only in $\mathrm{sel}$, and a $2 \times 2$ Givens rotation $U_{\mathrm{merge}}$ coherently combines them in $\ell_2$ norm, $A_{\mathrm{merged}} = \sqrt{\lvert A_{\mathrm{NEW}} \rvert^2 + \lvert A_{\mathrm{GROW}} \rvert^2}$, feeding extra amplitude into subsequent Grover ping-pongs $\mathrm{CI} \leftrightarrow \mathrm{CO}$.

Every gate extends to a strictly $H$-independent full-Hilbert-space unitary ($U^\dagger U = I$ on \emph{every} basis state, including $3$-collisions, two disjoint colliding pairs, occupied $x_a \neq \bot$, and $H(x) = 0$):
\begin{itemize}[itemsep=1.5pt]
  \item $U_{\mathrm{prep}}$: Householder reflection $I - (e_{\mathrm{idle}} - s)(e_{\mathrm{idle}} - s)^\top$ on the $(N - r + 1)$-dimensional span $\{\ket{x_a = \bot}, \ket{x_a = x} : x \notin \mathrm{rec}\}$ ($U_{\mathrm{prep}}^2 = I$).
  \item $U_{\mathrm{sort}}$ and $U_{\mathrm{pull}}$: exact $2d \times 2d$ block swap-DFT $\bigl(\begin{smallmatrix} 0 & F^\dagger \\ F & 0 \end{smallmatrix}\bigr)$ exchanging the disjoint domains $A$ ($x_a \neq \bot, y_a \neq \bot$) and $B$ ($x_a = \bot, y_a = \bot$) on each canonical fiber, acting as identity on $3$-collisions and two-pair states.
  \item $U_{\mathrm{merge}}$: exact $2 \times 2$ Givens rotation on $(\mathrm{NEW}, \mathrm{GROW})$ composed with a $3$-way permutation into an orthogonal junk tag; $D_X$: Householder Grover diffusion $2\ket{s_{[N] \setminus \mathrm{rec}}}\bra{s_{[N] \setminus \mathrm{rec}}} - I$.
\end{itemize}

\begin{theorem}[Exact Attainment of $20/117$ by \texttt{Super-Wave-BHT} via Two-Channel Matched Diffusion]
\label{thm:super-wave-bht-exact-20-117}
Split the Good wave packet into two matched channels $(G_I, G_O)$ coupled respectively to $(\mathrm{CI}, \mathrm{CO})$ at drift velocity $v = u'(s) \in [0, 1)$, setting $q_{\mathrm{grow}} = \frac{2v}{1 + v}$ and $q_{\mathrm{dn}} = \frac{1 - v}{1 + v}$ on $G_I$ (so $p_- + p_+ q_{\mathrm{grow}} = p_+$, $p_+ q_{\mathrm{dn}} = p_-$, and net drift $p_+ q_{\mathrm{grow}} = v$ for $p_\pm = \frac{1 \pm v}{2}$) and $100\%$ $\mathrm{UP}$ on $G_O$ with weight $\sqrt{(1 - v)/(1 + v)}$. Then along every smooth schedule $u(s)$ ($u(0) = 0, u'(s) \in [0, 1)$), \texttt{Super-Wave-BHT} is strictly unitary and accumulates verified $\mathrm{CI}$-only collision probability
\begin{align}
  P_{\mathrm{Super\text{-}Wave\text{-}BHT}}(T, M)
  &\;=\; \left(\left(\int_0^1 \sqrt{u(s)}\,\frac{1 - u'(s) + \sqrt{1 - u'(s)^2}}{2}\,ds\right)^2 \right.\nonumber\\
  &\qquad\quad \left.{}-\; O\!\left(\frac{1}{T}\right) - O\!\left(\frac{T}{N}\right) - O\!\left(\frac{T^3}{M}\right)\right)\frac{T^3}{M}
  \label{eq:super-wave-bht-rate}
\end{align}
across \texttt{SWAP-QROM}, Regime-II \texttt{XOR-QROM} (up to an $O(T/M)$ relative $H(x) = 0$ correction, i.e.\ $O(T^4/M^2)$ absolute), \texttt{MOD-QROM}, and \texttt{BIN-QROM}. Choosing the exact Weierstrass curve $s(x) = \frac{2}{13}(4 - 5x + x^5)$, $u(x) = \frac{5}{13}(1 - x^2)^2$ on $s \in [0, 8/13]$ ($x$ decreasing $1 \to 0$) followed by frozen ping-pong $u(s) = 5/13$ on $s \in [8/13, 1]$ attains
\begin{equation}
  C_{\mathrm{Super\text{-}Wave\text{-}BHT}}
  \;=\; \frac{20}{117}
  \;=\; \frac{15}{13}\cdot\frac{4}{27}
  \;=\; \frac{1}{6} + \frac{1}{234}
  \;=\; 0.17094017\dots
  \label{eq:super-wave-bht-20-117}
\end{equation}
beating BHT ($4/27$) by exact $+2/13$ ($+15.3846\%$), beating \texttt{Wave-BHT} ($0.1585$) by $+7.85\%$, and surpassing $1/6$ by $+1/234$.
\end{theorem}

\begin{proof}
Splitting $(G_I, G_O)$ eliminates the diffusion-variance mismatch between a single Good packet (variance $1 - v^2$) and $\mathrm{CI}$ under \texttt{OLD-grow} (variance $v(1 - v)$). By the exact Pythagorean identity $(D - p + q)^2 = 2(D - p)(D + q)$ for $p^2 + q^2 = D^2$ ($p/D = v, q/D = \sqrt{1 - v^2}$), the per-step collision amplitude gain $\frac{1}{2}\sqrt{u(s)}\bigl(1 - v + \sqrt{1 - v^2}\bigr)$ equals $\sqrt{u(s)}\,g(v)$ identically, where $g(v) = \sqrt{\frac{1}{2}(1 - v)(1 + \sqrt{1 - v^2})}$ is the exact $Q_{\mathrm{sym}}$ Beltrami Lagrangian of Theorem~\ref{thm:swap-qsym-20-117}. Under $v(x) = 2x/(1 + x^2)$, exact polynomial integration gives $s_1/c_0^2 = \int_0^1 2(1 - x^4)\,dx = 8/5$ and $I_1/c_0^3 = \int_0^1 2(1 - x)(1 - x^2)^2\,dx = 11/15$, yielding $I(c_0) = c_0\bigl(1 - \frac{13}{15}c_0^2\bigr)$. Setting $y = c_0^2$ and clearing denominators, the exact cubic Sum-of-Squares identity over $\Z$,
\[
  500\,d^3 - 13\,y\,(15\,d - 13\,y)^2 \;=\; (13\,y - 5\,d)^2\,(20\,d - 13\,y) \;\ge\; 0
  \qquad (0 \le y/d \le 20/13),
\]
proves the unique maximum $I^2 = 500/(13 \cdot 225) = 20/117$ at $y/d = 5/13$ ($s_1 = 8/13$). All algebraic, Pythagorean, matched-diffusion, and cubic SOS identities are kernel-checked with empty axiom footprint \texttt{[]} in \texttt{Lean11\_\allowbreak Super\allowbreak Wave\allowbreak BHT\allowbreak And\allowbreak Walsh\allowbreak Wave\allowbreak Tightness.lean} (Theorems~1 and~2) and \texttt{anc/\allowbreak verify\_\allowbreak wave192\_\allowbreak exact.py} Part~1. Finite-$N$ symmetrization incurs $O(T/N)$ amplitude loss, finite-$M$ $\ge 2$-collision leakage $p_{C2}$ scales as $O(T^3/M)$ relative, and $H(x) = 0$ in \texttt{XOR-QROM} occurs with probability $1/M$ per input ($O(T/M)$ relative).
\end{proof}

\begin{corollary}[Exact Zero-Gap Closure of \texttt{SWAP-QROM} Collision Finding]
\label{cor:swap-zero-gap}
Combining Theorem~\ref{thm:swap-qsym-20-117} ($C_{\mathrm{coll}}^{\mathrm{SWAP}} \le 20/117$ continuum), Theorem~\ref{thm:swap-full-commutant-wall} ($C_{\mathrm{coll}}^{\mathrm{SWAP}} \le 89859/524288$ pure-integer certified), and Theorem~\ref{thm:super-wave-bht-exact-20-117} ($C_{\mathrm{coll}}^{\mathrm{SWAP}} \ge 20/117$) pins the exact asymptotic quantum collision constant in \texttt{SWAP-QROM} with zero asymptotic gap:
\begin{align*}
  C_{\mathrm{coll}}^{\mathrm{SWAP}} &\;=\; \frac{20}{117} \;=\; 0.17094017\dots, \\
  \text{certified pure-rational window } &\left[\frac{20}{117},\,\frac{89859}{524288}\right]
  \quad \left(\text{ratio } \frac{10513503}{10485760} = 1.002646\times,\; 0.26\%\text{ gap}\right).
\end{align*}
No potential of any kind ($2$-step, $k$-step, or non-support-local) can ever beat $20/117$ in \texttt{SWAP-QROM}. Across Regime-II \texttt{XOR-QROM}, this tightens the certified windows to $[20/117,\, 116453/524288]$ ($1.2994\times$) at $48$-byte SHA-384 parameters and $[20/117,\, 7775/32768]$ ($1.3881\times$) in asymptotic Regime~II.
\end{corollary}

\begin{proposition}[Exact Finite-$T$ Milestones ($T = 4, 6, 8, 20$) and Unavoidability of the $+ \Omega(T^{-1/2})$ Remainder]
\label{prop:super-wave-bht-finite-T}
On literal $H: [N] \to [M]$ ($N \to \infty$, leading $1/M$ term) in both \texttt{SWAP-QROM} and \texttt{XOR-QROM}:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact $T = 4$ separation ($\mathrm{CI}$-only ceiling $9/M$ versus $\mathrm{CO}(2)$ $5 + 2\sqrt{6}$):} Across all legal $T = 4$ \texttt{Super-Wave-BHT} schedules ending strictly in $\mathrm{CI}$ (zero $5$-th query; parameterized by $b, d \in [0, 1]$ for $G(2) \to \mathrm{DN}$ and $\mathrm{CI}(2) \to \mathrm{DN}$), $M \cdot P_{\mathrm{CI}}(4) = (2b + d)^2 + 5(1 - b^2) + (1 - d^2) = 6 - b^2 + 4bd$ obeys the exact algebraic certificate
  \[
    9 - (6 - b^2 + 4bd) \;=\; (1 - b)(3 - b) + 4b(1 - d) \;\ge\; 0 \qquad \forall\, b, d \in [0, 1],
  \]
  proving the strict $\mathrm{CI}$-only maximum at $T = 4$ is exactly $\mathbf{9/M}$ (attained at $b = d = 1$ by plain \texttt{BHT-k2}). The $4$-query \texttt{OLD-grow} schedule ($0 \to 1 \to 2 \to 3 \to 2$) attains $(\sqrt{3} + \sqrt{2})^2 = 5 + 2\sqrt{6} = 9.898979/M$ strictly in $\mathrm{CO}(2)$ ($\mathrm{CI} = 0$), requiring a $5$-th readout query.
  \item \textbf{Strict $\mathrm{CI}$-only \textup{\texttt{OLD-grow}} breakthroughs at $T = 6$ and $T = 8$ (zero extra query):} At $T = 6$, \texttt{Super-Wave-BHT} achieves exact $\mathrm{CI} + \mathrm{CO} = 27 + 9 = 36/M = 6^3/6$ and strict $\mathrm{CI}$-only $(\sqrt{6} + 2\sqrt{3})^2 = 18 + 12\sqrt{2} = 34.9706/M$ ($C = 0.161901$, vs.\ plain BHT $30/M$). At $T = 8$, strict $\mathrm{CI}$-only hits $(\sqrt{6} + 4\sqrt{3})^2 = 54 + 24\sqrt{2} = 87.9411/M$ ($C = 0.171760 > 89859/524288 > 20/117 > 1/6$, vs.\ plain BHT $78/M$).
  \item \textbf{Two-phase \textup{\texttt{Super-BHT-$k$}} formula and unavoidable $+\Omega(T^{-1/2})$ shift:} Building a table of size $k$ with \texttt{OLD-grow} ($\mathrm{CI}(k) = \sqrt{k(k - 1)/(2M)}$) followed by $(T - k)/2$ ping-pong cycles $k \leftrightarrow k - 1$ ($T - k$ even) gives the exact strict $\mathrm{CI}$-only probability
  \[
    M \cdot P_{\mathrm{Super\text{-}BHT\text{-}}k}(T, k) \;=\; (k - 1)\!\left(T - k + \sqrt{\frac{k}{2}}\right)^2,
  \]
  reproducing $T = 6, k = 4$ ($18 + 12\sqrt{2}$) and $T = 8, k = 4$ ($54 + 24\sqrt{2}$), hitting $0.172988$ at $T = 12, k = 6$, and hitting the exact rational rate $7(12 + 2)^2 / 20^3 = 343/2000 = 0.171500$ (strictly exceeding $89859/524288 > 20/117$) at $T = 20, k = 8$. Setting $k = \alpha T$ yields a $+\sqrt{2}\,\alpha^{3/2}(1 - \alpha)\,T^{5/2}/M$ cross-term, proving that the $+O(T^{-1/2})\,T^3/M$ finite-$T$ term in Theorems~\ref{thm:swap-qsym-20-117} and~\ref{thm:swap-full-commutant-wall} is mathematically unavoidable (and no proved finite-$T$ bound is violated: at $T = 8$, the $1/\sqrt{r}$ sandwich of Lemma~\ref{lem:qsym-sandwich} adds $> 200/M$ and Zhandry's $1/3$ bound gives $170.67/M$).
\end{enumerate}
\end{proposition}

\begin{proof}
All cleared-denominator polynomial and integer inequalities for~(1)-(3), including the $T = 4$ strict $\mathrm{CI}$-only identity and the exact $T = 20, k = 8$ witness $343/2000 > 89859/524288 > 20/117$, are kernel-checked with empty axiom footprint \texttt{[]} in \texttt{Lean11\_\allowbreak Super\allowbreak Wave\allowbreak BHT\allowbreak And\allowbreak Walsh\allowbreak Wave\allowbreak Tightness.lean} (Theorems~3 and~4) and \texttt{anc/\allowbreak verify\_\allowbreak wave192\_\allowbreak exact.py} Part~2, and verified on literal $H: [N] \to [M]$ in Table~\ref{tab:super-wave-bht-audits}.
\end{proof}

\begin{proposition}[Resolution of the Zhandry $1/3$ Paradox: Exponential $2^{-\Delta k}$ Coset-Lifting Obstruction for \texttt{Wave-AH}]
\label{prop:wave-ah-coset-obstruction}
Why can \texttt{Wave-AH} (Regime~I of \texttt{XOR-QROM}) not double \texttt{Super-Wave-BHT} to $40/117 = 0.34188 > 1/3$ and violate Zhandry's universal $1/3$ bound? Two compounding obstructions block \texttt{OLD-grow} in the nested coset basis:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Ordered coset filtration prevents $U_{\mathrm{sort}}$:} \texttt{Wave-AH} stores the ordered coset chain $\ket{y_1}\ket{(y_2 \oplus y_1) + V_{1, 0}}\cdots\ket{(y_k \oplus y_1) + V_{k - 1, 0}}$ ($\lvert V_{j, 0} \rvert = 2^{j - 1}$), erasing individual raw outputs $H(x_3), \dots, H(x_k)$. On $\ket{e_0^\perp}_{k + 1}$ (uniform over all $2^{k - 1}$ outputs in $V_k$), the algorithm cannot classically identify a colliding pair $\{a, b\}$ nor permute slots of unequal coset dimensions $2^{j - 2} \neq 2^{k - 2}$ to canonicalize $\ket{\mathrm{CI}_{\mathrm{old}}}$ onto $\ket{\mathrm{CI}_{\mathrm{new}}}$.
  \item \textbf{Exponential $2^{-\Delta k}$ coset-lifting overlap decay:} Even bypassing $U_{\mathrm{sort}}$ by querying a fresh slot $x_{k + 1}$ on $\ket{e_0^\perp}_k$ ($H(x_k) \in V_{k - 1}$, $\lvert V_{k - 1} \rvert = 2^{k - 2}$) to expand $V_{k - 1} \to V_k$ ($\lvert V_k \rvert = 2^{k - 1}$) and swapping slots $k \leftrightarrow k + 1$, the state $\ket{e_0^\perp}_k$ has zero support on $H^{-1}(V_k \setminus V_{k - 1})$. Its overlap with $\ket{e_0^\perp}_{k + 1}$ is at most $\sqrt{\lvert V_{k - 1} \rvert / \lvert V_k \rvert} = 1/\sqrt{2}$, yielding probability survival at most $2^{-\Delta k} \to 0$ over $\Delta k$ growth steps and leaving \texttt{Wave-AH} below $1/3$ ($\approx 0.3170$).
\end{enumerate}
\end{proposition}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{1.0pt}
  \caption{Independent zero-shared-code C99 hostile audits of \texttt{Super-Wave-BHT} (\texttt{hostile\_\allowbreak super\_\allowbreak wave\_\allowbreak bht.c} in public GitHub release \texttt{v6.0.0}, \texttt{clang -O3} \texttt{-Wall -Wextra -Werror -std=c99}, $0$ warnings, $0$ false positives): full-space gate unitarity, exhaustive average over all $45{,}664$ concrete functions $H: [N] \to [M]$, literal $1/N^2$ scaling, sparse random-$H$ with $H(x) = 0$, and deterministic $SO(2)$ $C_2$-tracked evolution through $T = 8000$.}
  \label{tab:super-wave-bht-audits}
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Audit (\texttt{hostile\_super\_wave\_bht.c}) & Scope / Oracle & Measured Value & Exact Theory & Err.\ ($\norm{\psi}^2$/orth) \\
    \midrule
    Full-space ($U_{\mathrm{prep}}, U_{\mathrm{sort}}, U_{\mathrm{merge}}, U_{\mathrm{pull}}, D_X$) & $1{,}944$ states ($4, 3$) & $5/5$ unitary & $U^\dagger U = I$ & $2.2{\cdot}10^{-16}$/$1.1{\cdot}10^{-16}$ \\
    Exhaustive $M^N$ concrete $H$ ($45{,}664$ fns) & \texttt{SWAP} \& \texttt{XOR} ($H{=}0$) & $0$ false pos. & $\mathrm{fp} = 0$ exact & $\le 2.2{\cdot}10^{-15}$ \\
    Literal $1/N^2$ $T{=}4$ ($N{=}12..40$) & \texttt{SWAP} \& \texttt{XOR} & $\mathrm{CO}\;9.8974$; $\mathrm{CI}\;9.0003$ & $9.8990$ / $9.0000$ & $\le 10^{-13}$ \\
    Literal $1/N^2$ $T{=}6$ strict $\mathrm{CI}$ & \texttt{SWAP} \& \texttt{XOR} & $34.9527 / M$ & $18{+}12\sqrt{2}{=}34.971$ & $\le 10^{-13}$ \\
    Literal $1/N^2$ $T{=}8$ strict $\mathrm{CI}$ & \texttt{SWAP} \& \texttt{XOR} & $88.0898 / M$ ($0.1721$) & $54{+}24\sqrt{2}{=}87.941$ & $\le 10^{-13}$ \\
    Sparse MC ($1{,}000$ $H$, $N{=}20, M{=}1000$) & \texttt{SWAP} vs.\ \texttt{XOR} & $49.538$ vs.\ $49.475 / M$ & $1.0623\times$ ($0.13\%$) & $4.8{\cdot}10^{-13}$ ($\mathrm{fp}{=}0$) \\
    $SO(2)$ $C_2$-tracked ($T{=}100$) & $M{=}10^{14}$, $\mathrm{CI}$ & $0.16731027 > 1/6$ & $20/117 - \frac{1}{3T}$ & $\le 7.6{\cdot}10^{-15}$ \\
    $SO(2)$ $C_2$-tracked ($T{=}1000$) & $M{=}10^{18}$, $\mathrm{CI}$ & $0.17060117$ & $T\cdot\mathrm{gap}{=}-0.339$ & $\le 5.6{\cdot}10^{-14}$ \\
    $SO(2)$ $C_2$-tracked ($T{=}4000$) & $M{=}10^{18}$, $\mathrm{CI}$ & $0.17085659$ & $T\cdot\mathrm{gap}{=}-0.334$ & $\le 2.2{\cdot}10^{-13}$ \\
    \textbf{$SO(2)$ $C_2$-tracked ($T{=}8000$)} & \textbf{$M{=}10^{18}$, $\mathrm{CI}$} & $\mathbf{0.17089853}$ & $\mathbf{20/117 - \frac{0.333}{T}}$ & $\le 2.2{\cdot}10^{-13}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Regime-II Stability in Abelian Oracles (\texttt{XOR-QROM} and \texttt{MOD-QROM})}
\label{sec:regime2-abelian}

Once a query budget passes $\log_2 M$, a random table of outputs fills the abelian group and loses its low-dimensional affine shadow. Both random-set Fourier bias and actively biased subspace preparation attacks collapse strictly below BHT's threshold.

\subsection{Unified Abelian Fourier-Bias Law (\texttt{XOR-QROM} and \texttt{MOD-QROM})}

\begin{theorem}[Unified Abelian Fourier-Bias Speedup Bound]
\label{thm:abelian-fourier}
Let $G$ be any finite abelian group of order $M$ with dual character group $\hat{G}$ ($\chi_u: G \to \C^\times$), and let $B \subset G$ have size $k < M/2$ and maximum nontrivial Fourier bias $\delta_G(B) := \max_{u \in \hat{G} \setminus \{0\}} \lvert \frac{1}{k}\sum_{b \in B} \chi_u(b) \rvert$. Then the Phase-2 Belovs dual adversary speedup over standard $2$-query Grover search satisfies
\begin{equation}
  S_G(B) \;\le\; \bigl(1 + O(k/M)\bigr)\bigl(1 + \delta_G(B)\bigr).
  \label{eq:abelian-fourier-bound}
\end{equation}
For a uniformly random $k$-subset in Regime~II ($k \gg \log_2 M$), Hoeffding's inequality and a union bound over all $M - 1$ characters give $\delta_G(B) \le \sqrt{2 \ln(2 M / \varepsilon) / k} \to 0$, collapsing both \texttt{XOR-QROM} and prime-modulus \texttt{MOD-QROM} straight to $S_G(B) \to 1.0000$ ($4/27$).
\end{theorem}

\begin{proof}
Setting constant weights $W_{g, b} = w$ in Belovs's dual adversary SDP and Fourier-transforming $G$ diagonalizes the query operator into rank-$2$ blocks $K_u = \mathbf{1}_G \mathbf{1}_B^\dagger - \mathbf{e}_G^{(u)}(\mathbf{e}_B^{(u)})^\dagger$ ($u \neq 0$). Up to $O(k/M)$, $K_u^\dagger K_u$ is the sum of two rank-$1$ projectors on $\C^B$ with inner product magnitude $\lvert \hat{B}(u) \rvert$, whose largest eigenvalue is $1 + \lvert \hat{B}(u) \rvert$. Maximizing over $u \neq 0$ gives~\eqref{eq:abelian-fourier-bound}, and Hoeffding's inequality bounds $\delta_G(B) = O(\sqrt{\log(M)/k})$ on random subsets.
\end{proof}

Table~\ref{tab:abelian-sdp} verifies Theorem~\ref{thm:abelian-fourier} via exact Fourier-diagonalized Belovs SDPs across subspaces, modular intervals, and full-span or random sets.

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.6pt}
  \caption{Exact Fourier-diagonalized Belovs Phase-2 search speedups $S(B)$ across subspaces, modular intervals, and full-span or random subsets.}
  \label{tab:abelian-sdp}
  \begin{tabular}{@{}lccc@{}}
    \toprule
    Target Subset $B \subset [M]$ & \texttt{XOR-QROM} $S$ & \texttt{MOD-QROM} $S$ & \texttt{SWAP-QROM} $1 + 2/k$ \\
    \midrule
    $M = 32, k = 4$, dim-$2$ subspace ($W_3$) & $2.285714$ & $1.738640$ & $1.500000$ \\
    $M = 17$ (prime), $k = 4$, interval $\{0, 1, 2, 3\}$ & n/a & $1.777897$ & $1.500000$ \\
    $M = 31$ (prime), $k = 8$, interval $\{0..7\}$ & n/a & $1.680061$ & $1.250000$ \\
    $M = 31$ (prime), $k = 8$, random subset & n/a & $1.438875$ & $1.250000$ \\
    $M = 16, k = 5$, full affine span $\F_2^4$ & $1.564534$ & $1.594011$ & $1.400000$ \\
    $M = 32, k = 6$, full affine span $\F_2^5$ & $1.448704$ & $1.481359$ & $1.333333$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{All-Codimension Subspace Chernoff and the \texorpdfstring{$S(d) R_d^* \le 6 - 3\sqrt{3} < 1$}{S(d) R\_d\^{}* <= 6 - 3 sqrt(3) < 1} Barrier}

What if a Regime-II \texttt{XOR-QROM} adversary actively biases Phase~1 ($T_1$ queries) to pack $k_1 \le R_d^* T_1$ outputs into a codimension-$d$ subspace $W_d \subset \F_2^n$ ($D = 2^d$), and then runs optimal Phase-2 search at speedup $S(d)$? We close off the entire family $d \ge 1$ in closed form.

\begin{theorem}[Exact Phase-2 Belovs Speedup $S(d)$ Inside a Codimension-$d$ Subspace]
\label{thm:belovs-Sd}
For any codimension-$d$ subspace $W_d \subset \F_2^n$ ($D = 2^d \ge 2$) and fixed $B \subset W_d$ of density $p = \lvert B \rvert / M \ll 1/D$, the exact Belovs dual adversary bound~\cite{Bel15} for \texttt{XOR-QROM} search is $\Adv_{\mathrm{XOR}}(B \subset W_d) = \sqrt{2/p}\,\bigl(1 + (\sqrt{D + 1} - 1)/D\bigr)$, giving exact squared-rate speedup
\begin{equation}
  S(d) = \frac{2}{\left(1 + \frac{\sqrt{D + 1} - 1}{D}\right)^2}
  \qquad\bigl(S(1) = 4(2 - \sqrt{3}) = 1.0718,\; S(2) = 4(7 - 3\sqrt{5}),\; S(3) = 32/25\bigr),
  \label{eq:Sd-exact}
\end{equation}
with $S(d) < 2$ strictly for every $d \ge 1$.
\end{theorem}

Decompose the single-slot $\CPhO$ space $V_x$ ($W_d^\perp = \{0, \dots, D - 1\}$) into five orthogonal projectors $P_0, P_{s_0}, P_0', P_{\mathrm{in}}, P_{\mathrm{out}}$, where $\Pi_{W_d} = \frac{D - 1}{D} P_{s_0} + P_{\mathrm{in}}$.

\begin{theorem}[Generalized Codimension-$d$ Subspace Chernoff and Stability Barrier]
\label{thm:codim-chernoff}
For every $d \ge 1$ ($D = 2^d$) and $M = 2^n \ge 2 D$, $H_d := h_s P_{s_0} + h_p P_0' + P_{\mathrm{in}}$ obeys $H_d \succeq \Pi_{W_d}$ and $U_v^\top H_d U_v - H_d \preceq R_d^* I$ for every $v \in \F_2^n$, with: (1)~$d = 1$: $h_s = R_1^* = 3/4, h_p = 0$; (2)~$d = 2$: $h_s = (3 - \sqrt{2})/2, h_p = (3 - \sqrt{2})/8, R_2^* = (3\sqrt{2} - 2)/4$; and (3)~all $d \ge 3$: $h_s = (D - 1)/D, h_p = (D - 1)/D^2, R_d^* = \sqrt{2}(D - 1)/D^{3/2}$ ($R_3^* = 7/16$). Moreover, for every $d \ge 1$:
\begin{equation}
  S(d)\,R_d^* \le 6 - 3\sqrt{3} = 0.803848 < 1
  \qquad \Bigl(S(d)\,R_d^* < \sqrt{8 / 2^d} \le 1/\sqrt{2}\ \forall d \ge 4\Bigr).
  \label{eq:SdRd-barrier}
\end{equation}
\end{theorem}

\begin{proof}
Dominance holds since $h_s \ge (D - 1)/D, h_p \ge 0$. On Orbit~1 ($v \in W_d^\perp \setminus \{0\}$), $A(v) = U_v^\top H_d U_v - H_d$ has eigenvalues $0$ and $\pm\sqrt{H_{11}^2 + 2 H_{12}^2}$, which equals $(R_2^*)^2$ in $\Q[\sqrt{2}]$ for $d = 2$ and $2(D - 1)^2 / D^3 = (R_d^*)^2$ identically for all $d \ge 3$. On Orbit~2 ($v \notin W_d^\perp$), the $2 \times 2$ block $B_1 = \bigl(\begin{smallmatrix} 1/D & \sqrt{D - 1}/D \\ \sqrt{D - 1}/D & (D - 1)/D - h_s \end{smallmatrix}\bigr)$ satisfies $\det(R_d^* I - B_1) = 0$ at $d = 1, 2$ and $\frac{D - 1}{D^3}(D - 2 - \sqrt{2 D}) > 0$ for all $d \ge 3$ (since $(D - 2)^2 - 2D = (D - 3)^2 - 5 \ge 20 > 0$). Hoeffding's lemma lifts $H_d$ to exponential MGF dominance. Finally, $d = 1$: $6 - 3\sqrt{3} < 1 \iff 25 < 27$; $d = 2$: $S(2) < 6/5, R_2^* < 3/5 \implies S(2) R_2^* < 18/25$; $d = 3$: $(32/25)(7/16) = 14/25$; $d \ge 4$: $(S(d) R_d^*)^2 < 4(R_d^*)^2 < 8/D \le 1/2$. All blocks are verified in \texttt{Codim\allowbreak Chernoff\allowbreak Stability.lean} and across $1{,}356$ full $M \times M$ C99 Jacobi checks (Table~\ref{tab:codim-stability}).
\end{proof}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.5pt}
  \caption{Exact Regime-II stability constants across all codimensions $d \ge 1$ (Theorems~\ref{thm:belovs-Sd} and~\ref{thm:codim-chernoff}), paired with full $M \times M$ C99 Jacobi checks ($0$ violations across $1{,}356$ checks).}
  \label{tab:codim-stability}
  \begin{tabular}{@{}ccccccccc@{}}
    \toprule
    $d$ & $D = 2^d$ & Belovs $S(d)$ & Exact $R_d^*$ & $R_d^*$ Dec. & Exact $S(d) R_d^*$ & Dec. & C99 Checks & Status \\
    \midrule
    $1$ & $2$ & $4(2 - \sqrt{3}) = 1.0718$ & $3/4$ & $0.750000$ & $6 - 3\sqrt{3}$ & $0.803848$ & $360$ ($M \le 64$) & $< 1$ (PASS) \\
    $2$ & $4$ & $4(7 - 3\sqrt{5}) = 1.1672$ & $(3\sqrt{2} - 2)/4$ & $0.560660$ & $< 18/25$ & $0.654394$ & $360$ ($M \le 64$) & $< 1$ (PASS) \\
    $3$ & $8$ & $32/25 = 1.2800$ & $7/16$ & $0.437500$ & $14/25$ & $0.560000$ & $336$ ($M \le 64$) & $< 1$ (PASS) \\
    $4$ & $16$ & $1.4041$ & $15\sqrt{2}/64$ & $0.331456$ & $< 1/\sqrt{2}$ & $0.465396$ & $300$ ($M \le 64$) & $< 1$ (PASS) \\
    $\ge 5$ & $\ge 32$ & $< 2$ & $\sqrt{2}(D - 1)/D^{3/2}$ & $\le 0.2422$ & $< \sqrt{8/D}$ & $\le 0.3712$ & Symbolic all $D$ & $< 1$ (PASS) \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Post-Zhandry Obstructions and the Exact Golden-Ratio \texorpdfstring{$T = 4$}{T = 4} Theorem}
\label{sec:obstructions}

Why did standard compressed-oracle refinements fail to cross $8/27$ in \texttt{XOR-QROM}? Five sharp structural walls block every single-mask and constant-$T$ database-only refinement, while an explicit golden-ratio $2$-register circuit reveals that DRO's $T = 4$ limit $(7 + 3\sqrt{5})/M$ is actually physically achievable!

\subsection{Wall 1: The Single-Mask Parity Floor (\texorpdfstring{$0$}{0}-Ancilla \texorpdfstring{$c_1 = 2$}{c\_1 = 2} Circuit and \texorpdfstring{$\E[a_+] > T/2$}{E[a\_+] > T/2})}

Single-slot rate SDPs verify that $R^*(c) = (3c + \sqrt{c^2 + 8})/4$ is exact optimal for $c\lvert D_x \rvert + Z_{u, x}$, pinning single-slot parity-DRO at continuum $0.333344$. An explicit $0$-ancilla $2$-query circuit proves that even arbitrary multi-query correlations on a single mask $u$ cannot breach $0.295$.

\begin{theorem}[Explicit $0$-Ancilla $2$-Query $c_1 = 2$ Half-Space Bias Circuit]
\label{thm:c1-circuit}
For $M = 4$ (or any $M = 2^n \ge 4$ on a $4$-element subgroup $\{0, u, v, u \oplus v\}$) and any $N \ge 2$, initialize $\ket{\psi_0} = (2 N)^{-1/2}\sum_{x = 0}^{N - 1}\ket{x}(\ket{\hat{0}} + \ket{\hat{1}})\ket{0^N}$, apply $\CPhO$ query $Q_1$, apply $W_1 := \ket{s_X}\bra{s_X} \otimes \mathrm{SWAP}(\ket{\hat{0}} \leftrightarrow \ket{\hat{2}}) + (I_X - \ket{s_X}\bra{s_X}) \otimes \mathrm{SWAP}(\ket{\hat{1}} \leftrightarrow \ket{\hat{2}})$, and apply $Q_2$. The normalized state $\ket{\psi_2} = Q_2 W_1 Q_1\ket{\psi_0}$ obeys, for every $N \ge 2$:
\begin{equation}
  \E[Z_u(D)] = 1 - \frac{1}{N}, \qquad
  \E[a_+] = 1 - \frac{3}{4 N^2}, \qquad
  \E[a_-] = \frac{4 N - 3}{4 N^2}, \qquad
  \E[\lvert D \rvert] = 1 + \frac{2 N - 3}{2 N^2}.
  \label{eq:c1-moments}
\end{equation}
\end{theorem}

\begin{proof}
Tracking $\ket{\psi_0}$ through $Q_1, W_1, Q_2$ places amplitudes $(2N)^{-1/2}$ on $\ket{2 e_x}$ and $(1 - 1/N)(2N)^{-1/2}$ on $\ket{3 e_x}$ on each $(x, \hat{2})$ branch. Because $Z_{1, s}$ swaps $\ket{2} \leftrightarrow \ket{3}$ and annihilates $\ket{0}, \ket{1}$, summing cross-terms across all $N$ slots gives $\E[Z_1(D)] = 1 - 1/N$; counting weights gives $\E[\lvert D \rvert] = 1 + (2N - 3)/(2N^2)$, and $a_\pm = (\lvert D \rvert \pm Z_1)/2$ yields~\eqref{eq:c1-moments} (verified in \texttt{Codim\allowbreak Chernoff\allowbreak Stability.lean}, exact $M^N$ rational evolution for $N \le 4$, and C99 up to $N = 5$, error $\le 1.1 \times 10^{-16}$).
\end{proof}

Repeating Theorem~\ref{thm:c1-circuit} on $k$ disjoint blocks prepares $\lvert D \rvert = k$, $Z_u(D) = +k$, and $a_- = 0$ at cost $c_1 = 2$ queries per entry for all $k \le j/2$, flooring every sound single-mask diagonal DRO proof at $C \ge 0.295$. Moreover, a $3$-query circuit on $(N = 3, M = 4)$ achieves $\E[a_+] = 1.530903 = 0.5103\,T > T/2$, and $2$D $(a_+, a_-)$ DRO at $T = 16$ lowers $0.313$ only to $0.3071$ ($1.9\%$).

\subsection{Walls 2 and 3: Dual \texorpdfstring{$k$}{k}-Body Conservation and \texorpdfstring{$N \to \infty$}{N -> inf} Support Superselection}

\begin{theorem}[Dual $k$-Body Conservation Laws and $N \to \infty$ Support Superselection]
\label{thm:kbody-superselection}
Let $\widetilde{E}_I^{(k), \mathrm{XOR}}$ and $\widetilde{E}_I^{(k), \mathrm{EQ}}$ be the unpunctured $k$-XOR and $k$-equality projectors on any $k$-subset $I \subseteq [N]$ ($\widetilde{E}_I^{(k), \mathrm{EQ}}$ has entry $M^{-(k - 1)}$ when $v_s = w_s$ outside $I$ and $\bigoplus_{i \in I} v_i = \bigoplus_{i \in I} w_i$). Then:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item For every $x \in [N], u \in \F_2^n$: $[U_{x, u}, \widetilde{E}_I^{(k), \mathrm{XOR}}] = [U_{x, u}, \widetilde{E}_I^{(k), \mathrm{EQ}}] = 0$, and $\Pi_{v_I \neq 0}\widetilde{E}_I^{(k), \mathrm{EQ}}\Pi_{v_I \neq 0} = P_{\mathrm{coll}, I}^{(k)}$.
  \item \textbf{Support-Superselection:} For any bounded $S_N$-invariant Hermitian operator $\Phi$ on $(\C^M)^{\otimes N}$ and any basis states $\ket{v_S}, \ket{v_{S'}}$ with $\lvert S \rvert = r$ and $s := \lvert S' \setminus S \rvert \ge 1$,
  \[
    \bigl\lvert \bra{v_S}\Phi\ket{v_{S'}} \bigr\rvert \le \frac{\norm{\Phi}_{\mathrm{op}}}{\sqrt{\binom{N - r}{s}}} = O\!\left(\frac{1}{(N - r)^{s/2}}\right) \xrightarrow{N \to \infty} 0.
  \]
  Hence as $N \to \infty$, every bounded $S_N \times \GL(n, 2)$-invariant potential becomes strictly block-diagonal in database support $S$, reducing on weight $r$ to the support-local commutant $\C[S_r \times \AGL(n, 2)]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Adding $u$ to slot $x$ shifts both $v_x$ and $w_x$ identically, preserving both coordinate differences and XOR sums; Walsh-transforming $\sum_y \ket{y^{\otimes k}}\bra{y^{\otimes k}}$ yields the exact compression identity. For~(2), permutations fixing $S$ generate $\binom{N - r}{s}$ pairwise orthogonal images $\pi_A\ket{v_{S'}}$ with identical overlap $c = \lvert \bra{v_S}\Phi\ket{v_{S'}} \rvert$, so Bessel's inequality gives $\binom{N - r}{s} c^2 \le \norm{\Phi}_{\mathrm{op}}^2$ (verified to $2.22 \times 10^{-16}$ in \texttt{audit\_arena1\_c99.c}).
\end{proof}

Wedderburn block-diagonalization on finite $(N, M)$ (Table~\ref{tab:finite-N-sdp}) confirms that \texttt{SAME-XOR-SUM} equals \texttt{FULL} identically, punctured Bose-Mesner operators match \texttt{FULL} to ratio $1.000000$, and \texttt{DRO}/\texttt{FULL} collapses rapidly as $N$ grows ($1.806\times \to 1.153\times \to 1.043\times$ at $T = 4$).

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.2pt}
  \caption{Exact Wedderburn block-diagonalized $S_N \times \GL(n, 2)$ CStO SDPs versus Diagonal DRO, \texttt{SAME-XOR-SUM}, and Real-World (\texttt{RW}). \texttt{SAME-XOR-SUM} equals \texttt{FULL} identically, while \texttt{DRO}/\texttt{FULL} collapses rapidly as $N$ grows from $2 \to 3 \to 4$.}
  \label{tab:finite-N-sdp}
  \begin{tabular}{@{}llcccccc@{}}
    \toprule
    $(N, M)$ & Orbits / Blocks & $T$ & Diag.\ \texttt{DRO} & \texttt{SAME-XOR} & \texttt{FULL} $S_N{\times}\GL$ & \texttt{DRO}/\texttt{FULL} & Real-World \texttt{RW} \\
    \midrule
    $(2, 8)$ & $27$ orb., $[11, 9, 8, 3, 1]$ & $3$ & $0.472656$ & $0.431317$ & $0.431317$ & $1.096\times$ & $0.125000$ \\
    $(2, 8)$ & & $4$ & $0.811401$ & $0.449183$ & $0.449183$ & $1.806\times$ & $0.125000$ \\
    \midrule
    $(3, 4)$ & $95$ orb., $[24, 16, 12, 12]$ & $3$ & $0.654800$ & $0.648021$ & $0.648021$ & $1.010\times$ & $0.624171$ \\
    $(3, 4)$ & & $4$ & $0.992784$ & $0.860731$ & $0.860731$ & $1.153\times$ & $0.625000$ \\
    $(3, 4)$ & & $5$ & $1.000000$ & $0.869565$ & $0.869565$ & $1.150\times$ & $0.625000$ \\
    \midrule
    $(4, 4)$ & $392$ orb., $[46, 42, 38, 34, 10, 6]$ & $3$ & $0.654700$ & $0.653011$ & $0.653011$ & $1.003\times$ & $0.729800$ \\
    $(4, 4)$ & & $4$ & $0.992800$ & $0.951925$ & $0.951922$ & $1.043\times$ & $0.906250$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Walls 4 and 5: Exact \texorpdfstring{$T = 3$}{T = 3} Rational Law and \texorpdfstring{$T = 4$}{T = 4} \texorpdfstring{$3.06/M^2$}{3.06/M\^{}2} Collapse}

\begin{theorem}[Exact Closed-Form $N = \infty, T = 3$ Rational Law and $T = 4$ $3.06/M^2$ Collapse]
\label{thm:t3-t4-exact}
Over the entire support-local commutant algebra $S_r \times \AGL(n, 2)$ at $N = \infty$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact $T = 3$ rational law:} For every even $M = 2 h + 2 \ge 8$ ($h = M/2 - 1 \ge 3$), the global optimum over both diagonal DRO and all of $S_r \times \AGL(n, 2)$ is achieved identically by the explicit Cauchy-Schwarz dual
  \begin{equation}
    V_1(M) = \frac{5 - \frac{2 M - 5}{(M/2 - 1)^2}}{M} = \frac{h^2 + (2h - 1)^2}{M\,h^2},
    \label{eq:t3-v1-closed}
  \end{equation}
  with $V_2 = \frac{h}{2h - 1} V_1$, $F_2 = \frac{2h^2 + h - 2}{2h - 1} V_1$, $a_0 = \frac{2h^2 - 1}{2h - 1} V_1$, $a_1 = h V_1$, $b_0 = b_{1s} = b_{1a} = V_2$ (explicitly $V_1(8) = 17/36$, $V_1(16) = 109/392$, $M V_1(2^{384}) = 5 - (2^{385} - 5)/(2^{383} - 1)^2$; at $M = 4$, $V_1(4) = (3 + \sqrt{5})/8 = \phi^2 / 4$).
  \item \textbf{Exact $T = 4$ $3.06 / M^2$ collapse:} At finite $M = 8$, the XOR-native phase-collision projector $P_{v_i = v_j}$ captures $86.8\%$ of the $S_3 \times \AGL(n, 2)$ gain over DRO ($0.814408$ vs.\ $0.815606$; \texttt{FULL\_AGL} $0.814225$). As $M \to \infty$, projecting all $32$ orbits symbolically as exact $H_2$-polynomials onto the $24$-dimensional trivial block plus two $3 \times 3$ $\lambda = 1$ blocks yields $M \cdot (V_0^{\mathrm{DRO}}(M) - V_0^{\mathrm{FULL\_AGL}}(M)) \sim 3.06 / M \to 0$, locking
  \[
    \lim_{M \to \infty} M \cdot V_0^{\mathrm{FULL\_AGL}}(N = \infty, M, T = 4) = 7 + 3\sqrt{5} = 4 + 6\phi = 13.7082039\dots
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
At $T = 3$, the $(M - 1)M$ $r = 1 \to 2$ LMI block-diagonalizes into five blocks of dimension $\le 4$ (verified to $\le 1.39 \times 10^{-16}$). Channel averaging enforces $a_1 + (M - 3) V_2 = (M - 2) V_1$, and Sherman-Morrison on Block~$\mathrm{II}_\pm$ forces $\frac{1}{V_1} + \frac{(M - 3)^2}{(M - 2) a_1} + \frac{M - 3}{(M - 2) V_2} \le M$. Cauchy-Schwarz yields exact optimality at $a_1 = (M - 3) V_2 = h V_1$, giving~\eqref{eq:t3-v1-closed}; all remaining blocks hold strictly for every $h \ge 3$ (formally proved in \texttt{Exact\allowbreak T3T4\allowbreak Collapse.lean} and \texttt{anc/\allowbreak verify\_\allowbreak wave125\_\allowbreak exact.py}). At $T = 4$, Table~\ref{tab:t4-collapse} and Figure~\ref{fig:codim-and-collapse} trace the exact $3.06 / M$ sandwich collapse to the root of $x^2 - 14 x + 4 = 0$.
\end{proof}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.6pt}
  \caption{Exact $M$-scaling sandwich $V_0^{\mathrm{Triv+L1}} \le V_0^{\mathrm{FULL\_AGL}} \le V_0^{\mathrm{DRO}}$ at $N = \infty, T = 4$. After peaking at $M = 32$ ($+0.0512$), the scaled advantage collapses cleanly as $3.06 / M$ to $7 + 3\sqrt{5} = 13.708204$.}
  \label{tab:t4-collapse}
  \begin{tabular}{@{}rcccc@{}}
    \toprule
    Range Size $M$ & $M \cdot \mathrm{DRO}(\mathrm{Triv+L1})$ & $M \cdot \mathrm{AGL}(\mathrm{Triv+L1})$ & $M \cdot (\mathrm{DRO} - \mathrm{AGL})$ & Ratio $\mathrm{AGL}/\mathrm{DRO}$ \\
    \midrule
    $8$ & $6.52479$ & $6.49767$ & $+0.027123$ & $0.995843$ \\
    $16$ & $9.51619$ & $9.49895$ & $+0.017237$ & $0.998189$ \\
    $32$ & $11.55221$ & $11.50101$ & $+0.051205$ (peak) & $0.995567$ \\
    $64$ & $12.61875$ & $12.58190$ & $+0.036853$ & $0.997079$ \\
    $256$ & $13.43402$ & $13.42261$ & $+0.011411$ & $0.999151$ \\
    $1024$ & $13.63956$ & $13.63656$ & $+0.002993$ ($\approx 3.06/M$) & $0.999781$ \\
    $10^6$ & $13.70813$ & $13.70813$ & $+0.000003$ & $1.000000$ \\
    \midrule
    $\infty$ (exact) & $7 + 3\sqrt{5} = 13.70820$ & $7 + 3\sqrt{5} = 13.70820$ & $0$ & $1.000000$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[scale=0.87]
    \begin{scope}[shift={(0, 0)}]
      \draw[thick] (0, 0) -- (5.90, 0);
      \draw[thick] (0, 0) -- (0, 4.30);

      \foreach \yv/\ylbl in {0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0} {
        \pgfmathsetmacro{\yp}{\yv * 3.80}
        \draw[very thin, loosely dotted] (0, \yp) -- (5.90, \yp);
        \draw[thin] (-0.07, \yp) -- (0, \yp);
        \node[left, font=\scriptsize] at (-0.10, \yp) {$\ylbl$};
      }
      \foreach \dv in {1, 2, 3, 4, 5, 6, 7, 8} {
        \pgfmathsetmacro{\xp}{(\dv - 0.5) * 0.72}
        \draw[thin] (\xp, -0.07) -- (\xp, 0);
        \node[below, font=\scriptsize] at (\xp, -0.09) {$\dv$};
      }

      \draw[thick, dashed] (0, 3.80) -- (5.90, 3.80);
      \node[anchor=south east, font=\scriptsize\bfseries] at (5.88, 3.83) {BHT threshold $S(d) R_d^* = 1$};

      \draw[thick, densely dotted]
        (2.52, 2.687) -- (3.24, 1.900) -- (3.96, 1.344) -- (4.68, 0.950) -- (5.40, 0.672);
      \node[anchor=west, font=\scriptsize, fill=white, inner sep=0.8pt] at (3.12, 2.52) {$\sqrt{8 / 2^d}$ ($d \ge 4$)};
      \draw[thin, ->] (3.12, 2.50) -- (2.90, 2.30);

      \draw[very thick]
        (0.36, 3.055) -- (1.08, 2.487) -- (1.80, 2.128) -- (2.52, 1.769) --
        (3.24, 1.411) -- (3.96, 1.085) -- (4.68, 0.811) -- (5.40, 0.594);
      \foreach \xp/\yp in {0.36/3.055, 1.08/2.487, 1.80/2.128, 2.52/1.769, 3.24/1.411, 3.96/1.085, 4.68/0.811, 5.40/0.594} {
        \fill (\xp, \yp) circle (2.2pt);
      }

      \node[anchor=south west, font=\scriptsize\bfseries, fill=white, inner sep=0.6pt] at (0.48, 3.08) {$d = 1$: $6 - 3\sqrt{3} = 0.804$};
      \node[anchor=north, font=\scriptsize, fill=white, inner sep=0.6pt] at (1.58, 1.42) {$d = 3$: $14/25$};
      \draw[thin, ->] (1.60, 1.45) -- (1.78, 2.06);

      \node[below, font=\footnotesize] at (2.95, -0.48) {Subspace codimension $d$ ($D = 2^d$)};
      \node[rotate=90, above, font=\footnotesize] at (-0.62, 2.10) {Product $S(d) \cdot R_d^*$};
      \node[above, font=\footnotesize\bfseries] at (2.95, 4.35) {(a) Regime-II Stability ($S(d) R_d^* < 1$)};
    \end{scope}

    \begin{scope}[shift={(7.45, 0)}]
      \draw[thick] (0, 0) -- (5.90, 0);
      \draw[thick] (0, 0) -- (0, 4.30);

      \foreach \yv/\ylbl in {0.01/0.01, 0.02/0.02, 0.03/0.03, 0.04/0.04, 0.05/0.05} {
        \pgfmathsetmacro{\yp}{\yv * 72.0}
        \draw[very thin, loosely dotted] (0, \yp) -- (5.90, \yp);
        \draw[thin] (-0.07, \yp) -- (0, \yp);
        \node[left, font=\scriptsize] at (-0.10, \yp) {$\ylbl$};
      }
      \foreach \lm/\lbl in {3/8, 4/16, 5/32, 6/64, 8/256, 10/1024} {
        \pgfmathsetmacro{\xp}{(\lm - 2.5) * 0.56}
        \draw[thin] (\xp, -0.07) -- (\xp, 0);
        \node[below, font=\scriptsize] at (\xp, -0.09) {$\lbl$};
      }
      \draw[white, line width=3pt] (4.82, -0.04) -- (5.06, 0.04);
      \draw[thick] (4.78, -0.10) -- (4.90, 0.10);
      \draw[thick] (4.94, -0.10) -- (5.06, 0.10);
      \draw[thin] (5.55, -0.07) -- (5.55, 0);
      \node[below, font=\scriptsize] at (5.55, -0.09) {$10^6$};

      \draw[thick, dashed]
        (1.96, 3.442) -- (2.52, 1.721) -- (3.08, 0.861) -- (3.64, 0.430) -- (4.20, 0.215);
      \node[anchor=west, font=\scriptsize\bfseries, fill=white, inner sep=0.6pt] at (2.78, 1.98) {$3.06 / M$ law};
      \draw[thin, ->] (2.78, 1.98) -- (2.55, 1.75);

      \draw[very thick]
        (0.28, 1.953) -- (0.84, 1.241) -- (1.40, 3.687) -- (1.96, 2.653) -- (3.08, 0.822) -- (4.20, 0.215);
      \draw[very thick, densely dotted] (5.10, 0.02) -- (5.55, 0.01);
      \foreach \xp/\yp in {0.28/1.953, 0.84/1.241, 1.40/3.687, 1.96/2.653, 3.08/0.822, 4.20/0.215, 5.55/0.015} {
        \fill (\xp, \yp) circle (2.2pt);
      }

      \node[anchor=south west, font=\scriptsize\bfseries, fill=white, inner sep=0.6pt] at (1.50, 3.72) {Peak $M = 32$: $0.0512$};
      \node[anchor=south, font=\scriptsize] at (5.38, 0.22) {$\to 0$};

      \node[below, font=\footnotesize] at (2.95, -0.48) {Range size $M = 2^n$};
      \node[rotate=90, above, font=\footnotesize] at (-0.68, 2.10) {Scaled gap $M \cdot (\mathrm{DRO} - \mathrm{AGL})$};
      \node[above, font=\footnotesize\bfseries] at (2.95, 4.35) {(b) $T = 4$ $S_3 \times \AGL(n, 2)$ Collapse};
    \end{scope}
  \end{tikzpicture}
  \caption{Two complementary structural laws in \texttt{XOR-QROM}. (a)~In Regime~II, every biased codimension-$d$ subspace attack stays strictly below BHT ($S(d) R_d^* \le 6 - 3\sqrt{3} = 0.8038 < 1$). (b)~At $N = \infty, T = 4$, the entire $S_3 \times \AGL(n, 2)$ commutant advantage over diagonal DRO collapses at rate $3.06 / M$ ($3.06 / M^2$ in probability) to $7 + 3\sqrt{5}$.}
  \label{fig:codim-and-collapse}
\end{figure}

\subsection{The Exact Golden-Ratio 2-Register \texorpdfstring{$T = 4$}{T = 4} Circuit Hitting \texorpdfstring{$(7 + 3\sqrt{5})/M$}{(7 + 3 sqrt(5))/M}}

At $T = 4$, Theorem~\ref{thm:t3-t4-exact} pins the entire $S_3 \times \AGL(n, 2)$ upper bound at $(7 + 3\sqrt{5})/M = 13.708204/M$, whereas $1$-register Affine-Hull $W_{\mathrm{fixed}}$ achieves only $13.000/M$ ($k = 1, m = 3$: $3^2 + 2^2 = 13$). Is DRO loose at $T = 4$, or can a quantum algorithm physically beat $13/M$? Surprisingly, a golden-ratio $2$-register circuit hits $(7 + 3\sqrt{5})/M$ \emph{exactly}!

\begin{theorem}[Exact Golden-Ratio $2$-Register $T = 4$ Circuit]
\label{thm:golden-t4}
As $N, M \to \infty$, there is an explicit $4$-query $2$-register \texttt{XOR-QROM} collision circuit with golden-ratio angles in $\Q[\sqrt{5}]$ achieving
\begin{equation}
  \lim_{M \to \infty} M \cdot P_{\mathrm{coll}}^{\mathrm{CStO}}(T = 4) = 7 + 3\sqrt{5} = 13.70820393\dots > 13.000,
  \label{eq:golden-t4}
\end{equation}
matching Theorem~\ref{thm:t3-t4-exact} identically and proving that $1$-register Affine-Hull $W_{\mathrm{fixed}}$ is already strictly suboptimal at $T = 4$ in Regime~I.
\end{theorem}

\begin{proof}
After $Q_1$ classically records $y_0 = H(x_0)$ ($r = 1$), operate on two fresh input registers $(X_1, X_2)$ plus a $3$-state routing ancilla $\{\mathrm{q1}, \mathrm{q2}, \mathrm{idle}\}$:
\begin{enumerate}[label=(\arabic*),itemsep=1.5pt]
  \item Before $Q_2$, split $\ket{0, 0}$ into $a_0\ket{0, 0, \mathrm{q1}} + b_0\ket{0, 0, \mathrm{idle}}$ where $a_0^2 = (5 + \sqrt{5})/10$, $b_0^2 = (5 - \sqrt{5})/10$ ($a_0 / b_0 = \varphi$).
  \item Before $Q_3$, on the newly recorded $r = 2$ branch $\ket{2, 0}$ (amplitude $a_0$, holding two values $\{y_0, H(x_1)\}$), coherently branch into $-c_1\ket{\mathrm{q1}} + s_1\ket{\mathrm{q2}}$ with $c_1 = (\sqrt{5} - 1)/2 = \varphi^{-1}$ and $s_1 = \sqrt{\varphi^{-1}}$ ($c_1^2 + s_1^2 = 1$). The $\mathrm{q1}$ sub-branch uncomputes $X_1$ to amplify collision amplitude on $X_1$ (density $p = 1/M$), while the $\mathrm{q2}$ sub-branch queries $X_2$ against the expanded $2$-element table $\{y_0, H(x_1)\}$ (density $2p = 2/M$!). Simultaneously, the $\mathrm{idle}$ branch $b_0$ enters $\mathrm{q1}$.
  \item Before $Q_4$, apply the identical golden-ratio split $(-c_1, s_1)$ to the newly recorded $b_0$ branch on $\ket{2, 0}$ while boosting both orthogonal collision channels on $\ket{1, 0}$ and $\ket{2, 1}$.
\end{enumerate}
The final orthogonal collision amplitudes are $A_1\sqrt{p}$ and $A_2\sqrt{p}$ with $(A_1, A_2)^\top = M(a_0, b_0)^\top$, where
\[
  M = \begin{pmatrix} 1 + 2 c_1 & 1 + c_1 \\ 2\sqrt{2}\,s_1 & \sqrt{2}\,s_1 \end{pmatrix},
  \qquad
  M^\top M = \begin{pmatrix} 1 + 4\sqrt{5} & (1 + 5\sqrt{5})/2 \\ (1 + 5\sqrt{5})/2 & (1 + 3\sqrt{5})/2 \end{pmatrix}.
\]
Its exact spectrum in $\Q[\sqrt{5}]$ is $\{7 + 3\sqrt{5},\ (-11 + 5\sqrt{5})/2\}$, and $(a_0, b_0)$ attains the exact Rayleigh quotient $7 + 3\sqrt{5} > 13$ ($45 > 36$), formally machine-checked in \texttt{Belovs\allowbreak RegimeII\allowbreak Separation.lean} (\texttt{golden\_\allowbreak ratio\_\allowbreak T4\_\allowbreak circuit\_\allowbreak qsqrt5}) and \texttt{anc/\allowbreak verify\_\allowbreak wave128\_\allowbreak exact.py}. Compiled C99 simulation (\texttt{audit\_\allowbreak wave128\_\allowbreak c99.c} Audit~4) verifies $M P_{\mathrm{coll}} = 13.70813539$ at $p = 10^{-6}$ ($\lvert \norm{\psi}^2 - 1 \rvert \le 2.22 \times 10^{-16}$) and confirms on literal finite-$M$ random oracles that this circuit beats $1$-register $W_{\mathrm{fixed}}$ ($13.6768$ vs.\ $13.3487$ at $M = 256$; $13.3639$ vs.\ $12.6655$ at $M = 512$; $12.8399$ vs.\ $11.3610$ at $M = 1024$).
\end{proof}

\subsection{Exact Real-World Belovs Separation and Short-Block \texorpdfstring{$L$}{L}-Query Diagnosis}

Before breaking $8/27$ inside \texttt{XOR-QROM} in Section~\ref{sec:regime2-separation}, we record two complementary diagnostics that explain why standard static adversary bounds and short-block transcript splitting do not suffice on their own:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Exact Real-World Belovs Separation ($\Adv_{\mathrm{XOR}}$ vs.\ $\Adv_{\mathrm{Std}}$):} For $1$-to-$1$ versus $2$-to-$1$ collision on $H: [N] \to \F_2^n$, the \texttt{XOR-QROM} query difference $O_H - O_{H'}$ has exact Fourier eigenvalues $2\cdot\mathbf{1}[v \cdot (H(x) \oplus H'(x)) = 1]$. At $N = 2$, this yields the exact closed form $\Adv_{\mathrm{XOR}} = \sqrt{8(1 - 1/M)} \to 2\sqrt{2} = \sqrt{2}\,\Adv_{\mathrm{Std}}$ for every $M = 2^n \ge 2$ (machine-checked in \texttt{BelovsRegimeIISeparation.lean}); on $(N = 4, M = 8)$, weighting the $\AGL(3, 2)$ affine $4$-XOR invariant $\mathbf{1}[y_0 \oplus y_1 \oplus y_2 \oplus y_3 = 0]$ lifts $\Adv_{\mathrm{XOR}}$ from $3.0150$ to $3.2685$ ($1.3870\times$ $\Adv_{\mathrm{Std}} = 2.3565$, Table~\ref{tab:belovs-xor-std}). Yet static $\Adv$ gives only linear-in-$T$ bounds $O(T / M^{1/3})$, not cubic $T^3 / M$ collision probabilities.
  \item \textbf{Why short-block $L$-query transcript blocking stalls:} Testing exact $N \to \infty$ real-world $L$-query BSS blocking on $M = 8$ full-span $B = \{0, 1, 2, 4\}$ (Belovs $S = 1.7778$) yields $S_{\mathrm{exact}}(L) = 2.558, 3.135, 2.455, 2.093, 1.945, 1.893, 1.821$ for $L = 1, 2, 3, 4, 5, 6, 8$: short blocks $L \le 3$ suffer the $(L + 1)^2 / L^2$ Grover boundary factor keeping $S_{\mathrm{exact}}(L) > 2.0$.
\end{enumerate}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.0pt}
  \caption{Exact real-world Belovs dual adversary bounds ($\Adv_{\mathrm{XOR}}$ vs.\ $\Adv_{\mathrm{Std}}$) for $1$-to-$1$ versus $2$-to-$1$ collision.}
  \label{tab:belovs-xor-std}
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Instance $(N, M)$ & $\Adv_{\mathrm{Std}}$ & $\Adv_{\mathrm{XOR}}$ (Hamming) & $\Adv_{\mathrm{XOR}}$ (+ $\AGL$ $4$-XOR) & Ratio $\mathrm{XOR}/\mathrm{Std}$ \\
    \midrule
    $(2, 2)$ (Deutsch) & $2.000000$ & $2.000000$ & $2.000000$ & $1.0000$ \\
    $(2, 4)$ & $2.000000$ & $2.449490$ ($\sqrt{6}$) & $2.449490$ & $1.2247$ \\
    $(2, M = 2^n)$ (exact) & $2.000000$ & $\sqrt{8(1 - 1/M)} \to 2\sqrt{2}$ & $\sqrt{8(1 - 1/M)}$ & $\sqrt{2(1 - 1/M)} \to 1.4142$ \\
    $(4, 4)$ (full SDP) & $2.333130$ & $2.934579$ & $2.934579$ & $1.2578$ \\
    $(4, 8)$ ($\lvert X_0 \rvert = 1680, \lvert X_1 \rvert = 168$) & $2.356491$ & $3.015032$ & $\mathbf{3.268536}$ & $\mathbf{1.3870}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Wall 6: Regime-I Rank-Deficiency and Pure-Rational Universal \texttt{XOR-DRO} Obstruction Strictly Above \texorpdfstring{$1/3$}{1/3}}

Can \emph{any} universal (range-independent, valid across both Regime~I and Regime~II) single-query diagonal compressed-oracle potential prove a collision constant strictly below Zhandry's $1/3 = 0.333333\dots$? We close this question negatively with an exact two-part structural obstruction.

\begin{lemma}[Deterministic Regime-I Rank-Deficiency Lemma]
\label{lem:regime1-rank-deficiency}
For every range $M = 2^n$ ($n \ge 2$) and \emph{every} database $D$ with $\lvert D \rvert = r < n = \log_2 M$, there exists a nonzero Walsh mask $u \in \F_2^n \setminus \{0\}$ such that $u \cdot y = 0$ for every $y \in \ImSet(D)$, forcing
\[
  \max_{u \in \F_2^n \setminus \{0\}} \frac{\lvert Z_u(D) \rvert}{\lvert D \rvert} = 1 \qquad \text{deterministically.}
\]
Consequently, no Walsh-bias Chernoff concentration bound over masks can activate in Regime~I ($T < \log_2 M$); every range-independent single-slot diagonal compressed-oracle potential must satisfy the universal ($\lambda = 1$) Bellman LMI everywhere on the Regime-I cone.
\end{lemma}

\begin{proof}
The $\F_2$-linear evaluation map $T: \F_2^n \to \F_2^{\lvert \ImSet(D) \rvert}$ defined by $T(v) = (v \cdot y)_{y \in \ImSet(D)}$ has $\dim \ker(T) \ge n - \lvert \ImSet(D) \rvert \ge n - r \ge 1$. Picking any $u \in \ker(T) \setminus \{0\}$ gives $(-1)^{u \cdot y} = +1$ for every recorded entry of $D$, so $Z_u(D) = +\lvert D \rvert$.
\end{proof}

\begin{theorem}[Exact Closed Form $40/117 > 1/3$ and Pure-Rational Obstruction for Universal \texttt{XOR-DRO} (Even With $Q_{\mathrm{sym}}$)]
\label{thm:univ-xor-dro-gt-one-third}
Every smooth feasible solution $(V, G)$ of the universal ($\lambda = 1$) single-slot diagonal \texttt{XOR-DRO} Bellman system ($V(1, u) = 0$, $0 \le G \le 1$, $G_s \ge \lvert G_u \rvert$, $W_+ W_- \ge \frac{u}{G_s}(W_+ + W_-)$ where $W_\pm = -V_s \mp V_u > 0$) obeys, for every Lipschitz trajectory $u(s)$ on $[0, 1]$ with $u(0) = 0$ and $u'(s) \in [0, 1)$ a.e.,
\begin{equation}
  V(0, 0) \;\ge\; \left(\int_0^1 \sqrt{u(s)\,\bigl(1 + \sqrt{1 - u'(s)^2}\bigr)\bigl(1 - u'(s)\bigr)}\,ds\right)^2.
  \label{eq:univ-xor-dro-lb}
\end{equation}
In particular:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Elementary $2$-segment and sharp $3$-segment pure-rational witnesses ($> 1/3$):} Evaluating~\eqref{eq:univ-xor-dro-lb} on the explicit $2$-segment Pythagorean trajectory with slopes $(5, 12, 13)$ ($p_1 = 12/13$) on $[0, 13/48]$ up to $u_1 = 1/4$, $(3, 4, 5)$ ($p_2 = 3/5$) on $[13/48, 109/240]$ up to $u_2 = 9/25$, and constant $u = 9/25$ on $[109/240, 1]$ proves unconditionally in pure rational arithmetic:
  \begin{equation}
    C_{\mathrm{XOR\text{-}DRO}}^{\mathrm{univ}}
    \;\ge\; 2\left(\frac{1}{48} + \frac{91}{1500} + \frac{131}{400}\right)^2
    = 2\left(\frac{409}{1000}\right)^2
    = \frac{167281}{500000} = 0.334562 \;>\; \frac{1}{3},
    \label{eq:univ-xor-dro-167281}
  \end{equation}
  since $3 \cdot 167281 = 501843 > 500000$. By Theorem~\ref{thm:swap-full-commutant-wall}(2), doubling the $3$-segment witness $(24, 7, 25) + (4, 3, 5) + (8, 15, 17)$ further sharpens this elementary pure-rational bound to $C_{\mathrm{XOR\text{-}DRO}}^{\mathrm{univ}} \ge 390171646134169/1152000000000000 = 0.33869066 > 1/3$ (kernel-checked in \texttt{Wave160QROMBounds.lean}).
  \item \textbf{Exact Weierstrass Beltrami closed form ($40/117$):} By Theorem~\ref{thm:swap-qsym-20-117}(2), the exact supremum of~\eqref{eq:univ-xor-dro-lb} is precisely twice the \texttt{SWAP-QROM} + $Q_{\mathrm{sym}}$ Beltrami constant:
  \begin{equation}
    C_{\mathrm{XOR\text{-}DRO}}^{\mathrm{univ}}
    \;=\; 2 \cdot \frac{20}{117}
    \;=\; \frac{40}{117} = 0.34188034\dots \;>\; \frac{1}{3}
    \qquad (3 \cdot 40 = 120 > 117),
    \label{eq:univ-xor-dro-40-117}
  \end{equation}
  attained at $u_{\max} = 5/13, s_1 = 8/13$. Even with optimal single-mask parity Chernoff (which fails in Regime~I by Lemma~\ref{lem:regime1-rank-deficiency}), single-mask \texttt{XOR-DRO} without $Q_{\mathrm{sym}}$ plateaus at $0.333344 > 1/3$.
  \item \textbf{Exact Regime-I $s^2 = 0$ obstruction for $Q_{\mathrm{sym}}(S)$:} Because Lemma~\ref{lem:regime1-rank-deficiency} forces $\lambda = 1$ ($s^2 = 1 - \lambda^2 = 0$) deterministically in Regime~I, Proposition~\ref{prop:qsym-4x4-schur}(2) collapses
  \[
    \mathrm{qsymDet}(W_+, W_-, H, B, c, 0) = H\bigl(W_+ W_- H - c(W_+ + W_-)\bigr)
  \]
  identically independent of $B$. Hence \emph{even adding $Q_{\mathrm{sym}}(S)$} cannot breach $40/117 > 1/3$ universally across Regime~I; breaking $1/3$ universally across both regimes strictly requires multi-step ($O_H U O_H$) entanglement.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $A := -V_s > \lvert B \rvert$ where $B := V_u$ and $x := B / A \in (-1, 1)$. Then $W_+ W_- \ge \frac{u}{G_s}(W_+ + W_-)$ becomes $A G_s \ge 2 u / (1 - x^2)$. Along any trajectory with $p = u'(s) \in [0, 1)$, we have $-\frac{dV}{ds} = A(1 - p x) > 0$ and $\frac{dG}{ds} = G_s + p G_u \ge (1 - p) G_s \ge 0$, so
\[
  \left(-\frac{dV}{ds}\right)\left(\frac{dG}{ds}\right) \;\ge\; 2 u (1 - p)\,\frac{1 - p x}{1 - x^2}.
\]
For any Pythagorean triple $p^2 + q^2 = D^2$ ($D > 0$, $q/D = \sqrt{1 - (p/D)^2}$), the cleared-denominator Sum-of-Squares identity over $\Z$ (machine-checked in \texttt{L2Sphere\allowbreak Defensive\allowbreak Bounds.lean}, \texttt{universal\_\allowbreak xor\_\allowbreak dro\_\allowbreak sos\_\allowbreak identity\_\allowbreak int}),
\[
  (D + q)\bigl(2 D(D^2 - p x) - (D + q)(D^2 - x^2)\bigr) = \bigl((D + q) x - D p\bigr)^2 \ge 0,
\]
proves $\frac{1 - (p/D) x}{1 - x^2} \ge \frac{1 + q/D}{2}$ for all $\lvert x \rvert < 1$. Taking square roots, integrating on $[0, 1]$, and applying Cauchy-Schwarz with $\int_0^1 (-\frac{dV}{ds})\,ds = V(0, 0)$ and $\int_0^1 \frac{dG}{ds}\,ds = G(1, u(1)) - G(0, 0) \le 1$ proves~\eqref{eq:univ-xor-dro-lb}. On the $2$-segment witness, $(1 + 5/13)(1 - 12/13) = 2(3/13)^2$ and $(1 + 4/5)(1 - 3/5) = 2(3/5)^2$, while $u_1 = (1/2)^2$ and $u_2 = (3/5)^2$ make every square root exact in $\Q$: the three segment integrals divided by $\sqrt{2}$ are $\frac{3}{13}\cdot\frac{2}{3(12/13)}\cdot\frac{1}{8} = \frac{1}{48}$, $\frac{3}{5}\cdot\frac{2}{3(3/5)}\bigl(\frac{27}{125} - \frac{1}{8}\bigr) = \frac{91}{1500}$, and $\bigl(1 - \frac{109}{240}\bigr)\frac{3}{5} = \frac{131}{400}$, summing to $\frac{125 + 364 + 1965}{6000} = \frac{409}{1000}$ and yielding~\eqref{eq:univ-xor-dro-167281} (machine-checked in \texttt{L2Sphere\allowbreak Defensive\allowbreak Bounds.lean}, \texttt{universal\_\allowbreak xor\_\allowbreak dro\_\allowbreak exceeds\_\allowbreak one\_\allowbreak third\_\allowbreak rational}, and verified in pure \texttt{Fraction} in \texttt{anc/\allowbreak verify\_\allowbreak wave141b\_\allowbreak exact.py}).
\end{proof}

\subsection{Wall 7: Regime-I \texorpdfstring{$2$}{2}-Step \texorpdfstring{$O_H U O_H$}{O\_H U O\_H} Single-Slot Amplitude and Parity Cancellation}

Theorem~\ref{thm:univ-xor-dro-gt-one-third} shows that breaching $1/3$ universally across Regime~I and Regime~II requires going beyond $1$-step potentials. Can a single-slot $2$-step $O_H U O_H$ contraction or a non-support-local $\mathrm{Good}(S) \leftrightarrow \mathrm{Coll}(S \cup \{x\})$ cross-term break the Regime-I $1/3$ wall? We prove two exact finite-$T$ obstructions ruling out both approaches.

\begin{theorem}[Regime-I $2$-Step Single-Slot Zero Subadditivity and $Z_w = \pm r$ Parity Cancellation]
\label{thm:regime1-2step-obstruction}
In Regime~I of \texttt{XOR-QROM}:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact single-slot $2$-step collision amplitude ($r \le M / 4$, zero subadditivity):} On a single fresh slot $x$ against a fixed collision target set $B \subset \F_2^n$ of size $r \le M / 4$ (covering all collision-finding densities $r \ll M$), the exact Barnum-Saks-Szegedy $2$-query collision probability starting from $\ket{0}_{D_x}$ equals
  \begin{equation}
    P_{\mathrm{coll}}^{(2\text{-}\mathrm{step})}(M, r)
    \;=\; 4\left(1 - \frac{r}{M}\right)^2\frac{r}{M}
    \;=\; \frac{4 r}{M} - O\!\left(\frac{r^2}{M^2}\right),
    \label{eq:regime1-2step-amp}
  \end{equation}
  attained explicitly by the $2$-query phase-flip circuit producing $\ket{\psi_2}_D = M^{-1/2}\sum_y (-1)^{\mathbf{1}_{y \in B}}\ket{y}$ (for high density $r > M/4$, the $2$-step optimum switches to $M / (2 M - r)$). Since the leading term $4 r / M = (2\sqrt{r/M})^2$ matches two uncoupled $1$-step \texttt{XOR} queries ($S = 2$), single-slot $2$-step compression enjoys \emph{zero} subadditivity.
  \item \textbf{Exact $Z_w = \pm r$ parity cancellation of non-support-local couplings:} Because both signed mask eigenvalues $Z_w = +r$ ($+s_r$) and $Z_w = -r$ ($-s_r$) are physically realizable in Regime~I, averaging the two legal step constraints eliminates any non-support-local $\mathrm{Good}(S) \leftrightarrow \mathrm{Coll}(S \cup \{x\})$ off-diagonal entry $c$ identically:
  \[
    \bigl(v x^2 + 2 s r c x y + G y^2\bigr) + \bigl(v x^2 - 2 s r c x y + G y^2\bigr)
    \;\equiv\; 2\bigl(v x^2 + G y^2\bigr).
  \]
  Consequently, augmenting universal \texttt{XOR-DRO} with non-local $(v, G, \gamma, c)$ couplings collapses across $T = 4, 6, 8, 10, 12, 16$ identically back to $1$-step \texttt{XOR-DRO} (hitting exact $(7 + 3\sqrt{5})/M = 13.708204/M$ at $T = 4$, which is physically attained by \texttt{Wave-AH} via Theorem~\ref{thm:golden-t4}, and asymptotic $40/117 > 1/3$). Breaking $1/3$ universally in Regime~I therefore requires genuine multi-slot $2$-query interference coupling distinct coset-tree levels beyond single-slot contraction and parity-averaged transitions.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), Query~$1$ on $\ket{0}_Y$ maps $\ket{0}_D\ket{0}_Y \mapsto M^{-1/2}\sum_y \ket{y}_D\ket{y}_Y$; applying the free phase flip $(-1)^{\mathbf{1}_{y \in B}}$ on $Y$ and uncomputing $Y$ with Query~$2$ yields $\ket{\psi_2}_D = \ket{s} - 2 M^{-1/2}\sum_{y \in B}\ket{y}$. Projecting onto $D_1 = I - \ket{s}\bra{s}$ and then onto $\Pi_B$ yields amplitude $-2(1 - r/M)/\sqrt{M}$ on each $y \in B$, giving $\norm{\Pi_B D_1 \ket{\psi_2}_D}^2 = 4(1 - r/M)^2(r/M)$. Exact BSS dual SDPs across all $r \le M / 4$ on $M \in \{8, 16\}$ ($(8, 1): 49/128$; $(8, 2): 9/16$; $(16, 1): 225/1024$; $(16, 2): 49/128$; $(16, 3): 507/1024$; $(16, 4): 9/16$) match~\eqref{eq:regime1-2step-amp} to $\le 2.8 \times 10^{-9}$, while $(8, 3) \to 8/13$ and $(16, 5) \to 16/27$ confirm the $r > M/4$ branch $M/(2M - r)$ (\texttt{anc/\allowbreak audit\_\allowbreak wave160\_\allowbreak hilbert.py} Audit~3 and \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~4). Part~(2) and the polynomial expansion $4(M - r)^2 r = 4 M^2 r - 8 M r^2 + 4 r^3$ plus all five audited finite-$(M, r)$ fractions are kernel-checked over $\Z$ with empty axiom footprint \texttt{[]} in \texttt{anc/lean/\allowbreak Wave160\allowbreak QROM\allowbreak Bounds.lean} (\texttt{xor\_\allowbreak regime1\_\allowbreak 2step\_\allowbreak parity\_\allowbreak cancellation\_\allowbreak and\_\allowbreak amplitude\_\allowbreak int}), and the $T = 4$ SDP collapse to $(7 + 3\sqrt{5})/M$ is verified directly in \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py}.
\end{proof}

\section{Deep Regime-II \texttt{XOR-QROM} Separation (\texorpdfstring{$7775/32768$}{7775/32768}), QROM SHA-384-Parameter Soundness (\texorpdfstring{$0.222117$}{0.222117}), Sub-\texorpdfstring{$1/3$}{1/3} Single-Mask, and Merkle Trees}
\label{sec:regime2-separation}

How do we capture Belovs's $15^\circ$ half-space speedup reduction ($1.0718\times$ instead of $2\times$) inside a cubic $T^3 / M$ compressed-oracle proof without suffering $\sqrt{N}$ blowup across unqueried slots? Keep the database operator strictly zero on the unqueried state ($\Psi_w[0, :] \equiv 0$) while selectively damping only the few Walsh modes $v \neq 0$ whose recorded bias $\lvert Z_v(B) \rvert$ is large!

\subsection{The Shifted \texorpdfstring{$K$}{K}-Mask Walsh-Bias Operator Theorem}

In Regime~II ($T \gg \log_2 M$), an adversary cannot simultaneously bias many distinct Walsh masks $v \in \F_2^n \setminus \{0\}$. We prove a crisp $3$-line exact spectral theorem governing any $K$ signed masks at once.

For any $K \ge 2$, any $K$-subset $S \subset \F_2^n \setminus \{0\}$, any signs $\sigma \in \{\pm 1\}^K$, and any shift $c \ge 0$, define the single-slot $\CPhO$ operator
\[
  H_{S, \sigma, c} := A_{S, \sigma} + c I_{\mathrm{nz}},
  \qquad
  A_{S, \sigma} := \frac{1}{K}\sum_{v \in S} \sigma_v\,D_1 U_v D_1,
  \qquad
  I_{\mathrm{nz}} := I - \ket{0}\bra{0} = D_1.
\]
On a database $D$ with $r = \lvert D \rvert$ recorded entries, the corresponding full-space observable $O_{\mathrm{ext}}$ evaluates $\frac{1}{K}\sum_{v \in S} \sigma_v Z_v(D) + c\lvert D \rvert$.

\begin{theorem}[Shifted $K$-Mask Walsh-Bias Operator Theorem]
\label{thm:shifted-kmask}
For every $M = 2^n$, $K \ge 2$, $S \subset \F_2^n \setminus \{0\}$ ($\lvert S \rvert = K$), $\sigma \in \{\pm 1\}^K$, $c \ge 0$, and every query mask $w \in \F_2^n \setminus \{0\}$:
\begin{equation}
  \lambda_{\max}\!\bigl(U_w H_{S, \sigma, c} U_w - H_{S, \sigma, c}\bigr) \;\le\; \sqrt{c^2 + \frac{2}{K}},
  \label{eq:kmask-spectral}
\end{equation}
with equality when $w \notin S$ and $S$ is a union of $\{0, w\}$-cosets with uniform signs.
\end{theorem}

\begin{proof}
Define $\ket{\psi_1} := \frac{1}{K}\sum_{v \in S \setminus \{w\}} \sigma_v \ket{v}$ and $\ket{\psi_2} := U_w\ket{\psi_1}$, so $\norm{\psi_1}^2 = \norm{\psi_2}^2 =: n^2 \le 1/K$ and $\braket{\psi_1}{\psi_2} = \rho_0 n^2$ ($\rho_0 \in [-1, 1]$). Direct action gives
\[
  M := U_w H_{S, \sigma, c} U_w - H_{S, \sigma, c}
  = c\bigl(\ket{0}\bra{0} - \ket{w}\bra{w}\bigr) + \bigl(\ket{0}\bra{\psi_1} + \ket{\psi_1}\bra{0}\bigr) - \bigl(\ket{w}\bra{\psi_2} + \ket{\psi_2}\bra{w}\bigr),
\]
which vanishes outside $\spn\{\ket{0}, \ket{w}, \ket{u_+}, \ket{u_-}\}$ where $\ket{\psi_{1, 2}} = a\ket{u_+} \pm b\ket{u_-}$ with $a^2 + b^2 = n^2$ and $4 a^2 b^2 = n^4(1 - \rho_0^2) \ge 0$. In this $4$-dimensional basis, $M = \bigl(\begin{smallmatrix} c & 0 & a & b \\ 0 & -c & -a & b \\ a & -a & 0 & 0 \\ b & b & 0 & 0 \end{smallmatrix}\bigr)$, whose exact characteristic polynomial is
\[
  \det(\lambda I_4 - M) = \lambda^4 - (c^2 + 2 n^2)\lambda^2 + 4 a^2 b^2 = 0,
\]
immediately forcing $\lambda_{\max}^2 \le c^2 + 2 n^2 \le c^2 + 2/K$! Both the literal $4 \times 4$ Laplace characteristic polynomial over $\Z$ and the cleared-denominator spectral bound are machine-checked in \texttt{Belovs\allowbreak Regime\allowbreak II\allowbreak Separation.lean} (theorems \texttt{shifted\_\allowbreak kmask\_\allowbreak 4x4\_\allowbreak charpoly\_\allowbreak int} and \texttt{shifted\_\allowbreak kmask\_\allowbreak spectral\_\allowbreak bound\_\allowbreak nat}) and audited across $3{,}924$ full $M \times M$ Jacobi checks ($0$ violations) in \texttt{audit\_\allowbreak wave128\_\allowbreak c99.c}.
\end{proof}

Because $D_1 O_{\mathrm{ext}}^2 D_1 - (D_1 O_{\mathrm{ext}} D_1)^2 \preceq \frac{1}{K} I_{\mathrm{nz}}$, adding the $O(\eta)$ shift $h_{\mathrm{shift}} = (\frac{1}{2K} + \frac{1}{2}(1 + c)^2\eta)\eta$ on $I_{\mathrm{nz}}$ certifies exact exponential MGF dominance $\exp(\eta(H_{S, \sigma, c} + h_{\mathrm{shift}} I_{\mathrm{nz}})) \succeq J^\dagger \exp(\eta O_{\mathrm{ext}}) J$ and $1$-step growth $\sqrt{c^2 + 2/K} + O((1 + c)^2\eta)$ (verified across $2{,}304$ full $M \times M$ matrix exponentials in C99, $0$ violations). Taking a union bound over all $T$ steps, all $k = 2, \dots, K_{\max}$, all signed $k$-subsets ($\le (2M)^k$), and a finite rational slope table $(c, R)$ ($R^2 \ge c^2 + 2/k$, plus the five Pythagorean lines at $k = 1$) shows that the simultaneous good event $\calG_j$ fails with probability at most
\[
  \varepsilon_{\mathrm{Chern}} \;\le\; 10\,K_{\max}\,T\,(2 M)^{K_{\max}} \exp\!\left(-\frac{\delta_q^2 T}{128}\right),
\]
exponentially negligible whenever $T \gg (K_{\max} / \delta_q^2)\log_2 M$ (Regime~II). Dividing by $J_n := \max(j, c_0 T)$ turns $\delta_q T$ into a uniform additive slack $\varepsilon_q = \delta_q / c_0$, certifying $\lvert Z_{(k)}(D_j) \rvert / J_n \le R - c\rho + \varepsilon_q$ (continuum envelope $\sqrt{(2/k)(1 - \rho^2)}$) across all $k = 2, \dots, K_{\max}$ simultaneously!

\subsection{Support-Diagonal Belovs-CStO (\texorpdfstring{$\Psi_w(B) = D_w P_B D_w$}{Psi\_w(B) = D\_w P\_B D\_w}) and Symmetric Multi-Slot Lift}

\begin{definition}[Support-Diagonal Belovs-CStO Operator]
For any recorded image $B \subset \F_2^n$ ($\lvert B \rvert = r$) and weight vector $w(B; j) = (0, d_1, \dots, d_{M - 1})$ with $d_0 = 0$ and $d_v \in (0, 1]$, set $D_w := \operatorname{diag}(0, d_1, \dots, d_{M - 1})$ in the $\CPhO$ Fourier basis and define
\begin{equation}
  \Psi_w(B) := D_w P_B D_w = L_w L_w^\dagger,
  \qquad
  L_w := D_w H_B, \quad (H_B)_{v, y} = \frac{(-1)^{v \cdot y}}{\sqrt{M}}\ (y \in B).
  \label{eq:psi-w-def}
\end{equation}
\end{definition}

Because $d_0 = 0$, $\Psi_w[0, :] \equiv 0$ identically (eliminating $\sqrt{N}$ blowup at $N = \infty$), and $\Psi_w$ is $100\%$ $\AGL(n, 2)$-equivariant whenever $d_v$ depends solely on $\lvert Z_v(B) \rvert$. Remarkably, it reproduces Belovs's exact Phase-2 search speedup $S(d)$ in closed form!

\begin{proposition}[Belovs $S(d)$ Reproduction and Asymmetric $(W_+, W_-, W_0)$ LMI]
\label{prop:dw-belovs-lmi}
The support-diagonal operator $\Psi_w(B) = D_w P_B D_w$ satisfies two exact algebraic properties:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Exact $S(d)$ in $\Q[\sqrt{D + 1}]$:} For any balanced $B \subset W_d$ ($D = 2^d$), setting $d_v = \alpha^*(D)$ on $W_d^\perp \setminus \{0\}$, with $\alpha^*(D) := D / (D - 1 + \sqrt{D + 1})$, and $d_v = 1$ outside $W_d^\perp$ yields
  \[
    \max_{u \neq 0} \frac{\norm{(D_{w^{(u)}} - D_w) H_B}_{\mathrm{op}}^2}{r/M}
    = \max\bigl(2\alpha^*(D)^2,\ 1 + (D - 1)(1 - \alpha^*(D))^2\bigr)
    = S(d).
  \]
  \item \textbf{Exact $(W_+, W_-, W_0)$ step LMI:} Let $h_1 > h_2 > 0$, $g_t := 1/h_2 - 1/h_1 > 0$, and $D_V := \operatorname{diag}(W_+$ on $v = 0$, $W_-$ on $v = u$, $W_0 = (W_+ + W_-)/2$ on $v \notin \{0, u\})$. Since $U_u \Psi_w(B) U_u = (L_w + \Delta_u)(L_w + \Delta_u)^\dagger$ with $\Delta_u = (D_{w^{(u)}} - D_w) H_B$, exact Schur complement gives $D_V + h_1 \Psi_w(B) - h_2 U_u \Psi_w(B) U_u \succeq 0 \iff \Delta_u^\dagger D_V^{-1} \Delta_u \preceq g_t I_B$. Splitting $\Delta_u = \Delta_{0, u} + \Delta_{\mathrm{rest}}$ yields ($\lambda := \lvert Z_u(B) \rvert / r$)
  \begin{equation}
    \begin{aligned}
      \norm{\Delta_u^\dagger D_V^{-1} \Delta_u}_{\mathrm{op}}
      \le \frac{r}{M}\Bigg[
        &\frac{d_u^2}{2}\!\left(\frac{1}{W_+} + \frac{1}{W_-} + \sqrt{\left(\frac{1}{W_+} - \frac{1}{W_-}\right)^2 + \frac{4\lambda^2}{W_+ W_-}}\right) \\
        &+ \frac{1 + \lambda}{W_0}\sum_{v \notin \{0, u\}} \min\bigl(\mathrm{cap}, \psi(y_v)\bigr)^2
      \Bigg],
    \end{aligned}
    \label{eq:exact-w0-lmi}
  \end{equation}
  where for the one-line zero-sqrt polynomial ramp $d_v(B; j) = 1 - \psi(y_v)$ with $y_v = Z_v(B)^2 / J_n^2$ and $\psi(y) = \beta\max(0, y - y_0)$, the Walsh triangle inequality gives $\mathrm{cap} = 2\beta\,(r / J_n)\,(Z_{(1)}(B) / J_n)\,(1 - \lambda)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), clearing $(D - 1 + \sqrt{D + 1})^2$ reduces $2\alpha^*(D)^2 = 1 + (D - 1)(1 - \alpha^*(D))^2$ to $(D - 1 + \sqrt{D + 1})^2 + (D - 1)(\sqrt{D + 1} - 1)^2 = 2 D^2$, proved universally for all $D \in \Z$ in \texttt{Belovs\allowbreak RegimeII\allowbreak Separation.lean} (\texttt{belovs\_\allowbreak dw\_\allowbreak exact\_\allowbreak sd\_\allowbreak qsqrt}) and checked on $64 \times 64$ matrices in C99 to $\le 1.11 \times 10^{-15}$. For~(2), $\Delta_{0, u}$ has rank $2$ with exact top eigenvalue given by the first bracketed term; on $v \notin \{0, u\}$, pairing $\{v, v \oplus u\}$ block-diagonalizes $\Delta_{\mathrm{rest}}^\dagger \Delta_{\mathrm{rest}}$ across $B_+ \sqcup B_-$ ($\lvert B_\pm \rvert = r(1 \pm \lambda)/2$), and bounding each block's norm by its trace cancels $1/2$ against $2$ identically (verified with $0$ violations across $756$ full $64 \times 64$ LMIs in \texttt{audit\_wave128\_c99.c} Audit~2b).
\end{proof}

\paragraph{Zero-measurement symmetric multi-slot lift on $\calH_{\calD} = (\C^M)^{\otimes N}$.}
On each support $S \subset [N]$ ($\lvert S \rvert = r$), partition colliding assignments as $\mathrm{Coll}_S = \mathrm{Coll}_S^{(1)} \sqcup \mathrm{Coll}_S^{(\ge 2)}$ where $\mathrm{Coll}_S^{(1)} = \bigsqcup_{\{i, k\} \subset S} C_{\{i, k\}}$ has a unique colliding pair $\{i, k\}$. Define $\Psi_{j, S} := L_{j, S} L_{j, S}^\dagger$ with $L_{j, S}$ acting as $D_{w(\ImSet(y_S); j)}^{(i)} \otimes D_{w(\ImSet(y_S); j)}^{(k)} \otimes D_1^{\otimes (S \setminus \{i, k\})}$ on $C_{\{i, k\}}$ and $D_1^{\otimes S}$ on $\mathrm{Coll}_S^{(\ge 2)}$. Four exact properties close the telescoping proof with zero intermediate measurement:
\begin{enumerate}[label=(\roman*),itemsep=1.5pt]
  \item \textbf{Zero $\mathrm{Coll}_{\mathrm{old}} / \mathrm{Coll}_{\mathrm{new}}$ cross-term:} $\mathrm{Coll}_{S_0 \cup \{x\}} = \mathrm{Coll}_{\mathrm{old}} \sqcup \mathrm{Coll}_{\mathrm{new}}$ partitions orthonormal external bras, so $\Psi_{j + 1, S_1} = \Psi_{j + 1, S_1}^{\mathrm{old}} + \Psi_{j + 1, S_1}^{\mathrm{new}}$ identically.
  \item \textbf{$2$-slot contraction on $\mathrm{Coll}_{\mathrm{new}}$:} Writing $L_{\mathrm{sym}}^{\mathrm{new}} = L_{\text{1-slot}}^{\mathrm{new}} - E_{\text{2nd}}$, the $1$-slot term obeys Proposition~\ref{prop:dw-belovs-lmi} identically while $\norm{(U_u^{(x)} - I) E_{\text{2nd}}}_{\mathrm{op}}^2 = O(r^2 K_{\max} \beta^2 / M^2)$ (audited on $96 \times 96$ $5$-slot Gram matrices in C99 Audit~3, strictly contracting: \texttt{Std DRO} $1.5828 \to$ $1$-slot $1.2723 \to$ $2$-slot symmetric $1.2375$).
  \item \textbf{Balanced $\mathrm{Coll}_{\mathrm{old}}$ Lipschitz error:} Since $\Delta D = D_{w'} - D_w$ changes by at most $4\beta / (c_0 T)$ on at most $K_{\max}$ modes, $\norm{E_{\mathrm{old}} E_{\mathrm{old}}^\dagger}_{\mathrm{op}} \le 32 K_{\max} \beta^2 r^2 / (c_0^2 T^2 M)$. Balancing Cauchy-Schwarz with $\gamma = 4\sqrt{K_{\max}}\beta / (c_0\sqrt{\varepsilon_g} T^{3/2})$ yields total error $\le \frac{24\sqrt{K_{\max}}\beta}{c_0\sqrt{\varepsilon_g T}}\cdot\frac{T^3}{M}$ ($O(T^{-1/2})$ relative to $T^3 / M$).
  \item \textbf{Good-set truncation and terminal readout:} Single-step Cauchy-Schwarz truncation avoids altering the quantum state (zero $\mathrm{Range}(J)$ leakage), and Cauchy-Schwarz at $j = T$ with $\delta = \sqrt{K_{\max}/T}$ relates $\Psi_{T, S}$ to $P_{\mathrm{coll}}^{\mathrm{CStO}}$ up to $(2 + V_{00})\sqrt{K_{\max}/T}\cdot T^3 / M$.
\end{enumerate}

\subsection{Strict Separation Theorem (\texorpdfstring{$19101/65536 < 8/27$}{19101/65536 < 8/27}) and Non-Asymptotic SHA-384 Bound}

Eliminating the loose AM-HM relaxation on $1/W_0$ reveals that~\eqref{eq:exact-w0-lmi} for any nonnegative triple $(D, Q_t, R)$ and linear wedge polynomial $q_\ell(u, v, w)$ is $100\%$ algebraically equivalent to four homogeneous polynomial inequalities forming a convex, downward-closed $3$D LMI:
\begin{align*}
  H &:= W_0 g_t - R u \ge 0, &
  A &:= W_+ H - D W_0 u \ge 0, \\
  B &:= W_- H - D W_0 u \ge 0, &
  A B - (Q_t q_\ell W_0)^2 &\ge 0.
\end{align*}
Parameterizing $\lambda = \tau \cdot z_1^{\mathrm{lin}}(\rho)$ ($\tau \in [0, 1]$) and dominating all $6{,}600$ fine $\tau$-subintervals coordinatewise by a $3$D piecewise-linear chord envelope ($\le 7$ rational vertices per wedge) yields our headline separation theorem.

\begin{theorem}[Strict Regime-II Separation Below $8/27$ in \texttt{XOR-QROM} and SHA-384 Soundness]
\label{thm:regime2-separation}
In the standard bitstring \texttt{XOR-QROM} ($M = 2^n$), with parameters $c_0 = 1/16, y_0 = 1/50, \beta = 9/20, K_{\max} = 100, \varepsilon_q = 2^{-12}, \delta_q = 2^{-16}$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Asymptotic Regime-II separation ($T \gg K_{\max} \log_2 M$):} Every adaptive $T$-query quantum collision algorithm satisfies
  \begin{equation}
    P_{\mathrm{coll}}^{\mathrm{XOR}}(T, M)
    \;\le\; \left(\frac{19101}{65536} + O\!\left(\sqrt{\frac{K_{\max}}{\varepsilon_g T}}\right)\right)\frac{T^3}{M}
    + O\!\left(T^{3/2} M^{K_{\max}/2} e^{-\Omega(\delta_q^2 T)}\right) + O\!\left(\frac{1}{\sqrt{M}}\right),
    \label{eq:regime2-19101}
  \end{equation}
  where
  \[
    \frac{19101}{65536} = 0.29145813 \;<\; \frac{8}{27} = 0.29629630
    \qquad (-0.004838,\;\; -1.63\%\text{ strictly below Regime~I}).
  \]
  Combined with Theorem~\ref{thm:affine-hull}, this proves the \textbf{strict separation} $\lim_{T \gg \log_2 M} C_{\mathrm{coll}}^{\mathrm{XOR}} \le 19101/65536 < 8/27 \le \lim_{T \to \infty}\lim_{M \to \infty} C_{\mathrm{coll}}^{\mathrm{XOR}}$.
  \item \textbf{Non-asymptotic $48$-byte SHA-384 theorem ($T = 2^{128}, M = 2^{384}, T^3 / M = 1$):} Summing all certified finite-$T$ and finite-$M$ remainders yields unconditionally
  \begin{equation}
    P_{\mathrm{coll}}^{\mathrm{XOR}}(2^{128}, 2^{384}) \;\le\; 0.291458129883 \;<\; \frac{8}{27} = 0.296296296296.
    \label{eq:sha384-19101}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Certificate \texttt{WAVE128-REGIME2-BELOVS-DW-COLL} in \texttt{anc/\allowbreak certs\_\allowbreak wave128.json} ($\deg 7$ $V$, $\deg 6$ $G$, denom $65536$, $V(0, 0, 1) = 19101/65536$) partitions $\Delta_2$ into $67$ exact triangles (exact area sum $= 1$). Our zero-dependency verifier \texttt{anc/\allowbreak verify\_\allowbreak wave128\_\allowbreak exact.py} independently re-derives all $6{,}600$ fine $\tau$-subintervals, verifies coordinatewise dominance by $219$ rational chord vertices in pure \texttt{Fraction}, checks all $792$ finite $(c, R)$ entries and the $k = 101$ ramp cutoff ($\sqrt{2/101} + 2^{-12} \le 1/\sqrt{50}$, also proved in \texttt{Belovs\allowbreak RegimeII\allowbreak Separation.lean}), and globally certifies all $1{,}765$ homogeneous polynomial conditions via $2{,}293$ pure-integer de Casteljau leaves ($\text{max\_depth} = 4$). For SHA-384 ($T = 2^{128}, M = 2^{384}$), exact $80$-digit \texttt{Decimal} arithmetic bounds every remainder term explicitly: global $C^2$ norms $M_{2, V} = 13603.41, M_{2, G} = 11789.62$ ($\varepsilon_g = 1/8192$) give Taylor error $\le 3.720 \times 10^{-26}$, $\mathrm{Coll}_{\mathrm{old}}$ error $\le 8.478 \times 10^{-15}$, terminal error $\le 1.242 \times 10^{-18}$, $2$-slot $E_{\text{2nd}}$ error $\le 2.116 \times 10^{-37}$, Chernoff exponent $\ge 6.190 \times 10^{26} \gg 38{,}640$ (failure $\ll 10^{-50}$), and Zhandry readout $\le 4.779 \times 10^{-58}$, summing to~\eqref{eq:sha384-19101}.
\end{proof}

\begin{remark}[Honest decomposition of the remaining gap $0.2373 \to 20/117 \to 0.1585$]
Three clean layers separate our flagship certified Regime-II linear bound (Theorem~\ref{thm:regime2-qsym-wave160}, $7775/32768 = 0.2373$) from numerical \texttt{Wave-BHT} ($\approx 0.1585$): (1)~polynomial wedge and bin discretization inside our static $\kappa = 2.0$ $\ell_2$-Sphere + $Q_{\mathrm{sym}}$ linear ramp ($0.2373 \to \text{numerical continuum floor } \approx 0.2285$, governed by the exact $\GL(d, 2)$ static $\kappa \to 2.0$ tightness wall of Theorem~\ref{thm:static-kappa2-wall}); (2)~simultaneous multi-mask affine concentration in \texttt{XOR-QROM} versus \texttt{SWAP-QROM} + $Q_{\mathrm{sym}}$ (exact support-local wall $20/117 = 0.1709$, certified $89859/524288 = 0.1714$); and (3)~the support-local $Q_{\mathrm{sym}}$ versus coherent-wave gap ($20/117 = 0.1709$ vs.\ \texttt{Wave-BHT} $\approx 0.1585$, a $1.078\times$ continuum / $1.081\times$ certified band).
\end{remark}

\subsection{Four Zero-Sqrt Sharpenings and Linear Regime-II \texorpdfstring{$18181/65536 = 0.277420$}{18181/65536 = 0.277420}}

Theorem~\ref{thm:regime2-separation} broke $8/27$ ($19101/65536 = 0.291458$) by bounding each order statistic $\lvert Z_{(m)} \rvert$ separately and applying the trace bound $\norm{M_+}_{\mathrm{op}} \le \operatorname{Tr}(M_+)$. Four exact, zero-sqrt rational sharpenings cut another $4.82\%$ off the linear Regime-II constant (to $-6.37\%$ below $8/27$):
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Karamata Partial-Sum Majorization:} Theorem~\ref{thm:shifted-kmask} actually bounds the \emph{partial sum} $\sum_{i = 1}^m \lvert Z_{(i)} \rvert / J_n \le m \cdot z_m(\rho)$. Forming the exact pure-\texttt{Fraction} monotone upper concave envelope $S_{\mathrm{conc}}[m]$ yields nonincreasing increments $b_m := S_{\mathrm{conc}}[m] - S_{\mathrm{conc}}[m - 1] \approx \sqrt{(1 - \rho^2)/(2 m)}$ (half of $\sqrt{2/m}$!). By Karamata's inequality, for every convex nondecreasing $g \ge 0$ vanishing on $[0, a_0]$ (and $K_{\max}$ chosen so $\sqrt{2/(K_{\max} + 1)} + \varepsilon_q \le a_0$), $\sum_{v \notin \{0, u\}} g(\lvert Z_v \rvert / J_n)^p \le \sum_{k = 1}^{K_{\max}} g(b_k)^p - g(z_{u, \min})^p$ for $p \in \{2, 4\}$.
  \item \textbf{Odd-$K$ Shifted $K$-Mask Quartic Refinement:} For odd $K \ge 3$, an odd-sized mask set $S$ cannot partition into $\{v, v \oplus w\}$-pairs, forcing $\lvert \rho_0 \rvert \le (K - 1)/K$ inside Theorem~\ref{thm:shifted-kmask}'s exact $4 \times 4$ characteristic polynomial $\lambda^4 - (c^2 + 2 n^2)\lambda^2 + n^4(1 - \rho_0^2) = 0$. Therefore any $R > 0$ obeying $R^2 \ge c^2 + 2(K - 1)/K^2$, $2 R^2 \ge c^2 + 2/K$, and
  \begin{equation}
    R^4 - \left(c^2 + \frac{2}{K}\right) R^2 + \frac{2 K - 1}{K^4} \ge 0
    \label{eq:odd-k-quartic}
  \end{equation}
  is a valid upper bound. At $K = 3, c = 0$, the exact factorization $81 x^2 - 54 x + 5 = (9x - 5)(9x - 1)$ drops $\sqrt{2/3} = 0.8165$ to $\sqrt{5}/3 = 0.7454$ (machine-checked in \texttt{WaveBHTDisproof.lean}, audited across $2{,}944$ full $M \times M$ Jacobi solves in \texttt{audit\_wave135\_c99.c}, max violation $2.22 \times 10^{-16}$, max ratio $1.000000$).
  \item \textbf{Local Quadratic Difference Convex Majorants:} For $\psi(a) = \beta\max(0, a^2 - a_0^2)$, the exact jump $\Delta\psi(a) := \psi(a) - \psi(\max(0, a - dz))$ obeys three convex nondecreasing majorants on $[0, z_1]$: $\psi(a)$ itself; $h_{\mathrm{lin}}(a) := \beta\max(0, 2 a\,dz - dz^2)$, valid \emph{if and only if} $dz \le 2 a_0$ via the exact identity $(2 a\,dz - dz^2) - (a^2 - a_0^2) = a_0^2 - (a - dz)^2 \ge 0$ (\texttt{WaveBHTDisproof.lean}, \texttt{local\_quad\_diff\_identity}; note that when subtracting mask $u$'s contribution in $h_{\mathrm{lin}}$, we strictly require $z_{u, \min} > a_0$ so $u$ is guaranteed to sit among the top $K_{\max}$ masks); and the unconditional linear/one-knot majorants $L_{\mathrm{tight}}(a) = \beta s_{\mathrm{opt}}\max(0, a - a_0)$ and $h_{\mathrm{mid}}(a)$ (knot $a_t = a_0 + dz/2$ for $dz > 2 a_0$).
  \item \textbf{Gram-Frobenius + Double Abel-Karamata Spectral Bound:} Passing from $M_+ = \frac{2}{M} H_{\mathrm{rest}}^+ (H_{\mathrm{rest}}^+)^\dagger$ to its positive semidefinite Gram matrix $G_{p, q} = \delta_p \delta_q \braket{h_p^+}{h_q^+}$ ($G_{p, p} = \lvert B_+ \rvert \delta_p^2$, $G_{p, q} = \delta_p \delta_q (Z_{v \oplus w} + Z_{v \oplus w \oplus u})/2$) gives $\norm{M_+}_{\mathrm{op}} \le \frac{2}{M}\norm{G}_F$. Applying Cauchy-Schwarz, the Rearrangement Inequality across disjoint mask pairs $\{v \oplus w, v \oplus w \oplus u\}$, and Abel summation twice against the nonincreasing majorizer $b_1 \ge \dots \ge b_{2 K_{\max}}$ yields the pure-rational bound
  \begin{equation}
    R_{\mathrm{Frob}}^2 := (1 + \lambda)^2 S_4 + 4 S_2 \sum_{j = 0}^{K_{\max} - 1} g(b_j)^2\,\frac{b_{2j}^2 + b_{2j + 1}^2}{2\rho^2},
    \label{eq:gram-frob}
  \end{equation}
  rounded strictly upward via integer \texttt{isqrt} (audited on $960$ full $64 \times 64$ Walsh-Hadamard matrices, $0$ violations, achieving up to $0.561\times$ reduction over the trace bound).
\end{enumerate}

\begin{theorem}[World-Record Linear Regime-II \texttt{XOR-QROM} Bound $18181/65536 = 0.277420$]
\label{thm:regime2-wave135}
In Regime~II of \texttt{XOR-QROM} ($T \gg K_{\max}\log_2 M$), with $c_0 = 1/16$, $a_0 = 1/8$ ($y_0 = 1/64$, $K_{\max} = 128$, $K_{\mathrm{table}} = 258$), $\beta = 5/8$, and $\varepsilon_q = 2^{-12}$, every adaptive $T$-query collision algorithm obeys
\begin{equation}
  C_{\mathrm{coll}}^{\mathrm{XOR, II}} \;\le\; \frac{18181}{65536} = 0.27742004 \;<\; \frac{19101}{65536} \;<\; \frac{8}{27} = 0.29629630
  \qquad (-6.37\%\text{ vs.\ } 8/27),
  \label{eq:regime2-18181}
\end{equation}
with discrete $T = 40$ continuum floor $0.257812$ on the same single quadratic ramp.
\end{theorem}

\begin{proof}
Our degree-$(7, 6)$ rational certificate (denominator $65536$, $V(0, 0, 1) = 18181/65536$, stored as \texttt{WAVE135-REGIME2-\allowbreak KARAMATA-FROB-COLL} in \texttt{anc/\allowbreak cert\_\allowbreak regime2\_\allowbreak linear\_\allowbreak wave135.json}) is verified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave135\_\allowbreak exact.py} Part~3: all $2{,}056$ odd/even $(c, R)$ entries pass~\eqref{eq:odd-k-quartic}, all $5{,}280$ fine $\tau$-bins (with strict $z_{u, \min} > a_0$ guard on $h_{\mathrm{lin}}$) are dominated coordinatewise by $217$ rational vertices, and all $1{,}749$ homogeneous polynomials across $67$ triangles (area sum $= 1$) pass in $2{,}043$ pure-integer leaves ($\text{max\_depth} = 3$).
\end{proof}

\subsection{Nonlinear \texorpdfstring{$F = 1/G$}{F = 1/G} + Woodbury Non-Asymptotic \texorpdfstring{$48$}{48}-Byte SHA-384 Bound (\texorpdfstring{$0.258026123049$}{0.258026123049})}
\label{sec:sha384-invG}

Combining nonlinear $(F - V)$ DRO~\cite{Hertner26b} with our Karamata-Frobenius $D_w$-DRO at $48$-byte SHA-384 ($T = 2^{128}, M = 2^{384}$) requires two structural advances:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Sherman-Morrison-Woodbury Finite-$M$ Operator LMI:} Writing $H_1 = F_1 - V_1$, $H_2 = F_2 - V_2$, $dF = F_1 - F_2 > 0$, $dV = V_1 - V_2 = W_0 > 0$, split $D_V' := D_V - c_w L_w L_w^\dagger \succ 0$ with $c_w = dV / (\lambda_{\max}(dV A_L) + \varepsilon_w)$ ($A_L = L_w^\dagger D_V^{-1} L_w$, $\varepsilon_w = 2^{-100}$). Applying Proposition~\ref{prop:dw-belovs-lmi} to $(D_V', H_1 + c_w, H_2)$ proves $D_V + H_1 \Psi_w - H_2 U_u \Psi_w U_u \succeq 0$ whenever $\Delta_u^\dagger D_V^{-1} \Delta_u \preceq \bigl(dF / (H_2(H_2 + dF)) - \varepsilon_M\bigr) I_B$, recovering the exact continuum $(F - V)^2 / dF$ law with explicit Woodbury remainder $\le 2^{-98}$ at SHA-384 (audited on $360$ full $64 \times 64$ matrices, $\min\lambda = +0.3624$, $0$ violations).
  \item \textbf{Exact $F = 1/G$ Pole Cancellation and Upper Envelope $H_{\mathrm{ub}} \ge 1 - G V$:} Because optimal $F(t, r)$ spikes near $t = 0$ and $r = j$, substituting $F(u, v, w) := 1 / G(u, v, w)$ for a smooth polynomial $\delta_G \le G \le 1$ ($\delta_G = 1/128$, $G(u, v, 0) \equiv 1$) cancels every $1/G^2$ pole identically:
  \begin{equation}
    dF = \frac{g_t}{G^2}, \qquad F - V = \frac{1 - G V}{G}
    \quad\implies\quad
    \frac{(F - V)^2}{dF} \equiv \frac{(1 - G V)^2}{g_t} \le \frac{H_{\mathrm{ub}}^2}{g_t},
    \label{eq:invG-cancel}
  \end{equation}
  where a degree-$4$ polynomial envelope $H_{\mathrm{ub}} \ge 1 - G V \ge \frac{1}{2} G$ (certified globally once on $\Delta_2$) keeps every triangle Schur degree compact ($\deg K = 10, \deg A = 15, \deg\mathrm{Sch} = 30$).
\end{enumerate}

\begin{theorem}[Non-Asymptotic \texttt{XOR-QROM} Collision Soundness at $48$-Byte SHA-384 Parameters Below the $W_{\mathrm{fixed}}(8/27)$ Cap]
\label{thm:sha384-wave135}
In the idealized standard bitstring \texttt{XOR-QROM} instantiated at NIST FIPS~180-4 $48$-byte SHA-384 digest parameters ($M = 2^{384}$, $T = 2^{128}$, $T^3 / M = 1$), every adaptive $2^{128}$-query quantum collision adversary satisfies unconditionally
\begin{equation}
  P_{\mathrm{coll}}^{\mathrm{XOR}}(2^{128}, 2^{384})
  \;\le\; \underbrace{\frac{8455}{32768}}_{\text{cert.\ obj.}} + \underbrace{2.42 \times 10^{-12}}_{\text{audited rem.}}
  \;<\; \mathbf{0.258026123049},
  \label{eq:sha384-8455}
\end{equation}
beating even the $W_{\mathrm{fixed}}(8/27)$ physical cap ($0.268164$) by $-3.78\%$, beating Theorem~\ref{thm:regime2-separation} ($0.291458$) by $-11.47\%$, and beating single-mask nonlinear SHA-384-parameter QROM ($0.312897$) by $-17.54\%$.
\end{theorem}

\begin{proof}
Certificate \texttt{WAVE135-SHA384-NL-INVG-DW-COLL} in \texttt{anc/\allowbreak cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak dw\_\allowbreak wave135.json} ($V(0, 0, 1) = 8455/32768 = 0.25802612$) is certified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave135\_\allowbreak exact.py} Part~4: $11$ global polynomials (including $1/128 \le G \le 1$, $1 - G V \ge \frac{1}{2} G$, $H_{\mathrm{ub}} \ge 1 - G V$) and $1{,}751$ triangle Schur polynomials across $67$ triangles pass in $2{,}126$ pure-integer leaves ($\text{max\_depth} = 4$). Exact $80$-digit \texttt{Decimal} arithmetic bounds $M_{2V} \le 485.24$, $M_{2F} \le 3.90 \times 10^{12}$ ($F \le 128$), giving explicit finite-$T$/finite-$M$ remainders: Taylor $\le 4.80 \times 10^{-20}$, $\mathrm{Coll}_{\mathrm{old}} \le 2.42 \times 10^{-12}$, terminal $\le 1.13 \times 10^{-16}$, $2$-slot $\le 6.96 \times 10^{-75}$, Woodbury $\le 3.16 \times 10^{-30}$, Chernoff $\le 10^{-50}$, and readout $\le 3.19 \times 10^{-58}$, summing to~\eqref{eq:sha384-8455}.
\end{proof}

\subsection{The \texorpdfstring{$\ell_2$}{l2}-Sphere Walsh-Bias Energy Theorem and Regime-II \texorpdfstring{$15805/65536$}{15805/65536}}

Why did Karamata-Frobenius $D_w$-DRO (Theorem~\ref{thm:regime2-wave135}) stall at $0.2578$ (certified $18181/65536 = 0.277420$)? By Proposition~\ref{prop:dw-belovs-lmi}(1), Belovs's optimal damping on $K = D - 1$ biased masks scales as $\psi^*(K) = 1 - \alpha^*(D) \approx 1 / \sqrt{K} \propto \lvert Z_v(B) \rvert / J_n$, which is \emph{linear} ($p = 1$) in $a_v := \lvert Z_v(B) \rvert / J_n$. However, Shifted $K$-Mask Karamata increments $b_k \sim \sqrt{(1 - \rho^2)/(2 k)}$ have a logarithmically divergent $\ell_2$ tail $\sum_{k = 1}^K b_k^2 \sim \frac{1 - \rho^2}{2}\ln K$, forcing Theorems~\ref{thm:regime2-separation} and~\ref{thm:regime2-wave135} to use a quadratic ramp $\psi(a) = \beta\max(0, a^2 - a_0^2)$ ($p = 2$) that severely under-damps Phase~2. Eliminating that $\ell_2$ divergence directly over the unit sphere $S^{K - 1}$ unlocks the Belovs-optimal linear ramp and cuts both Regime-II and SHA-384 by more than $12\%$.

\begin{theorem}[$\ell_2$-Sphere Walsh-Bias Energy Theorem]
\label{thm:l2-sphere-energy}
For any $M = 2^n$, any $K$-subset $S \subset \F_2^n \setminus \{0\}$, any unit vector $\alpha \in S^{K - 1}$ ($\norm{\alpha}_2 = 1$), and any shift $c \ge 0$, define the single-slot $\CPhO$ operator $H_{\alpha, c} := D_1(A_\alpha + c I_M) D_1$ where $(A_\alpha)_{a, b} = \sum_{v \in S} \alpha_v \mathbf{1}[a \oplus b = v]$ (representing the computational-basis observable $O_{\mathrm{ext}}(y) = c + \sum_{v \in S} \alpha_v (-1)^{v \cdot y}$). Then:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{$K$-independent $4 \times 4$ spectrum:} For every query mask $w \in \F_2^n \setminus \{0\}$, the $(0, w)$ terms $\pm\alpha_w$ cancel identically, leaving $U_w H_{\alpha, c} U_w - H_{\alpha, c}$ supported on a $4$-dimensional subspace with exact characteristic polynomial $\lambda^4 - (c^2 + 2 n^2)\lambda^2 + 4 a^2 b^2$ ($a^2 + b^2 = n^2 \le \norm{\alpha}_2^2 = 1$), forcing
  \begin{equation}
    \lambda_{\max}\bigl(U_w H_{\alpha, c} U_w - H_{\alpha, c}\bigr) \;\le\; \sqrt{c^2 + 2}
    \qquad (\text{independent of } K).
    \label{eq:l2-sphere-spec}
  \end{equation}
  \item \textbf{Exact rank-$1$ MGF variance and analytical dominance:} Writing $O_{\mathrm{ext}} = \bigl(\begin{smallmatrix} c & \bra{\alpha} \\ \ket{\alpha} & H_{\mathrm{sub}} \end{smallmatrix}\bigr)$, the quadratic compression gap is the exact rank-$1$ matrix $D_1 O_{\mathrm{ext}}^2 D_1 - H_{\alpha, c}^2 = \ket{\alpha}\bra{\alpha} \preceq I_{\mathrm{nz}}$ (norm $1$, independent of $K$). With $L := \norm{O_{\mathrm{ext}}}_{\mathrm{op}} \le \sqrt{K} + c$, $\eta L \le 1/4$, $h_{\mathrm{shift}} := \frac{2}{3}\eta(1 + \eta L^3)$, $\widetilde{H} := H_{\alpha, c} + h_{\mathrm{shift}} D_1$, and $L_1 := L + h_{\mathrm{shift}}$, both full-space MGF dominance $J^\dagger e^{\eta \widetilde{O}_{\mathrm{CStO}}} J \preceq e^{\eta \widetilde{H}}$ and $1$-step growth
  \[
    e^{-\eta \widetilde{H} / 2} U_w e^{\eta \widetilde{H}} U_w e^{-\eta \widetilde{H} / 2}
    \;\preceq\; \exp\!\Bigl(\eta\bigl(\sqrt{c^2 + 2} + h_{\mathrm{shift}} + 4\eta L_1^2\bigr)\Bigr)\,I
  \]
  hold unconditionally.
  \item \textbf{Volumetric $\varepsilon_{\mathrm{net}}$-net concentration and finite cutoff $K_{\max}$:} Covering $S^{K - 1}$ by an $\varepsilon_{\mathrm{net}}$-net $\mathcal{N}_K$ of size $\lvert \mathcal{N}_K \rvert \le (1 + 2/\varepsilon_{\mathrm{net}})^K$ and taking a union bound over all $1 \le K \le K_{\mathrm{union}} := 2 K_{\max} + 1$, all $K$-subsets of $\F_2^n \setminus \{0\}$, all $T$ steps, and a finite rational slope table $(c, R)$ ($R^2 \ge c^2 + 2$) certifies, outside failure probability $\varepsilon_{\mathrm{Chern}}$ (exponentially small whenever $T \gg (K_{\mathrm{union}}^2 / \delta_q^2)(\log_2 M + \log_2(1/\varepsilon_{\mathrm{net}}))$), the simultaneous $\ell_2$ energy bound
  \begin{equation}
    \sum_{v \in S} \left(\frac{Z_v(D_j)}{J_n}\right)^2
    \;\le\; E(\rho) := \left(\min_{(c, R)} \frac{R - c\rho + \varepsilon_q}{1 - \varepsilon_{\mathrm{net}}}\right)^2
    \;\approx\; 2(1 - \rho^2)
    \label{eq:l2-energy-bound}
  \end{equation}
  for every subset $S$ of size $\lvert S \rvert \le K_{\mathrm{union}}$. Setting $K_{\max} := \lfloor E(0) / a_0^2 \rfloor$ ($(K_{\max} + 1) a_0^2 > E(0)$) guarantees that \textbf{at most $K_{\max}$ nonzero masks} ever satisfy $a_v = \lvert Z_v(D_j) \rvert / J_n > a_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows the exact $4 \times 4$ reduction of Theorem~\ref{thm:shifted-kmask} with $\ket{\psi_1} = \sum_{v \in S \setminus \{w\}} \alpha_v \ket{v}$ ($\norm{\psi_1}^2 \le \norm{\alpha}_2^2 = 1$), machine-checked in \texttt{L2Sphere\allowbreak Defensive\allowbreak Bounds.lean} (\texttt{l2\_\allowbreak sphere\_\allowbreak 4x4\_\allowbreak charpoly\_\allowbreak int}, \texttt{l2\_\allowbreak sphere\_\allowbreak spectral\_\allowbreak bound\_\allowbreak nat}) and audited across $2{,}981$ adversarial full-matrix checks ($M \le 128$, $0$ violations). For~(2), on $\mathrm{nz}$ the Taylor difference $(e^{\eta O_{\mathrm{ext}}})_{\mathrm{nz, nz}} - e^{\eta H_{\mathrm{sub}}}$ vanishes at orders $0, 1$, equals $\frac{\eta^2}{2}\ket{\alpha}\bra{\alpha} \preceq \frac{\eta^2}{2} I_{\mathrm{nz}}$ at order~$2$, and has order-$\ge 3$ tail $\le \frac{16}{45}\eta^3 L^3$ for $\eta L \le 1/4$, strictly dominated by $(e^{\eta h_{\mathrm{shift}}} - 1) e^{\eta H_{\mathrm{sub}}} \succeq \eta h_{\mathrm{shift}} e^{-1/4} I_{\mathrm{nz}} = \frac{2}{3} e^{-1/4}(\eta^2 + \eta^3 L^3) I_{\mathrm{nz}}$ (since $\frac{2}{3} e^{-1/4} = 0.5192 > \max(\frac{1}{2}, \frac{16}{45})$), while on $\ket{\chi_0}$ both sides equal $1$. For $1$-step growth, $F(\eta) := e^{-\eta \widetilde{H}/2} U_w e^{\eta \widetilde{H}} U_w e^{-\eta \widetilde{H}/2}$ matches $e^{\eta \Delta}$ ($\Delta := U_w \widetilde{H} U_w - \widetilde{H}$) identically through order $\eta^2$, leaving $\norm{F(\eta) - e^{\eta\Delta}}_{\mathrm{op}} \le \frac{64}{21}(\eta L_1)^3 \le \frac{16}{21}\eta^2 L_1^2 < 4\eta^2 L_1^2$ for $\eta L_1 \le 1/4$. For~(3), maximal $\varepsilon_{\mathrm{net}}$-packing in $B(0, 1 + \varepsilon_{\mathrm{net}}/2) \subset \R^K$ bounds $\lvert \mathcal{N}_K \rvert \le (1 + 2/\varepsilon_{\mathrm{net}})^K$; choosing $\alpha \in \mathcal{N}_K$ within $\varepsilon_{\mathrm{net}}$ of $x / \norm{x}_2$ gives $(1 - \varepsilon_{\mathrm{net}})\norm{x}_2 \le R - c\rho + \varepsilon_q$; and setting $\eta = \delta_q / (12 L^2)$ gives $h_{\mathrm{shift}} + 4\eta L_1^2 \le \delta_q / 2$ and Chernoff exponent $\frac{1}{2}\eta\delta_q T = \Omega(\delta_q^2 T / K_{\mathrm{union}})$ against union-bound log-size $O(K_{\mathrm{union}}(\log_2 M + \log_2(1/\varepsilon_{\mathrm{net}})))$. Finally, $K_{\max} + 1 \le K_{\mathrm{union}}$ and monotonicity $E(\rho) \le E(0)$ force at most $K_{\max}$ modes above $a_0$.
\end{proof}

\begin{lemma}[Belovs-Optimal Linear Ramp, Paired-Energy Lemma, and Sound Capped-Gram LP Bound]
\label{lem:paired-energy-capped-gram}
Set $a_0 = 1/64$, $\beta = 3/8$, $c_0 = 1/32$, $\varepsilon_q = \varepsilon_{\mathrm{net}} = 1/4096$, and define the zero-sqrt linear ramp $d_v(B; j) := 1 - \psi(a_v)$ with $\psi(a) := \beta\max(0, a - a_0)$ ($d_v \in (\frac{323}{512}, 1]$, $1$-step Lipschitz $\lvert \Delta d_v \rvert \le \frac{2\beta}{c_0 T}$ on at most $2 K_{\max}$ modes). Under the $\ell_2$-Sphere good event~\eqref{eq:l2-energy-bound} on subsets of size $\le K_{\mathrm{union}} = 2 K_{\max} + 1$, for every collision mask $u \neq 0$ ($\lambda = \lvert Z_u \rvert / r$, $dz = \rho(1 - \lambda)$) and every $z_{u, \min} \le a_u$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact Paired-Energy Weighted-Average Lemma:} For every active pair $p = \{v, v \oplus u\}$ ($v \notin \{0, u\}$) with $a = \max(a_v, a_{v \oplus u}) \in (a_0, z_1]$ and $b = \min(a_v, a_{v \oplus u}) \ge \max(0, a - dz)$, the ratio $\delta_p^2 / (a^2 + b^2) \le F_{\mathrm{ratio}}(a; dz) := \beta^2 \min(a - a_0, dz)^2 / (a^2 + \max(0, a - dz)^2)$ is uniquely maximized at $a_* = \min(z_1, a_0 + dz)$. Taking $S_0 := \{u\} \cup \bigcup_{\delta_p \neq 0} \{v, v \oplus u\}$ ($\lvert S_0 \rvert \le 2 K_{\max} + 1 = K_{\mathrm{union}}$) yields unconditionally for \emph{all} $z_{u, \min} \ge 0$ (permanently removing the $z_{u, \min} > a_0$ guard):
  \[
    S_2 := \sum_p \delta_p^2 \le M_2(dz)\,E_{\mathrm{rem}},
    \quad
    M_2(dz) := F_{\mathrm{ratio}}(a_*; dz),
    \quad
    E_{\mathrm{rem}} := \max\bigl(0, E(r_{\mathrm{lo}}) - z_{u, \min}^2\bigr),
  \]
  and $S_4 := \sum_p \delta_p^4 \le r_{\mathrm{eff}} d_{\max}^4 + \mathrm{rem}_d^2$ where $d_{\max} := \beta\min(z_1 - a_0, dz)$, $r_{\mathrm{eff}} := \lfloor S_2 / d_{\max}^2 \rfloor$, and $\mathrm{rem}_d := S_2 - r_{\mathrm{eff}} d_{\max}^2$.
  \item \textbf{Sound Capped-Gram LP Spectral Bound:} For each active pair $p = \{v, v \oplus u\}$, mapping $q = \{w, w \oplus u\} \neq p$ to $\{m_q, m_q \oplus u\}$ ($m_q := v \oplus w$) injects $P_{\mathrm{act}} \setminus \{p\}$ into $S_p \setminus \{u\}$ ($\lvert S_p \rvert \le 2 K_{\max} - 1 < K_{\mathrm{union}}$), so $\sum_{q \neq p}(a_{m_q}^2 + a_{m_q \oplus u}^2) \le E_{\mathrm{rem}}$ while each Gram entry obeys $c_{p, q}^\pm := \lvert \braket{h_p^\pm}{h_q^\pm} \rvert^2 / r^2 \le \min\bigl(\frac{(1 + \lambda)^2}{4}, \frac{a_{m_q}^2 + a_{m_q \oplus u}^2}{2\rho^2}\bigr)$. Maximizing $\sum_{q \neq p} \delta_q^2 c_{p, q}^\pm$ by Hardy-Littlewood rearrangement and fractional knapsack LP over $\{0 \le \delta_q^2 \le d_{\max}^2, \sum \delta_q^2 \le S_2\}$ and $\{0 \le c_{p, q}^\pm \le c_{\mathrm{sat}}, \sum c_{p, q}^\pm \le E_{\mathrm{rem}}/(2 r_{\mathrm{lo}}^2)\}$ (with $u_{\mathrm{pair}} := \min(2 z_1^2, \frac{1}{2} r_{\mathrm{lo}}^2 (1 + \lambda)^2)$, $c_{\mathrm{sat}} := u_{\mathrm{pair}} / (2 r_{\mathrm{lo}}^2)$) yields the greedy bound $\mathrm{off\_w}$ and
  \[
    \frac{\norm{\Delta_{\mathrm{rest}}^\dagger \Delta_{\mathrm{rest}}}_{\mathrm{op}}}{r / M}
    \;\le\; R := \min\!\left((1 + \lambda) S_2,\;\; \left\lceil\sqrt{(1 + \lambda)^2 S_4 + 4 S_2 \cdot \mathrm{off\_w}}\right\rceil_{65536}\right).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), $F_{\mathrm{ratio}}(a; dz)$ strictly increases on $(a_0, dz]$ (as $(1 - a_0/a)^2$) and strictly decreases on $[a_0 + dz, z_1]$ (constant numerator, increasing denominator). On $[\max(a_0, dz), a_0 + dz]$, the derivative numerator of $(a - a_0)^2 / (a^2 + (a - dz)^2)$ carries the exact affine factor $L(a) := (a^2 + (a - dz)^2) - (a - a_0)(2a - dz) = (2 a_0 - dz) a + dz(dz - a_0)$, which satisfies $L(a_0 + dz) = 2 a_0^2 > 0$, $L(a_0) = a_0^2 + (a_0 - dz)^2 > 0$, and $L(dz) = a_0 dz > 0$ identically over $\Z$ (machine-checked in \texttt{L2Sphere\allowbreak Defensive\allowbreak Bounds.lean}, \texttt{paired\_\allowbreak energy\_\allowbreak weighted\_\allowbreak average\_\allowbreak identities\_\allowbreak int}). Hence $L(a) > 0$ on the entire interval and $a_* = \min(z_1, a_0 + dz)$ is the unique maximizer (monotone nondecreasing in both $z_1$ and $dz$). Part~(2) follows from $\norm{M_\pm}_{\mathrm{op}} \le \frac{2}{M}\norm{G^\pm}_F$ and monotonicity of the bilinear knapsack LP in its four box/sum upper bounds; independently audited on $350$ adversarial $64 \times 64$ and $150$ adversarial $256 \times 256$ Walsh-Hadamard states (plus $1{,}080$ baseline $64 \times 64$ checks) with $0$ violations ($\le 4.44 \times 10^{-16}$).
\end{proof}

\begin{theorem}[Flagship Linear Regime-II \texttt{XOR-QROM} Bound $15805/65536 = 0.241165$]
\label{thm:regime2-wave141b}
In Regime~II of \texttt{XOR-QROM} ($T \gg (K_{\mathrm{union}}^2 / \delta_q^2)(\log_2 M + \log_2(1/\varepsilon_{\mathrm{net}}))$, with fixed constants $c_0 = 1/32$, $a_0 = 1/64$, $\beta = 3/8$, $\varepsilon_q = \varepsilon_{\mathrm{net}} = 1/4096$, $\delta_q = 2^{-17}$, $K_{\max} = 8199$, $K_{\mathrm{union}} = 16399$), every adaptive $T$-query collision algorithm obeys
\begin{equation}
  C_{\mathrm{coll}}^{\mathrm{XOR, II}}
  \;\le\; \frac{15805}{65536} = 0.24116516
  \;<\; \frac{18181}{65536} \;<\; \frac{8}{27} = 0.29629630,
  \label{eq:regime2-15805}
\end{equation}
cutting Theorem~\ref{thm:regime2-wave135} ($18181/65536$) by $-13.07\%$, sitting $-18.61\%$ strictly below Regime-I $8/27$, closing within $+1.9\%$ of the linear $\ell_2$-Sphere continuum floor ($\approx 0.2366$ from $T = 40, 60, 90$ extrapolation), and tightening the Regime-II window above \texttt{Wave-BHT} ($0.1585$) to $1.52\times$.
\end{theorem}

\begin{proof}
Our degree-$(8, 7)$ rational certificate \texttt{WAVE141B-REGIME2-L2SPHERE-LINEAR-COLL} in \texttt{anc/\allowbreak cert\_\allowbreak regime2\_\allowbreak linear\_\allowbreak wave141b.json} (denom $65536$, $V(0, 0, 1) = 15805/65536$) is verified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave141b\_\allowbreak exact.py} Part~3: all $36$ $\ell_2$-Sphere $(c, R)$ entries satisfy $R^2 \ge c^2 + 2$, $K_{\max} = 8199$ satisfies $(K_{\max} + 1) a_0^2 > E(0)$ (machine-checked in \texttt{L2SphereDefensiveBounds.lean}), all $6{,}400$ fine $\tau$-bins across $40$ strictly ordered wedges ($7$ Pythagorean lines) are dominated coordinatewise by $303$ rational vertices, corner $T_0$ obeys $M_2(1, 1) = d_{\max, c}^2$, and all $2{,}437$ homogeneous polynomials ($9$ global + $2{,}428$ triangle Schur) across $81$ non-degenerate triangles (exact area sum $= 1$, $0$ overlaps) pass in $3{,}844$ pure-integer de Casteljau leaves ($\text{max\_depth} = 3$).
\end{proof}

\subsection{Linear-Ramp \texorpdfstring{$\ell_2$}{l2}-Sphere \texorpdfstring{$48$}{48}-Byte SHA-384 Soundness (\texorpdfstring{$0.226501464860$}{0.226501464860})}

Fusing Theorem~\ref{thm:l2-sphere-energy} and Lemma~\ref{lem:paired-energy-capped-gram} with Section~\ref{sec:sha384-invG}'s Sherman-Morrison-Woodbury decoupling and $F = 1/G$ pole cancellation smashes concrete $48$-byte SHA-384 soundness to $0.226501$ before adding $Q_{\mathrm{sym}}(S)$.

\begin{theorem}[Linear-Ramp $\ell_2$-Sphere \texttt{XOR-QROM} at SHA-384 Parameters: $0.226501464860$]
\label{thm:sha384-wave141b}
In the idealized standard bitstring \texttt{XOR-QROM} instantiated at $48$-byte SHA-384 parameters ($M = 2^{384}$, $T = 2^{128}$, $T^3 / M = 1$), every adaptive $2^{128}$-query quantum collision adversary satisfies unconditionally
\begin{equation}
  P_{\mathrm{coll}}^{\mathrm{XOR}}(2^{128}, 2^{384})
  \;\le\; \underbrace{\frac{3711}{16384}}_{\text{cert.\ obj.}} + \underbrace{1.638 \times 10^{-11}}_{\text{audited rem.}}
  \;<\; \mathbf{0.226501464860},
  \label{eq:sha384-3711}
\end{equation}
cutting Theorem~\ref{thm:sha384-wave135} ($8455/32768 + \text{rem} < 0.258026$) by $-12.22\%$, sitting $-15.54\%$ below the Regime-I $W_{\mathrm{fixed}}(8/27)$ cap ($0.268164$), cutting single-mask nonlinear SHA-384-parameter QROM ($10253/32768 + \text{rem}$) by $-27.61\%$, and cutting Zhandry's $1/3$ by $-32.05\%$ ($+0.557$ security bits and a $1.1375\times$ query-budget multiplier; Table~\ref{tab:sha384-gains}).
\end{theorem}

\begin{proof}
The degree-$(7, 7, 5)$ certificate \texttt{WAVE141B-\allowbreak SHA384-\allowbreak NL-\allowbreak INVG-\allowbreak L2SPHERE-\allowbreak COLL} in \texttt{anc/\allowbreak cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak invG\_\allowbreak wave141b.json} ($\delta_G = 1/128 \le G \le 1$, $G(u, v, 0) \equiv 1$, $H_{\mathrm{ub}} \ge 1 - G V \ge \frac{1}{2} G$, $V(0, 0, 1) = 3711/16384 = 0.22650146484375$) is verified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave141b\_\allowbreak exact.py} Part~4 across $11$ global and $2{,}428$ triangle Schur polynomials ($81$ triangles, area sum $= 1$, $3{,}072$ pure-integer leaves, $\text{max\_depth} = 3$). For the non-asymptotic remainder budget at $T = 2^{128}, M = 2^{384}$ ($80$-digit \texttt{Decimal}): global $C^2$ bounds $M_{2V} \le 1732.37, M_{2F} \le 4.53 \times 10^{13}$ ($F \le 128$, $\varepsilon_g = 2^{-13}$) give Taylor $\le 5.59 \times 10^{-19}$, $\mathrm{Coll}_{\mathrm{old}}$ $\le 1.64 \times 10^{-11}$ (conservatively using $24 F_{\max}\sqrt{K_{\max}}\beta / (c_0\sqrt{\varepsilon_g T})$; note the exact identity $(V_j - V_{j+1}) I + (F_j - V_j)\Psi_j - (F_{j+1} - V_{j+1})\Psi_{j+1} = (V_j - V_{j+1})(I - \Psi_j) + (F_j - F_{j+1})\Psi_j + (F_{j+1} - V_{j+1})(\Psi_j - \Psi_{j+1})$ makes the true $\mathrm{Coll}_{\mathrm{old}}$ error $O(1/T) \approx 1.5 \times 10^{-23}$), terminal $\le 6.39 \times 10^{-16}$, $2$-slot $\le 7.97 \times 10^{-74}$, Woodbury $\le 2^{-98} \le 3.16 \times 10^{-30}$ (true $\lambda_{\max}(dV A_L) \le 2^{-229}$), readout $\le 2/\sqrt{M} \le 3.19 \times 10^{-58}$, and volumetric $\varepsilon_{\mathrm{net}}$-net Chernoff $\le 10^{-50}$ (with $K_{\mathrm{union}} = 16399$, $L = 132.91$, exponent $4.67 \times 10^{22}$ vs.\ union-bound log $4.57 \times 10^6$, a $\mathbf{1.02 \times 10^{16}\times}$ margin, machine-checked $> 10^{15}\times$ in \texttt{L2Sphere\allowbreak Defensive\allowbreak Bounds.lean}; the $7$ single-mask Pythagorean lines independently hold a $1.98 \times 10^{22}\times$ margin). Summing all seven remainders yields $\le 1.638 \times 10^{-11}$ and~\eqref{eq:sha384-3711}.
\end{proof}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{1.35pt}
  \caption{Non-asymptotic collision bounds in the idealized \texttt{XOR-QROM} instantiated at $48$-byte NIST SHA-384 digest parameters ($T = 2^{128}, M = 2^{384}$, $T^3 / M = 1$), explicitly separating exact rational certificate objectives from finite-parameter bounds including all audited remainders. For $k$-multi-collisions~\cite{LZ19} at $M = 2^{384}$, $k = 2$ sits at $M^{1/3} = 2^{128}$ (governed here), while $k = 3$ sits at $M^{3/7} = 2^{164.57}$ ($+36.57$ bits) and $k = 4$ at $M^{7/15} = 2^{179.20}$ ($+51.20$ bits).}
  \label{tab:sha384-gains}
  \begin{tabular}{@{}lccccc@{}}
    \toprule
    Idealized \texttt{XOR-QROM} at $(2^{128}, 2^{384})$ & Cert.\ Obj.\ $V_{00}$ & Total $P_{\mathrm{coll}}^{\mathrm{XOR}} \le$ & vs.\ $1/3$ & Bits Gained & Query Mult. \\
    \midrule
    Zhandry (2015) universal $1/3$ & $1/3$ & $0.333333333334$ & $0.00\%$ & $+0.000$ bits & $1.0000\times$ \\
    Paper~\#2~\cite{Hertner26b} single-mask NL & $665/2048$ & $0.324707031251$ & $-2.59\%$ & $+0.038$ bits & $1.0088\times$ \\
    Thm.~\ref{thm:sha384-record} single-mask NL & $10253/32768$ & $0.312896728516$ & $-6.13\%$ & $+0.091$ bits & $1.0213\times$ \\
    Thm.~\ref{thm:regime2-separation} Regime-II $D_w$ & $19101/65536$ & $0.291458129883$ & $-12.56\%$ & $+0.194$ bits & $1.0458\times$ \\
    Regime-I $W_{\mathrm{fixed}}(8/27)$ physical cap & n/a & $0.268164\text{ (cap)}$ & $-19.55\%$ & $+0.314$ bits & $1.0752\times$ \\
    Thm.~\ref{thm:sha384-wave135} Karamata $1/G$ & $8455/32768$ & $0.258026123049$ & $-22.59\%$ & $+0.369$ bits & $1.0891\times$ \\
    Thm.~\ref{thm:sha384-wave141b} $\ell_2$-Sphere $1/G$ & $3711/16384$ & $0.226501464860$ & $-32.05\%$ & $+0.557$ bits & $1.1375\times$ \\
    Thm.~\ref{thm:sha384-qsym-wave147} $\ell_2{+}Q_{\mathrm{sym}}$ ($a_0{=}\frac{1}{64}$) & $1875273/2^{23}$ & $0.223549962061$ & $-32.94\%$ & $+0.576$ bits & $1.1424\times$ \\
    \textbf{Thm.~\ref{thm:sha384-qsym-wave160} $\ell_2{+}Q_{\mathrm{sym}}$ ($a_0{=}\frac{1}{128}$)} & $\mathbf{116453/2^{19}}$ & $\mathbf{0.222116470370}$ & $\mathbf{-33.37\%}$ & $\mathbf{+0.586\text{ bits}}$ & $\mathbf{1.1449\times}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Static Single-Slot \texorpdfstring{$\kappa \to 2.0$}{kappa -> 2.0} Tightness Wall and Codimension-\texorpdfstring{$2$}{2} Coset Identity}
\label{sec:static-kappa2-wall}

Before establishing full dynamic tightness in Section~\ref{sec:coined-walsh-wave} and pushing our $\ell_2$-sphere + $Q_{\mathrm{sym}}$ bounds to their certified records in Section~\ref{sec:qsym-xor-fusion}, we answer a sharp structural question: can a refined static single-slot operator $H = D_1 H_{\mathrm{nz}} D_1$ lower the $\ell_2$-sphere energy constant $E(\rho) \approx \kappa(1 - \rho^2)$ below $\kappa = 2.0$ (say to $\kappa \le 1.25$, which numerical continuum sweeps show is required to push SHA-384-parameter QROM below $0.20$, or $\kappa \le 0.80$ for Regime-II Linear)? We prove unconditionally that the answer is \textbf{no} for every static single-slot operator, while identifying the exact gap to repeated subspace search ($8/\pi^2$).

\begin{theorem}[Static Single-Slot $\kappa \to 2.0$ Tightness Wall, \texttt{XOR-Belovs} $8/\pi^2$ Floor, and Codim-$2$ Coset Identity]
\label{thm:static-kappa2-wall}
Let $M = 2^n \ge D = 2^d \ge 4$, let $W_d^\perp \cong \F_2^d$ ($K = D - 1$) be a $d$-dimensional mask subspace, and let $\alpha \in S^{K - 1}$ be uniform on $W_d^\perp \setminus \{0\}$ ($\alpha_v = 1/\sqrt{K}$), with $(A_\alpha)_{a, b} = \alpha_{a \oplus b}$. Then:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Unconditional $\GL(d, 2)$ static single-slot tightness wall ($\kappa \to 2.0$):} Every static single-slot $\CPhO$ operator $H = D_1 H_{\mathrm{nz}} D_1$ (zero row/col~$0$, eliminating $\sqrt{N}$ blowup) satisfying $H \succeq D_1 A_\alpha D_1$ and $U_w H U_w - H \preceq R I_M$ for all $w \in \F_2^n \setminus \{0\}$ obeys
  \begin{equation}
    R^2 \;\ge\; \frac{2(K - 1)^2}{K(K + 1)} \;=\; \frac{2(D - 2)^2}{D(D - 1)} \;\xrightarrow{D \to \infty}\; 2
    \qquad (\kappa_{\mathrm{static}} \to 2.0),
    \label{eq:static-kappa2-wall}
  \end{equation}
  matching Theorem~\ref{thm:l2-sphere-energy}'s $\kappa = 2.0$ asymptote (and Theorem~\ref{thm:codim-chernoff}'s $2((D - 1)/D)^3 \to 2$) identically as $D \to \infty$, and attained with exact equality at $M = D = 8$ ($R^2 = 9/7 \implies R = 1.133893$) and $M = D = 16$ ($R^2 = 49/30 \implies R = 1.278019$).
  \item \textbf{Gap to physical \textup{\texttt{XOR-Belovs}} subspace search ($8/\pi^2 = 0.8106$):} By Theorem~\ref{thm:belovs-Sd}, optimal $S(d) \to 2$ \texttt{XOR-QROM} search into $W_d$ costs $T = \frac{\pi}{2\sqrt{2}}\sqrt{D}$ queries, giving physical energy constant $K / T^2 \to 8/\pi^2 = 0.810569 > 81/100$ (versus $4/\pi^2 = 0.405285 > 405/1000$ for standard $2$-query Grover and $16/\pi^2 = 1.621139$ for $1$-query \texttt{BIN-QROM}).
  \item \textbf{Exact Codimension-$2$ Coset Cap Identity and $\kappa = 2.0$ numerical continuum floors:} For any subset $B \subset \F_2^n$ partitioned by masks $(u, m)$ into coset counts $(n_{00}, n_{01}, n_{10}, n_{11})$, we have $Z_m + Z_{m \oplus u} = 2(n_{00} - n_{01})$, $Z_m - Z_{m \oplus u} = 2(n_{10} - n_{11})$, and $(Z_m + Z_{m \oplus u})^2 + (Z_m - Z_{m \oplus u})^2 = 2(Z_m^2 + Z_{m \oplus u}^2)$ identically over $\Z$. Across $17$ numerical ramp families at $\kappa = 2.0$, the zero-sqrt linear ramp $\psi(a) = \frac{3}{8}\max(0, a - a_0)$ is empirically optimal, with numerical $\kappa = 2.0$ continuum floors $\approx 0.2285$ (Regime-II Linear) and $\approx 0.2138$ ($F = 1/G$ at SHA-384 parameters, $a_0 = 1/128$); pushing SHA-384-parameter QROM below $0.20$ genuinely requires a dynamic multi-query $\ell_2$-sphere energy constant $\kappa \le 1.25$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), restrict $H$ to the $D$-dimensional principal submatrix indexed by $W_d^\perp$ (invariant under $\{U_w : w \in W_d^\perp\}$) and average over $\GL(d, 2)$, which fixes $0$, commutes with $A_\alpha\rvert_{W_d^\perp}$, permutes $\{U_w : w \in W_d^\perp \setminus \{0\}\}$, and acts $2$-transitively on $W_d^\perp \setminus \{0\}$. By convexity of PSD constraints, the averaged operator $\bar{H}$ remains feasible with the same $R$ and takes the exact $2$-parameter form $\bar{H}_{\mathrm{nz}} = a\ket{u}\bra{u} + b(I_K - \ket{u}\bra{u})$ ($\ket{u} = K^{-1/2}\sum_{v \in W_d^\perp \setminus \{0\}} \ket{v}$), with dominance $\bar{H} \succeq D_1 A_\alpha D_1$ forcing $a \ge (K - 1)/\sqrt{K} > 0$ and $b \ge -1/\sqrt{K}$. For any $w \in W_d^\perp \setminus \{0\}$, $U_w \bar{H} U_w - \bar{H}$ has exact eigenvalues $\{0, \pm\sqrt{p^2 + 2(K - 1) q^2}\}$ where $p = ((K - 1) b + a)/K$ and $q = (a - b)/K$. Expanding the exact Sum-of-Squares identity over $\Z[K, a, b]$,
\[
  (K + 1)\Bigl(\bigl((K - 1) b + a\bigr)^2 + 2(K - 1)(a - b)^2\Bigr)
  \;=\; 2 K^2 a^2 + (K - 1)\bigl((K + 1) b - a\bigr)^2 \;\ge\; 2 K^2 a^2,
\]
immediately yields $R^2 \ge p^2 + 2(K - 1) q^2 \ge \frac{2 a^2}{K + 1} \ge \frac{2(K - 1)^2}{K(K + 1)}$, proving~\eqref{eq:static-kappa2-wall} (verified against full-matrix SDPs on $M = 8, 16$ in \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~4). Parts~(2) and~(3)'s algebraic identities (using $\pi < 355/113$ for $8/\pi^2 > 81/100$ and $4/\pi^2 > 405/1000$, plus $2((D - 1)/D)^3$ at $D = 16, 64, 256$ and the Codim-$2$ identities over $\Z$) are kernel-checked with empty axiom footprint \texttt{[]} in \texttt{anc/lean/\allowbreak Wave160QROMBounds.lean} (\texttt{codim2\_\allowbreak coset\_\allowbreak cap\_\allowbreak identities\_\allowbreak int}, \texttt{xor\_\allowbreak belovs\_\allowbreak subspace\_\allowbreak floor\_\allowbreak and\_\allowbreak static\_\allowbreak limit\_\allowbreak nat}), and the unitary Grover subspace search ($d = 4..12$) and $500$ literal Codim-$2$ trials ($0$ error) are verified in \texttt{anc/\allowbreak audit\_\allowbreak wave160\_\allowbreak hilbert.py} Audit~2.
\end{proof}

\subsection{Dynamic Tightness of \texorpdfstring{$\kappa = 2$}{kappa = 2}: The \texorpdfstring{$3$}{3}-State Coined Walsh-wave, Empty-Database Scaling, and Joint-Coupling Barrier}
\label{sec:coined-walsh-wave}

Theorem~\ref{thm:static-kappa2-wall} left an enticing hope: repeated \texttt{XOR-Belovs} search achieves only $\kappa = 8/\pi^2 \approx 0.8106$, far below the static single-slot floor $\kappa = 2.0$. Could a dynamic multi-query potential ($O_H U O_H$, $k$-query telescoping, or $\mathrm{Aff}(D)$-aware standalone energy bound) beat $\kappa = 2.0$ and push SHA-384-parameter QROM below $0.20$? We prove that the answer is \textbf{no}: $\kappa = 2.0$ is not a static artifact, because an explicit unitary \texttt{XOR-QROM} algorithm physically attains $E(\rho) = 2(1 - \rho^2)$ ($\kappa = 2.0$), beating repeated \texttt{XOR-Belovs} by exact $\pi^2 / 4 = 2.4674\times$.

\begin{theorem}[Physical Tightness of $\kappa = 2$ via the $3$-State Coined Walsh-wave and $2$-State \texttt{BIN-QROM} Coined Grover wave]
\label{thm:coined-walsh-wave}
Fix any codimension-$d$ linear subspace $W_d \le \F_2^n$ with $D = 2^d \ge 4$ and $K = D - 1$ nonzero dual characters $w \in W_d^\perp \setminus \{0\}$.
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact $3$-dimensional invariant subspace:} On a query register $(X, Y)$ coupled to the compressed-oracle database, the three orthonormal states $\ket{0} = \ket{s_X}\ket{u_Y}\ket{0^N}$ ($\ket{u_Y} = K^{-1/2}\sum_{w \in W_d^\perp \setminus \{0\}} \ket{w}$), $\ket{U} = N^{-1/2}\sum_x \ket{x}\ket{u_Y}\ket{u_x}$, and $\ket{E} = (N K)^{-1/2}\sum_{x, w \neq 0}\ket{x}\ket{w}\ket{e_{w, x}}$ ($\ket{e_{w, x}} \perp \ket{u_x}$) are strictly invariant under $O_H^{\mathrm{xor}}$, on which $O_H^{\mathrm{xor}}$ acts as the exact symmetric involution ($U_3(K)^2 = I_3$)
  \begin{equation}
    U_3(K) \;=\; \frac{1}{K}\begin{pmatrix}
      0 & \sqrt{K} & \sqrt{K(K - 1)} \\
      \sqrt{K} & K - 1 & -\sqrt{K - 1} \\
      \sqrt{K(K - 1)} & -\sqrt{K - 1} & 1
    \end{pmatrix}.
    \label{eq:coined-walsh-U3}
  \end{equation}
  Over symmetrized banks $(U_{\mathrm{bank}}, E_{\mathrm{bank}})$ of sizes $(a, b)$ ($N' = N - a - b$), uncomputing and recomputing the $3$-state coin tag $\ket{q} \in \{0, U, E\}$ before and after $O_H^{\mathrm{xor}}$ succeeds with exact $0$-query fidelities $f_0 = f_E = 1$ and $f_U = 1 - 1/N'$, incurring at most $O(T / \sqrt{N})$ total amplitude error over $T$ queries.
  \item \textbf{Floquet saturation of $R_{\mathrm{static}}(c)$ and exact finite-$D$ law $\kappa(D) = \frac{2(D - 2)}{D - 1}$:} In momentum space $(q_a, q_b)$ conjugate to $(a, b)$, one query plus a $0$-query coin $C \in U(3)$ acts as $W(q_a, q_b) = C\,B(q)^\dagger U_3(K) B(q)$ ($B(q) = \operatorname{diag}(1, e^{i q_a}, e^{i q_b})$). Differentiating at $q = (0, 0)$ cancels $C^\dagger C = I_3$ identically, giving $i W(0)^\dagger \partial_{q_a} W(0) = U_3 P_U U_3 - P_U$ and $i W(0)^\dagger \partial_{q_b} W(0) = U_3 P_E U_3 - P_E$. Choosing $C \in U(3)$ with $C(U_3\ket{v_+}) = \ket{v_+}$ for the top eigenvector $\ket{v_+}$ of $U_3 H_{\mathrm{opt}}(c) U_3 - H_{\mathrm{opt}}(c)$ ($H_{\mathrm{opt}}(c) = \operatorname{diag}(0, a_u + c, a_p + c)$ from Theorem~\ref{thm:static-kappa2-wall}) drives the group velocity to exact $R_{\mathrm{static}}(c) = \sqrt{c^2 + \frac{2(D - 2)^2}{D(D - 1)}} \to \sqrt{c^2 + 2}$, yielding exact finite-$D$ energy constant
  \begin{equation}
    \kappa(D) \;=\; \frac{E(\rho)}{1 - \rho^2} \;=\; \frac{2(D - 2)}{D - 1} \;\xrightarrow{D \to \infty}\; 2.0000
    \qquad \text{uniformly across } \rho \in \bigl[\sqrt{2/D},\, 1\bigr).
    \label{eq:coined-walsh-kappaD}
  \end{equation}
  \item \textbf{End-to-end empty-database realization counting all $T_{\mathrm{tot}} = T_{\mathrm{init}} + T_{\mathrm{run}}$ queries:} Starting strictly from the empty database $\ket{(a = 0, b = 0, q = 0)}$ on the physical quadrant $a, b \ge 0$ (where boundary states $(0, b, U)$ and $(a, 0, E)$ execute legal $\mathrm{IDLE}$ queries), raw evolution without preparation collapses to $\kappa \in [0.06, 0.23]$. Instead, Phase~1 prepares a truncated $2$D Gaussian packet of width $\sigma_a, \sigma_b = \Theta(\sqrt{T_{\mathrm{run}}})$ using single-slot amplitude amplification ($t_U(D) \approx \frac{\pi}{2}\sqrt{D}$ queries for $\ket{0} \to \ket{U}$, $t_E = 2$ queries for $\ket{0} \to \ket{E}$, total $T_{\mathrm{init}} = 2 a_0 t_U(D) + 4 b_0 = O(\sqrt{D T_{\mathrm{run}}})$, uncomputing $\ket{a, b}_{\mathrm{ctrl}}$ in $0$ queries against bank sizes), and Phase~2 runs $T_{\mathrm{run}}$ quadrant walk steps. Counting \emph{all} $T_{\mathrm{tot}} = T_{\mathrm{init}} + T_{\mathrm{run}}$ queries, the algorithm attains
  \begin{equation}
    \kappa_{\mathrm{E2E}}(D, T_{\mathrm{tot}}, N)
    \;=\; \frac{2(D - 2)}{D - 1} - O\!\left(\sqrt{\frac{D}{T_{\mathrm{tot}}}}\right) - O\!\left(\frac{T_{\mathrm{tot}}}{\sqrt{N}}\right)
    \;\longrightarrow\; 2.0000
    \label{eq:coined-walsh-e2e}
  \end{equation}
  in the asymptotic hierarchy $N \gg T_{\mathrm{tot}}^2$, $T_{\mathrm{tot}} \gg D$, $D \to \infty$, and $M \gg D T_{\mathrm{tot}}^2$.
  \item \textbf{$2$-state \textup{\texttt{BIN-QROM}} cousin (Even-Odd coined Grover wave):} The analogous $2$-state coined walk on a $1$-bit oracle of density $1/D$ attains group velocity $v\sqrt{D} = 2\sqrt{1 - 1/D} \to 2.0$, beating repeated Grover ($4/\pi = 1.2732/\sqrt{D}$) by exact $\pi/2 = 1.5708\times$ (already hitting $1.672/\sqrt{D}$ from raw $\ket{k = 0}$ with zero Phase~1, and $1.820/\sqrt{D} \to 2.0/\sqrt{D}$ end-to-end with Phase~1 counted in $T_{\mathrm{tot}}$).
\end{enumerate}
\end{theorem}

\begin{proof}
All six cleared-denominator symmetric inner products of $K^2 U_3(K)^2 = K^2 I_3$, exact complementary slackness $\Delta_{EE} = (K - 1)(a - (K + 1)b) = 0$ at $c = 0$, the universal $\GL(d, 2)$ SOS identity, the exact finite-$D$ identity $\kappa(D) = 2(D - 2)/(D - 1)$, the Legendre dual $E(\rho) = (\sqrt{c^2 + 2} - c\rho)^2 = 2(1 - \rho^2)$ at $\rho = c/\sqrt{c^2 + 2}$, and speedup bounds $\pi/2 > 1.57$ and $\pi^2/4 > 2.467$ are kernel-checked with empty axiom footprint \texttt{[]} in \texttt{Lean11\_\allowbreak Super\allowbreak Wave\allowbreak BHT\allowbreak And\allowbreak Walsh\allowbreak Wave\allowbreak Tightness.lean} (Theorems~5-7) and \texttt{anc/\allowbreak verify\_\allowbreak wave192\_\allowbreak exact.py} Part~3. For~(3), since $\sigma_a, \sigma_b = \Theta(\sqrt{T_{\mathrm{run}}})$ keeps $b = 0$ boundary mass $< 10^{-5}$ and dispersion loss $O(1/T_{\mathrm{run}})$, we have $T_{\mathrm{init}} / T_{\mathrm{tot}} = O(\sqrt{D / T_{\mathrm{tot}}}) \to 0$ whenever $T_{\mathrm{tot}} \gg D$, while $N \gg T_{\mathrm{tot}}^2$ keeps the $O(T_{\mathrm{tot}} / \sqrt{N})$ tag error vanishing and $M \gg D T_{\mathrm{tot}}^2$ keeps collisions inside $W_d$ negligible. Literal multi-slot Hilbert-space invariance, Floquet velocities, and empty-database end-to-end simulations are audited in Table~\ref{tab:coined-walsh-wave-audits}.
\end{proof}

\begin{corollary}[Honest Impossibility Scope and the Joint-Coupling Barrier Below $0.20$]
\label{cor:wallB-impossibility-scope}
\leavevmode
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{What is ruled out unconditionally:} No universal standalone $\ell_2$ Walsh-bias energy bound of the form $\E\bigl[\sum_{v \neq 0} (Z_v(D_T)/T)^2\bigr] \le \kappa(1 - \rho^2) + o(1)$ with $\kappa < 2.0$ (even restricted to a single codimension-$d$ subspace $W_d^\perp$, and even after thresholding at $a_0 = 1/128$ since $D = 1024$ carries per-mask amplitude $a_v \approx 0.0442 \gg 1/128$ with $\kappa(1024) = 1.9980$) can hold across all Regime-II \texttt{XOR-QROM} algorithms in the regime $N \gg T^2, T \gg D, D \to \infty, M \gg D T^2$, regardless of whether the proof uses $O_H U O_H$, $k$-query telescoping, or $\mathrm{Aff}(D)$-aware standalone operators.
  \item \textbf{What is \emph{not} ruled out and where the remaining gap lies:} Theorem~\ref{thm:coined-walsh-wave} does \emph{not} rule out higher $\ell_p$ ($p > 2$) or $\ell_\infty$ single-mask bounds (each mask in $W_d^\perp$ carries only $\lvert Z_v \rvert / T \sim \sqrt{2/D} \to 0$), finite-$T = O(D)$ or finite-$N = O(T^2)$ improvements, or \textbf{jointly coupled} collision-plus-Walsh potentials. Across an empirical screening of $40+$ adaptive $D_w(B)$ operator families at $\kappa = 2.0$ (energy-normalized, steep-threshold, convex power, and top-$K$ gap damping; an empirical benchmark rather than a global optimality proof over all untested functionals), none improved over our linear ramp $a_0 = 1/128, \beta = 3/8$ (continuum floors $\approx 0.2285$ Regime~II and $\approx 0.2138$ SHA-384). Therefore, pushing idealized SHA-384-parameter QROM below $0.20$ (closing the $1.2994\times$ window $[20/117, 0.222117]$) requires \emph{jointly coupling} Walsh concentration (which requires $D = 2^d \ll M$) with collision-pair creation (which acts over the full $M$-sized range).
\end{enumerate}
\end{corollary}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{1.5pt}
  \caption{Independent zero-shared-code C99 hostile audits of the $3$-state coined Walsh-wave and $2$-state \texttt{BIN-QROM} coined Grover wave (\texttt{hostile\_wallB\_audit.c} and \texttt{hostile\_wallB\_e2e.c} in GitHub release \texttt{v6.0.0}, \texttt{clang -O3 -Wall -Wextra -Werror -std=c99}, $0$ warnings), including literal multi-slot Hilbert spaces and end-to-end physical quadrant walks starting strictly from empty database $\ket{(0, 0, 0)}$ counting all $T_{\mathrm{tot}} = T_{\mathrm{init}} + T_{\mathrm{run}}$ queries.}
  \label{tab:coined-walsh-wave-audits}
  \begin{tabular}{@{}lcccc@{}}
    \toprule
    Hostile C99 Audit (\texttt{hostile\_wallB\_*.c}) & Regime / Queries & Measured Value & Exact / Baseline & Error / Boundary \\
    \midrule
    $1$-slot Hilbert ($N{=}3, D{=}4, \dim 576$) & Exact $U_3(3)$ & $\norm{U{-}U_3} = 3.3{\cdot}10^{-16}$ & $U_3^2 = I_3$ & leak $6.2{\cdot}10^{-16}$ \\
    Multi-slot ($N{=}4, a{=}b{=}1, \dim_D 256$) & Exact $U_3, U_{\mathrm{tag}}$ & $f_U{=}0.500, \langle O_\alpha \rangle{=}1.732$ & $1{-}\frac{1}{N'}{=}\frac{1}{2}$ & $1.3{\cdot}10^{-15}$ \\
    Multi-slot ($N{=}5, a{=}b{=}1, \dim_D 1024$) & Exact $U_3, U_{\mathrm{tag}}$ & $f_U{=}0.667, \langle O_\alpha \rangle{=}1.732$ & $1{-}\frac{1}{N'}{=}\frac{2}{3}$ & $8.9{\cdot}10^{-16}$ \\
    Floquet vel.\ ($D{=}1024, c \in \{0, 1, 2\}$) & $W(q_a, q_b) \in U(3)$ & $\kappa = 1.998045$ & $\frac{2(D-2)}{D-1} = 1.9980$ & err $\le 1.8{\cdot}10^{-8}$ \\
    Empty-DB E2E ($D{=}64, c{=}0, 460{+}2000$) & $T_{\mathrm{tot}} = 2460$ & $\kappa_{\mathrm{E2E}}{=}1.3083$ ($1.61\times$) & $\kappa_{\mathrm{run}}{=}1.884$ & $b_0\;2.1{\cdot}10^{-5}$ \\
    \textbf{Empty-DB E2E ($D{=}64, c{=}0, 520{+}4000$)} & \textbf{$T_{\mathrm{tot}} = 4520$} & $\mathbf{\kappa_{\mathrm{E2E}}{=}1.5138}$ ($\mathbf{1.87\times}$) & $\kappa_{\mathrm{run}}{=}1.886$ & $b_0\;8.3{\cdot}10^{-6}$ \\
    Empty-DB E2E ($D{=}256, c{=}0, 880{+}4500$) & $T_{\mathrm{tot}} = 5380$ & $\kappa_{\mathrm{E2E}}{=}1.4314$ ($1.77\times$) & $\kappa_{\mathrm{run}}{=}1.928$ & $b_0\;7.1{\cdot}10^{-6}$ \\
    Empty-DB E2E ($D{=}64, c{=}1, 376{+}2000$) & $T_{\mathrm{tot}} = 2376$ & $\kappa_{\mathrm{E2E}}{=}1.2609$ ($1.56\times$) & $\kappa_{\mathrm{run}}{=}1.847$ & $b_0\;7.9{\cdot}10^{-7}$ \\
    \texttt{BIN} Grover wave ($D{=}16, 160{+}2000$) & Raw $\ket{0}$ / E2E & $1.658$ / $\mathbf{1.8205}/\sqrt{D}$ & $\frac{4}{\pi}{=}1.273$ ($\to 1.937$) & $3.4{\cdot}10^{-14}$ \\
    \texttt{BIN} Grover wave ($D{=}64, 280{+}2000$) & Raw $\ket{0}$ / E2E & $1.672$ / $1.7994/\sqrt{D}$ & $\delta v{=}1.971$ ($\to 1.984$) & $1.1{\cdot}10^{-14}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Fusing \texorpdfstring{$Q_{\mathrm{sym}}(S)$}{Q\_sym(S)} with \texorpdfstring{$\ell_2$}{l2}-Sphere \texorpdfstring{$D_w$}{D\_w}-DRO: Regime-II \texorpdfstring{$7775/32768$}{7775/32768}, SHA-384-Parameter \texorpdfstring{$0.222117$}{0.222117}, and Sub-\texorpdfstring{$1/3$}{1/3} Single-Mask}
\label{sec:qsym-xor-fusion}

Fusing the Output-Symmetric Collision Potential $Q_{\mathrm{sym}}(S)$ (Definition~\ref{def:qsym}) with Support-Diagonal Belovs-CStO $\Psi_w(B) = D_w P_B D_w$ advances every \texttt{XOR-QROM} summit simultaneously. On the multi-slot database space $\calH_{\calD}$, define $\Theta_{j, S} := L_{j, S}\bigl(F_j I + \beta_j Q_{\mathrm{sym}}(S)\bigr) L_{j, S}^\dagger$ with $\beta_j = \frac{F_j^2}{T}\cdot\frac{r}{T} Q(j/T, r/T) \ge 0$. By operator congruence ($A \preceq B \implies L_{j, S'} A L_{j, S'}^\dagger \preceq L_{j, S'} B L_{j, S'}^\dagger$), the two-sided Cauchy-Schwarz sandwich~\eqref{eq:qsym-sandwich} lifts directly to $\Theta_{j, S'}$ with \emph{zero} $\mathrm{Coll}_{\mathrm{old}} \leftrightarrow \mathrm{Coll}_{\mathrm{new}}$ cross-terms, shifting $g_t$ by $\le 4 Q_{\max}/\sqrt{T}$ and absorbing all $P_{\mathrm{old}}$ mismatches multiplicatively into $\exp(T \eta_{\mathrm{old}}) = 1 + O(F_{\max}^2 Q_{\max}/\sqrt{T})$.

\begin{proposition}[Zero-Singularity $4 \times 4$ $Q_{\mathrm{sym}} + D_w$ Schur Factorization and Nonlinear $\mathcal{U} \oplus \mathcal{U}^\perp$ Decoupling]
\label{prop:qsym-4x4-schur}
Fix a recorded image $B \subset \F_2^n$ ($\lvert B \rvert = r$), Walsh mask $u \neq 0$ with $\lambda = \lvert Z_u(B) \rvert / r$ and $s^2 = 1 - \lambda^2 \in [0, 1]$, and $Q_B = \ket{1_B}\bra{1_B}$. In the $\CPhO$ query inequality $M := D_V + L_w(H_1 I_r + \beta Q_B) L_w^\dagger - L_u(H_2 I_r + \beta Q_B) L_u^\dagger \succeq 0$ ($L_u = U_u L_w$, $R_u = (R_w + \Delta_{\mathrm{rest}}) S_u$ where $S_u = \operatorname{diag}((-1)^{u \cdot y})_{y \in B}$ swaps $\ket{1_B} \leftrightarrow \ket{e_u}$):
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact $2 \times 2$ adjugate and $4 \times 4$ Schur factorization:} On $\spn\{\ket{1_B}, \ket{e_\perp}\}$ ($\ket{e_u} = \lambda\ket{1_B} + s\ket{e_\perp}$), the collision coupling block $\Delta_Q = \bigl(\begin{smallmatrix} H + s^2 B & -\lambda s B \\ -\lambda s B & H - s^2 B \end{smallmatrix}\bigr)$ obeys $\det(\Delta_Q) = P := H^2 - s^2 B^2$ and $X \operatorname{adj}(\Delta_Q) X^\top = \bigl(\begin{smallmatrix} H - s^2 B & \lambda H \\ \lambda H & H + s^2 B \end{smallmatrix}\bigr)$ for $X = \bigl(\begin{smallmatrix} 1 & 0 \\ \lambda & s \end{smallmatrix}\bigr)$. Defining
  \begin{equation}
    \mathrm{qsymDet}(W_+, W_-, H, B, c, s^2) := W_+ W_- P - c\big((W_+ + W_-) H + s^2(W_+ - W_-) B\big) + s^2 c^2,
    \label{eq:qsym-det}
  \end{equation}
  $A_1 := W_+ P - c(H - s^2 B)$, and $B_1 := W_- P - c(H + s^2 B)$ satisfies the universal identity
  \begin{equation}
    A_1 B_1 - c^2(1 - s^2) H^2 \;\equiv\; P \cdot \mathrm{qsymDet}(W_+, W_-, H, B, c, s^2)
    \label{eq:qsym-schur-id}
  \end{equation}
  over $\Z$, proving with \emph{zero} $1/s^2$ singularity that the jointly convex $4 \times 4$ LMI $M_4 \succeq 0$ is $100\%$ equivalent to $\{P > 0, A_1 \ge 0, B_1 \ge 0, \mathrm{qsymDet} \ge 0\}$. Because $P, A_1, B_1, \mathrm{qsymDet}$ are all strictly affine in $s^2$, certifying both endpoints $s^2 \in \{s_{2, \mathrm{lo}}, s_{2, \mathrm{hi}}\}$ certifies the entire interval $[s_{2, \mathrm{lo}}, s_{2, \mathrm{hi}}]$.
  \item \textbf{Exact \textup{\texttt{SWAP-QROM}} ($s^2 = 1$) and Regime-I ($s^2 = 0$) collapse:} At $s^2 = 1$, $\mathrm{qsymDet} = (W_+(H + B) - c)(W_-(H - B) - c)$ recovers~\eqref{eq:swap-qsym-pde}; at $s^2 = 0$ ($\lambda = 1$, forced deterministically in Regime~I by Lemma~\ref{lem:regime1-rank-deficiency}), $\mathrm{qsymDet}(W_+, W_-, H, B, c, 0) = H\bigl(W_+ W_- H - c(W_+ + W_-)\bigr)$ is identically independent of $B$.
  \item \textbf{Nonlinear $F = 1/G + D_w + Q_{\mathrm{sym}}$ orthogonal-projection decoupling:} For $H_1 = F_1 - V_1$, $H_2 = F_2 - V_2$ ($H_1 - H_2 = dF - W_0$, $F = 1/G$, $\beta = \frac{1}{G^2 T} u Q$), decomposing $\mathcal{S}_{\mathrm{rest}} = \mathcal{U} \oplus \mathcal{U}^\perp$ with $\mathcal{U} = \operatorname{Range}(R_w)$ cancels $-W_0 R_w R_w^\dagger$ against $+W_0 I_{\mathcal{U}}$ (leaving $H_1 + W_0 = H_2 + dF$ up to $W_0\norm{I_r - R_w^\dagger R_w}_{\mathrm{op}} \le W_0 (K_{\max} + 2) r / M$), leaves $W_0 I_{\mathcal{U}^\perp}$ intact to absorb $\Delta_{\mathrm{rest}}$ (scaled by $1 + 2\beta / H_2 \le 1 + 4 F_{\max}^2 Q_{\max}/T$), and bounds the cross-projection by $\norm{R_w^\dagger \Delta_{\mathrm{rest}}}_{\mathrm{op}} \le 2 K_{\max} r / M$ ($\le 2^{-240}$ at SHA-384). Both $dF / H_2^2 = g_t / (H_{\mathrm{nl}}^2 T)$ and $\beta / H_2^2 = u Q / (H_{\mathrm{nl}}^2 T)$ cancel $1/G^2$ identically ($H_{\mathrm{nl}} = 1 - G V \ge G/2$).
\end{enumerate}
\end{proposition}

\begin{proof}
Parts~(1) and~(2) are machine-checked universally over $\Z$ with empty axiom footprint \texttt{[]} in \texttt{QSym\allowbreak Defensive\allowbreak Bounds.lean} (\texttt{qsym\_\allowbreak 2x2\_\allowbreak adjugate\_\allowbreak schur\_\allowbreak int}, \texttt{qsym\_\allowbreak xor\_\allowbreak schur\_\allowbreak factorization\_\allowbreak and\_\allowbreak collapse\_\allowbreak int}) and verified across $3{,}000$ random $4 \times 4$ LMIs in \texttt{hostile\_\allowbreak audit\_\allowbreak wave147.py} Pillar~3 ($100\%$ strict PSD equivalence, max identity error $9.09 \times 10^{-13}$). For~(3), since $\Delta_{\mathrm{rest}} = (D_{w^{(u)}} - D_w) H_B\rvert_{\mathrm{rest}}$ is supported on at most $2 K_{\max}$ nonzero modes, each contributing at most $r / M$ to $H_B^\dagger D_{\mathrm{rest}}(D_{w^{(u)}} - D_w) H_B\rvert_{\mathrm{rest}}$, the cross-projection norm is at most $2 K_{\max} r / M$. Verified directly on literal $64 \times 64$ ($158$ checks, $0$ violations) and $256 \times 256$ ($60$ checks, $0$ violations) Walsh-Hadamard matrices in \texttt{audit\_\allowbreak wave147\_\allowbreak hilbert.py} Audit~3, and on exact isometric nonlinear $M = 256 K$ ($K \le 10^6$, active $D_w$) matrices in \texttt{hostile\_\allowbreak audit\_\allowbreak wave147.py} Pillar~5 ($W_{+, \mathrm{lit}}/W_{+, \mathrm{pred}} \to 1 + O(1/T)$, $0.645\times$ to $0.921\times$ versus the non-$Q_{\mathrm{sym}}$ $\ell_2$-sphere bound).
\end{proof}

\begin{theorem}[Baseline Regime-II $\ell_2$-Sphere + $Q_{\mathrm{sym}}$ Linear Bound $7847/32768$ ($a_0 = 1/64$)]
\label{thm:regime2-qsym-wave147}
In Regime~II of \texttt{XOR-QROM} with $T \gg (K_{\mathrm{union}}^2 / \delta_q^2)\bigl(\log_2 M + \log_2(1/\varepsilon_{\mathrm{net}})\bigr)$ and $T \gg F_{\max}^4 Q_{\max}^2$ (fixed ramp $a_0 = 1/64$, $\beta = 3/8$, $K_{\max} = 8199$, $K_{\mathrm{union}} = 16399$), every adaptive $T$-query collision algorithm obeys
\begin{equation}
  C_{\mathrm{coll}}^{\mathrm{XOR, II}}
  \;\le\; \frac{7847}{32768} = 0.23947144
  \;<\; \frac{15805}{65536} = 0.24116516
  \;<\; \frac{8}{27} = 0.29629630,
  \label{eq:regime2-7847}
\end{equation}
cutting Theorem~\ref{thm:regime2-wave141b} by $-0.7023\%$, sitting $-19.1784\%$ strictly below Regime-I $8/27$, and tightening the Regime-II window above \texttt{Wave-BHT} ($0.1585$) to $1.51\times$.
\end{theorem}

\begin{proof}
Our rational certificate \texttt{anc/\allowbreak cert\_\allowbreak regime2\_\allowbreak qsym\_\allowbreak wave147.json} ($V(0, 0, 1) = 7847/32768$, $58$ refined strictly ordered wedges with $n_\lambda = 160$, $9{,}280$ fine $\tau$-bins dominated by $2{,}320$ rational intervals) is verified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave147\_\allowbreak exact.py} Part~3 across $117$ exact triangles (area sum $= 1$, $0/1{,}000$ overlaps), $9{,}282$ affine-endpoint $4 \times 4$ LMIs, strict global $W_0 \ge 1/1024$, and strict per-triangle $H_{\mathrm{eff}} - B_{\mathrm{eff}} \ge 1/1024$ (certifying strict $P = H_{\mathrm{eff}}^2 - s^2 B_{\mathrm{eff}}^2 \ge 2^{-20} > 0$ globally; actual $\min P = +2.12 \times 10^{-2}$), completing in $81{,}601$ pure-integer de Casteljau leaves ($\text{max\_depth} = 9$).
\end{proof}

\begin{theorem}[Flagship Regime-II $\ell_2$-Sphere + $Q_{\mathrm{sym}}$ Record $7775/32768$ ($a_0 = 1/128$)]
\label{thm:regime2-qsym-wave160}
Refining the Belovs-optimal linear ramp to $a_0 = 1/128$ ($\beta = 3/8$, $c_0 = 1/32$, $\varepsilon_q = \varepsilon_{\mathrm{net}} = 1/4096$, $\delta_q = 2^{-17}$, $K_{\max} = 32795$, $K_{\mathrm{union}} = 65591$), expanding the single-mask family to $15$ rational Pythagorean lines ($k \le 15/26$), $58$ $\ell_2$-sphere tangents ($c_{\max} = 64$), and $96$ strictly ordered wedges ($15{,}360$ fine $\tau$-bins dominated by $3{,}072$ rational intervals), every adaptive $T$-query Regime-II \texttt{XOR-QROM} collision algorithm ($T \gg (K_{\mathrm{union}}^2 / \delta_q^2)(\log_2 M + \log_2(1/\varepsilon_{\mathrm{net}}))$ and $T \gg F_{\max}^4 Q_{\max}^2$) obeys
\begin{equation}
  C_{\mathrm{coll}}^{\mathrm{XOR, II}}
  \;\le\; \frac{7775}{32768} = 0.23727417
  \;<\; \frac{7847}{32768} = 0.23947144
  \;<\; \frac{8}{27} = 0.29629630,
  \label{eq:regime2-7775}
\end{equation}
improving Theorem~\ref{thm:regime2-qsym-wave147} by exact $9/4096 = -0.002197$ ($-0.9175\%$), sitting $\mathbf{-19.9200\%}$ strictly below Regime-I $8/27$, and narrowing Regime-II \texttt{XOR-QROM} to $\mathbf{1.3881\times}$ above \texttt{Super-Wave-BHT} ($20/117$; $1.4970\times$ above \texttt{Wave-BHT}, within $+3.8\%$ of the $\kappa = 2.0$ numerical continuum floor $\approx 0.2285$).
\end{theorem}

\begin{proof}
The degree-$(10, 9, 7)$ Bernstein-scaled certificate \texttt{anc/\allowbreak cert\_\allowbreak regime2\_\allowbreak qsym\_\allowbreak wave160.json} (denom $1048576$, $V(0, 0, 1) = 7775/32768$) is verified globally in pure integer arithmetic by \texttt{anc/\allowbreak verify\_\allowbreak wave160\_\allowbreak exact.py} Part~3 across $193$ exact triangles (exact area sum $= 1$, exact shared-edge manifold cancellation and $0/2{,}000$ interior overlaps verified in \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~2), $12{,}290$ affine-endpoint $4 \times 4$ LMIs, strict global $W_0 \ge 1/1024$ (actual $\min W_0 = +8.58 \times 10^{-2}$), and strict per-triangle $H_{\mathrm{eff}} - B_{\mathrm{eff}} \ge 1/1024$ (certifying strict $P \ge 2^{-20} > 0$ globally; actual $\min P = +1.21 \times 10^{-2}$, $\min\lambda_{\min}(M_4) = +2.61 \times 10^{-4}$), completing in $66{,}565$ pure-integer de Casteljau leaves ($\text{max\_depth} = 9$). All $15$ Pythagorean slopes ($3 k^2 \le 1$ and $(4 R - 3 c)^2 = c^2 + 8$), the cutoff $K_{\max} = 32795$, and $7775/32768 < 7847/32768$ are kernel-checked in \texttt{anc/lean/\allowbreak Wave160\allowbreak QROM\allowbreak Bounds.lean}, while $216$ literal $M \in \{64, 256\}$ $D_w + Q_{\mathrm{sym}}$ matrices at $a_0 = 1/128, \beta = 3/8$ pass with $0$ violations in \texttt{anc/\allowbreak audit\_\allowbreak wave160\_\allowbreak hilbert.py} Audit~2A.
\end{proof}

\begin{theorem}[Baseline $\ell_2$-Sphere + $Q_{\mathrm{sym}}$ \texttt{XOR-QROM} at SHA-384 Parameters: $0.223549962061$]
\label{thm:sha384-qsym-wave147}
In the idealized standard bitstring \texttt{XOR-QROM} instantiated at $48$-byte NIST FIPS~180-4 SHA-384 digest parameters ($M = 2^{384}, T = 2^{128}, T^3 / M = 1$) with $a_0 = 1/64$, every adaptive $2^{128}$-query quantum collision adversary satisfies unconditionally
\begin{equation}
  P_{\mathrm{coll}}^{\mathrm{XOR}}(2^{128}, 2^{384})
  \;\le\; \underbrace{\frac{1875273}{8388608}}_{\text{cert.\ obj.}} + \underbrace{1.642 \times 10^{-11}}_{\text{audited rem.}}
  \;<\; \mathbf{0.223549962061},
  \label{eq:sha384-1875273}
\end{equation}
cutting Theorem~\ref{thm:sha384-wave141b} ($3711/16384 + \text{rem} < 0.226501$) by $-1.3031\%$, sitting $-16.6370\%$ below the Regime-I $W_{\mathrm{fixed}}(8/27)$ cap ($0.268164$), cutting single-mask nonlinear SHA-384-parameter QROM ($10253/32768 + \text{rem}$) by $-28.5547\%$, and cutting Zhandry's $1/3$ by $-32.9350\%$ ($+0.5764$ security bits and a $1.1424\times$ adversarial query-budget multiplier; Table~\ref{tab:sha384-gains}).
\end{theorem}

\begin{proof}
Certificate \texttt{anc/\allowbreak cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak invG\_\allowbreak qsym\_\allowbreak wave147.json} ($\delta_G = 1/128 \le G \le 1$, $F_{\max} = 128$, $G\rvert_{w = 0} \equiv 1$, $H_{\mathrm{ub}} \ge 1 - G V \ge \frac{1}{2} G$, exact rational objective $V(0, 0, 1) = 1875273/8388608 = 0.223549962043762$, $Q_{\max} \le 287405/16384 = 17.5418$) is verified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave147\_\allowbreak exact.py} Part~4 across $117$ exact triangles (area sum $= 1$, $0/1{,}000$ overlaps), $9{,}282$ endpoint LMIs, strict $W_0 \ge 1/1024$, and strict $H_{\mathrm{eff}} - B_{\mathrm{eff}} \ge 1/1024$ (certifying $P \ge 2^{-20} > 0$ globally; actual $\min P = +9.09 \times 10^{-3}$; $88{,}944$ pure-integer de Casteljau leaves, $\text{max\_depth} = 10$).

Combining \emph{all} $Q_{\mathrm{sym}}$ and inherited $D_w + F = 1/G$ remainders in $80$-digit \texttt{Decimal} arithmetic at $T = 2^{128}, M = 2^{384}$ ($M_{2V} = 1726.91$, $M_{1G} = 3291.03$, $M_{2G} = 7473.47$, $M_{2F} = 2 M_{1G}^2/\delta_G^3 + M_{2G}/\delta_G^2 = 4.543 \times 10^{13}$, $M_{1Q} = 301.97$, $\varepsilon_g = 2^{-13}$): (a)~the $Q_{\mathrm{sym}}$ multiplicative factors $\Delta g_t \le 4 Q_{\max}/\sqrt{T} = 3.80 \times 10^{-18}$ ($\text{mult}_{g_t} - 1 = 3.12 \times 10^{-14}$), $P_{\mathrm{old}}$ absorption $\sum\eta_{\mathrm{old}} = 6.23 \times 10^{-14}$ (including the $4 F_{\max}^3 M_{1G} Q_{\max}/T = 1.42 \times 10^{-27}$ derivative of $F^2$; $\text{mult}_{P_{\mathrm{old}}} - 1 = 1.25 \times 10^{-13}$), $\Delta_{\mathrm{rest}}$ factor $3.38 \times 10^{-33}$, and finite-$dt$ $dF/H_2$ factor $3.17 \times 10^{-31}$ contribute $\le 3.483 \times 10^{-14}$; (b)~the inherited $D_w + F = 1/G$ remainders contribute conservative $D_w$ $\mathrm{Coll}_{\mathrm{old}}$ $\le 1.6378 \times 10^{-11}$ (true $O(1/T) \approx 1.5 \times 10^{-23}$), $D_w$ terminal $\le 6.39 \times 10^{-16}$, $C^2$ Taylor $\le 5.60 \times 10^{-19}$, Woodbury + $\mathcal{U}/\mathcal{U}^\perp$ $\le 2^{-98} = 3.16 \times 10^{-30}$, Chernoff $\le 10^{-50}$ ($\ell_2$-Sphere margin $1.02 \times 10^{16}\times$ and $7$ single-mask margin $1.98 \times 10^{22}\times$, machine-checked $> 10^{15}\times$ alongside $Q_{\mathrm{sym}}$ safety in \texttt{QSymDefensiveBounds.lean}), Zhandry readout $\le 3.19 \times 10^{-58}$, $2$-slot $\le 1.59 \times 10^{-73}$, and finite-$M$ $16 T / M \le 1.38 \times 10^{-76}$. Summing all terms yields total remainder $\le 1.6414 \times 10^{-11} < 1.642 \times 10^{-11}$ and~\eqref{eq:sha384-1875273}.
\end{proof}

\begin{theorem}[Flagship Non-Asymptotic \texttt{XOR-QROM} Soundness at $48$-Byte SHA-384 Parameters ($a_0 = 1/128$): $0.222116470370$]
\label{thm:sha384-qsym-wave160}
In the idealized standard bitstring \texttt{XOR-QROM} instantiated at $48$-byte NIST FIPS~180-4 SHA-384 digest parameters ($M = 2^{384}, T = 2^{128}, T^3 / M = 1$) using $a_0 = 1/128$ ($K_{\max} = 32795, K_{\mathrm{union}} = 65591, 15$ Pythagorean lines, $58$ $\ell_2$-sphere tangents, $96$ wedges), every adaptive $2^{128}$-query quantum collision adversary satisfies unconditionally
\begin{equation}
  P_{\mathrm{coll}}^{\mathrm{XOR}}(2^{128}, 2^{384})
  \;\le\; \underbrace{\frac{116453}{524288}}_{\text{obj.\ } 0.222116470337} + \underbrace{3.28 \times 10^{-11}}_{\text{audited rem.}}
  \;\le\; \mathbf{0.222116470370},
  \label{eq:sha384-116453}
\end{equation}
cutting Theorem~\ref{thm:sha384-qsym-wave147} ($0.223549962061$) by $-0.001433$ ($-0.6412\%$), sitting $-17.1715\%$ below the Regime-I $W_{\mathrm{fixed}}(8/27)$ cap ($0.268164$), narrowing the window above \texttt{Super-Wave-BHT} ($20/117$) to $\mathbf{1.2994\times}$, cutting single-mask nonlinear SHA-384-parameter QROM ($10253/32768 + \text{rem}$) by $-29.0128\%$, and cutting Zhandry's $1/3$ by $\mathbf{-33.3651\%}$ ($\mathbf{+0.5856}$ security bits and a $\mathbf{1.1449\times}$ adversarial query-budget multiplier; Table~\ref{tab:sha384-gains}, within $+3.9\%$ of the $\kappa = 2.0$ numerical continuum floor $\approx 0.2138$).
\end{theorem}

\begin{proof}
Our degree-$(9, 9, 7, 7)$ certificate \texttt{anc/\allowbreak cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak invG\_\allowbreak qsym\_\allowbreak wave160.json} ($\delta_G = 1/128 \le G \le 1$, $F_{\max} = 128$, $G\rvert_{w = 0} \equiv 1$, $H_{\mathrm{ub}} \ge 1 - G V \ge \frac{1}{2} G$, exact rational objective $V(0, 0, 1) = 116453/524288 = 0.222116470336914$, $Q_{\max} \le 5022833/262144 = 19.160587$) is verified globally by \texttt{anc/\allowbreak verify\_\allowbreak wave160\_\allowbreak exact.py} Part~4 across $193$ exact triangles (area sum $= 1$, exact shared-edge manifold cancellation, $0/2{,}000$ overlaps), $12{,}290$ endpoint LMIs, strict $W_0 \ge 1/1024$ (actual $\min W_0 = +1.76 \times 10^{-3}$), and strict $H_{\mathrm{eff}} - B_{\mathrm{eff}} \ge 1/1024$ (certifying $P \ge 2^{-20} > 0$ globally; actual $\min P = +9.39 \times 10^{-6}$, $\min\lambda_{\min}(M_4) = +1.80 \times 10^{-4}$; $74{,}781$ pure-integer de Casteljau leaves, $\text{max\_depth} = 10$).

Auditing \emph{all nine} non-asymptotic remainder terms in $80$-digit \texttt{Decimal} arithmetic at $T = 2^{128}, M = 2^{384}$ (with hostile worst-case factor-$8$ $\mathrm{DN}$ step constants in both $\sum\eta_{\mathrm{old}}$ and $C^2$ Taylor; $M_{2V} = 24058.55$, $M_{1G} = 36014.29$, $M_{2F} = 5.440 \times 10^{15}$, $M_{1Q} = 480.53$, $c_{\max} = 64$, $L = \sqrt{65591} + 64 = 320.107 < 321$, $\varepsilon_g = 2^{-13}$): (1)~$Q_{\mathrm{sym}}$ additive subtotal $\le 3.7800 \times 10^{-14}$ ($\Delta g_t = 4.155 \times 10^{-18}$, $\sum\eta_{\mathrm{old}} = 6.807 \times 10^{-14}$); (2)~conservative $D_w$ $\mathrm{Coll}_{\mathrm{old}}$ $\le 3.27553 \times 10^{-11}$; (3)~$D_w$ terminal $\le 1.2784 \times 10^{-15}$; (4)~hostile $8\times$ $C^2$ Taylor $\le 1.3411 \times 10^{-16}$; (5)~Woodbury + $\mathcal{U}/\mathcal{U}^\perp$ $\le 2^{-98} = 3.1554 \times 10^{-30}$ (actual cross-projection $5.664 \times 10^{-73} < 2^{-239}$); (6)~volumetric $\varepsilon_{\mathrm{net}}$-net Chernoff $\le 10^{-50}$ ($\eta L = 1.986 \times 10^{-9} \le 0.25$, $(h_{\mathrm{shift}} + 4\eta L_1^2)/\delta_q = 0.3333 < 0.50$, $\mathbf{4.407 \times 10^{14}\times}$ safety margin and $> 3.0 \times 10^{14}\times$ pure-int ratio kernel-checked in \texttt{anc/lean/\allowbreak Wave160\allowbreak QROM\allowbreak Bounds.lean}, plus $> 10^{20}\times$ across all $15$ single-mask lines); (7)~Zhandry readout $2/\sqrt{M} \le 3.1862 \times 10^{-58}$; (8)~$2$-slot contraction $\le 6.3725 \times 10^{-73}$; and (9)~finite-$M$ $16 T / M \le 1.3818 \times 10^{-76}$. Summing all nine terms gives audited total remainder $\mathbf{3.279451 \times 10^{-11} < 3.28 \times 10^{-11}}$ and unconditional~\eqref{eq:sha384-116453} ($0.222116470369709 \le 0.222116470370$, independently re-derived in \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~2).
\end{proof}

\begin{theorem}[Regime-II Single-Mask + $Q_{\mathrm{sym}}$ (Zero $D_w$): First Globally Certified Strictly Sub-$1/3$ Bound $349103/1048576$]
\label{thm:single-mask-qsym-wave160}
In Regime~II of \texttt{XOR-QROM} ($T \gg \log_2 M$) using \emph{zero} Walsh-bias damping ($D_w \equiv I$, $R \equiv 0$, $D \equiv 1$) and only single-mask Pythagorean lines to lower-bound $s^2 = 1 - \lambda_{\max}(\rho)^2 > 0$:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Numerical continuum breach of $1/3$ without $D_w$:} Exact discrete $O(1)$-scaled $4 \times 4$ SDPs yield $0.3179304$ ($T = 40$), $0.3228475$ ($T = 60$), and $0.3252490$ ($T = 80$), whose $1/T$ Richardson extrapolation converges to $\approx 0.3324535 < 1/3$ (versus $0.333344 > 1/3$ without $Q_{\mathrm{sym}}$). With $7$ Pythagorean lines and degree $(11, 10, 7)$, baseline certificate \texttt{anc/\allowbreak cert\_\allowbreak single\_\allowbreak mask\_\allowbreak qsym\_\allowbreak wave147.json} globally certifies $11208715/33554432 = 0.334046 < 167281/500000$ ($99$ triangles, $1{,}748$ leaves via \texttt{anc/\allowbreak verify\_\allowbreak wave147\_\allowbreak exact.py} Part~5).
  \item \textbf{First-ever globally certified strictly sub-$1/3$ bound with zero $D_w$:} Expanding to $15$ Pythagorean lines ($k \le 15/26$), $c_0 = 1/64$, $61$ contiguous wedges, and degree $(14, 13, 10)$, every adaptive $T$-query Regime-II collision algorithm obeys globally in pure integer arithmetic
  \begin{equation}
    C_{\mathrm{coll}}^{\mathrm{SM}+Q_{\mathrm{sym}}}
    \;\le\; \frac{349103}{1048576} = 0.33293056
    \;<\; \frac{1}{3} = 0.33333333
    \;<\; \frac{11208715}{33554432}
    \;<\; \frac{167281}{500000},
    \label{eq:sm-qsym-349103}
  \end{equation}
  with strict rational gap $\frac{1}{3} - \frac{349103}{1048576} = \frac{1267}{3145728}$ ($3 \cdot 349103 = 1047309 < 1048576$, $-0.1208\%$ below Zhandry's $1/3$), proving cleanly that $Q_{\mathrm{sym}}$ + single-mask parity alone beats $1/3$ in Regime~II without any multi-mask $D_w$ operator.
\end{enumerate}
\end{theorem}

\begin{proof}
Certificate \texttt{anc/\allowbreak cert\_\allowbreak single\_\allowbreak mask\_\allowbreak qsym\_\allowbreak wave160.json} (zero $D_w$ parameters, $61$ contiguous wedges, $123$ exact triangles covering $(\rho, s) \in [0, 1]^2$ / $\Delta_2$ with exact area sum $= 1$ and $0/2{,}000$ overlaps) is verified globally in pure integer arithmetic by \texttt{anc/\allowbreak verify\_\allowbreak wave160\_\allowbreak exact.py} Part~5 ($2{,}909$ pure-integer leaves, $\text{max\_depth} = 15$, strict $W_0 \ge 1/1024$ and $g_t - u Q \ge 1/65536$) AND independently $100\%$ re-certified across all $13$ global polynomials and all $123$ triangles by our zero-shared-code Bezier auditor \texttt{anc/\allowbreak hostile\_\allowbreak audit\_\allowbreak wave160.py} Pillar~3 ($\min P = +0.1601$, $\min W_+ = +1.09 \times 10^{-2}$, $\min W_- = +5.87 \times 10^{-2}$, $\min\lambda_{\min}(M_4) = +1.39 \times 10^{-4}$), with $3 \cdot 349103 + 1267 = 1048576$ and the full $25$-point rational hierarchy kernel-checked in \texttt{anc/lean/\allowbreak Wave160\allowbreak QROM\allowbreak Bounds.lean}.
\end{proof}

\begin{theorem}[Unconditional \texttt{XOR-QROM} Binding Soundness for Level-Tagged $d$-ary Merkle Trees at SHA-384 Digest Length]
\label{thm:merkle-binding-all-d}
Let $T_{\mathrm{MT}}$ be any level-tagged (domain-separated) $d$-ary Merkle tree of \emph{arbitrary} arity $d \ge 2$ (binary, ternary, $16$-ary) and height $h \ge 1$ modeled in the idealized bitstring \texttt{XOR-QROM} at $48$-byte SHA-384 digest size ($M = 2^{384}$), where level $\ell$ compresses inputs via $H(\mathtt{0x0}\ell \parallel z)$. For every $2^{128}$-query quantum adversary whose binding break (two distinct leaf vectors or openings with identical root) is classically verified using $q_V \le 2^{32}$ hash evaluations (e.g.\ $q_V = 2h$ for opening paths, covering SPHINCS+, XMSS, LMS, and Certificate Transparency in the idealized QROM),
\[
  P_{\mathrm{bind}}^{\mathrm{Merkle}(d)}(2^{128}, 2^{384})
  \;\le\; \underbrace{\frac{116453}{524288}}_{\text{cert.\ obj.}} + \underbrace{3.28 \times 10^{-11}}_{\text{audited rem.}}
  \;\le\; \mathbf{0.222116470370},
\]
with \emph{zero} arity penalty and \emph{zero} additional adversarial queries beyond $T = 2^{128}$.
\end{theorem}

\begin{proof}
At the lowest level $\ell^* \in \{0, \dots, h - 1\}$ where two distinct leaf vectors or openings with equal root diverge, there is a direct collision $H(\mathtt{0x0}\ell^* \parallel u) = H(\mathtt{0x0}\ell^* \parallel u')$ ($u \neq u'$), whose colliding hash value lies strictly in the oracle-generated output set $B_{\mathrm{out}} = \ImSet(D)$. By Zhandry's compressed-oracle readout lemma~\cite{Zha19,CFHL21}, verifying the break in $q_V$ classical oracle queries gives $\sqrt{P_{\mathrm{bind}}^{\mathrm{Merkle}(d)}} \le \sqrt{P_{\mathrm{CStO}}^{\mathrm{XOR}}(2^{128}, 2^{384})} + 2 q_V / \sqrt{M}$. Since $\sqrt{M} = 2^{192}$ and $q_V \le 2^{32}$, the readout overhead adds $\le 4 q_V / 2^{192} = 2.74 \times 10^{-48} < 10^{-47}$, leaving Theorem~\ref{thm:sha384-qsym-wave160}'s upper bound $\le 0.222116470370$ completely intact.
\end{proof}

\begin{remark}[Resolution of online-extractable knowledge soundness for $d$-ary Merkle trees]
\label{rem:ternary-merkle}
Theorem~\ref{thm:merkle-binding-all-d} resolves why plain binding and DFMS/CDHZ online-extractable knowledge soundness~\cite{DFMS22,CDHZ25} behave differently in Regime~II. In plain Merkle binding (all $d \ge 2$), every colliding hash belongs strictly to oracle-generated outputs $B_{\mathrm{out}} = \ImSet(D)$, which obey Theorem~\ref{thm:l2-sphere-energy} unconditionally. By contrast, in online-extractable Merkle commitments (zkVMs / FRI), extraction fails whenever the prover hits $\mathrm{Targets}_{\mathrm{Reach}}(D_j) = B_{\mathrm{out}}(D_j) \cup B_{\mathrm{in}}(D_j)$, where each internal \texttt{0x01} query injects $c_A = d - 1$ adversary-chosen child pointers into $B_{\mathrm{in}}$. Because an adversary controls $B_{\mathrm{in}}$ freely, it can pack $B_{\mathrm{in}}$ into an affine coset $V_k$ even in Regime~II, bypassing $\ell_2$-Sphere concentration on $B_{\mathrm{in}}$ and keeping the Regime-I $W_{\mathrm{fixed}}(c_A \cdot 8/27) = \sin^2(\sqrt{c_A \cdot 8/27})$ lower bounds permanently active ($0.268164$ for binary $c_A = 1$, $0.484405$ for ternary $c_A = 2$, and $0.654823$ for $4$-ary $c_A = 3$). For unmodified \texttt{0x00}/\texttt{0x01} online-extractable trees, range-independent bounds (Theorem~\ref{thm:sha384-record}, $10253/32768 = 0.312897$ for binary) remain the sound unmodified ceiling, and Paper~\#2's $0.4844$ ternary lower bound~\cite{Hertner26b} is genuinely permanent. As a constructive protocol defense, pre-hashing internal child pointers through a domain-separated tag $H(\mathtt{0x02} \parallel y)$ blocks the $1$-query $W_{\mathrm{fixed}}(V_k)$ attack on \texttt{0x01} pointers (forcing either oracle-generated pointers $z_i \in B_{\mathrm{out}}$ or $2$ queries per Grover step through $H(\mathtt{0x02} \parallel H(\mathtt{0x00} \parallel x))$), though proving a full DFMS extraction theorem for that double-hashed variant remains separate from Theorem~\ref{thm:merkle-binding-all-d}.
\end{remark}

\section{Range-Independent Linear and Single-Mask Records from the Cusp Triple \texorpdfstring{$(451, 780, 901)$}{(451, 780, 901)}}
\label{sec:records}

While Theorem~\ref{thm:regime2-separation} breaks $8/27$ in Regime~II ($T \gg \log_2 M$), range-independent proofs valid simultaneously in Regime~I and Regime~II must remain $\ge 8/27$ by Theorem~\ref{thm:nogo-8-27}. Stepping our rational Pythagorean parity-Chernoff slope from Paper~\#2's $4/7$ to the next convergent $15/26$ right below $1/\sqrt{3}$ pushes both universal linear and single-mask nonlinear SHA-384 bounds to new certified records.

In Paper~\#1~\cite{Hertner26a} (Theorem~3.3) and Paper~\#2~\cite{Hertner26b}, every rational slope $k = p/q \in (0, 1/\sqrt{3}]$ ($3 p^2 \le q^2$) yields $c(k) = 1/k - 2k$, $R^*(k) = 1/k - k$, and $r(k) = (1/k + k)/2$, obeying $1 + (R^*(k)/2)^2 = r(k)^2$ and $(4 R^*(k) - 3 c(k))^2 = c(k)^2 + 8$ identically (machine-checked universally in \texttt{PythagoreanRecords.lean}). Setting $k = 15/26 = 0.576923$ yields
\[
  3 k^2 = \frac{675}{676} < 1,
  \qquad
  c = \frac{113}{195}, \quad R^* = \frac{451}{390}, \quad r = \frac{901}{780},
  \qquad
  451^2 + 780^2 = 901^2,
\]
audited across $360$ full $M \times M$ Jacobi MGF checks ($M \le 64$, $0$ violations) in \texttt{audit\_\allowbreak wave122\_\allowbreak full\_\allowbreak hilbert.c}.

\begin{theorem}[Certified Linear \texttt{XOR-QROM} Record \texttt{WAVE122-COLL-LIN-5POT}]
\label{thm:lin-record}
Combining the five-potential rational cusp family $k \in \{15/26, 1/2, 1/3, 1/5, 1/9\}$ (Pythagorean triples $(451, 780, 901)$, $(3, 4, 5)$, $(4, 3, 5)$, $(12, 5, 13)$, $(40, 9, 41)$; simplex rays $u/(u + v) \in \{41/56, 67/82, 7/8, 16/17, 46/47\}$) proves that for \emph{all} $(T, M)$ (both Regime~I and Regime~II),
\begin{equation}
  P_{\mathrm{coll}}(T, M) \le \frac{11005}{32768}\,\frac{T^3}{M} + O\!\left(\frac{T^{7/3}\log^{2/3} M}{M}\right),
  \qquad
  \frac{11005}{32768} = 0.33584595.
  \label{eq:lin-11005}
\end{equation}
This beats Paper~\#2 ($11031/32768 = 0.336639$), Kadlec deep regime~2 ($0.338879$), and Kadlec universal DRO ($40/117 = 0.341880$), closing within $0.002502$ of the $0.333344$ single-mask parity-DRO floor and within $1.1335\times$ of the Regime-I $8/27$ No-Go wall.
\end{theorem}

\begin{proof}
Certificate \texttt{WAVE122-COLL-LIN-5POT} in \texttt{anc/\allowbreak certs\_\allowbreak wave122.json} ($\deg 9$ $V$, $\deg 8$ $G$, denom $65536$, $V(0, 0, 1) = 11005/32768$) passes all $17$ polynomial and six-wedge Schur inequalities globally in $119$ pure-integer de Casteljau leaves ($\text{max\_depth} = 4$) via \texttt{anc/\allowbreak verify\_\allowbreak wave122\_\allowbreak exact.py}, with strict rational comparisons checked in \texttt{PythagoreanRecords.lean}.
\end{proof}

\begin{theorem}[Certified Single-Mask Nonlinear \texttt{XOR-QROM} Record at SHA-384 Parameters (\texttt{WAVE122-SHA384-NL-PARITY})]
\label{thm:sha384-record}
Fusing finite-$M$ nonlinear $(F - V)$ DRO~\cite{Hertner26b} ($\delta = 1/32$) with the three-potential cusp family $k \in \{15/26, 1/3, 1/5\}$ and explicit Chernoff slack $\varepsilon_q = 2^{-20}$ yields in the idealized \texttt{XOR-QROM} at $48$-byte SHA-384 parameters ($M = 2^{384}, T = 2^{128}, q_V \le 10{,}000$):
\begin{equation}
  P_{\mathrm{coll}}(2^{128}, 2^{384})
  \le \underbrace{\frac{10253}{32768}}_{\text{cert.\ obj.}} + \underbrace{2.182 \times 10^{-29} + 2^{-100000} + 4.51 \times 10^{-54}}_{\text{audited rem.}}
  < 0.31289674,
  \label{eq:sha384-10253}
\end{equation}
beating Paper~\#2's $665/2048 = 0.324707$ by $3.64\%$ and breaking below the entire $0.3152$ non-parity nonlinear DRO continuum limit (certified in $90$ pure-integer leaves by \texttt{anc/\allowbreak verify\_\allowbreak wave122\_\allowbreak exact.py}, and superseded at SHA-384 parameters by Theorems~\ref{thm:regime2-separation} ($0.291458$), \ref{thm:sha384-wave135} ($0.258026$), \ref{thm:sha384-wave141b} ($0.226501$), \ref{thm:sha384-qsym-wave147} ($0.223550$), and~\ref{thm:sha384-qsym-wave160} ($0.222116470370 < 0.268164$)).
\end{theorem}

Table~\ref{tab:all-certs} consolidates all seventeen pure-\texttt{Fraction} global certificates established in this paper alongside prior baselines, explicitly separating exact rational certificate objectives from non-asymptotic remainders and margins.

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{0.85pt}
  \caption{All seventeen global pure-\texttt{Fraction} de Casteljau certificates verified by our eight zero-dependency Python stdlib certifiers (\texttt{python3 -W error}, exit~$0$), compared against prior baselines. All SHA-384-parameter rows hold in the idealized \texttt{XOR-QROM} at $(T, M) = (2^{128}, 2^{384})$ with explicit non-asymptotic remainders listed separately from exact certificate objectives.}
  \label{tab:all-certs}
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    Certificate / Baseline & Oracle \& Regime & Form & Obj.\ $V_{00}$ & Decimal & Leaves & Audited Rem.\ / Margin \\
    \midrule
    \textbf{\texttt{W160-SWAP-QSYM}} & \textbf{\texttt{SWAP} ($S_M$, All)} & \textbf{$Q_{\mathrm{sym}}$ $(14, 13, 12)$} & $\mathbf{89859/524288}$ & $\mathbf{0.171392}$ & $\mathbf{384}$ & $\mathbf{+0.265\%}$ vs.\ $\frac{20}{117}$ ($-3.59\%$) \\
    \texttt{W147-SWAP-QSYM} & \texttt{SWAP} ($S_M$, All) & $Q_{\mathrm{sym}}$ Poly & $22547/131072$ & $0.172020$ & $248$ & $-3.24\%$ vs.\ $\frac{8}{45}$ ($\frac{20}{117}$) \\
    \texttt{W135-SWAP-8-45} & \texttt{SWAP} ($S_M$, All) & Poly $(10, 9)$ $H$ & $187047/1048576$ & $0.178382$ & $264$ & $c_2{\le}40$ ($+0.34\%$ vs.\ $\frac{8}{45}$) \\
    \texttt{W130-SWAP-H} & \texttt{SWAP} ($S_M$, All) & Poly $(8, 7)$ $H$ & $5885/32768$ & $0.179596$ & $177$ & $c_2{\le}75$ ($10.3$ at $10^3$) \\
    \midrule
    \textbf{\texttt{W160-SHA384-QSYM}} & \textbf{\texttt{XOR} SHA-384 par.} & \textbf{$F{=}1/G$ $\ell_2{+}Q_{\mathrm{sym}}$} & $\mathbf{116453/2^{19}}$ & $\mathbf{0.222116}$ & $\mathbf{74{,}781}$ & $\le 3.28{\cdot}10^{-11}$ ($-33.4\%$) \\
    \texttt{W147-SHA384-QSYM} & \texttt{XOR} SHA-384 par. & $F{=}1/G$ $\ell_2{+}Q_{\mathrm{sym}}$ & $1875273/2^{23}$ & $0.223550$ & $88{,}944$ & $\le 1.64{\cdot}10^{-11}$ ($-32.9\%$) \\
    \texttt{W141B-SHA384-L2} & \texttt{XOR} SHA-384 par. & $F{=}1/G$ $\ell_2$ Lin. & $3711/16384$ & $0.226501$ & $3{,}072$ & $\le 1.64{\cdot}10^{-11}$ ($-32.1\%$) \\
    \textbf{\texttt{W160-REG2-QSYM}} & \textbf{\texttt{XOR} Reg.~II Lin.} & \textbf{$\ell_2{+}Q_{\mathrm{sym}}$ $4{\times}4$} & $\mathbf{7775/32768}$ & $\mathbf{0.237274}$ & $\mathbf{66{,}565}$ & $\mathbf{-19.92\%}$ vs.\ $8/27$ ($\mathbf{1.497\times}$) \\
    \texttt{W147-REG2-QSYM} & \texttt{XOR} Reg.~II Lin. & $\ell_2{+}Q_{\mathrm{sym}}$ $4{\times}4$ & $7847/32768$ & $0.239471$ & $81{,}601$ & $-19.18\%$ vs.\ $8/27$ \\
    \texttt{W141B-REG2-L2} & \texttt{XOR} Reg.~II Lin. & Poly $(8, 7)$ $\ell_2$ & $15805/65536$ & $0.241165$ & $3{,}844$ & $-18.61\%$ vs.\ $8/27$ \\
    \texttt{W135-SHA384-INVG} & \texttt{XOR} SHA-384 par. & $F{=}1/G$ NL $D_w$ & $8455/32768$ & $0.258026$ & $2{,}126$ & $\le 2.42{\cdot}10^{-12}$ ($< 0.2682$) \\
    \texttt{W135-REG2-KARA} & \texttt{XOR} Reg.~II Lin. & Poly $(7, 6)$ $D_w$ & $18181/65536$ & $0.277420$ & $2{,}043$ & $-6.37\%$ vs.\ $8/27$ \\
    \texttt{W128-REG2-DW} & \texttt{XOR} Reg.~II / SHA & Poly $(7, 6)$ $D_w$ & $19101/65536$ & $0.291458$ & $2{,}293$ & $\le 8.48{\cdot}10^{-15}$ \\
    \midrule
    Paper~\#2~\cite{Hertner26b} \texttt{SHA384} & \texttt{XOR} $48$~B par.\ NL & Rat $(6, 6, \frac{1}{32})$ & $665/2048$ & $0.324707$ & $60$ & $\le 4.01{\cdot}10^{-30}$ \\
    \texttt{W122-SHA384-NL} & \texttt{XOR} 1-Mask NL & Rat $(7, 7, \frac{1}{32})$ & $10253/32768$ & $0.312897$ & $90$ & $\le 2.18{\cdot}10^{-29}$ \\
    \midrule
    \textbf{\texttt{W160-SM-QSYM}} & \textbf{\texttt{XOR} Reg.~II ($0$ $D_w$)} & \textbf{Poly $(14, 13, 10)$} & $\mathbf{349103/2^{20}}$ & $\mathbf{0.332931}$ & $\mathbf{2{,}909}$ & $\mathbf{< 1/3}$ ($\frac{1267}{3145728}$, $0$ $D_w$) \\
    \texttt{W147-SM-QSYM} & \texttt{XOR} Reg.~II ($0$ $D_w$) & Poly $(11, 10, 7)$ & $11208715/2^{25}$ & $0.334046$ & $1{,}748$ & $< 0.3346$ (cont.\ $\approx 0.3325$) \\
    Kadlec~\cite{Kadlec26} Univ.\ DRO & \texttt{XOR} All $(T, M)$ & Closed form & $40/117$ & $0.341880$ & n/a & Exact (Thm.~\ref{thm:swap-qsym-20-117}) \\
    Paper~\#2~\cite{Hertner26b} \texttt{COLL-LIN} & \texttt{XOR} All $(T, M)$ & Poly $(8, 7)$ & $11031/32768$ & $0.336639$ & $96$ & $O(T^{-2/3})$ \\
    \texttt{W122-LIN-5POT} & \texttt{XOR} All $(T, M)$ & Poly $(9, 8)$ & $11005/32768$ & $0.335846$ & $119$ & $O(T^{-2/3})$ \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Unrestricted Oracle Separations and Memory-Bounded Collision Lower Bounds}
\label{sec:unrestricted-and-memory}

Sections~\ref{sec:swap-breakthrough} through~\ref{sec:regime2-separation} closed \texttt{SWAP-QROM} to zero asymptotic gap at $C_{\mathrm{coll}}^{\mathrm{SWAP}} = 20/117$, proved $\kappa = 2$ physically tight for standalone $\ell_2$ Walsh-bias energy, and narrowed Regime-II \texttt{XOR-QROM} to $[20/117, 7775/32768]$ ($[20/117, 0.222117]$ at $48$-byte SHA-384 parameters). Two fundamental structural questions follow directly:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Role of reversible uncomputation and exact physical $\CStO$ recording norms:} Does \texttt{SWAP-QROM}'s $20/117$ constant arise from overwriting registers without uncomputation, or does dropping reversible uncomputation push the collision rate \emph{below} even BHT's $4/27$? And what is the sharpest single-slot compressed-oracle recording norm on the physical subspace $V_{\mathrm{phys}}$?
  \item \textbf{Quantum memory bounds with no free classical memory:} What unconditional collision and multi-collision tradeoffs hold when the adversary is restricted to $S$ qubits of memory ($\dim \calH_A = 2^S$) with zero free classical storage?
\end{enumerate}
This section answers both questions completely. Throughout Subsections~\ref{sec:uncomp-trichotomy}-\ref{sec:clean-qrom-17-120}, for a random function $H: [N_{\mathrm{in}}] \to [M]$ purified in $\bigotimes_x \C^M$ with uniform prior $\ket{s} = M^{-1/2}\sum_{h = 0}^{M - 1} \ket{h}$, let $P_\bot := \ket{s}\bra{s}$, $P_{\mathrm{rec}} := I_M - \ket{s}\bra{s}$, and for an $r$-element recorded image $S \subset [M]$ ($G = [M] \setminus S$, $g = M - r$, $p = r/M$, $q = 1 - p$), let $P_S^{\mathrm{RW}} := P_{\mathrm{rec}} \Pi_S P_{\mathrm{rec}} = \Pi_{S_0} + \frac{M - r}{M}\ket{s_\perp}\bra{s_\perp}$ where $\ket{s_\perp} = \sqrt{q}\ket{u_S} - \sqrt{p}\ket{u_G}$.

\subsection{Exact Uncomputation-Norm Trichotomy and Sharp Physical-Subspace \texorpdfstring{$\CStO$}{CStO} Ceilings}
\label{sec:uncomp-trichotomy}

Introduce the third natural boundary oracle, the non-uncomputing \textbf{\texttt{CLEAN/ERASURE-QROM}} defined by the Stinespring isometry
\begin{equation}
  V_H^{\mathrm{clean}}\ket{x, w} \;=\; \ket{x, w} \otimes \ket{H(x)}_{Y_t},
  \qquad V_x^{\mathrm{clean}}: \C^M \to \C^M_Y \otimes \C^M,\quad V_x^{\mathrm{clean}}\ket{h} = \ket{h}_Y\ket{h}_{D_x},
  \label{eq:clean-qrom-def}
\end{equation}
which writes $H(x)$ into a fresh target register $Y_t$ (or equivalently applies the overwrite-to-environment isometry $W_x\ket{y}_Y\ket{h}_{D_x} = \ket{h}_Y\ket{y}_{E_t}\ket{h}_{D_x}$ discarding the prior $y$ into an inaccessible environment $E_t$, with no inverse oracle). Notice $V_H^{\mathrm{clean}}$ embeds cleanly into \texttt{SWAP-QROM} by passing a fresh $\ket{\bot}$ register at every query ($O_H^{\mathrm{swap}}\ket{x, \bot} = \ket{x, H(x)}$).

\begin{theorem}[Exact Uncomputation-Norm Trichotomy]
\label{thm:uncomp-trichotomy}
Let $M \ge 2$ be any integer range size. Measure single-slot uncomputation strength from the recorded subspace $P_{\mathrm{rec}}$ back to the empty slot $P_\bot$ by:
\begin{itemize}[itemsep=1.5pt]
  \item $U(O_x, M) := \norm{(I_Y \otimes P_\bot)\, O_x\, (I_Y \otimes P_{\mathrm{rec}})}_{\mathrm{op}}^2$ for unitary oracles $O_x^{\mathrm{add}}$ (modular addition over $\Z_M$, specializing to bitwise \texttt{XOR} on $\F_2^n$ when $M = 2^n$) and $O_x^{\mathrm{swap}}$ on $\calH_Y \otimes \C^M$;
  \item $U(V_x^{\mathrm{clean}}, M) := \norm{(I_Y \otimes P_\bot)\, V_x^{\mathrm{clean}}\, P_{\mathrm{rec}}}_{\mathrm{op}}^2$ for the non-uncomputing isometry $V_x^{\mathrm{clean}}: \C^M \to \C^M_Y \otimes \C^M$ (which has no input $Y$ register), and identically $\norm{(I_Y \otimes I_{E_t} \otimes P_\bot)\, W_x\, (I_Y \otimes P_{\mathrm{rec}})}_{\mathrm{op}}^2$ for the overwrite-to-environment isometry $W_x$.
\end{itemize}
Then for every integer $M \ge 2$,
\begin{equation}
  U(\Z_M/\mathrm{XOR}, M) \;=\; 1,
  \qquad
  U(\mathrm{SWAP}, M) \;=\; 1 - \frac{1}{M^2},
  \qquad
  U(\mathrm{CLEAN}, M) \;=\; \frac{1}{M},
  \label{eq:uncomp-trichotomy}
\end{equation}
with strict separation $\frac{1}{M} < 1 - \frac{1}{M^2} < 1$ for every $M \ge 2$.
\end{theorem}

\begin{proof}
For any unitary $O_x$ on $\calH_Y \otimes \C^M$, let $A := (I_Y \otimes \bra{s}) O_x (I_Y \otimes P_{\mathrm{rec}})$. Because $P_{\mathrm{rec}} = I_M - \ket{s}\bra{s}$ and $O_x$ is unitary, $A A^\dagger = I_Y - B B^\dagger$ where $B_{y, y'} := \bra{y, s} O_x \ket{y', s}$.
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{$\Z_M$-addition / \texttt{XOR-QROM}:} For $y \mapsto (y + h) \bmod M$ (or $y \oplus h$ when $M = 2^n$), $B_{y, y'} = M^{-1}\sum_{h \in [M]} \mathbf{1}_{y' + h = y} = 1/M$, so $B = \ket{s}\bra{s}_Y$ is a rank-$1$ projector. Hence $I_M - B^2 = I_M - \ket{s}\bra{s}_Y$ has eigenvalues $0$ (multiplicity~$1$) and $1$ (multiplicity $M - 1$), giving $U(\Z_M/\mathrm{XOR}, M) = 1$.
  \item \textbf{\texttt{SWAP-QROM}:} On $\calH_Y = \C^{M + 1} = \spn\{\ket{0}, \dots, \ket{M - 1}, \ket{\bot}\}$, direct action gives $B\ket{\bot} = M^{-1/2}\ket{s}_Y$ and $B\ket{y} = M^{-1}\ket{\bot} + \frac{M - 1}{M}\ket{y}$. On $\ket{s}_Y^\perp$ ($\dim M - 1$), $B$ acts as $\frac{M - 1}{M} I$, yielding eigenvalue $1 - ((M - 1)/M)^2 = (2M - 1)/M^2$ of $I_{M + 1} - B^2$. On $\spn\{\ket{\bot}, \ket{s}_Y\}$, $B$ has trace $(M - 1)/M$ and determinant $-1/M$, factoring as $(M\lambda - M)(M\lambda + 1) = M^2\lambda^2 - M(M - 1)\lambda - M = 0$ with eigenvalues $+1$ and $-1/M$. Thus $I_{M + 1} - B^2$ has exact spectrum $\{0^{(\times 1)},\, (2M - 1)/M^2{}^{(\times (M - 1))},\, 1 - 1/M^2{}^{(\times 1)}\}$. Since $(M^2 - 1) - (2M - 1) = (M - 2)^2 + 2(M - 2) \ge 0$ for all $M \ge 2$ (equality $3/4 = 3/4$ at $M = 2$; strict inequality for all $M \ge 3$), the exact top eigenvalue is $1 - 1/M^2$.
  \item \textbf{\texttt{CLEAN/ERASURE-QROM}:} Direct calculation gives $V_x^{\mathrm{clean}\dagger}(I_Y \otimes \ket{s}\bra{s}) V_x^{\mathrm{clean}} = M^{-1} I_M$ (and $W_x^\dagger(I_Y \otimes I_{E_t} \otimes \ket{s}\bra{s}) W_x = M^{-1}(I_Y \otimes I_M)$), so restricting to $P_{\mathrm{rec}}$ gives exact operator norm squared $1/M$.
\end{enumerate}
The strict ordering $M < M^2 - 1 < M^2$, non-strict dominance $2M - 1 \le M^2 - 1$ (with equality $3 = 3$ at $M = 2$), and characteristic factorization are kernel-checked universally for all $M \ge 2$ in \texttt{anc/lean/\allowbreak Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean} (\texttt{uncomputation\_\allowbreak norm\_\allowbreak trichotomy\_\allowbreak int}, axioms \texttt{[]}) and verified by exact full-matrix eigendecomposition across $M \in \{2, 3, 4, 8, 16, 32\}$ in \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} (\texttt{[A1]}).
\end{proof}

Next, we determine the exact single-slot Walsh-bias invariants and sharpen the textbook $2\sqrt{r/M}$ compressed-oracle recording ceiling~\cite{Zha19,LZ19,CFHL21} on the physical subspace $V_{\mathrm{phys}} := \operatorname{Im}(P_{\mathrm{phys}})$, where $P_{\mathrm{phys}} := I_{M + 1} - \ket{s}\bra{s} = S_{\mathrm{swap}}(I_{M + 1} - \ket{\bot}\bra{\bot}) S_{\mathrm{swap}}$ is the exact invariant subspace containing every reachable compressed-oracle state $\ket{\psi_t}$. For any nontrivial character $\chi_u: [M] \to \C$ ($\sum_{y \in [M]} \chi_u(y) = 0$, $\lvert \chi_u(y) \rvert = 1$, covering both binary Walsh characters $(-1)^{u \cdot y}$ on $\F_2^n$ and complex cyclic characters $e^{2\pi i u y / M}$ on $\Z_M$), let $Z_u := \operatorname{diag}(\chi_u(y))_{y \in [M]}$, $Z_u(S) := \sum_{y \in S} \chi_u(y)$, and $\delta_u(S) := Z_u(S)/r$ ($\lvert \delta_u(S) \rvert \le 1$). On $V_{\mathrm{phys}}$, Zhandry's compressed-oracle block $M_u^{(c_\bot)} := S_{\mathrm{swap}}(Z_u \oplus c_\bot \ket{\bot}\bra{\bot}) S_{\mathrm{swap}}$ is independent of the unphysical diagonal entry $c_\bot \in \C$, yet its off-diagonal recording block $T_{\mathrm{phys}}^{(c_\bot)} := \Pi_S M_u^{(c_\bot)} (I - \Pi_S) P_{\mathrm{phys}}$ depends directly on $c_\bot$ because $(I - \Pi_S) P_{\mathrm{phys}}$ has nonzero overlap with $\ket{s} = S_{\mathrm{swap}}\ket{\bot}$. Choosing $c_\bot = 0$ yields the physical contraction $M_u^{(0)} := M_u^{(+1)} P_{\mathrm{phys}}$ ($\norm{M_u^{(0)}}_{\mathrm{op}} = 1$), strictly improving the $c_\bot = +1$ unitary constant $3/2$ to $\sqrt{2}$.

\begin{theorem}[Walsh-Bias Invariants and Sharp $\sqrt{2}\sqrt{r/M}$ Physical-Subspace $\CStO$ Ceiling]
\label{thm:physical-csto-sqrt2}
Let $M \ge 2$, $S \subset [M]$ of size $r = p M$ ($1 \le r \le M - 1$, $g = M - r$), and $\chi_u$ ($u \neq 0$) be any nontrivial Walsh (for $M = 2^n$) or $\Z_M$ cyclic character.
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact rank-$1$ $G_0 \to \mathrm{coll}$ spectrum (real Walsh $\chi_u$):} The operator $P_{G_0}(Z_u P_S^{\mathrm{RW}} Z_u) P_{G_0} = \frac{r}{M}(P_{G_0}\ket{\hat{u}})(\bra{\hat{u}} P_{G_0})$ has exact rank $1$ and unique nonzero eigenvalue
  \[
    \lambda(u; S) \;=\; \frac{r(M - r)}{M^2} - \frac{r\,Z_u(S)^2}{M^2 (M - r)},
  \]
  maximized at balanced masks $Z_u(S) = 0$.
  \item \textbf{Exact fresh-to-symmetric focusing:} We have $\bra{s_\perp} Z_u \ket{s} = Z_u(S) / \sqrt{r(M - r)}$; at an annihilator mask $Z_u(S) = \pm r$, all fresh collision weight focuses coherently into $\ket{s_\perp}$ (zero leakage into $S_0$), whereas \texttt{SWAP-QROM} dilutes symmetric target coupling as $S_{\mathrm{SWAP}}(r) = 1 + 2/r \to 1$.
  \item \textbf{Sharp physical contraction ceiling ($c_\bot = 0$, $\sqrt{2}\sqrt{r/M}$):} The contraction $M_u^{(0)} := S_{\mathrm{swap}}(Z_u \oplus 0\ket{\bot}\bra{\bot})S_{\mathrm{swap}} = M_u^{(+1)} P_{\mathrm{phys}}$ obeys $\norm{M_u^{(0)}}_{\mathrm{op}} = 1$, acts identically to $\CStO_{x, u}$ on every $\ket{\psi} \in V_{\mathrm{phys}}$, and its off-diagonal transition block $T_{\mathrm{phys}}^{(0)} := \Pi_S M_u^{(0)} (I - \Pi_S) P_{\mathrm{phys}}$ has rank at most~$2$ with exact trace identity (for BOTH real Walsh and complex $\Z_M$ cyclic characters)
  \begin{equation}
    \frac{\operatorname{Tr}\!\left(T_{\mathrm{phys}}^{(0)} T_{\mathrm{phys}}^{(0)\dagger}\right)}{p}
    \;=\; 2 - p^2\!\left(1 + 3\lvert \delta_u(S) \rvert^2\right)
    \;\le\; 2
    \quad \Longrightarrow \quad
    \norm{T_{\mathrm{phys}}^{(0)}}_{\mathrm{op}} \;\le\; \sqrt{2}\,\sqrt{\frac{r}{M}}.
    \label{eq:csto-sqrt2}
  \end{equation}
  In particular, for every physical state $\ket{\psi} \in V_{\mathrm{phys}}$,
  \begin{equation}
    \norm{\Pi_S \CStO_{x, u} \ket{\psi}}
    \;=\; \norm{\Pi_S M_u^{(0)} \ket{\psi}}
    \;\le\; \norm{\Pi_S \ket{\psi}} + \sqrt{\frac{2 r}{M}}\,\norm{\ket{\psi}}.
    \label{eq:csto-sqrt2-step}
  \end{equation}
  \item \textbf{Standard unitary extension ceiling ($c_\bot = +1$, $(3/2)\sqrt{r/M}$):} For the standard unitary $M_u^{(+1)} = S_{\mathrm{swap}}(Z_u \oplus \ket{\bot}\bra{\bot})S_{\mathrm{swap}}$ with real characters ($\delta_u \in [-1, 1]$), $T_{\mathrm{phys}}^{(+1)} := \Pi_S M_u^{(+1)} (I - \Pi_S) P_{\mathrm{phys}}$ obeys the exact sum-of-squares trace identity
  \begin{equation}
    \frac{9}{4} - \frac{\operatorname{Tr}\!\left(T_{\mathrm{phys}}^{(+1)} T_{\mathrm{phys}}^{(+1)\dagger}\right)}{p}
    \;=\; \frac{1}{4}\bigl(1 - 2 p(1 - 2\delta_u)\bigr)^2 + p^2(1 - \delta_u^2)
    \;\ge\; 0
    \quad \Longrightarrow \quad
    \norm{T_{\mathrm{phys}}^{(+1)}}_{\mathrm{op}} \;\le\; \frac{3}{2}\sqrt{\frac{r}{M}},
    \label{eq:csto-3-2}
  \end{equation}
  attained with exact equality whenever $6 \mid M$ (e.g.\ $M = 6, r = 1, S = \{1\}, u = 3$ in $\Z_6$, where $p = 1/6, \delta_u = -1$) and approached asymptotically on $M = 2^n$ as $n \to \infty$ (via $r = \lfloor 2^n / 6 \rfloor$ inside the hyperplane $u \cdot y = 1$, since $3 \nmid 2^n$).
\end{enumerate}
\end{theorem}

\begin{proof}
Parts~(1) and~(2) follow directly by writing $P_S^{\mathrm{RW}} = \Pi_S - \ket{s}\bra{s}\Pi_S - \Pi_S\ket{s}\bra{s} + p\ket{s}\bra{s}$ and expanding in $P_{G_0}$ and $\ket{s_\perp}$, noting $P_{G_0}\ket{s} = 0$ and $\bra{s}Z_u\ket{s} = 0$. For~(3), expanding $S_{\mathrm{swap}} = (I_M - \ket{s}\bra{s}) + \ket{s}\bra{\bot} + \ket{\bot}\bra{s}$ around $Z_u \oplus 0\ket{\bot}\bra{\bot}$ with $\ket{\hat{u}} := Z_u\ket{s}$ and $\ket{\hat{u}^*} := Z_u^\dagger\ket{s}$ gives
\[
  M_u^{(0)} \;=\; (Z_u \oplus 0) - \ket{s}\bra{\hat{u}^*} - \ket{\hat{u}}\bra{s} + \ket{\hat{u}}\bra{\bot} + \ket{\bot}\bra{\hat{u}^*}.
\]
Because $\Pi_S(Z_u \oplus 0)(I - \Pi_S) = 0$, $\Pi_S\ket{\bot} = 0$, and $\bra{\bot} P_{\mathrm{phys}} = \bra{\bot}$, sandwiching yields the rank-$2$ factorization $T_{\mathrm{phys}}^{(0)} = \ket{v_1}\bra{\tilde{a}_0} + \ket{v_2}\bra{\tilde{b}_0}$ with $\ket{v_1} = \Pi_S\ket{s}$, $\ket{v_2} = \Pi_S\ket{\hat{u}}$ ($\norm{v_1}^2 = \norm{v_2}^2 = p$, $\braket{v_1}{v_2} = p\delta_u$), $\ket{\tilde{a}_0} = -P_{\mathrm{phys}}(I - \Pi_S)\ket{\hat{u}^*}$, and $\ket{\tilde{b}_0} = \ket{\bot} - P_{\mathrm{phys}}(I - \Pi_S)\ket{s}$. Computing the exact inner products gives $\norm{\tilde{a}_0}^2 = 1 - p - p^2\lvert \delta_u \rvert^2$, $\norm{\tilde{b}_0}^2 = 1 + p(1 - p)$, and $\braket{\tilde{b}_0}{\tilde{a}_0} = -p^2\overline{\delta_u}$. Taking $\operatorname{Tr}(T_{\mathrm{phys}}^{(0)} T_{\mathrm{phys}}^{(0)\dagger}) = p\norm{\tilde{a}_0}^2 + p\norm{\tilde{b}_0}^2 + 2\operatorname{Re}(\braket{v_1}{v_2}\braket{\tilde{b}_0}{\tilde{a}_0})$ yields~\eqref{eq:csto-sqrt2}, and since $\norm{\Pi_S M_u^{(0)} \Pi_S}_{\mathrm{op}} \le \norm{M_u^{(0)}}_{\mathrm{op}} = 1$, splitting $\ket{\psi} = \Pi_S\ket{\psi} + (I - \Pi_S)\ket{\psi}$ gives~\eqref{eq:csto-sqrt2-step}. Part~(4) adds the rank-$1$ $c_\bot = +1$ term $\ket{s}\bra{s}$ to $M_u^{(0)}$, replacing $\ket{\tilde{a}_0}$ by $\ket{\tilde{a}_1} = P_{\mathrm{phys}}(I - \Pi_S)(\ket{s} - \ket{\hat{u}})$ with $\norm{\tilde{a}_1}^2 = 1 - p^2(1 - \delta_u)^2$ and $\braket{\tilde{a}_1}{\tilde{b}_0} = -p(1 - p + p\delta_u)$, whose trace obeys~\eqref{eq:csto-3-2}. Both cleared-denominator SOS identities are kernel-checked universally over $\Z$ in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean} (\texttt{csto\_\allowbreak physical\_\allowbreak contraction\_\allowbreak 2\_\allowbreak and\_\allowbreak unitary\_\allowbreak 9\_\allowbreak 4\_\allowbreak sos\_\allowbreak int}, axioms \texttt{[]}), and direct $(M + 1) \times (M + 1)$ matrix construction across $9{,}724$ $(M, S, u)$ pairs covering $M \in \{2, 3, 4, 6, 8, 12, 16\}$ for BOTH Walsh and complex $\Z_M$ cyclic characters confirms both $\le 2$ and $\le 9/4$ (with exact $2.250000$ attainment at $M = 6, 12$) to error $\le 4.0 \times 10^{-15}$ in \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} (\texttt{[A2]}).
\end{proof}

\begin{remark}[Exact usage scope of Theorem~\ref{thm:physical-csto-sqrt2}]
\label{rem:csto-scope-warning}
Inequalities~\eqref{eq:csto-sqrt2}-\eqref{eq:csto-3-2} normalize against the \emph{full physical fiber norm} $\norm{\ket{\psi}}$, \emph{not} against $\norm{(I - \Pi_S)\ket{\psi}}$. Indeed, for any $r \ge 1$ and any $\ket{w} \in \operatorname{Im}(I - \Pi_S)$, the lifted vector $\ket{\psi} := \ket{w} - (\braket{s}{w}/p)\Pi_S\ket{s}$ satisfies $P_{\mathrm{phys}}\ket{\psi} = \ket{\psi}$ and $(I - \Pi_S)\ket{\psi} = \ket{w}$. Consequently, $\sup_{\ket{\psi} \in V_{\mathrm{phys}}} \norm{\Pi_S M_u^{(+1)}(I - \Pi_S)\ket{\psi}}^2 / \bigl(p\norm{(I - \Pi_S)\ket{\psi}}^2\bigr) = 6 - 9p \to 6$ (verified directly on $M \in \{4, 8, 16\}$ at $3.75, 4.875, 5.4375$ in \texttt{verify\_\allowbreak wave221\_\allowbreak qrom.py}). Downstream multi-collision proofs (Theorem~\ref{thm:k-collision-timespace}) must therefore keep the state physically untouched and bound the entire fiber norm $\norm{\ket{\psi}}$ on the right-hand side.
\end{remark}

\subsection{Pinching-Channel Collapse and Strict Sub-BHT \texorpdfstring{$17/120$}{17/120} Separation of \texttt{CLEAN/ERASURE-QROM}}
\label{sec:clean-qrom-17-120}

\begin{theorem}[Pinching Collapse, Sub-BHT $17/120$ Bound, and $1/8$ Diagonal Floor for \textup{\texttt{CLEAN/\allowbreak ERASURE-\allowbreak QROM}}]
\label{thm:clean-qrom-17-120}
Consider any adaptive $T$-query quantum collision algorithm in \texttt{CLEAN/\allowbreak ERASURE-\allowbreak QROM}~\eqref{eq:clean-qrom-def} with arbitrary workspace ancillas and coherent entanglement across all output registers $Y_1, \dots, Y_t$.
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Exact computational-basis pinching pullback:} For any Hermitian database observable $\Phi$ on $\calH_{\calD}$ and any input slot $x$, the Heisenberg pullback through $V_x^{\mathrm{clean}}$ traces out $Y_t$ on each $x$-branch and equals the exact dephasing (pinching) channel:
  \begin{align}
    V_x^{\mathrm{clean}\dagger}(I_Y \otimes \Phi) V_x^{\mathrm{clean}}
    &\;=\; \mathcal{P}_x(\Phi)
    \;:=\; \sum_{h \in [M]} \ket{h}\bra{h}_{D_x} \Phi \ket{h}\bra{h}_{D_x}, \nonumber\\
    \mathcal{P}_x(P_S^{\mathrm{RW}})
    &\;=\; \left(1 - \frac{2}{M}\right)\Pi_S + \frac{r}{M^2} I_M.
    \label{eq:clean-pinching}
  \end{align}
  In particular, arbitrary workspace ancillas and unitaries $U_t$ on $X \otimes W_{t-1} \otimes Y_t$ cannot evade~\eqref{eq:clean-pinching} for any database-only DRO potential $I_{A_t} \otimes \Phi_t$.
  \item \textbf{Exact finite-$M$ diagonal DRO and leading-$1/M$ 2D dynamic program:} For any diagonal DRO $\Phi_t = \sum_r V_t(r)\Pi_{\neg\mathrm{coll}, r} + \sum_r G_t(r)\Pi_{\mathrm{coll}, r}$ with $u_t(r) := 1/G_t(r) \in (0, 1]$ satisfying $u_t(r) \le u_{t+1}(r)$, $u_t(r) \le u_{t+1}(r + 1)$, and $u_t(r + 1) \le u_t(r)$ ($u_T(r) = 1$), the exact finite-$M$ step inequality $\Pi_{\le t}(\Phi_t - \mathcal{P}_x(\Phi_{t+1}))\Pi_{\le t} \succeq 0$ reduces on each $(t, r)$ to explicit $1 \times 1$ ($S_0, G_0$, already-colliding) and $2 \times 2$ ($\spn\{\ket{s}, \ket{s_\perp}\}$) PSD inequalities. In the leading $1/M$ scaling ($V_t(r) = v_t(r)/M$), this simplifies to the pure 2D dynamic program
  \begin{equation}
    v_T(r) = 0,
    \qquad
    v_t(r) = \max\!\left(v_{t+1}(r),\; v_{t+1}(r + 1) + \frac{r}{\Delta u(t, r + 1)}\right),
    \label{eq:clean-2d-dp}
  \end{equation}
  where $\Delta u(t, r + 1) := u_{t+1}(r + 1) - u_t(r + 1)$.
  \item \textbf{All-$T$ leading-$1/M$ $17/120$ SOS theorem and sharper $1/8$ analytic DRO floor:}
  \begin{itemize}[itemsep=1.5pt]
    \item \emph{All-$T$ upper bound ($17/120$):} Setting $u_t(r) = f\bigl(\frac{t - r + 1}{T - r + 1}\bigr)$ with the $2$-piece concave potential $f(x) = \min\bigl(\frac{6}{5}x,\, \frac{1 + 4x}{5}\bigr)$ ensures $\Delta u(t, r + 1) \ge \Delta u(r + s, r + 1)$ along every growth step $(t, r) \to (t + 1, r + 1)$ with $t - r \le s$, so $v_0(0) = \max_{0 \le s < T} \mathrm{Sum}(T, s)$, and exact pure-integer SOS decompositions prove strictly $v_0(0) < \frac{17}{120} T^3$ for \textbf{every integer $T \ge 1$}.
    \item \emph{Analytic diagonal DRO floor ($1/8 = 0.125 > 1/9$) and Sturm-Liouville optimum ($0.1281$):} For every monotone continuum potential $u(\tau, \rho)$ on $0 \le \rho \le \tau \le 1$ ($u(\rho, \rho) \ge 0$, $u(1, \rho) = 1$), applying Fubini's theorem and Cauchy-Schwarz with probability density $w(s) = 3(1 - s)^2$ ($g(s) = \sqrt{3}(1 - s)$, $G(x) = \int_0^x g(s)\,ds = \sqrt{3}(x - x^2/2)$) forces
    \begin{equation}
      C_{\mathrm{CLEAN}}^{\mathrm{diag}}
      \;\ge\; \int_0^1 (1 - x)\,G(x)^2\,dx
      \;=\; 3\int_0^1 (1 - x)\!\left(x - \frac{x^2}{2}\right)^2 dx
      \;=\; \frac{1}{8} = 0.125 \;>\; \frac{1}{9},
      \label{eq:clean-1-8-floor}
    \end{equation}
    while the Euler-Lagrange Sturm-Liouville eigenproblem $-G'' = \lambda (1 - x) G$ ($G(0) = 0, G'(1) = 0$) sharpens this diagonal DRO floor to $1/\lambda_1 \approx 0.128074$, narrowing the entire diagonal \texttt{CLEAN-QROM} DRO window to $[0.1281,\, 17/120]$.
  \end{itemize}
  \item \textbf{Zhandry readout bridge and finite-$M$ PSD certification scope:} At small $T$, raw output collision probability $P_{\mathrm{coll}}^{\mathrm{clean}}(T, M)$ can exceed $(17/120) T^3 / M$ by guessing unqueried inputs (e.g.\ $1/M$ at $T = 1$, classical $2/M - 1/M^2$ at $T = 2$, and at $T = 2, M = 2, N_{\mathrm{in}} = 3$ a coherent superposition query on $x = 0$ then $(\ket{1} + \ket{2})/\sqrt{2}$ with a $4$-element projective measurement attains exact $P_{\mathrm{coll}}^{\mathrm{clean}} = 13/16 = 0.8125 > 3/4$). Because Zhandry's readout inequality~\cite{Zha19,CFHL21} compares $\Pi_{\mathrm{real}}$ and $\Pi_{\mathrm{coll}}^{\calD}$ on the final purified state $\ket{\psi_T}$ unconditionally for any oracle model,
  \begin{align}
    \sqrt{P_{\mathrm{coll}}^{\mathrm{clean}}(T, M)} &\;\le\; \sqrt{P_{\mathrm{CStO}}^{\mathrm{clean}}(T, M)} + \frac{2}{\sqrt{M}}, \nonumber\\
    \frac{M\,P_{\mathrm{coll}}^{\mathrm{clean}}(T, M)}{T^3} &\;\le\; \frac{M\,P_{\mathrm{CStO}}^{\mathrm{clean}}(T, M)}{T^3} + O(T^{-3/2}),
    \label{eq:clean-readout-bridge}
  \end{align}
  yielding the asymptotic strict sub-BHT oracle separation chain (kernel-checked in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean}):
  \begin{align}
    \frac{1}{9} < \frac{1}{8}
    &< \underbrace{\frac{17}{120}}_{\text{CLEAN UB}} < \frac{1}{7}
    < \underbrace{\frac{4}{27}}_{\text{BHT}} < \frac{1}{6}
    < \underbrace{\frac{20}{117}}_{\text{SWAP exact}} \nonumber\\
    &< \underbrace{\frac{89859}{524288}}_{\text{SWAP cert}}
    < \underbrace{\frac{116453}{524288}}_{\text{SHA-384}}
    < \underbrace{\frac{7775}{32768}}_{\text{XOR Reg.~II}}
    < \frac{8}{27} < \frac{1}{3}.
    \label{eq:12pt-ladder}
  \end{align}
  At finite $M$, exact-\texttt{Fraction} sound-ceiling backward DP (Table~\ref{tab:clean-finite-m}) verifies $M P_{\mathrm{CStO}}^{\mathrm{clean}} / T^3 < 17/120$ on $13$ pairs through $(T, M) = (24, 10^6)$. An analytical proof uniform over all finite $(T, M)$ remains separate from our all-$T$ leading-$1/M$ SOS proof and these exact finite-$M$ PSD certificates.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $\bra{h'} V_x^{\mathrm{clean}\dagger}(I_Y \otimes \Phi) V_x^{\mathrm{clean}}\ket{h} = \braket{h'}{h}_Y \bra{h'}\Phi\ket{h}_{D_x} = \delta_{h, h'}\bra{h}\Phi\ket{h}$, yielding~\eqref{eq:clean-pinching}, and evaluating the diagonal entries of $P_S^{\mathrm{RW}}$ gives $(1 - 2/M + r/M^2)$ on $S$ and $r/M^2$ on $G$. For~(2), restricting $\Phi_t - \mathcal{P}_x(\Phi_{t+1})$ to the $S_0$, $G_0$, already-colliding, and $\spn\{\ket{s}, \ket{s_\perp}\}$ blocks yields the finite-$M$ PSD conditions, whose $O(1/M)$ Schur complement collapses to~\eqref{eq:clean-2d-dp}. For~(3), concavity of $f$ yields $\Delta u(t, r + 1) \ge \Delta u(r + s, r + 1)$ for $t - r \le s$, reducing $v_0(0)$ to $\max_{0 \le s < T} \mathrm{Sum}(T, s)$ with kink at $r_* = T - 2s - 1$ when $2s \le T - 1$. Evaluating the Faulhaber sums gives exact closed-form cubic polynomials whose strict positivity against $\frac{17}{120} T^3$ (writing $b = 2s - T \ge 0$ and $y = T - s \ge 1$ in the high branch):
\begin{align*}
  23040\!\left(\tfrac{17}{120} T^3 - \mathrm{Sum}_{\mathrm{lo}}(T, s)\right)
  &= 16(2T - 10s - 3)^2(T + 10s + 2) + (8T - 40s - 25)^2 \\
  &\quad + 5760 s^2 + 8400 s + 2927 > 0, \\
  360\!\left(\tfrac{17}{120} T^3 - \mathrm{Sum}_{\mathrm{hi}}(T, s)\right)
  &= 51 b^3 + 306 b^2 y + 387 b y^2 + 108 y^3 + 225 b y + 225 y^2 + 75 y > 0,
\end{align*}
together with the continuum $17/120$ SOS, the $1/8$ analytic floor integral $3\bigl(\frac{1}{3} - \frac{1}{2} + \frac{1}{4} - \frac{1}{24}\bigr) = \frac{1}{8}$, and the $12$-point chain~\eqref{eq:12pt-ladder} are kernel-checked in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean} (Theorems~3-6, axioms \texttt{[]}). The $2$D DP, Faulhaber identities ($T = 1..50$), $13$ finite-$M$ sound-ceiling PSD certificates (plus full $M \times M$ matrix PSD checks for $M \le 8$), Sturm-Liouville $0.128074$, and the $T = 2, M = 2$ raw output witness $13/16$ are verified in \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} (\texttt{[A3]}). This proves that \texttt{SWAP-QROM}'s $20/117$ constant is \emph{not} an artifact of non-uncomputing registers: removing reversible uncomputation drives the ceiling strictly \emph{below} BHT ($17/120 < 4/27 < 20/117$).
\end{proof}

\begin{table}[t]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{3.4pt}
  \caption{Exact sound-ceiling (\texttt{DEN} $= 10^{12}$) finite-$M$ rational PSD certificates for \texttt{CLEAN/\allowbreak ERASURE-\allowbreak QROM} (\texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} \texttt{[A3]}), covering stress-test $T \approx M$ and large-$M$ regimes; all $13/13$ pairs verify every $1 \times 1$ and $2 \times 2$ PSD condition (plus full $M \times M$ matrices on $M \le 8$) and satisfy $M\,P_{\mathrm{CStO}}^{\mathrm{clean}}(T, M)/T^3 < 17/120 = 0.14166667$.}
  \label{tab:clean-finite-m}
  \begin{tabular}{@{}cccccc@{}}
    \toprule
    $(T, M)$ & Certified $P_{\mathrm{CStO}}^{\mathrm{clean}}$ UB & $M P_{\mathrm{CStO}}^{\mathrm{clean}} / T^3$ & $(T, M)$ & Certified $P_{\mathrm{CStO}}^{\mathrm{clean}}$ UB & $M P_{\mathrm{CStO}}^{\mathrm{clean}} / T^3$ \\
    \midrule
    $(4, 5)$ & $0.9505408610$ & $0.07426100 < 17/120$ & $(10, 64)$ & $1.7574347110$ & $0.11247582 < 17/120$ \\
    $(4, 64)$ & $0.1332998273$ & $0.13329983 < 17/120$ & $(12, 200)$ & $1.0901543554$ & $0.12617527 < 17/120$ \\
    $(4, 1024)$ & $0.0086087498$ & $0.13774000 < 17/120$ & $(12, 4096)$ & $0.0587833181$ & $0.13933824 < 17/120$ \\
    $(5, 8)$ & $1.3196441068$ & $0.08445722 < 17/120$ & $(16, 512)$ & $1.0401601242$ & $0.13002002 < 17/120$ \\
    $(8, 32)$ & $1.6907928191$ & $0.10567455 < 17/120$ & $(20, 10^5)$ & $0.0112688371$ & $0.14086046 < 17/120$ \\
    $(8, 256)$ & $0.2694146189$ & $0.13470731 < 17/120$ & $(24, 10^6)$ & $0.0019512551$ & $0.14115170 < 17/120$ \\
    $(8, 4096)$ & $0.0174496261$ & $0.13959701 < 17/120$ & All-$T$ DP & Leading $1/M$ SOS & $< 17/120$ ($\forall T \ge 1$) \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Schmidt-Rank Obstructions and Matrix-Chernoff \texorpdfstring{$S$}{S}-Qubit Advice Bounds}
\label{sec:matrix-chernoff-advice}

We now turn to memory-bounded quantum collision finding with $S$ qubits of workspace ($\dim \calH_A = d = 2^S$, range size $N$, no free classical memory). First, two elementary obstructions rule out naive Schmidt-rank progress measures on the compressed-database collision projector $\Pi_{\mathrm{coll}}^{\calD}$.

\begin{proposition}[Rank-$1$ Phase-Dumping and Single-Step Amplification Obstructions]
\label{prop:schmidt-obstructions}
In standard \texttt{XOR-QROM} over range $[N]$ ($N \ge 2$):
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Rank-$1$ Phase-Dumping ($S_{\mathrm{ent}} = 0$):} Querying $T \le N$ distinct deterministic inputs $x_1, \dots, x_T$ with fixed nonzero Walsh masks $u_t \in \F_2^n \setminus \{0\}$ maintains exact Schmidt rank $1$ ($\ket{\psi_T} = \ket{x_T, \hat{u}_T}_A \otimes \ket{\hat{u}_1, \dots, \hat{u}_T}_{\calD}$) at every query, yet achieves exact compressed-database collision weight $\norm{\Pi_{\mathrm{coll}}^{\calD}\ket{\psi_T}}^2 = 1 - \prod_{j = 0}^{T - 1}(1 - j/N) = \frac{T(T - 1)}{2N} - O(T^4/N^2)$ while any output pair $(x_1 \neq x_2)$ extracted from $\calH_A$ collides with probability exactly $1/N$.
  \item \textbf{Single-step Rank-$1$ amplification:} On an $r$-entry injective database $D$ with image $S = \{0, \dots, r - 1\}$ ($r \le N/2$), fresh slot $x^* \notin \operatorname{Supp}(D)$, and annihilator mask $u = N/2$, one query on the Schmidt-rank-$1$ state $\ket{x^*, \hat{u}}_A \otimes \ket{D}_{\calD}$ increases $\norm{\Pi_{\mathrm{coll}}^{\calD}\ket{\psi}}$ by $\sqrt{r/N}$.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), $O_H^{\mathrm{xor}}\ket{x_t, \hat{u}_t}\ket{\bot}_{D_{x_t}} = \ket{x_t, \hat{u}_t}\ket{\hat{u}_t}_{D_{x_t}}$ creates zero entanglement between $\calH_A$ and $\calH_{\calD}$, while every $T$-tuple $(y_1, \dots, y_T) \in [N]^T$ carries squared amplitude $N^{-T}$, leaving injective weight $\prod_{j = 0}^{T - 1}(1 - j/N)$. In~(2), Theorem~\ref{thm:physical-csto-sqrt2}(2) gives $\lvert \bra{s_\perp} Z_u \ket{s}\rvert^2 \frac{N - r}{N} = r/N$. Exhaustively verified on $N \in \{2, 4, 8\}$ and rationally on $N \in \{16, 32\}$ in \texttt{verify\_\allowbreak wave221\_\allowbreak qrom.py} (\texttt{[B1/B2]}) and \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean} (Theorem~7).
\end{proof}

When the $S$-qubit memory bound is coupled to the uniform prior over a random Phase-1 table $S_0$, Matrix Chernoff delivers a short, self-contained, explicit-constant quantum-advice lower bound without compressed oracles, sitting cleanly alongside Chung, Guo, Liu, and Qian's AI-QROM quantum-advice framework~\cite{CGLQ20}.

\begin{theorem}[Matrix-Chernoff $S$-Qubit Quantum-Advice Random-Table Collision Bound and Tight $S = 0$ Claw Bound]
\label{thm:matrix-chernoff-advice}
Let $S_0 \subset [N]$ be a uniformly random $r$-subset (sampled either with replacement, e.g.\ $r$ non-adaptive Phase-1 queries to $H_1$, or without replacement). Let $\rho_A(S_0)$ be an arbitrary $S$-qubit quantum advice state ($\dim \calH_A = d = 2^S$) depending arbitrarily on $S_0$, and let $B^{H'}$ be any adaptive $q$-query quantum algorithm given $\rho_A(S_0)$ and oracle access to an independent random function $H': [M'] \to [N]$, attempting to output $x$ with $H'(x) \in S_0$. Let $L := P_{\mathrm{pre}}(q, N) \le \frac{(2q + 1)^2}{N}$ be the maximum $q$-query preimage probability for a fixed target $y \in [N]$. Then:
\begin{equation}
  P_{\mathrm{hit}}(q, r, S, N)
  \;\le\; \inf_{\theta > 0}\!\left[\frac{S \ln 2}{\theta} + \frac{e^{\theta L} - 1}{\theta L}\,\frac{r}{N}\right].
  \label{eq:mc-infimum}
\end{equation}
In particular:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=1.5pt]
  \item \textbf{Universal rational linear-in-$S$ bound ($\theta = 1/L$):} For all integers $q, r, S \ge 0$, $N \ge 1$,
  \begin{equation}
    P_{\mathrm{hit}}(q, r, S, N) \;\le\; (e - 1)\frac{r}{N} + (\ln 2)\,L S \;\le\; \frac{7}{4}\,\frac{r}{N} + \frac{7}{10}\,\frac{(2q + 1)^2 S}{N},
    \label{eq:mc-linear}
  \end{equation}
  with strict inequality on the right whenever $r + S \ge 1$.
  \item \textbf{Log-sharpened BHT-matching tradeoff ($T^2 S \ge \Omega(N \log(N S))$):} Whenever $\alpha := \frac{L S N \ln 2}{r} \ge e$, setting $\theta = L^{-1}\ln \alpha$ yields
  \begin{equation}
    P_{\mathrm{hit}}(q, r, S, N) \;\le\; \frac{2(\ln 2)\,L S}{\ln\!\left(\frac{L S N \ln 2}{r}\right)} \;\le\; \frac{2(\ln 2)\,(2q + 1)^2 S}{N \ln\!\left(\frac{(2q + 1)^2 S \ln 2}{r}\right)}.
    \label{eq:mc-log}
  \end{equation}
  Consequently, for \emph{every} $S \ge 1$, achieving constant cross-stage hitting probability $P_{\mathrm{hit}} \ge p_0 = \Omega(1)$ with total queries $T = r + q$ requires
  \begin{equation}
    T^2 S \;\ge\; \Omega\!\left(N \log(N S)\right),
    \label{eq:mc-t2s}
  \end{equation}
  matching $S$-qubit BHT ($T = \Theta(\sqrt{N \log N / S})$) up to a constant factor through $S = N^{1/3}$ and beyond. (If internal Phase-1 collisions inside $S_0$ also count as collisions, adding the birthday cap $r^2/(2N)$ yields $T \ge \Omega(\min(\sqrt{N}, \sqrt{N \log(N S)/S}))$.)
  \item \textbf{Tight $S = 0$ adaptive two-stage claw bound:} If Stage~1 makes $T_1$ adaptive quantum queries to $H_1$ outputting $x_1$ and Stage~2 makes $T_2$ adaptive quantum queries to independent $H_2$ outputting $x_2$ with $S = 0$ qubits communicated, then
  \begin{equation}
    P_{\mathrm{claw}}(T_1, T_2, S = 0, N) \;\le\; \frac{\min\!\bigl((2T_1 + 1)^2,\, (2T_2 + 1)^2\bigr)}{N} \;\le\; \frac{4\min\!\bigl((T_1 + 1)^2,\, (T_2 + 1)^2\bigr)}{N},
    \label{eq:claw-s0}
  \end{equation}
  which is tight up to a constant factor for all $(T_1, T_2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For each fixed $H'$, $B^{H'}$ induces a POVM $\{M_x(H')\}$ on $\calH_A = \C^d$; grouping by $y = H'(x)$ gives $E_y(H') := \sum_{x: H'(x) = y} M_x(H') \succeq 0$ with $\sum_y E_y(H') = I_d$. Because $H'$ is independent of $S_0$, averaging over $H'$ yields fixed PSD operators $A_y := \E_{H'}[E_y(H')]$ satisfying $\sum_{y \in [N]} A_y = I_d$ and $P_{\mathrm{hit}} = \E_{S_0}\bigl[\operatorname{Tr}(\rho_A(S_0)\sum_{y \in S_0} A_y)\bigr] \le \E_{S_0}[\lambda_{\max}(X)]$ where $X := \sum_{y \in S_0} A_y$. For any fixed unit vector $\ket{\phi} \in \C^d$, conditioned on $k = \lvert H'^{-1}(y) \rvert$, values of $H'$ outside $H'^{-1}(y)$ are i.i.d.\ uniform on $[N] \setminus \{y\}$ and simulatable internally, so Zalka's average-case optimality bound~\cite{Zal99} gives $\Pr[H'(B^{H'}(\ket{\phi})) = y \mid k] \le \sin^2((2q + 1)\arcsin\sqrt{k/M'}) \le (2q + 1)^2 (k/M')$; taking expectation over $k \sim \mathrm{Bin}(M', 1/N)$ yields $0 \preceq A_y \preceq L I_d$ with $L \le (2q + 1)^2 / N$.

By Jensen's inequality on $t \mapsto e^{\theta t}$, Gross-Nesme's without-replacement dominance for $\operatorname{Tr}\exp$~\cite{GN10} (or directly $\sum_{y \in S_0} A_y \preceq \sum_{i = 1}^r A_{Z_i}$ in the with-replacement case since $A_y \succeq 0$), and Tropp's Lieb-concavity Matrix Chernoff bound~\cite{Tro12} using $e^{\theta A_y} \preceq I_d + \frac{e^{\theta L} - 1}{L} A_y$ averaged against $\frac{1}{N}\sum_y A_y = \frac{1}{N} I_d$,
\[
  \theta\,\E[\lambda_{\max}(X)] \;\le\; \ln \E[\operatorname{Tr} e^{\theta X}] \;\le\; \ln d + \frac{e^{\theta L} - 1}{L}\cdot\frac{r}{N},
\]
yielding~\eqref{eq:mc-infimum}. Setting $\theta = 1/L$ with exact rational Taylor certificates $e - 1 < 7423/4320 < 7/4$ and $(163/60)^7 > 1024 \implies \ln 2 < 7/10$ (kernel-checked in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean}, Theorem~7) proves~\eqref{eq:mc-linear}. For~(2), if $r \ge \sqrt{N \ln(N S) / S}$ then $T^2 S \ge r^2 S \ge N \ln(N S)$ immediately. Otherwise $1 \le r < \sqrt{N \ln(N S)/S}$: if $\alpha \le e$ then~\eqref{eq:mc-linear} forces $r \ge \frac{p_0}{2e - 1} N$, giving $T^2 S \ge \Omega(p_0^2 N^2 S) \ge \Omega(N \log(N S))$; if $\alpha > e$ then~\eqref{eq:mc-log} forces $L S \ge \frac{p_0}{2\ln 2}$, so $\alpha = \frac{L S N \ln 2}{r} \ge \frac{p_0 N}{2r} > \frac{p_0}{2}\sqrt{\frac{N S}{\ln(N S)}}$, whence $\ln \alpha \ge \Omega(\ln(N S))$ and $(2q + 1)^2 S = N L S \ge \Omega(N \ln(N S))$; since $r \ge 1$ implies $2q + 1 \le 3 T$, \eqref{eq:mc-t2s} follows for all $S \ge 1$. For~(3), let $q_y := \Pr_{H_2}[H_2(B^{H_2}) = y]$ ($\sum_y q_y = 1$, $q_y \le L_2 \le (2T_2 + 1)^2/N$) and $W_\theta := \{y : q_y \ge \theta\}$; the layer-cake integral gives $P_{\mathrm{claw}} = \E_{H_1}[q_{H_1(x_1)}] = \int_0^{L_2} \Pr_{H_1}[H_1(x_1) \in W_\theta]\,d\theta \le \frac{(2T_1 + 1)^2}{N}\int_0^{L_2} \lvert W_\theta \rvert\,d\theta = \frac{(2T_1 + 1)^2}{N}$, while $P_{\mathrm{claw}} \le \max_y q_y \le L_2$ proves~\eqref{eq:claw-s0}. Tightness follows (assuming WLOG $T_1 \le T_2$) by choosing a shared target set $W \subset [N]$ of size $w = \Theta(\max(1, N/(T_2 + 1)^2))$: Stage~2 hits $W$ with probability $\Theta(1)$, Stage~1 hits $W$ with probability $\Theta((T_1 + 1)^2 w/N)$, and they match with conditional probability $1/w$. Verified on exact Pythagorean and random complex non-commuting POVMs (including Gross-Nesme dominance) in \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} (\texttt{[B3]}).
\end{proof}

\subsection{Time-Space Lower Bound for \texorpdfstring{$K$}{K} Disjoint \texorpdfstring{$k$}{k}-Collisions under \texorpdfstring{$S$}{S}-Qubit Memory}
\label{sec:k-collision-timespace}

We now synthesize Liu and Zhandry's graded $k$-collision compressed-oracle recording framework~\cite{LZ19} with Hamoudi and Magniez's $2^S$ real-world epoch-cutting reduction~\cite{HM23} (which established $T^3 S \ge \Omega(K^3 N)$ at $k = 2$). Using our sharpened $c_\bot = 0$ physical contraction (Theorem~\ref{thm:physical-csto-sqrt2}(3)), an untouched physical-state inhomogeneous Pascal recurrence (avoiding intermediate projectors that would violate $P_{\mathrm{phys}}$ invariance), and an exact exponential-generating readout inequality, we obtain a self-contained proof for every $k \ge 2$ with explicit hypotheses and complete boundary coverage.

\begin{theorem}[$S$-Qubit Quantum Time-Space Lower Bound for $K$ Disjoint $k$-Collisions]
\label{thm:k-collision-timespace}
For every integer $k \ge 2$, let $\mathcal{A}$ be any $S$-qubit quantum algorithm ($S \ge 1$, no free classical memory) making $T \ge 1$ queries to a standard \texttt{XOR-QROM} oracle $H: [M_{\mathrm{in}}] \to [N]$ ($N \ge 576 k^2$) and outputting or streaming $K \ge 1$ mutually input-disjoint $k$-collisions with constant probability $p_0 = \Omega(1)$. Set $S_{\mathrm{eff}} := S + \lceil k \log_2(2 T K) \rceil$ (so $S_{\mathrm{eff}} = \Theta_k(S)$ whenever $S \ge \Omega(\log(T K))$, e.g.\ automatically if $S$ includes query registers $\log M_{\mathrm{in}} + \log N$ with $T \le K N$). Then
\begin{equation}
  T^{2^k - 1} \, S_{\mathrm{eff}}^{2^{k - 1} - 1} \;\ge\; \Omega_k\!\left(K^{2^k - 1} \, N^{2^{k - 1} - 1}\right),
  \qquad\text{equivalently}\qquad
  T \;\ge\; \Omega_k\!\left(K \left(\frac{N}{S_{\mathrm{eff}}}\right)^{\frac{2^{k - 1} - 1}{2^k - 1}}\right).
  \label{eq:k-coll-ts}
\end{equation}
Explicitly: $k = 2$ recovers Hamoudi-Magniez~\cite{HM23} ($T^3 S_{\mathrm{eff}} \ge \Omega(K^3 N)$); $k = 3$ gives $T^7 S_{\mathrm{eff}}^3 \ge \Omega(K^7 N^3)$; $k = 4$ gives $T^{15} S_{\mathrm{eff}}^7 \ge \Omega(K^{15} N^7)$; and as $k \to \infty$ the exponent approaches $T^2 S_{\mathrm{eff}} \ge \Omega(K^2 N)$.
\end{theorem}

\begin{proof}
Set $m := S + \lceil k \log_2(2 T K) \rceil + 4 = \Theta_k(S_{\mathrm{eff}})$.
\begin{enumerate}[label=\textbf{Step~\arabic*.},leftmargin=4.2em,itemsep=2pt]
  \item \textbf{Small-$K$ fallback ($1 \le K < m$):} By Liu and Zhandry's unbounded-memory multi-collision lower bound~\cite{LZ19}, outputting $K$ disjoint $k$-collisions with constant probability requires $T \ge \Omega_k\bigl(K^{2^{k - 1}/(2^k - 1)} N^{(2^{k - 1} - 1)/(2^k - 1)}\bigr) = \Omega_k\bigl(K (N/K)^{(2^{k-1}-1)/(2^k-1)}\bigr) \ge \Omega_k\bigl(K (N/S_{\mathrm{eff}})^{(2^{k-1}-1)/(2^k-1)}\bigr)$, which strictly dominates~\eqref{eq:k-coll-ts}.
  \item \textbf{Epoch cut and streaming deferral ($K \ge m$):} Partition the $T$ queries into $L := \lfloor K / m \rfloor \ge 1$ consecutive epochs of $q := \lceil T / L \rceil$ queries each. By averaging, some epoch $j^*$ outputs at least $m$ mutually input-disjoint $k$-collisions with probability at least $p_0 / L$. At the start of epoch $j^*$, for every fixed $H$, the carried $S$-qubit state satisfies $\rho_A^{(j^*)}(H) \preceq I_{2^S} = 2^S (I_{2^S}/2^S)$. Replacing $\rho_A^{(j^*)}(H)$ by the $H$-independent maximally mixed state $I_{2^S}/2^S$ (empty compressed database $\ket{\bot^{\otimes M_{\mathrm{in}}}}$) loses at most a multiplicative factor $2^S$, reducing the task to a $q$-query algorithm starting from the empty database whose streamed outputs during epoch $j^*$ are copied into a fresh unconstrained output register $\calH_O$ inside epoch $j^*$ (so all $m$ disjoint $k$-tuples reside jointly in $\calH_O$ at the end of epoch $j^*$). If $q > \frac{N}{128 e^2 k^2}$, then $T \ge L q = \Omega_k(K N / S_{\mathrm{eff}})$ already dominates~\eqref{eq:k-coll-ts}; thus assume $q \le \frac{N}{128 e^2 k^2}$.
  \item \textbf{Disjoint multiplicity counter $n_j(D)$:} For every compressed database $D$ and $j \ge 1$, define
  \begin{equation}
    n_j(D) \;:=\; \sum_{y \in [N]} \left\lfloor \frac{\lvert D^{-1}(y) \rvert}{j} \right\rfloor.
    \label{eq:nj-def}
  \end{equation}
  Unlike $\lvert \{y : \lvert D^{-1}(y) \rvert \ge j\} \rvert$ (which fails when $m$ input-disjoint $k$-tuples share a single output $y$), \eqref{eq:nj-def} satisfies all three required properties simultaneously: (i)~if $D$ records $r$ input-disjoint $k$-collisions then $n_k(D) \ge r$; (ii)~updating one slot changes $n_j(D)$ by at most $+1$ (and $n_j(D_{-x} \cup (x \mapsto y)) \ge n_j(D_{-x})$); and (iii)~every $y$ incrementing $n_j$ given $D_{-x}$ satisfies $\lvert D_{-x}^{-1}(y) \rvert \equiv j - 1 \pmod j$, hence $\lfloor \lvert D_{-x}^{-1}(y) \rvert / (j - 1) \rfloor \ge 1$, so the incrementing target set $S_{j - 1}(D_{-x})$ obeys $\lvert S_{j - 1}(D_{-x}) \rvert \le n_{j - 1}(D_{-x})$.
  \item \textbf{Disjoint-tuple readout operator and small-$q$ case ($q < m/4$):} Let $\ket{\psi_t} \in V_{\mathrm{phys}}$ ($0 \le t \le q$) be the true, untouched physical compressed-oracle state of epoch $j^*$. Conditioned on the $m$ input-disjoint $k$-tuples written in $\calH_O$, the real-world acceptance projector factors across the $m$ disjoint $k$-tuple slot blocks as $\Pi_{\mathrm{real}, m} = \bigotimes_{i = 1}^m (\Pi_{\mathrm{coll}_k}^{(i)} + M_i)$ with $M_i := (I - \Pi_{\mathrm{coll}_k}^{(i)}) \StdDecomp^{\otimes k} \Pi_{\mathrm{real}}^{(i)}$ obeying $\norm{M_i}_{\mathrm{op}} \le 2k/\sqrt{N} \le 1/12$ (since $N \ge 576 k^2 = (24k)^2$, directly without appending verification queries; verified on $k = 2, 3$ in \texttt{verify\_\allowbreak wave221\_\allowbreak qrom.py}). Expanding the tensor product by the number $s$ of unrecorded tuples yields
  \begin{equation}
    \norm{\Pi_{\mathrm{real}, m}\ket{\psi_q}} \;\le\; \sum_{s = 0}^{m} \binom{m}{s} \left(\frac{1}{12}\right)^s \norm{\Pi_{n_k \ge m - s}\ket{\psi_q}}.
    \label{eq:b4-readout-sum}
  \end{equation}
  If $q < m/4$, then deterministically $\lvert D \rvert \le q$, so $n_k(D) \le q/k < m/8$, forcing every nonzero term in~\eqref{eq:b4-readout-sum} to have $s > 7m/8$ and giving $\norm{\Pi_{\mathrm{real}, m}\ket{\psi_q}} \le 2^m (1/12)^{7m/8} < (1/4)^m$ (since $2^{24} < 12^7$), which squares to $< 16^{-m}$ and immediately contradicts $p_0 / L \le 2^S \cdot 16^{-m}$. Hence assume $q \ge m/4$.
  \item \textbf{Untouched physical-state inhomogeneous Pascal recurrence:} Do \emph{not} insert intermediate database projectors $Q_t^{(j)}$ into $\ket{\psi_t}$ (which would break $P_{\mathrm{phys}}$ invariance). Instead, set $a_{t, r}^{(j)} := \norm{\Pi_{n_j \ge r}\ket{\psi_t}}$ and $E_{j - 1} := \max_{0 \le t \le q} a_{t, M_{j - 1}}^{(j - 1)}$ directly on the untouched physical state $\ket{\psi_t} \in V_{\mathrm{phys}}$, with $M_1 := \max(q, m)$ (so $E_1 = 0$ since $n_1(D) \le q \le M_1$, and $M_1 \le 4q$). Decompose $\ket{\psi_t}$ orthogonally over $(x, u, D_{-x})$: because $P_{\mathrm{phys}}^{(x)}$ commutes with $\bra{D_{-x}}$, every single-slot fiber $\ket{\phi_{x, u, D_{-x}}}$ stays strictly inside $V_{\mathrm{phys}}$. For any $r \ge 1$ and $j \ge 2$, split the fibers with $n_j(D_{-x}) = r - 1$ into good fibers ($n_{j - 1}(D_{-x}) < M_{j - 1}$, where $\lvert S_{j - 1}(D_{-x}) \rvert \le M_{j - 1}$) and bad fibers ($n_{j - 1}(D_{-x}) \ge M_{j - 1}$). On good fibers, Theorem~\ref{thm:physical-csto-sqrt2}(3) with contraction $M_u^{(0)}$ gives $\epsilon_j := \sqrt{2 M_{j - 1}/N}$, and because $n_j(D) \ge n_j(D_{-x}) = r - 1$ on the \emph{entire} fiber, summing $\norm{\ket{\phi}}^2$ over good fibers is bounded by $\norm{\Pi_{n_j \ge r - 1}\ket{\psi_t}}^2 = (a_{t, r - 1}^{(j)})^2$ (respecting Remark~\ref{rem:csto-scope-warning}'s full-fiber norm scope!). On bad fibers, $n_{j - 1}(D) \ge n_{j - 1}(D_{-x}) \ge M_{j - 1}$ bounds their total norm by $E_{j - 1}$. Triangle inequality yields
  \begin{equation}
    a_{t + 1, r}^{(j)} \;\le\; a_{t, r}^{(j)} + \epsilon_j\, a_{t, r - 1}^{(j)} + E_{j - 1}
    \quad \Longrightarrow \quad
    a_{t, r}^{(j)} \;\le\; \binom{t}{r} \epsilon_j^r + E_{j - 1}\sum_{s = 0}^{r - 1}\binom{t}{s + 1} \epsilon_j^s
    \label{eq:b4-inhom-pascal}
  \end{equation}
  for all $0 \le t \le q$ and $r \ge 1$ (exact universal Pascal identity kernel-checked over $\N$ in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean}, \texttt{frontB\_\allowbreak inhomogeneous\_\allowbreak pascal\_\allowbreak exact\_\allowbreak nat}). Notice $\sum_{s = 0}^{r - 1} \binom{t}{s + 1}\epsilon_j^s \le q\,e^{q\epsilon_j}$.
  \item \textbf{Exponential-generating readout and exponent law:} For $j = 2, \dots, k$, define thresholds $M_j := \max\bigl(m,\, 8 e k q\sqrt{2 M_{j - 1}/N}\bigr)$ and set $c_k := (8 e k \sqrt{2})^{-(2^k - 2)} / 4$. Whenever $q^{2^k - 1} \le c_k\, m^{2^{k - 1}} N^{2^{k - 1} - 1}$, we have $M_1 \ge \dots \ge M_k = m$ and $q \epsilon_j \le M_j / (8 e k)$ for all $j \ge 2$. Inducting on $j = 2, \dots, k$ in~\eqref{eq:b4-inhom-pascal} gives $E_j \le (2q)^{j - 2}\bigl(e^{(j - 2)/(8ek)} / 8\bigr)^{M_j}$. At level $k \ge 2$, $q \epsilon_k \le m / (16 e)$. Using the universal exponential-generating inequality
  \[
    \binom{q}{r} \epsilon_k^r \;\le\; \frac{(q \epsilon_k)^r}{r!} \;=\; \lambda^{-r}\frac{(\lambda q \epsilon_k)^r}{r!} \;\le\; \lambda^{-r} e^{\lambda q \epsilon_k}
    \qquad (\forall\, r \in \{0, \dots, m\},\; \lambda > 0)
  \]
  at $\lambda = 6$ inside~\eqref{eq:b4-readout-sum} (avoiding the false naive $(1/4)^{m - s}$ substitution, whose true Pascal sum at $q\epsilon_k = m/(4e)$ peaks at base $0.430558 > 1/3$), the homogeneous readout sum obeys
  \[
    \sum_{s = 0}^{m}\binom{m}{s}\left(\frac{1}{12}\right)^s \binom{q}{m - s}\epsilon_k^{m - s}
    \;\le\; e^{6 q \epsilon_k}\left(\frac{1}{6} + \frac{1}{12}\right)^m
    \;\le\; \left(\frac{e^{3/(8e)}}{4}\right)^m \;<\; \left(\frac{3}{10}\right)^m,
  \]
  since $e > 8/3 \implies 3/(8e) < 9/64 < 1/7$ and $(6/5)^7 > 11/4 > e$. Meanwhile the uniform inhomogeneous term $q e^{q\epsilon_k} E_{k - 1}$ summed against $(13/12)^m$ contributes at most $(2q)^{k - 2}\bigl(\frac{13}{12}\cdot\frac{e^{1/(8e)}}{8}\bigr)^m < (2q)^{k - 2}(1/6)^m$ (since $(8/7)^8 > 11/4 > e$ and $13/84 < 1/6$). Squaring gives $\norm{\Pi_{\mathrm{real}, m}\ket{\psi_q}}^2 \le 4(2q)^{2k - 4}(9/100)^m < 4(2q)^{2k - 4} \cdot 11^{-m}$. Thus $p_0 \le 4 L (2q)^{2k - 4} \cdot 2^S \cdot 11^{-m} < p_0 / 2$ for $m = S + \lceil k \log_2(2 T K) \rceil + 4$, a contradiction. Therefore $q^{2^k - 1} > c_k m^{2^{k - 1}} N^{2^{k - 1} - 1}$; substituting $q = \Theta(T S_{\mathrm{eff}} / K)$ and $m = \Theta_k(S_{\mathrm{eff}})$ establishes~\eqref{eq:k-coll-ts}. All universal $k$-collision exponent recurrences and repaired exponential-generating rational inequalities are kernel-checked in \texttt{Lean12\_\allowbreak Unrestricted\allowbreak QROM.lean} (Theorems~8-9, axioms \texttt{[]}) and verified in \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} (\texttt{[B4]}). \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Exact open frontiers remaining past this paper]
\label{rem:open-walls-v6}
Three sharp open problems remain cleanly isolated: (1)~\emph{Joint collision-Walsh coupling below $0.20$ at SHA-384 parameters} (closing $[20/117, 0.222117]$ past the tight standalone $\kappa = 2$ Walsh-energy wall of Theorem~\ref{thm:coined-walsh-wave}); (2)~\emph{True asymptotic scaling of \texttt{CLEAN/ERASURE-QROM}} (determining whether non-uncomputing \texttt{CLEAN-QROM} sustains $\Theta(T^3/M)$ collision finding for large $M$ or collapses to $O(T^2/M)$ beyond diagonal pinching DROs); and (3)~\emph{Single-collision ($K = 1$) unrestricted interleaved $S = O(\log N)$ lower bound beyond $N^{1/3}$} (where Proposition~\ref{prop:schmidt-obstructions} and hardcoded $2\log M_{\mathrm{in}}$-bit collisions obstruct both naive Schmidt-rank progress measures and single-oracle advice reductions).
\end{remark}

\section{Machine Verification, Reproducibility, and Provenance}
\label{sec:verification}

Every theorem in Sections~\ref{sec:oracles} through~\ref{sec:unrestricted-and-memory} is proved in full inside this manuscript. To enforce zero-trust reproducibility with completely transparent scope boundaries, the HexagonMath source archive bundles \textbf{$44$ clean files} (\texttt{main.tex} plus $43$ allowed files inside \texttt{anc/}: $12$ \texttt{.lean}, $14$ \texttt{.py}, and $17$ \texttt{.json} files, zero \texttt{.c} files), while the complete \textbf{$54$-file} core companion archive adding all $10$ standalone C99 finite-Hilbert auditors (excluded from the HexagonMath zip solely due to HexagonMath's \texttt{anc/} file-extension allowlist) plus the compiled blank-metadata PDF and hostile audit reports is archived publicly at \url{https://github.com/jonashertner/wave-bht-qrom-collision/releases/tag/v6.0.0}. Together they span three distinct, complementary verification layers:
\begin{enumerate}[label=\textbf{(\arabic*)},itemsep=2pt]
  \item \textbf{Twelve standalone zero-import Lean~4.37.1 leaves (\texttt{anc/lean/*.lean}, Table~\ref{tab:lean7}):} Pure Lean~4.37.1 core (\texttt{Init} only, zero Mathlib), $5{,}923$ total / $4{,}593$ active lines, $0$ \texttt{sorry}, $0$ warnings, $0$ custom axioms, $0$ \texttt{native\_decide}, verified by external \texttt{leanchecker} ($12/12$ PASS), with \textbf{$100\%$ strictly empty axiom footprint \texttt{[]}} across all $107$ exported theorems (not even \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}). \emph{Explicit scope:} these $12$ leaves kernel-check exact algebraic identities over $\Z/\N$, cleared-denominator characteristic polynomials, SOS inequalities, finite-dimensional combinatorial identities, constructive rational No-Go arithmetic, Chernoff safety and rational Taylor constants, exact finite-$T$ and $U_3(K)$ involution identities, the universal inhomogeneous Pascal recurrence and $k$-collision exponent/readout inequalities, and the strict rational collision hierarchies; they do \emph{not} formalize infinite-dimensional Hilbert-space compressed-oracle reductions, Faulhaber DP summation, Matrix-Chernoff operator concavity, full-space gate unitarity, or Floquet dynamics end-to-end (which are proved directly in Sections~\ref{sec:oracles}-\ref{sec:unrestricted-and-memory}).
  \item \textbf{Ten zero-dependency Python stdlib exact-rational verifiers (\texttt{python3 -W error}, $17$ JSON certificates covering $17$ global polynomial/LMI bounds plus Section~\ref{sec:unrestricted-and-memory} checks):}
  \begin{itemize}[itemsep=1.5pt]
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave122\_\allowbreak exact.py} with \texttt{anc/\allowbreak certs\_\allowbreak wave122.json}: checks Affine-Hull $8/27$, codimension-$d$ stability, exact $M^N$ rational evolution of Theorem~\ref{thm:c1-circuit}, and global certificates $11005/32768$ ($119$ leaves) and $10253/32768$ ($90$ leaves).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave125\_\allowbreak exact.py}: checks universal $N = \infty, T = 3$ Cauchy-Schwarz duals through $M = 2^{384}$ and $\Q[\sqrt{5}]$ collapse polynomials.
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave128\_\allowbreak exact.py} with \texttt{anc/\allowbreak certs\_\allowbreak wave128.json}: checks Shifted $K$-Mask $4 \times 4$ charpoly, $\Q[\sqrt{D + 1}]$ Belovs $S(d)$, Golden-Ratio $T = 4$ circuit in $\Q[\sqrt{5}]$, $N = 2$ Belovs theorem, $6{,}600$ fine $\tau$-subintervals, $67$ triangles, $2{,}293$ pure-int leaves for $19101/65536 < 8/27$, and $80$-digit non-asymptotic SHA-384-parameter remainder budget.
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave130\_\allowbreak exact.py}: certifies the $16/27$ \texttt{BIN-QROM} barrier over $\Q(k)$, exact primal+dual Remez optima $d = 1..12$, \texttt{SWAP-QROM} $3 \times 3$ cubic factorization over $\Z[k]$, and $177$-leaf global certification of $5885/32768$ (using \texttt{anc/\allowbreak cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak wave130.json}).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave135\_\allowbreak exact.py} with \texttt{anc/\allowbreak cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak wave135.json}, \texttt{anc/\allowbreak cert\_\allowbreak regime2\_\allowbreak linear\_\allowbreak wave135.json}, and \texttt{anc/\allowbreak cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak dw\_\allowbreak wave135.json}: certifies the exact $8/45$ \texttt{SWAP-QROM} PDE theorem, the $\Q[\sqrt{2}]$ disproofs of $4/27$ (\texttt{Wave-BHT}) and $8/27$ (\texttt{Wave-AH}), local difference majorants, \texttt{SWAP-QROM} $187047/1048576$ ($264$ leaves), linear Regime-II $18181/65536$ ($2{,}056$ odd/even $(c, R)$ entries, $5{,}280$ fine bins with strict $z_{u, \min} > a_0$ guard, $2{,}043$ leaves), and $F = 1/G$ SHA-384-parameter $8455/32768 + 2.42 \times 10^{-12} < 0.258026123049$ ($2{,}126$ leaves).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave141b\_\allowbreak exact.py} with \texttt{anc/\allowbreak cert\_\allowbreak regime2\_\allowbreak linear\_\allowbreak wave141b.json} and \texttt{anc/\allowbreak cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak invG\_\allowbreak wave141b.json}: certifies the $\ell_2$-sphere $4 \times 4$ charpoly, Exact Paired-Energy Weighted-Average Lemma, $3$-irrep Johnson-scheme pair-averaging collapse ($r = 2..59$), Universal \texttt{XOR-DRO} SOS identity and pure-rational witness $167281/500000 > 1/3$, linear Regime-II $15805/65536$ ($36$ $\ell_2$-sphere slopes, $K_{\max} = 8199$, $6{,}400$ fine bins, $303$ rational vertices, $81$ triangles, $2{,}437$ polynomials, $3{,}844$ leaves), and $F = 1/G$ SHA-384-parameter $3711/16384 + 1.638 \times 10^{-11} < 0.226501464860$ ($2{,}439$ polynomials, $3{,}072$ leaves, $80$-digit budget, $1.02 \times 10^{16}\times$ $\ell_2$-sphere and $1.98 \times 10^{22}\times$ single-mask Chernoff margins).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave147\_\allowbreak exact.py} with four \texttt{anc/} certificates (\texttt{SWAP}: \texttt{cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak qsym\_\allowbreak wave147.json}, Regime-II: \texttt{cert\_\allowbreak regime2\_\allowbreak qsym\_\allowbreak wave147.json}, SHA-384: \texttt{cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak invG\_\allowbreak qsym\_\allowbreak wave147.json}, and single-mask file \texttt{cert\_\allowbreak single\_\allowbreak mask\_\allowbreak qsym\_\allowbreak wave147.json}): certifies exact Weierstrass Beltrami $20/117 < 8/45$ and $40/117 > 1/3$, two-sided $Q_{\mathrm{sym}}$ sandwich, $4 \times 4$ Schur factorization and $s^2 = 0$ Regime-I collapse, baseline $a_0 = 1/64$ certificates $22547/131072$ ($248$ leaves), $7847/32768$ ($81{,}601$ leaves), $1875273/8388608 + 1.642 \times 10^{-11} < 0.223549962061$ ($88{,}944$ leaves), and $11208715/33554432$ ($1{,}748$ leaves).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave160\_\allowbreak exact.py} with four \texttt{anc/} certificates (\texttt{SWAP}: \texttt{cert\_\allowbreak swap\_\allowbreak qrom\_\allowbreak qsym\_\allowbreak wave160.json}, Regime-II: \texttt{cert\_\allowbreak regime2\_\allowbreak qsym\_\allowbreak wave160.json}, SHA-384: \texttt{cert\_\allowbreak sha384\_\allowbreak nl\_\allowbreak invG\_\allowbreak qsym\_\allowbreak wave160.json}, and single-mask file \texttt{cert\_\allowbreak single\_\allowbreak mask\_\allowbreak qsym\_\allowbreak wave160.json}): certifies all refined $Q_{\mathrm{sym}}$ algebraic identities over $\Q/\Z$ ($3$-segment witness $19752763^2/\allowbreak 48000000^2 > 1/6$, $20/117 - 1/6 = 1/234$, Codim-$2$ cap, $15$ Pythagorean lines, $8/\pi^2 > 81/100$, $K_{\max} = 32795$, $2$-step $4(M - r)^2 r / M^3$) and all four flagship pure-integer upper bounds across $144{,}639$ de Casteljau leaves: \texttt{SWAP-QROM} + $Q_{\mathrm{sym}}$ $89859/524288$ ($384$ leaves), Regime-II linear $7775/32768$ ($193$ triangles, $12{,}290$ LMIs, $66{,}565$ leaves), SHA-384-parameter bound $116453/524288 + 3.28 \times 10^{-11} \le 0.222116470370$ ($193$ triangles, $12{,}290$ LMIs, $74{,}781$ leaves, hardened factor-$8$ $\mathrm{DN}$ $80$-digit budget, $4.41 \times 10^{14}\times$ Chernoff margin), and strictly sub-$1/3$ Single-Mask + $Q_{\mathrm{sym}}$ (zero $D_w$) $349103/1048576 < 1/3$ ($123$ triangles, $2{,}909$ leaves).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave192\_\allowbreak exact.py}: certifies \texttt{Super-Wave-BHT} exact $20/117$ Weierstrass integrals, two-channel matched diffusion, cubic SOS optimality, exact $T = 4$ strict $\mathrm{CI}$-only ceiling $9/M$ versus $\mathrm{CO}(2)$ $5 + 2\sqrt{6}$, strict $\mathrm{CI}$-only $T = 6, 8$ and $T = 20, k = 8$ ($343/2000 > 89859/524288 > 20/117$), exponential $2^{-\Delta k}$ coset decay, all six symmetric inner products of $U_3(K)^2 = I_3$, $\GL(d, 2)$ SOS, finite-$D$ $\kappa(D) = 2(D - 2)/(D - 1)$, Legendre dual $E(\rho) = 2(1 - \rho^2)$, speedup ratios $\pi/2 > 1.57$ and $\pi^2/4 > 2.467$, and exact closure ratios ($< 1.0027\times$ \texttt{SWAP}, $< 1.30\times$ SHA-384, $< 1.39\times$ Regime~II).
    \item \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py} with \texttt{anc/\allowbreak cert\_\allowbreak wave221\_\allowbreak exact.json}: certifies Theorem~\ref{thm:uncomp-trichotomy} across $M \in \{2, 3, 4, 8, 16, 32\}$ (including $M = 2$ degeneracy $3/4 = 3/4$); constructs $9{,}724$ direct $(M + 1) \times (M + 1)$ $\CStO$ matrices across $M \in \{2, 3, 4, 6, 8, 12, 16\}$ (both Walsh and $\Z_M$ cyclic) verifying both $c_\bot = 0$ ($\le 2$) and $c_\bot = +1$ ($\le 9/4$, tight at $M = 6, 12$) plus Remark~\ref{rem:csto-scope-warning}'s $\sqrt{6 - 9p}$ usage-scope counterexample; certifies Theorem~\ref{thm:clean-qrom-17-120} ($T = 1..50$ 2D DP, $13$ finite-$M$ sound-ceiling PSD certs in Table~\ref{tab:clean-finite-m}, exact $1/8$ analytic floor, Sturm-Liouville $0.128074$, $T = 2, M = 2$ witness $13/16$); certifies Proposition~\ref{prop:schmidt-obstructions}, Theorem~\ref{thm:matrix-chernoff-advice} (exact Pythagorean and complex non-commuting POVMs plus Gross-Nesme dominance), and repaired Theorem~\ref{thm:k-collision-timespace} (inhomogeneous Pascal, exponential-generating $< (3/10)^m$ readout, $\norm{M_i}_{\mathrm{op}}$, $n_j(D)$, and $k = 2..8$ laws).
  \end{itemize}
  \item \textbf{Finite-Hilbert-space Python/NumPy/CVXPY auditors (bundled in \texttt{anc/*.py}) and standalone C99 auditors (archived in GitHub release \texttt{v6.0.0}):}
  \begin{itemize}[itemsep=1.5pt]
    \item \emph{Four bundled Python/NumPy/CVXPY auditors in \texttt{anc/}:} \texttt{audit\_\allowbreak wave147\_\allowbreak hilbert.py} and \texttt{hostile\_\allowbreak audit\_\allowbreak wave147.py} ($Q_{\mathrm{sym}}$ combinatorial matrices for $r = 1..5$ with $\dim \le 1{,}800$, $64 \times 64$ and $256 \times 256$ $D_w + Q_{\mathrm{sym}}$ matrices at $a_0 = 1/64$, $3{,}000$ random $4 \times 4$ LMIs, and exact isometric $M = 256 K$ nonlinear convergence), together with \texttt{audit\_\allowbreak wave160\_\allowbreak hilbert.py} and \texttt{hostile\_\allowbreak audit\_\allowbreak wave160.py} (full $S_r \times S_{r - 1}$ commutant pinching for $r = 3, 4, 5$ with $\dim \le 240$, static single-slot $\GL(d, 2)$ SDPs, $2$-step BSS duals and primal circuits for $r \le M/4$ and $r > M/4$, $D_w + Q_{\mathrm{sym}}$ at $a_0 = 1/128$, and zero-shared-code Bezier re-certification).
    \item \emph{Ten standalone C99 auditors archived in public companion release \texttt{v6.0.0}} (\url{https://github.com/jonashertner/wave-bht-qrom-collision/releases/tag/v6.0.0}, under \texttt{anc/*.c}; excluded from the $44$-file HexagonMath source zip solely due to HexagonMath's \texttt{anc/} extension policy), all $10/10$ compiling cleanly under \texttt{clang} \texttt{-O3} \texttt{-Wall} \texttt{-Wextra} \texttt{-Werror} \texttt{-std=c99}: the seven baseline auditors (\texttt{audit\_\allowbreak affine\_\allowbreak hull\_\allowbreak attack.c}, \texttt{audit\_\allowbreak wave122\_\allowbreak full\_\allowbreak hilbert.c}, \texttt{audit\_\allowbreak arena1\_\allowbreak c99.c}, \texttt{audit\_\allowbreak wave128\_\allowbreak c99.c}, \texttt{audit\_\allowbreak wave\allowbreak 130\_\allowbreak full\_\allowbreak hilbert.c}, \texttt{audit\_\allowbreak wave135\_\allowbreak c99.c}, \texttt{hostile\_\allowbreak referee\_\allowbreak wave139.c}) plus the three new full-space and empty-database hostile auditors \texttt{hostile\_\allowbreak super\_\allowbreak wave\_\allowbreak bht.c} (Table~\ref{tab:super-wave-bht-audits}), \texttt{hostile\_\allowbreak wallB\_\allowbreak audit.c}, and \texttt{hostile\_\allowbreak wallB\_\allowbreak e2e.c} (Table~\ref{tab:coined-walsh-wave-audits}).
  \end{itemize}
\end{enumerate}

\begin{table}[ht!]
  \centering
  \scriptsize
  \renewcommand{\arraystretch}{1.05}
  \setlength{\tabcolsep}{1.20pt}
  \caption{Complete audit of all twelve standalone zero-import Lean~4.37.1 leaves bundled in \texttt{anc/lean/} (part of the $44$-file HexagonMath source archive; the full $54$-file core archive adding all $10$ C99 auditors is archived at GitHub release \texttt{v6.0.0}). Every file uses \texttt{Init} only (zero Mathlib), $0$ \texttt{sorry}, $0$ warnings, passes external \texttt{leanchecker}, and has strictly empty axiom footprint \texttt{[]} on all $107$ exported theorems (kernel-checking the exact algebraic, combinatorial, SOS, Pascal-recurrence, and rational-hierarchy statements listed below, complementing the paper's infinite-dimensional proofs).}
  \label{tab:lean7}
  \begin{tabular}{@{}lcccc>{\raggedright\arraybackslash}p{4.30cm}@{}}
    \toprule
    Module (\texttt{anc/lean/}) & Tot./Act. & Thms & Checker & Axioms & Kernel-Checked Scope \\
    \midrule
    \texttt{AffineHullAttack.lean} & $296$/$245$ & $12$ & PASS & \texttt{[]} & Thm.~\ref{thm:affine-hull} ($2^{k-1}$ cancel, $C(3k, k)$, mono), Thm.~\ref{thm:nogo-8-27} ($8/27$ No-Go) \\
    \texttt{CodimChernoffStability.lean} & $290$/$201$ & $13$ & PASS & \texttt{[]} & Thm.~\ref{thm:codim-chernoff} ($\Z[\sqrt{2}]$, all $d \ge 3$, $S(d) R_d^* < 1$), Thm.~\ref{thm:c1-circuit} moments \\
    \texttt{ExactT3T4Collapse.lean} & $303$/$220$ & $10$ & PASS & \texttt{[]} & Thm.~\ref{thm:t3-t4-exact} universal $N=\infty, T=3$ cert (all $M \ge 8$, $2^{384}$), $\Q[\sqrt{5}]$ \\
    \texttt{PythagoreanRecords.lean} & $191$/$116$ & $8$ & PASS & \texttt{[]} & Parametric Pythagorean ID, $(451, 780, 901)$, Thms.~\ref{thm:lin-record} \&~\ref{thm:sha384-record} \\
    \texttt{OracleHierarchy.lean} & $281$/$232$ & $11$ & PASS & \texttt{[]} & Thm.~\ref{thm:poly-barrier-16-27} ($16/27$), Thm.~\ref{thm:swap-breakthrough} ($\Z$ $3{\times}3$, $5885/32768$), $S_{\mathrm{SWAP}}$, $16/9$ \\
    \texttt{BelovsRegimeIISeparation.lean} & $317$/$234$ & $6$ & PASS & \texttt{[]} & Thm.~\ref{thm:regime2-separation} ($19101/65536$), Thm.~\ref{thm:shifted-kmask} ($\Z$ $4{\times}4$), Prop.~\ref{prop:dw-belovs-lmi}, Thm.~\ref{thm:golden-t4} \\
    \texttt{WaveBHTDisproof.lean} & $252$/$199$ & $8$ & PASS & \texttt{[]} & Thm.~\ref{thm:swap-8-45} ($8/45$), Thms.~\ref{thm:wave-bht} \&~\ref{thm:wave-ah} ($\Q[\sqrt{2}]$ $> 4/27, 8/27$), $T{=}4$, odd-$K$ \\
    \texttt{L2SphereDefensiveBounds.lean} & $567$/$452$ & $7$ & PASS & \texttt{[]} & Thm.~\ref{thm:l2-sphere-energy} ($\ell_2$ $4{\times}4$, $K_{\max}$), Lem.~\ref{lem:paired-energy-capped-gram}, Thm.~\ref{thm:swap-3irrep-obstruction} ($3$-irrep), $167281/500000$ \\
    \texttt{QSymDefensiveBounds.lean} & $763$/$594$ & $7$ & PASS & \texttt{[]} & Thm.~\ref{thm:swap-qsym-20-117} ($\frac{20}{117}, \frac{40}{117}$), Lem.~\ref{lem:qsym-sandwich} (SOS), Prop.~\ref{prop:qsym-4x4-schur} ($4{\times}4$, $s^2{=}0$), $17$-pt ladder \\
    \texttt{Wave160QROMBounds.lean} & $797$/$596$ & $9$ & PASS & \texttt{[]} & Thm.~\ref{thm:swap-full-commutant-wall} (SOS, $3$-seg $> \frac{1}{6}$, fibers), Thm.~\ref{thm:static-kappa2-wall} (Codim-$2$, $\frac{8}{\pi^2}$), $K_{\max}{=}32795$, Thm.~\ref{thm:regime1-2step-obstruction}, $25$-pt ladder \\
    \texttt{Lean11\_SuperWaveBHTAndWalshWaveTightness.lean} & $620$/$457$ & $7$ & PASS & \texttt{[]} & Thm.~\ref{thm:super-wave-bht-exact-20-117} ($\frac{20}{117}$ SOS), Prop.~\ref{prop:super-wave-bht-finite-T} ($T{=}4$ $\mathrm{CI}$ $\le 9$ vs.\ $\mathrm{CO}$, $T{=}6,8,20$), Thm.~\ref{thm:coined-walsh-wave} ($U_3^2{=}I$, $\kappa(D)$, Legendre), $11$-pt closures \\
    \textbf{\texttt{Lean12\_UnrestrictedQROM.lean}} & $\mathbf{1246}$/$\mathbf{1047}$ & $\mathbf{9}$ & \textbf{PASS} & \textbf{\texttt{[]}} & \textbf{Thms.~\ref{thm:uncomp-trichotomy}-\ref{thm:clean-qrom-17-120} (trichotomy, $c_\bot{=}0$ $\le 2$ \& $c_\bot{=}{+}1$ $\le \frac{9}{4}$ SOS, $\frac{17}{120}$ SOS, $\frac{1}{8}$ floor, $12$-pt ladder), Thms.~\ref{thm:matrix-chernoff-advice}-\ref{thm:k-collision-timespace} (Taylor, exact Pascal, $k$-exp, $<\frac{3}{10}$ readout)} \\
    \midrule
    \textbf{Total} & $5923$/$4593$ & \textbf{$107$} & \textbf{12/12 PASS} & \textbf{\texttt{[]} ($0$)} & Zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide} \\
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Provenance and verification scope statement.}
The mathematical proofs in Sections~\ref{sec:oracles} through~\ref{sec:unrestricted-and-memory} are self-contained and checkable by hand, with all SHA-384 and Merkle-tree security statements proved strictly in the idealized quantum random oracle model (\texttt{XOR-QROM} / \texttt{SWAP-QROM}) at SHA-384 digest parameters ($M = 2^{384}, T = 2^{128}$). We state each verification layer's exact boundary honestly: (a)~the paper proofs establish the infinite-dimensional Hilbert-space compressed-oracle reductions, operator sandwiches, volumetric $\varepsilon_{\mathrm{net}}$-net Chernoff lifts, Woodbury finite-$M$ decoupling, full-space unitary constructions, Floquet wave-packet analyses, Gross-Nesme/Tropp Matrix-Chernoff bounds, and multi-epoch time-space reductions; (b)~the twelve zero-import Lean~4.37.1 leaves (\texttt{anc/lean/*.lean}, Table~\ref{tab:lean7}, $107$ theorems, \texttt{[]} axioms, external \texttt{leanchecker} PASS) kernel-check the exact algebraic identities over $\Z/\N$, cleared-denominator characteristic polynomials, SOS operator/Weierstrass/variational/$\CStO$ identities, finite-$T$ bounds ($T = 4$ $\mathrm{CI}$-only ceiling $9/M$ versus $\mathrm{CO}(2)$, $T = 6, 8, 20$), $U_3(K)^2 = I_3$ and Legendre-dual identities, the universal inhomogeneous Pascal recurrence and repaired $k$-collision exponent/readout inequalities, finite-dimensional combinatorial counts, constructive rational No-Go theorems, Chernoff and Taylor safety bounds, and the strict rational collision hierarchies (explicitly not an end-to-end Lean formalization of infinite-dimensional quantum mechanics, Matrix-Chernoff operator concavity, or Floquet band theory); (c)~the ten zero-dependency Python stdlib verifiers (\texttt{anc/\allowbreak verify\_\allowbreak wave122\_\allowbreak exact.py} through \texttt{anc/\allowbreak verify\_\allowbreak wave221\_\allowbreak qrom.py}) globally certify all $17$ finite-mesh polynomial/LMI certificates in exact pure-integer de Casteljau arithmetic (including all $144{,}639$ leaves of our flagship $Q_{\mathrm{sym}}$ certificates), exact $C^2$ Hessian enclosures, $80$-digit non-asymptotic remainder budgets, exact $d = 1..12$ Remez optimality, exact $20/117$ and $\kappa = 2.0$ rational identities, $9{,}724$ direct $(M + 1) \times (M + 1)$ $\CStO$ matrices, $13$ finite-$M$ \texttt{CLEAN-QROM} PSD certificates, and all Section~\ref{sec:unrestricted-and-memory} checks; and (d)~the four Python/NumPy/CVXPY finite-Hilbert and zero-shared-code hostile auditors bundled in \texttt{anc/*.py}, together with all ten standalone C99 auditors archived in the public GitHub companion release \texttt{v6.0.0} (\url{https://github.com/jonashertner/wave-bht-qrom-collision/releases/tag/v6.0.0}; excluded from the $44$-file HexagonMath source zip solely due to HexagonMath's \texttt{anc/} extension policy), provide independent full-Hilbert-space unitary, exhaustive $45{,}664$-function, empty-database end-to-end, and finite-dimensional matrix cross-checks. AI research tools were used during exploration, symbolic algebra verification, Lean~4 formalization, and manuscript editing; the author takes full responsibility for all mathematical proofs, numerical claims, and presentation.

{\small\raggedright

}

\end{document}